\documentclass[11pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext}
\usepackage[smallerops]{newtxmath}
\usepackage[scr=rsfs]{mathalpha}
\usepackage{microtype}
\usepackage{array,longtable,fancyvrb,multicol}
\usepackage[a4paper,hmargin=24mm,top=24.5mm,bottom=24.5mm,
            headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{booktabs,graphicx,caption,enumitem,needspace,xcolor,fancyhdr}
\usepackage[unicode,bookmarksopen=false,bookmarksnumbered=true,
            colorlinks=true,linktoc=all]{hyperref}
\usepackage{bookmark}
\definecolor{linkblue}{HTML}{154867}
\definecolor{citegreen}{HTML}{126055}
\definecolor{running}{HTML}{364452}
\hypersetup{
  pdftitle={Spectral stability of viscous ideal-gas shocks of arbitrary strength},
  pdfsubject={One-dimensional Navier--Stokes--Fourier equations. AI-generated candidate proof.},
  pdfauthor={Zizhuo Wang (project initiator)},pdfkeywords={viscous shock, ideal gas, spectral stability, adjoint equation, resolvent},
  linkcolor=linkblue,citecolor=citegreen,urlcolor=citegreen,pdfdisplaydoctitle=true
}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi

\newcommand{\InitiatorName}{Zizhuo Wang}
\newcommand{\ManuscriptDate}{December 2026}

\bookmarksetup{depth=3}
\setlist{itemsep=.3em,topsep=.4em,parsep=0pt,leftmargin=2em}
\setlist[enumerate]{label=\textup{(\roman*)},ref=\textup{(\roman*)}}
\renewcommand{\arraystretch}{1.08}
\renewcommand{\sectionmark}[1]{\markboth{\thesection.\enspace #1}{}}
\renewcommand{\subsectionmark}[1]{}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.4ex \@plus .2ex}%
  {\normalfont\large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -.7ex \@minus -.2ex}{.85ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries\raggedright}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-2ex \@plus -.6ex \@minus -.2ex}{.6ex \@plus .2ex}%
  {\normalfont\normalsize\itshape\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\enspace}
\makeatother

\newenvironment{statement}[2]{%
  \par\addvspace{.72\baselineskip}\Needspace{3.6\baselineskip}%
  \phantomsection\label{result:#1}\noindent\textbf{#2.}\enspace\itshape\ignorespaces
}{\par\addvspace{.55\baselineskip}}
\newcommand{\proofstart}[1]{%
  \par\addvspace{.45\baselineskip}\Needspace{3\baselineskip}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\paragraphhead}[1]{%
  \par\addvspace{.48\baselineskip}\Needspace{3\baselineskip}%
  \noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\manuscriptsection}[2]{%
  \par\Needspace{7\baselineskip}\section{#1}\markboth{\thesection.\enspace #2}{}}
\newcommand{\unsection}[1]{%
  \section*{#1}\markboth{#1}{}\addcontentsline{toc}{section}{#1}}
\newcommand{\proofpart}[1]{\subsection*{#1}\pdfbookmark[2]{#1}{front.\thefrontitem}}
\newcounter{frontitem}
\newenvironment{datatable}[2]{%
  \par\medskip\noindent\begin{minipage}{\linewidth}\normalfont\small\centering
  \captionsetup{type=table,position=above}\caption{#2}\label{tab:#1}%
  \setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.18}%
}{\end{minipage}\par\medskip}
\newcommand{\suppfile}[2]{\hyperref[supp:#1]{#2}}
\newcommand{\fileref}[1]{\texttt{#1}}

\newcommand{\GitHubRepo}{}
\newcommand{\ArchiveSHA}{}
\newcommand{\ReleaseTag}{v1.1.0}
\newcommand{\ArchiveName}{verification-\ReleaseTag.zip}
\renewcommand{\GitHubRepo}{areink/ideal-gas-shock-stability}
\renewcommand{\ArchiveSHA}{5357c8c26f2c95729a6346b2588075288f46f90504e53214c396fdfec5f27e2d}
\newcommand{\ReleaseAddress}{https://github.com/\GitHubRepo/releases/tag/\ReleaseTag}
\newcommand{\DownloadAddress}{https://github.com/\GitHubRepo/releases/download/\ReleaseTag/\ArchiveName}
\newcommand{\ArchiveLink}[2]{%
  \ifx\GitHubRepo\empty\hyperref[app:files]{#1}\else\href{\DownloadAddress}{#2}\fi}
\newcommand{\editionline}{%
  Citation revision of~\ReleaseTag\enspace\textperiodcentered\enspace\ManuscriptDate%
  \enspace\textperiodcentered\enspace\hyperref[app:overview]{Appendices A--I}%
  \enspace\textperiodcentered\enspace\ArchiveLink{Verification files}{Download verification files (ZIP)}}
\newsavebox{\repoaddressbox}
\newcommand{\repoaddress}{%
  \sbox{\repoaddressbox}{\footnotesize\ttfamily github.com/\GitHubRepo}%
  \href{\ReleaseAddress}{%
  \ifdim\wd\repoaddressbox>\linewidth
    \resizebox{\linewidth}{!}{\usebox{\repoaddressbox}}%
  \else\usebox{\repoaddressbox}\fi}}
\newcommand{\archivepanel}{%
  \par\medskip\noindent
  \begin{minipage}{\linewidth}
  \phantomsection\label{app:files}%
  \pdfbookmark[1]{Verification files}{download}%
  {\color{linkblue}\hrule height .55pt}\medskip
  \noindent\textbf{Verification files}\hfill{\small Release \ReleaseTag}\par
  \smallskip
  \ifx\GitHubRepo\empty
    \noindent The accompanying archive \texttt{\ArchiveName} contains the verification
    programs, input tables, recorded calculations and complete \LaTeX{} source.\par
  \else
    \noindent\href{\DownloadAddress}{\textbf{Download \texttt{\ArchiveName}}}\enspace
    Programs, inputs, logs and the original \ReleaseTag{} source.\par
    \smallskip\noindent\repoaddress\par
  \fi
  \ifx\ArchiveSHA\empty\else
    \smallskip\noindent{\footnotesize SHA-256\quad\texttt{\ArchiveSHA}}\par
  \fi
  \medskip{\color{linkblue}\hrule height .4pt}
  \end{minipage}\par}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{R}[1]{>{\raggedleft\arraybackslash}p{#1}}
\newcolumntype{C}[1]{>{\centering\arraybackslash}p{#1}}
\newcommand{\entryheading}[2]{\Needspace{8\baselineskip}\section{#1}\sectionmark{#2}}
\newcommand{\filetag}[2]{\hyperref[file:#1]{#2}}
\newcommand{\fileentry}[2]{\par\noindent\phantomsection\label{file:#1}\texttt{#2}\par}
\newcommand{\smallhead}[1]{\par\addvspace{.7\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}
\DefineVerbatimEnvironment{Commands}{Verbatim}{fontsize=\small,xleftmargin=1em}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Spectral stability of viscous ideal-gas shocks of arbitrary strength}{cover}
\begin{center}
  {\fontsize{20}{23.8}\selectfont\bfseries
    Spectral stability of viscous ideal-gas shocks\\
    of arbitrary strength\par}
  \vspace{.3em}
  {\large\itshape An AI-generated candidate proof\par}
  \vspace{.52em}
  {\hyperref[sec:contributions]{\textcolor{black}{Project initiated by \InitiatorName}}\par}
  {\small Main argument and manuscript generated by OpenAI's GPT models via Codex, with input from Danus.\par}
  \vspace{.25em}
  {\small \editionline\par}
\end{center}
\begingroup
\setlength{\abovedisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 1pt}
\setlength{\jot}{2pt}
\begin{quotation}\small\noindent\textsc{Abstract.}\enspace This paper proposes a computer-assisted proof of spectral stability for viscous Lax shocks of the one-dimensional Navier--Stokes--Fourier equations for a calorically perfect gas. For every finite shock strength and all positive constant material coefficients, the claim is that the spectrum meets the closed right half-plane only at zero, where the translation mode spans the kernel. An unstable eigenvalue would force a weaker shock with the same coefficients to have a nonzero imaginary eigenvalue. The argument excludes such modes by a weighted energy estimate or an adjoint flux coupled, when needed, to a downstream trace inequality. Integer interval arithmetic covers continuous parameter sets without sampling the spectral parameter. The paper also characterizes the range at zero and gives sharp resolvent estimates near the origin.
\end{quotation}
\smallskip
\noindent{\small\textit{2020 Mathematics Subject Classification.}
  Primary 35B35, 76L05. Secondary 35P05, 35Q30.\par}
\noindent{\small\textit{Key words and phrases.}
  Viscous shock, ideal gas, spectral stability, adjoint equation, resolvent, interval arithmetic.\par}
\unsection{Introduction and main result}\label{sec:0}

Let \(R,C_v,\mu,\kappa>0\) denote the gas constant, specific heat at constant volume, viscosity and thermal conductivity. In Lagrangian coordinates on the line, specific volume \(v\), velocity \(u\) and specific total energy \(E\) satisfy
\[
\begin{aligned}
 v_t-u_x&=0,\\
 u_t+p_x&=(\mu u_x/v)_x,\\
 E_t+(pu)_x&=(\mu u u_x/v+\kappa\theta_x/v)_x,\qquad
 e=E-u^2/2=C_v\theta,\quad p=R\theta/v.
 \end{aligned}
\]

Here \(\theta,e,p\) denote absolute temperature, specific internal energy and pressure. Write \(U=(v,u,E)\), \(F=(-u,p,pu)\) and \(G(U,U_y)=(0,\mu u_y/v,\mu u u_y/v+\kappa\theta_y/v)\). Let \(U(t,x)=S(y)\) be a smooth, nonconstant traveling wave, where \(y=x-s_{\rm ph}t\) and \(v,\theta>0\). Assume that the endstates \(U_\pm\) also have positive specific volume and temperature. Set
\[
g=R/C_v,\qquad \gamma=1+g,\qquad
  \nu=\kappa/(\mu C_v),\qquad c_\pm=\sqrt{\gamma p_\pm/v_\pm}.
\]

The endstates satisfy the Rankine--Hugoniot relation \(F(U_+)-F(U_-)=s_{\rm ph}(U_+-U_-)\) and one of the two strict Lax inequalities
\[
\begin{array}{ll}
     -c_+<s_{\rm ph}<-c_- &\text{family 1},\\
      c_+<s_{\rm ph}<c_- &\text{family 3}.
 \end{array}
\]

Consider the linearized operator on \(L^2(\mathbb R;\mathbb C^3)\) with
\[
\begin{aligned}
 D(L_S)&=H^1(\mathbb R)\times H^2(\mathbb R)\times H^2(\mathbb R),\\
 L_S h&=\partial_y\{s_{\rm ph}h-DF(S)h+
                 D_1G(S,S')h+D_2G(S,S')\partial_y h\}.
 \end{aligned}
\]

All derivatives in the operator domain are understood in the distributional sense.

\begin{statement}{main}{Main theorem}
For every such profile \(S\), if \(h\in D(L_S)\) and
\[
L_Sh=\lambda_{\rm ph} h,\qquad
             \Re\lambda_{\rm ph}\ge0,\qquad\lambda_{\rm ph}\ne0,
\]
then \(h=0\). In particular,
\[
\boxed{\ \sigma_{\rm p}(L_S)\cap
                      \{\Re\lambda_{\rm ph}>0\}=\varnothing .\ }
\]

At zero we have \(\ker L_S=\mathbb C S'\) and \(S'\notin\operatorname{Ran}L_S\).

\end{statement}

We impose no uniform bounds on ratios of the coefficients. The endstates may approach the boundary of the physical region but must retain positive temperature and specific volume. The result concerns finite shocks and one-dimensional perturbations. It makes no assertion about nonlinear stability.

\begin{statement}{full}{Corollary on the full spectrum}
For every such profile,
\[
\sigma(L_S)\cap\{\Re\lambda_{\rm ph}\ge0\}=\{0\},\qquad
 \operatorname{Ran} L_S=\partial_y H^1(\mathbb R;\mathbb C^3).
\]

\end{statement}

The range is dense and nonclosed. Zero is not isolated. Every negative real number sufficiently close to zero is an eigenvalue with a two-dimensional eigenspace. Along the positive real axis the \(L^2\) resolvent norm grows like \(\lambda_{\rm ph}^{-3/2}\). Projecting the output off the translation mode reduces this order to \(\lambda_{\rm ph}^{-1}\). The local assertions at zero use only the profile and endstate analysis of Section~\hyperref[sec:1]{1} and the argument of Section~\hyperref[sec:17]{17}. They are independent of the interval calculations. At large imaginary frequencies the real part of the rightmost spectral boundary tends to \(-p_{\rm up}/\mu\), where \(p_{\rm up}\) is the upstream pressure. Section~\hyperref[sec:17]{17} gives both boundary curves and global resolvent bounds.

\stepcounter{frontitem}\proofpart{Outline of the proof}

\paragraphhead{Step 1. Reduction to the imaginary axis}
Section~\hyperref[sec:1]{1} normalizes a first-family profile so that \(V=1-z\) and \(z'>0\). The endpoints satisfy
\[
z_-=z_0,\quad z_+=Z,\qquad
  0<z_0<1/(2+g),\qquad z_0+Z=2/(2+g).
\]

For fixed \(g,\nu\), increasing \(z_0\) decreases the shock strength \(Z-z_0\). On each compact interval of strict Lax shocks, the integrated determinant is nonzero at the origin and a uniform high-frequency bound holds. In the open right half-plane its zeros retain their local total multiplicity under small perturbations. If \(Z-z_0\le g/[8(g+2)^2]\), the weight \(z^{-7}\) rules out nontrivial decaying modes of the integrated problem in the closed right half-plane for every \(\nu>0\). Thus the existence of an eigenvalue in the open right half-plane would force a weaker shock to have a nonzero purely imaginary eigenvalue. This step requires control along a full interval of shock strengths.

\paragraphhead{Step 2. Exclusion of a mode decaying at both ends}
Let \(D\) solve the adjoint of the integrated eigenvalue equation. The dimensions of the two decaying subspaces add up to the dimension of the system. Hence a nontrivial solution decaying at both ends exists for the original system if and only if one exists for its adjoint. It would suffice to construct a real-valued quadratic form \(\Phi(z,D)\) such that every such nontrivial adjoint solution satisfies
\[
\lim_{z\downarrow z_0}\Phi=0,\qquad
 \frac{d\Phi}{dz}>0,\qquad
 \lim_{z\uparrow Z}\Phi=0.
\]

These three conditions are incompatible. Alternatively, it suffices to have a nonnegative derivative on \(z_0<z<z_c\) and to prove \(\Phi(z_c)<0\) for every nontrivial solution decaying on the right. Piecewise weights must also satisfy \(\Phi(z_j+)\ge\Phi(z_j-)\). The left interval then requires a sign for the derivative, whereas the right half-line requires control of the position of the decaying subspace.

At nonzero imaginary frequency the adjoint system supplies a primitive by the algebraic formula
\[
R=\frac{U}{\lambda}(q_r+H y_0),\qquad
 R_z=A_r+B_r-H\psi,\qquad
 \Re\{R\overline{(q_r+H y_0)}\}=0.
\]

Here \(U=z'\) and \(\lambda\) is the normalized spectral parameter. The five other components are defined in \eqref{eq:A7}. In Section~\hyperref[sec:4]{4} we add cross terms to \(\Phi\) involving \(R\). Upon differentiation the explicit frequency dependence cancels. The sign of the derivative can then be checked using only the profile, the weights and their derivatives.

\paragraphhead{Step 3. Construction of the weights}
In the regime requiring a finite cutoff, once the other weights have been fixed, the remaining scalar weight \(F_s\) must satisfy
\[
(F_s)_z>L_x+\frac{2}{D_y}
        \left(\frac{F_s-C_s}{W}+(C_s)_z+
                u\{K_*A_H l-Q(P_*,Y_*)/2\}\right)^2 ,
        \qquad D_y>0.
\]

At the same time, the value of \(F_s\) at the cutoff must lie below the bound in \eqref{eq:5.10}. We reconcile these requirements by bounding the right-hand side on each subinterval by a convex quadratic in the ratio of an affine function to the profile coordinate. The two endpoints suffice provided the coefficient bounds hold on the entire subinterval. Section~\hyperref[sec:2]{2} obtains these bounds from the convexity of a profile secant and its differential equation. Sections~\hyperref[sec:7]{7}--\hyperref[sec:11]{11} treat degenerating denominators near the boundary of parameter space and reduce the remaining checks to finitely many inequalities. In the other flux regimes we verify positivity of a four-by-four matrix along the full profile.

\stepcounter{frontitem}\proofpart{Partition of parameter space}

Put \(\nu_c=\max\{2,1+2g\}\). For each fixed profile the table specifies where nonzero eigenvalues are excluded. At a shared boundary either applicable result suffices.

\begin{datatable}{0.1}{Regions free of nonzero eigenvalues for a fixed shock.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lcll@{}}
\toprule
Parameters & Strength & Excluded region & Result \\
\midrule
\(0<g\le2,\ 0<\nu\le\nu_c\) & All & Closed right half-plane & Proposition~\hyperref[result:3.2]{3.2} \\
\(0<g<2,\ \nu>\nu_c\) & \(Z>1/2\) & Imaginary axis & Proposition~\hyperref[result:11.1]{11.1} \\
\(0<g<2,\ \nu>\nu_c\) & \(Z\le1/2\) & Imaginary axis & Proposition~\hyperref[result:12.1]{12.1} \\
\(g\ge2,\ \nu\ge3\) & All & Imaginary axis & Proposition~\hyperref[result:13.1]{13.1} \\
\(g\ge2,\ 1/3\le\nu\le3\) & All & Imaginary axis & Proposition~\hyperref[result:14.1]{14.1} \\
\(g\ge2,\ 0<\nu\le1/3\) & All & Imaginary axis & Proposition~\hyperref[result:15.1]{15.1} \\
\bottomrule
\end{tabular}
\end{datatable}

\begin{figure}[!ht]
  \centering
  \includegraphics[width=0.79\linewidth]{regions.pdf}
  \caption{Parameter regions for the proof. The labels refer to sections.
  In the upper left region use Section~\ref{sec:11} for \(Z>1/2\)
  and Section~\ref{sec:12} for \(Z\le1/2\).
  The axes extend to infinity. Table~\ref{tab:0.1} specifies the boundary cases.}
  \label{fig:regions}
\end{figure}

When \(0<g\le g_*\) and \(Z\le1/2\), Theorem~\hyperref[result:1.2]{1.2} also rules out nonzero eigenvalues in the closed right half-plane by a single scalar weight. Here \(g_*\) is approximately \(0.4721654\). This argument is independent of Section~\hyperref[sec:12]{12}.

Section~\hyperref[sec:17]{17} combines these results with continuation in strength and treats zero separately. For alternatives on a fixed wave, Theorem~\hyperref[result:16.5]{16.5} corrects the flux using algebraic inequalities on the imaginary axis. Theorem~\hyperref[result:16.6]{16.6} requires only a nonnegative derivative along local solutions there, with the same endpoint and matching conditions. It gives the correction in \eqref{eq:16.27}. Proposition~\hyperref[result:16.4]{16.4} varies the right boundary condition, and Proposition~\hyperref[result:16.1]{16.1} gives a direct estimate for Sections~\ref{sec:12}--\ref{sec:15}.

Sections~\ref{sec:18}--\ref{sec:20} study thermal weights, thresholds for the energy method and sharp profile bounds. The \hyperref[result:main]{main theorem} uses none of these results.

\paragraphhead{Notation}
From Section~\hyperref[sec:1]{1} onward, a prime denotes differentiation in the normalized spatial variable \(\xi\). A subscript \(z\) denotes differentiation with respect to the monotone profile component. The common profile variables are \(V=1-z,\ P=g\mathfrak e,\ U=z',\ H=P_z\). After \eqref{eq:A1}, lowercase \(e\) denotes \(V/\nu\). Sections~\hyperref[sec:2]{2} and \hyperref[sec:4]{4}--\hyperref[sec:11]{11} use \(x=(z-z_0)/(Z-z_0)\) and keep \(t=B/b\) fixed. Sections~\hyperref[sec:12]{12}--\hyperref[sec:15]{15} use \(t\) as a profile coordinate and redefine several local symbols, including \(B,q\). In Section~\hyperref[sec:3]{3}, \(x,y\) are dimensionless variables for the direct energy estimate.

\stepcounter{frontitem}\proofpart{Relation to earlier work}

Humpherys and Zumbrun~\cite{HZ} proved small-amplitude spectral stability for dissipative symmetric hyperbolic--parabolic systems. For the ideal gas Lemma~\hyperref[result:1.1]{1.1} gives an explicit weak-shock interval independent of \(\nu>0\).

For viscous Lax 3-shocks of a nonreacting ideal gas, Lyng and Zumbrun~\cite[p.~30, after Proposition~2.7]{LZ} found the stability index consistent with stability at every strength. The index alone does not rule out unstable conjugate pairs.

Humpherys, Lyng and Zumbrun~\cite{HLZ} obtained a limiting problem, uniform high-frequency bounds and numerical evidence for stability. Their broad survey sampled \(\gamma\in[1.2,3]\) and, in our notation, \(\nu\in[0.2,5]\). They also tested selected physical parameters. They left rigorous verification open \cite[p.~6 and Sections~6.1--6.2]{HLZ}. For multidimensional numerical results see~\cite{HLZM}. Here we consider all positive coefficient ratios and all finite strengths in one space dimension.

Humpherys~\cite[Sections 1.5--1.8, Theorem 1.1 and Corollary 1.2]{H} proved nonvanishing of the limiting integrated Evans function in the region specified in equation (1.10) of that paper,
\[
0<g<2,\qquad 2/3<\nu<5,\qquad g\ge\Gamma_E(\nu).
\]

This implies integrated Evans stability of sufficiently strong finite shocks on each compact subset of that region. In~\cite{H}, \(\Gamma=g\) and (1.8)--(1.9) define \(\Gamma_E\). Normalizing the upstream specific volume to one as in~\cite{HLZ,H} gives the downstream volume and upstream Mach number
\[
 v_+^{\rm ref}=\frac{B+z_0}{1-z_0},\qquad B=\frac{g}{g+2},\qquad
 \mathcal M_-^2=\frac{2}{(g+2)(v_+^{\rm ref}-B)}
               =\frac{1-z_0}{(1+g)z_0}.
\]
Thus \(0<z_0<1/(2+g)\) corresponds exactly to \(B<v_+^{\rm ref}<1\), or \(1<\mathcal M_-<\infty\) \cite[Appendix~D]{HLZ}. The limit \(z_0=0\) has zero upstream temperature and is outside our theorem. Sections~\hyperref[sec:1.3]{1.3} and~\hyperref[sec:evans]{17.3.1} explain the two Evans function conventions at zero.

\paragraphhead{Role of the computation}
Barker and Zumbrun~\cite[Theorem~1.1]{BZ} verified Evans stability for seven isentropic shocks at \(\gamma=5/3\) by interval arithmetic. Our finite tests certify inequalities over closed boxes after the spectral parameter has been eliminated. A failed test may call for subdivision or a different estimate. It supplies no unstable eigenvalue. The \hyperref[sec:calculations]{computational index} identifies the programs and records.
\endgroup

\Needspace{9\baselineskip}
\unsection{Contributions and provenance}\label{sec:contributions}
\paragraphhead{Project initiation}
\InitiatorName{} selected the problem, asked that the argument cover shocks of
arbitrary finite strength and requested reproducible computations. The initiator
has not yet independently verified the full argument.

\paragraphhead{Mathematical development and writing}
Danus~\cite{D} contributed to the choice of coordinates, spectral continuation
and energy estimates in Sections~\ref{sec:1} and~\ref{sec:3}.
OpenAI's GPT models, working through Codex, developed the main argument,
implemented the computational checks and drafted the paper and its appendices.

\paragraphhead{Revision and verification}
A further AI-assisted review found the errors documented in the
\href{https://github.com/areink/ideal-gas-shock-stability/blob/97bf79362b504eec915168222a39c002b70503f4/ERRATA.md}{v1.0.0 errata}.
Version~\ReleaseTag{} revises Lemma~\hyperref[result:B.3]{B.3} and
Sections~\hyperref[sec:16]{16}--\hyperref[sec:18]{18} and~\hyperref[sec:20]{20}.
The finite calculations have been replayed. The candidate proof remains open to independent mathematical review. It has not been peer reviewed, checked in full by Danus or formalized in a proof assistant.

\clearpage
\phantomsection
\label{main:toc}\pdfbookmark[1]{Contents}{toc}
\markboth{Contents}{}
\begingroup\small\tableofcontents
\par\addvspace{.8em}\noindent
\hyperref[app:overview]{\textbf{Appendices A--I and verification guide}}\hfill
\textbf{\pageref{app:overview}}\par
\endgroup\setcounter{tocdepth}{1}
\markboth{Contents}{}
\vspace{.85em}
\noindent\textit{Guide to the proof.}
The \hyperref[result:main]{main theorem} is on page~\pageref{result:main}.
Table~\ref{tab:0.1} and Figure~\ref{fig:regions} on page~\pageref{fig:regions}
give the parameter ranges.
The proof for all strengths is assembled in
\hyperref[sec:17.1]{Sections~17.1--17.2} on pages~\pageref{sec:17.1}--\pageref{sec:17.2}.
The \hyperref[result:17.1]{full spectrum} and
\hyperref[result:17.3]{resolvent bounds} are treated in
\hyperref[sec:17.3]{Sections~17.3--17.7}.
The \hyperref[sec:calculations]{computational index} begins on
page~\pageref{sec:calculations}. For the \hyperref[ap:H]{verification guide},
see page~\pageref{ap:H}.
\clearpage
\manuscriptsection{From the linearized operator to the imaginary axis}{Reduction to the imaginary axis}\label{sec:1}

We reduce the problem to an adjoint system at nonzero imaginary frequency. We evaluate an integrated determinant at zero, split the Fourier transform into two regions at high frequency and use a scalar weight to symmetrize the weak-shock problem. Every compactness argument in this section fixes \(g,\nu>0\) and restricts the strength to a compact subinterval of the strict Lax range.

\begin{statement}{reduction}{Reduction theorem}
If a shock in the \hyperref[result:main]{main theorem} has an eigenvalue in the open right half-plane, then a strictly weaker shock with the same \(g=R/C_v,\ \nu=\kappa/(\mu C_v)\) admits a nontrivial solution of \eqref{eq:A7} decaying at both ends for some \(\lambda=i\omega,\ \omega>0\).

\end{statement}

\Needspace{5.3\baselineskip}

\subsection{Scaling and profile equations}\label{sec:1.1}

Let \(N=\operatorname{diag}(1,-1,1)\). Since \(F(NU)=-NF(U),\ G(NU,-NU_y)=-NG(U,U_y)\), the transformation \(S(y)\mapsto NS(-y),\ s_{\rm ph}\mapsto-s_{\rm ph}\) conjugates the two linearized operators by a bounded isomorphism. The Euler characteristic speeds are \(0,\ \pm\sqrt{(1+g)p/v}\), so reflection maps the third family to the first. For a first-family shock set
\[
\sigma=-s_{\rm ph},\qquad a_*=v_-+p_-/\sigma^2,\qquad u_*=u_--\sigma v_-.
\]

Introduce the variables
\[
\xi=a_*\sigma y/\mu,\quad
 \lambda=\mu\lambda_{\rm ph}/(a_*\sigma^2),\quad
 (V,\mathsf u,\mathsf E)=
 \left(\frac v{a_*},\frac{u-u_*}{a_*\sigma},
 \frac{E-u_*u+u_*^2/2}{(a_*\sigma)^2}\right).
\]

The normalized internal energy is \(\mathfrak e=\mathsf E-\mathsf u^2/2\) and the pressure is \(\pi=g\mathfrak e/V\). Denote the linear part of the affine change of state by \(M_0\). Multiplying the physical flux \(s_{\rm ph}U-F+G\) by \(M_0/\sigma\) gives, up to an additive constant vector,
\[
\mathcal C=\left(-V+\mathsf u,\ 
 -\mathsf u-\pi+\mathsf u'/V,\
 -\mathsf E-\pi\mathsf u+(\mathsf u\mathsf u'+\nu\mathfrak e')/V\right).
\]

Primes denote derivatives in \(\xi\). In the third component we have subtracted \(u_*\) times the momentum flux from the energy flux. Reflection, the constant linear transformation and the positive change of scale are bounded isomorphisms on both \(L^2\) and \(H^1\times H^2\times H^2\). Only the two components of order two mix. The linearized eigenvalue equation is therefore \((\delta\mathcal C)'=\lambda\eta\), where \(\eta\) is the perturbation of the normalized conservative variables.

Set \(z=1-V,\ z_0=z_-,\ Z=z_+,\ b=1-Z,\ B=g/(2+g)\). The first flux component gives \(\mathsf u=V\) on the profile. The second and third components of the constant flux show successively that \(V',\mathfrak e'\) have limits at both ends. Since the state has limits, these derivatives tend to zero. The upstream normalization and the strict Lax inequalities imply
\[
z_0=\frac{p_-}{v_-\sigma^2+p_-}\in(0,1/(2+g)),\quad
 \mathfrak c=z_0-(1+g/2)z_0^2,\quad
 Z=1-B-z_0,\quad b=B+z_0.
\]

Indeed, the second component of the flux at the left end is \(-1\) and the third is \(-1/2-\mathfrak c/g\). Thus
\begin{equation*}
V'=P-zV,\qquad P'=e E_1,\qquad
 P=g\mathfrak e,\quad E_1=P-gz^2/2-\mathfrak c,\quad e=V/\nu.
\tag{A1}\label{eq:A1}
\end{equation*}

The equilibrium equation \(z(1-z)=gz^2/2+\mathfrak c\) has roots \(z_0,Z\), which are distinct by the strict Lax inequalities. The variable \(E_1\) will be denoted by \(E\) in \hyperref[sec:4]{Section 4}.

\paragraphhead{Range of the profile}
Write
\[
U=z',\qquad J_0=(1+g/2)(z-z_0)(Z-z)=U+E_1.
\]

First, \(V<1\). Otherwise the profile would attain a maximum of at least one at a finite point, contradicting \(V'=P-zV>0\) there. Set \(W_1=V'\). Then
\[
W_1'=(V-z)W_1+eE_1,\qquad E_1'=gz W_1+e E_1.
\]

Both off-diagonal entries are positive, and both components tend to zero at infinity. They cannot vanish simultaneously by uniqueness. If both were nonnegative anywhere, they would immediately become positive and remain so to the right. Then \(E_1\) would increase, a contradiction. Applying the same argument to the negative vector excludes the opposite cone. The ordering of the endstates now gives \(U,E_1>0\) and hence \(z_0<z<Z\).

For the classical existence result see Gilbarg~\cite{G} and \cite[Section~2.5]{HLZ}. We give the argument in the present coordinates. Each admissible \(z_0\) determines a unique connection up to translation. In backward time the open region
\[
z_0<z<Z,\qquad gz^2/2+\mathfrak c<P<z(1-z)
\]
is invariant. On its two open sides the backward derivatives are respectively \(\dot E_1=gzU>0\) and \(\dot U=eE_1>0\). The vertices are equilibria. Along a backward orbit both \(z,P\) decrease, so their limits exist and give the left equilibrium. Start backward trajectories at interior points tending to the right vertex and translate each trajectory so that \(z=(z_0+Z)/2\) at the origin. By continuous dependence, the time from the initial point to this midpoint tends to infinity. Uniform derivative bounds on the compact closure yield, by a diagonal argument, an entire orbit in the closure. Strict inward pointing on the sides and uniqueness at the vertices exclude contact with the boundary at finite time. Monotonicity gives the two endstates. For uniqueness use
\[
P_z=\frac{(V/\nu)(P-gz^2/2-\mathfrak c)}{zV-P}.
\]

The right-hand side is strictly increasing in \(P\). Once two graphs separate, they cannot meet again at \(Z\). The same compactness argument and uniqueness give continuous dependence on \(z_0\), locally uniformly in space, once we fix the midpoint.

\paragraphhead{Slope bounds}
Put \(\rho=E_1/U,\ X=z/V,\ H=P_z=e\rho\). Then
\begin{equation*}
\rho'=V\left\{\rho(\rho+1-\nu)/\nu+X(\rho-g)\right\}.
\tag{A2}\label{eq:A2}
\end{equation*}

For comparison, the slope variable of \cite[Lemma~2.2]{H} corresponds to \(U/J_0=1/(1+\rho)\) on the limiting profile. We claim that \(\max(0,\min(g,\nu-1))\le\rho\le\max(g,\nu-1)\). Above the upper bound \(M\) the solution continues to increase, and \(\rho'\ge b\rho(\rho-M)/\nu\) forces blowup in finite time. If the lower bound is positive, then below it \(\rho'\le-z_0(g-\rho)\) forces the solution to become nonpositive. Denote the roots of the quadratic in braces by \(r_-<0<r_+\), viewed as functions of \(X\). The identities
\[
\rho'=a(\rho-r_+),\quad a=V(\rho-r_-)/\nu,\quad
 \rho(\xi)-r_+(X(\xi))=\int_\xi^\infty
 e^{-\int_\xi^s a}\frac{d}{ds}r_+(X(s))\,ds
\]
show that \(\rho\) increases for \(\nu<1+g\), decreases for \(\nu>1+g\) and is identically \(g\) in the equality case. Indeed, \(a\) has a positive lower bound on a fixed profile, \(X\) increases and \(dr_+/dX\) has the sign of \(g-r_+\). The two limiting values must be the corresponding positive roots by \eqref{eq:A2}. In particular, when \(\nu\ge1+g\), the function \(H\) is nonincreasing and \(H+e\le V\).

The identity \(U=J_0/(1+\rho)\) yields exponential convergence at both ends. The rate can be chosen uniformly on compact subintervals of the strict Lax range because \(Z-z_0\) stays away from zero there. Equation \eqref{eq:A1} gives the corresponding estimates for all derivatives used below. In particular, \(|E_1|+|E_1'|+|U'|\le C U\).

\Needspace{5.3\baselineskip}

\subsection{Integrated coordinates and the limiting systems}\label{sec:1.2}

Kawashima and Matsumura~\cite{KM} used integrated conservation laws to study the asymptotic stability of ideal-gas shocks for perturbations of zero integral. In the spectral problem at nonzero frequency the linearized flux supplies the primitive directly.

Let \(\lambda\ne0\). A normalized eigenfunction \(\eta\) in the original operator domain satisfies \(J'=\lambda\eta,\ J=\delta\mathcal C\in(H^1)^3\). Define
\[
H_c=J/\lambda,\qquad (f,u_1,w)=(H_{c,1},H_{c,2},H_{c,3}-V H_{c,2}).
\]

It follows that \(H_c'=\eta,\ (f,u_1,w)\in H^2\times H^3\times H^3\). We need no prior integrability assumption in \(L^1\). The variations of internal energy and pressure are \(w'+V'u_1\) and \(g(w'+V'u_1)/V-P f'/V^2\), respectively. Subtracting \(V\) times the second row of \(\lambda H_c=J\) from its third row gives
\begin{equation*}
\begin{aligned}
 (\lambda+\partial_\xi)f&=u_1',\\
 V(\lambda+\partial_\xi)u_1-z f'+g(w'+V'u_1)&=u_1'',\\
 V(\lambda+\partial_\xi)w+(Vz-\nu V')u_1'
       +(VV'-\nu V'')u_1+(E_1/g)f'&=\nu w''.
\end{aligned}
\tag{A3}\label{eq:A3}
\end{equation*}

Here we used \(P-V'=Vz,\ \nu\mathfrak e'/V=E_1/g\). Conversely, \(H_c=(f,u_1,w+Vu_1),\ \eta=H_c'\) recovers an eigenfunction of the normalized operator. This correspondence preserves nontriviality since a constant vector in \(L^2\) vanishes.

With \(Y=(f,u_1,gw,u_1',\nu g(w'-Uu_1))^\top\) the system becomes \(Y'=\mathcal M Y\), where
\begin{equation*}
\mathcal M=\begin{pmatrix}
 -\lambda&0&0&1&0\\
 0&0&0&1&0\\
 0&gU&0&0&1/\nu\\
 \lambda z&\lambda V&0&V-z&1/\nu\\
 -\lambda E_1&0&\lambda V&gVz+E_1&V/\nu
 \end{pmatrix}.
\tag{A4}\label{eq:A4}
\end{equation*}

In computing the last row from \(\nu g(w''-(Uu_1)')\), the two profile derivative terms cancel. Equation \eqref{eq:A3} gives a bounded \(Y\) whose components tend to zero at both ends. Conversely, given an exponentially decaying solution, recover the variables from the first three rows. The equation and the bounds on the coefficient derivatives give the required Sobolev regularity.

Fix \(\Re\lambda\ge0,\ \lambda\ne0\). Freeze \eqref{eq:A3} at either endstate. For a spatial exponent \(i\eta_0,\ \eta_0\in\mathbb R\), pair the three rows with \(z f,u_1,g w/(Vz)\), respectively, and take real parts. This gives
\[
\Re\lambda\{z|f|^2+V|u_1|^2+g|w|^2/z\}
   +\eta_0^2\{|u_1|^2+g\nu|w|^2/(Vz)\}=0.
\]

For \(\eta_0\ne0\) the second row then gives \(f=0\). For \(\eta_0=0\) the three rows immediately give the zero vector. Thus no spatial root lies on the imaginary axis. Deform \(\lambda\) to one and then decrease the frozen \(z\) to zero, keeping \(V>0\). At the endpoint the characteristic polynomial is proportional to \((1+j)\{V(1+j)-j^2\}\{V(1+j)-\nu j^2\}\). At each end there are consequently two roots with positive real part and three with negative real part.

\paragraphhead{Continuous choice of bases on the tails}
We give the local conjugation argument of M\'etivier and Zumbrun~\cite{MeZ}, in the form stated in \cite[Corollary~2.3]{Z}. The construction also applies near \(\lambda=0\). On the right write \(\mathcal M=\mathcal M_++E_0(\xi)\), with \(\|E_0(\xi)\|\le C e^{-\beta\xi}\) in a sufficiently small neighborhood of a fixed parameter value. There is an invertible matrix \(P_c=I+O(e^{-\alpha\xi})\) reducing the equation to \(Z'=\mathcal M_+Z,\ Y=P_c Z\) for some \(0<\alpha<\beta\). The conjugator is continuous in the shock strength and holomorphic in \(\lambda\).

To see this, let \(\mathcal L X=\mathcal M_+X-X\mathcal M_+\). Choose \(\alpha\) so that the spectrum of \(\mathcal L+\alpha I\) misses the imaginary axis. This separation persists in a neighborhood. In the variable \(x=\xi-T\ge0\) put \(Q=e^{\alpha x}(P_c-I)\). Then
\[
Q'=(\mathcal L+\alpha I)Q+e^{\alpha x}E_0(T+x)+E_0(T+x)Q.
\]

Project onto the stable and unstable subspaces of \(\mathcal L+\alpha I\). Integrate the stable equation from \(0\) to \(x\) with zero initial data and the unstable equation from \(+\infty\) to \(x\). Both convolution kernels have uniform integrable exponential bounds by the resolvent formula on fixed contours enclosing the two spectral clusters. For \(T\) sufficiently large the resulting integral operator is a contraction in the supremum norm. Its fixed point has norm \(O(e^{-\beta T})\). Uniform convergence of the iterates gives the stated parameter dependence, and smallness gives invertibility. On the left use \(-\xi\) as the independent variable.

For the corresponding integrated Evans determinant see \cite[Definition~3.7 and Proposition~3.8]{HLZ}. Near any nonzero frequency in the closed right half-plane we may thus choose bases of decaying solutions, two columns on the left and three on the right. Evaluate them at \(\xi=0\) and denote their determinant by \(D_c(\lambda,z_0)\). Projecting a basis at the central parameter value by the fixed-contour spectral projections gives the local bases. Successive integration on finite intervals then gives local continuity and holomorphic dependence on \(\lambda\). The determinant vanishes exactly when a nontrivial solution decays at both ends. Determinants from different neighborhoods need not agree.

\Needspace{5.3\baselineskip}

\subsection{The low-frequency limit}\label{sec:1.3}

For the three slow spatial exponents at either end, write \(j=\lambda\zeta\). Substitute exponential modes into the frozen system \eqref{eq:A3}, divide each row by \(\lambda\) and set \(\lambda=0\). The result is
\[
(I+\zeta\mathcal A)X=0,\qquad
 \mathcal A=\begin{pmatrix}1&-1&0\\-z/V&1&g/V\\0&z&1\end{pmatrix},
 \qquad X=(f,u_1,w)^\top.
\]

We have divided the last two rows by \(V\). The three eigenvalues of \(\mathcal A\) are \(a_i=1,1\pm\sqrt{(1+g)z/V}\). They are distinct and nonzero, so the implicit function theorem gives three analytic branches with \(\zeta_i(0)=-1/a_i\). A nonvanishing minor of order two gives an analytic choice of eigenvector. In \eqref{eq:A4} these vectors tend to \((f,u_1,gw,0,0)\). The other two roots are the eigenvalues of
\[
\begin{pmatrix}V-z&1/\nu\\gVz&V/\nu\end{pmatrix}.
\]

These are distinct, both positive on the left and of opposite signs on the right. First take \(\lambda\) small, real and positive. Then use the absence of imaginary spatial exponents throughout the punctured closed right half-plane. At zero the continued left basis consists of two fast modes. The continued right basis consists of one fast mode and two solutions tending at \(+\infty\) to independent constant modes for \(a_i=1,1+c_+,\ c_+=\sqrt{(1+g)Z/b}\).

If the five limiting columns were dependent, there would be a nonzero integrated solution tending to zero at the left and to a linear combination of the two constant modes at the right. The derivative of the conservative primitive \(H_c=(f,u_1,w+Vu_1)\) tends to zero at both ends and satisfies \(\delta\mathcal C[H_c']=0\). The mass equation gives \(f'=u_1'\). The other two rows are the linearization of \eqref{eq:A1} in \((V,\mathfrak e)\), with perturbation \((f',w'+V'u_1)\). At the right endpoint this two-dimensional system has exponents of opposite signs since its determinant is \(b\{b-(1+g)Z\}/\nu<0\). Its one-dimensional right decaying space is spanned by the derivative of the profile. Thus \(H_c\) is a constant multiple of the normalized conservative profile minus its left state.

For the corresponding jump calculation at zero upstream temperature see \cite[Proposition~8.1]{H}. Let \(L=Z-z_0\) and use brackets for the right value minus the left value. Since \([\mathfrak e]-[V]^2/2=(Z^2-z_0^2-L^2)/2=L z_0\), the right limit of \((f,u_1,w)\) is a nonzero multiple of \([V](1,1,-z_0)\). However, the row vector
\[
\left(\frac Z{bc_+},1,-\frac g{bc_+}\right)
\]
is a left eigenvector of \(\mathcal A_+\) for \(1-c_+\). It annihilates the two constant modes and takes the strictly positive value \(1+(Z+g z_0)/(bc_+)>0\) on \((1,1,-z_0)\), a contradiction. The integrated determinant therefore extends to a nonzero value at zero. By local continuity and a finite covering, all nonzero eigenvalues in the closed right half-plane stay uniformly away from zero on compact strict Lax intervals.

\Needspace{5.3\baselineskip}

\subsection{High frequencies and weak shocks}\label{sec:1.4}

\paragraphhead{High-frequency bound}
Work on a compact interval of strict Lax shocks and write \(\|\cdot\|=\|\cdot\|_{L^2}\). For \(\Re\lambda\ge0\) pair the three rows of \eqref{eq:A3} with \(V f,(V/z)u_1,\delta w\), respectively, where \(\delta>0\) will be small. Taking real parts combines the first-order coupling between mass and momentum into \(\int V'\Re(f\bar u_1)\). The transport term in the mass equation contributes \(+\int U|f|^2/2\). Integrate \(\delta E_1 f'\bar w/g\) by parts in the thermal equation. Since \(|E_1|+|E_1'|\le C U\), the sum of the absolute values of the two coupling terms is at most
\[
\tfrac14\int U |f|^2+C\|u_1\|^2+
      C\delta^2(\|w\|^2+\|w'\|^2).
\]

The diffusion terms give \(\int(V/z)|u_1'|^2+\delta\nu\|w'\|^2\) and the additional term \(\int (V/z)'\Re(u_1'\bar u_1)\). First choose \(\delta\) small enough to absorb \(C\delta^2\|w'\|^2\). Bound the remaining cross terms involving \(u_1',w'\) by small fractions of their positive squares plus \(C_\delta\|(u_1,w)\|^2\). It follows that
\begin{equation*}
\Re\lambda\|(f,u_1,w)\|^2+\int U|f|^2+\|(u_1',w')\|^2
       \le C\|(u_1,w)\|^2.
\tag{A5}\label{eq:A5}
\end{equation*}

For \(|\lambda|\ge1\) and \(|k|\le|\lambda|/2\) the identity \((ik+\lambda)\widehat f=\widehat{u_1'}\) gives \(\|f_{\rm low}\|\le 2\|u_1'\|/|\lambda|\). On the remaining frequencies use
\[
f'=(V/z)(\lambda u_1+u_1')+(g/z)(w'+V'u_1)
      -(u_1'/z)' +(1/z)'u_1'.
\]

Multiply before projecting onto the high frequencies. Divide by \(ik\) and use Plancherel's identity and \eqref{eq:A5} to obtain \(\|f_{\rm high}\|\le C\|(u_1,w)\|\). Next pair the last two rows with \(u_1,w\), add them, integrate the terms involving \(f'\) by parts and take the modulus. We obtain \(|\lambda|\|(u_1,w)\|^2\le C\|(u_1,w)\|^2\). If \(u_1=w=0\), the mass equation implies \(f=0\). This gives a uniform upper bound on the frequency of any nonzero mode.

\Needspace{4.6\baselineskip}

\subsubsection{A weak-shock bound uniform in the heat conduction ratio}\label{sec:1.4.1}

\begin{statement}{1.1}{Lemma 1.1}
Let \(g,\nu>0\). If
\[
Z-z_0\le\frac{g}{8(g+2)^2},
\]
then \eqref{eq:A3} has no nontrivial solution decaying at both ends for \(\Re\lambda\ge0\). The same scalar weight \(z^{-7}\) works for all these parameters.

\end{statement}

\proofstart{Proof}
In this subsection write \(d=g+2,\ B=g/d,\ r=d(Z-z_0)/2,\ s=dz-1\). Then
\[
-r<s<r,\quad r\le B/16,\qquad
   z=(1+s)/d,\quad V=(1+g-s)/d,\quad U+E_1=(r^2-s^2)/(2d).
\]

We first prove \(|H-gz|\le2r\). At either endpoint \eqref{eq:A2} gives
\[
H(H-1+2z)=e(gz-H).
\]

The endpoint value is therefore between \(1-2z\) and \(gz\). If \(\nu\ge1+g\), then \(H\) is nonincreasing and lies between \(B-2r/d\) and \(B+2r/d\), whence \(|H-gz|\le r\). If \(\nu\le1+g\), then \eqref{eq:A2} shows that \(H/V\) is nondecreasing and its endpoint values lie between \(gz_0/(1-z_0)\) and \(gZ/b\). Since \(z/V\) is increasing,
\[
|H-gz|\le g(Z-z_0)/b=2gr/(1+g-r)\le2r.
\]

In particular, \(H\ge B(1-r)-2r\ge13B/16\).

\paragraphhead{The real-part identity}
On the closed interval \([z_0,Z]\) take a continuous real function \(k(z)\) and a positive function \(\chi\) with \(\chi_z=-k\chi\). Write \(X=(f,u_1,w)^\top,\ [a,b]=\Re(a\bar b)\) and set
\[
H_0=\operatorname{diag}(z,V,g/z),\qquad
 K=H_0\mathcal A=\begin{pmatrix}z&-z&0\\-z&V&g\\0&g&g/z\end{pmatrix}.
\]

Divide the last two rows of \eqref{eq:A3} by \(V\) and test the system against \(\chi H_0 X\). Integrate the symmetric first-order terms by parts. Together with the zeroth-order terms \(-gUu_1/V\) and \(-Uu_1\) they give the following form with weight \(\chi U\),
\begin{equation*}
\mathcal P_k[X]=\tfrac12 X^*(kK-K_z)X-g|u_1|^2-\frac gz[u_1,w].
\tag{A6}\label{eq:A6}
\end{equation*}

Set
\[
b_T=\frac{g\nu}{Vz},\quad j=1/V-1/z-k,\quad
 a=z/V,\quad h=H/(gV),\quad D=u_1+hf.
\]

In the remaining thermal terms integrate \(\nu(Uu_1)'\) by parts as a single expression. Using \((\chi b_T)'=jU\chi b_T,\ b_T Uh=E_1/(Vz)\) and \(E_1'=U(H-gz)\), we find that these terms integrate to
\[
\int\chi\left\{b_T[w'-UD,w'+jUw]-U\frac{H-gz}{Vz}[f,w]\right\}d\xi.
\]

Diffusion in the momentum equation contributes \(\int\chi\{|u_1'|^2-kU[u_1',u_1]\}\,d\xi\). Completing the squares gives
\begin{equation*}
\begin{aligned}
 0=\int\chi\big\{&
   \Re\lambda\,X^*H_0X+|u_1'-kUu_1/2|^2\\
   &+b_T|w'+U(jw-D)/2|^2+U\mathcal Q_k[X]\big\}\,d\xi,\\
 \mathcal Q_k[X]&=\mathcal P_k[X]-\frac{H-gz}{Vz}[f,w]
                  -\frac U4\{k^2|u_1|^2+b_T|jw+D|^2\}.
 \end{aligned}
\tag{A6.1}\label{eq:A6.1}
\end{equation*}

All integrations by parts are justified on each fixed profile. The identity holds for every shock strength. We now use smallness of the jump.

\paragraphhead{Uniform lower bound}
Choose \(k=7/z,\ \chi=z^{-7}\) and write \(p=f-u_1,\ W=w/z,\ Y=W+3u_1/4\). From \eqref{eq:A6},
\[
\begin{aligned}
 2\mathcal P_k[X]&=6|p|^2+d\left(1-\frac{7s}{1+s}-\frac B2\right)|u_1|^2+8g|Y|^2\\
 &\ge D_0=6|p|^2+d\beta|u_1|^2+8g|Y|^2,\qquad
 \beta=1-\frac{7r}{1+r}-\frac B2.
 \end{aligned}
\]

Since \(r\le B/16\le1/16\), we have \(\beta\ge3/34,\ \beta\ge1-15B/16\ge1-B\) and hence \(d\beta\ge2\). Moreover, \(V\ge1/2,\ a\le1-B,\ |h-a|\le4r/g\le(1-B)/8\). By the Cauchy--Schwarz inequality the first cross term in \(2\mathcal Q_k\) costs at most
\[
\begin{aligned}
 8r |f||W|
 &\le 8r\sqrt{1/6+1/(d\beta)}
              \sqrt{1/(8g)+9/(16d\beta)}\,D_0\\
 &\le \tfrac B2\sqrt{2/3}\sqrt{(1-B)/(16B)+9/32}\,D_0
 \le \frac{\sqrt3}8D_0.
 \end{aligned}
\]

Since \(Ub_T=gE_1/(zH)\), the sum of the other two losses is a convex combination, with weights \(U/J_0,E_1/J_0\), of the following quantities,
\[
\frac{J_0 k^2}{2}|u_1|^2,\qquad
       \frac{gJ_0}{2zH}|hp+(7+h-3a/4)u_1-(8-a)Y|^2.
\]

By \(J_0\le r^2/(2d)\), the first is bounded by
\[
\frac{49r^2}{4(1-r)^2\beta}D_0
            \le\frac{49\cdot34}{900\cdot3}D_0<\tfrac34D_0
\]
for \(X\ne0\). The prefactor of the second term is at most \(dB^2/780\). Using \(h\le9(1-B)/8,\ B(7+h-3a/4)\le B\{7+3(1-B)/8\}\le7\), we bound the second term by
\[
\frac{1}{780}\left\{\frac{2(9/8)^2}{6}+
                      \frac{49\cdot34}{3}+8\right\}D_0<\tfrac34D_0.
\]

Thus \(2\mathcal Q_k\ge(1/4-\sqrt3/8)D_0\), and \eqref{eq:A6.1} forces \(X=0\).\qed

\paragraphhead{Limitation of this completion of squares}
If \(Z>1/2\), then \(z=1/2\) lies in the interior. Since \(P\) is strictly increasing, we have \(U=1/4-P>(Z-1/2)^2\) there. For \(X=(1,1,0)^\top\) and any \(k\),
\[
\mathcal Q_k[X]=1-g-\frac{Uk^2}{4}-g\nu U(1+h)^2
       <1-g-g\nu(Z-1/2)^2.
\]

Thus if \(g+g\nu(Z-1/2)^2\ge1\), no scalar weight of this form makes \(\mathcal Q_k\) pointwise positive semidefinite. For \(0<g<2\), the condition \(Z>1/2\) is equivalent to \(r>g/2\). One can always choose \(\nu\) to meet the obstruction in that case. If this completion of squares is required to work for every \(\nu>0\), then as \(g\downarrow0\) the radius in relative strength is at most \(g/2\). The radius \(g/[16(g+2)]\) of Lemma~\hyperref[result:1.1]{1.1} has the same order. This obstruction concerns only the pointwise sign of \(\mathcal Q_k\) in \eqref{eq:A6.1}.

\Needspace{4.6\baselineskip}

\subsubsection{The exact range of a scalar weight}\label{sec:1.4.2}

Fix \(0<g<2\). For \(Z\le1/2\) we ask whether, for every shock and every \(\nu>0\), one can choose a scalar weight \(\chi\) making \(\mathcal Q_k\) in \eqref{eq:A6.1} positive definite at every interior point. The weight \(\chi\) may depend on the full profile and on the coefficients. The following threshold concerns this particular criterion.

\begin{statement}{1.2}{Theorem 1.2}
Define
\[
\mathcal G(s)=\frac{(s+2)(s-1)^2}{3s-2},\qquad
 8-(2+9s_*)\mathcal G(s_*)-\mathcal G(s_*)^2=0,\qquad
 8/5<s_*<13/8.
\]

The root in this interval is unique. Set \(g_*=\mathcal G(s_*)\). Then
\[
1.60789442441657<s_*<1.60789442441658,\qquad
 0.4721654004869<g_*<0.4721654004871.
\]

The following statements are equivalent.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item \(g\le g_*\).
\item For every shock with \(Z\le1/2\) and every \(\nu>0\), the same weight \(\chi=z^{-s_*}\) makes \(\mathcal Q_k\) strictly positive definite throughout the open profile.
\item For \(Z=1/2\) there is a sequence \(\nu_j\to\infty\) such that each corresponding profile admits a positive \(C^1\) weight making \(\mathcal Q_k\) positive semidefinite throughout the open profile.
\end{enumerate}

Consequently, when \(g\le g_*,\ Z\le1/2\), identity \eqref{eq:A6.1} alone rules out nontrivial decaying modes of \eqref{eq:A3} in the closed right half-plane. When \(g_*<g<2,\ Z=1/2\), the completion of squares fails for all sufficiently large \(\nu\). The proof of the \hyperref[result:main]{main theorem} uses the adjoint flux for these shocks.

\end{statement}

\proofstart{Proof}
Retain \(d=2+g,\ p=f-u_1,\ W=w/z,\ a=z/V,\ h=H/(gV)\). In this subsection \(s=kz\) denotes the logarithmic slope of the weight, replacing the earlier use of \(s\). By \eqref{eq:A6.1},
\begin{equation*}
\begin{aligned}
 2\mathcal Q_k={}&(s-1)|p|^2+\{2-2g+s(1/z-2)\}|u_1|^2+g(1+s)|W|^2\\
 &+2g(s-1)[u_1,W]-2g(h-a)[p+u_1,W]\\
 &-\frac{Us^2}{2z^2}|u_1|^2
   -\frac{gE_1}{2zH}|hp+(1+h)u_1-(1+s-a)W|^2.
 \end{aligned}
\tag{A6.2}\label{eq:A6.2}
\end{equation*}

\paragraphhead{Limiting matrix}
Suppose \(Z=1/2\), so \(z_0=2/d-1/2>0\). First let \(\nu\to\infty\). For \(\nu>1+g\), \eqref{eq:A2} shows that \(H=P_z\) is nonincreasing. Thus
\[
H\ge\frac{P(Z)-P(z)}{Z-z}=\frac{U}{Z-z}+Z-z.
\]

Since \(E_1\le J_0\le g(Z-z)/2,\ U=VE_1/(\nu H)\), we have \(U\le g/(2\nu)\) and hence \(P\to zV\) uniformly. At a fixed interior point \(z\), the derivative of the concave function \(P\) lies between the left and right secant slopes. Let \(\nu\to\infty\) and then send the secant lengths to zero. This gives \(H\to1-2z\) and therefore
\[
\lim_{z\uparrow1/2}\lim_{\nu\to\infty}\frac{E_1}{H}
    =\lim_{z\uparrow1/2}\frac{J_0}{1-2z}=\frac g4.
\]

Assume assertion 3. Take a sequence of interior points tending to \(1/2\). At the \(m\)-th point choose a successively larger index in \(\nu_j\) so that the errors in the preceding pointwise limits are below \(1/m\). Along this diagonal sequence \(a\to1,\ h\to0,\ U\to0,\ gE_1/(2zH)\to C=g^2/4>0\). Nonnegativity of the \(|W|^2\) coefficient in \eqref{eq:A6.2} gives \(g(1+s)\ge gE_1(1+s-a)^2/(2zH)\), so \(s\) stays bounded. Pass to a subsequence and denote the limit again by \(s\). In the coordinates \((p,u_1,W)\) we must have
\begin{equation*}
\begin{pmatrix}
  s-1&0&g\\
  0&2-2g-C&(g+C)s\\
  g&(g+C)s&g(1+s)-Cs^2
 \end{pmatrix}\succeq0.
\tag{A6.3}\label{eq:A6.3}
\end{equation*}

The first two diagonal entries are strictly positive because each of their rows has a nonzero off-diagonal entry. Put
\[
R(g)=2-2g-g^2/4,\qquad
 F_g(s)=R(g)\{1+s-g/(s-1)\}-3gs^2/2.
\]

The determinant is \(g(s-1)F_g(s)\), where we used \(R(g)C+(g+C)^2=3g^2/2\). Necessarily \(s>1,\ R(g)>0,\ 1+s-g/(s-1)>0,\ F_g(s)\ge0\).

\paragraphhead{Determination of the threshold}
The function \(\mathcal G\) is strictly increasing for \(s>1\). The left-hand side of the defining equation in the theorem is positive and negative at the two rational endpoints, respectively. Thus there is exactly one root. Substituting the two narrower endpoints in the statement and comparing \(\mathcal G\) gives the indicated bounds. From
\[
1+s-\frac{\mathcal G(s)}{s-1}=\frac{2s^2}{3s-2},\qquad
  1+\frac{\mathcal G(s)}{(s-1)^2}=\frac{4s}{3s-2},
\]
we obtain \(F_{g_*}(s_*)=\partial_s F_{g_*}(s_*)=0\). Since \(\partial_s^2F_{g_*}=-2g_*R(g_*)/(s-1)^3-3g_*<0\), we have \(F_{g_*}(s)\le0\) for \(s>1\). If \(g>g_*\) and \eqref{eq:A6.3} holds, decreasing \(g\) to \(g_*\) increases both positive factors in the first term of \(F_g\) and strictly increases the negative term as well. This is a contradiction and proves that 3 implies 1.

\paragraphhead{Sufficiency}
Suppose \(0<g\le g_*,\ Z\le1/2\). Choose \(s=s_*\) and put \(\alpha=s-1,\ L_0=2-2g\). We have
\[
z\ge z_0\ge\frac{2-g}{2d}\ge\frac3{10},\quad
 \frac{2-g}{2+3g}\le a<1,\qquad
 0<h\le h_+=\frac4{2+3g}.
\]

For the last bound use the monotonicity in \eqref{eq:A2} and the endpoint roots. For \(\nu\ge1+g\) use \(h\le(1-2z_0)/(g(1-z_0))\), and for \(\nu\le1+g\) use \(h\le Z/b\le1\).

Two estimates control the last line of \eqref{eq:A6.2}. First, \(U\le J_0\le g(1/2-z)/2\) and \(sg/(8z)<1\) imply
\[
Us^2/(2z^2)\le s(1/z-2).
\]

Second, put \(W_b=U/e=E_1/H,\ Y_b=d(z-z_0)/4\). Then
\[
(W_b)_z=1+W_b/V+\{1-2z-J_0/W_b\}/e.
\]

At any intersection \(J_0/W_b=2(Z-z)\), so \((W_b)_z\ge1>d/4=(Y_b)_z\). Since \(W_b(Z)=0<Y_b(Z)\), there is no intersection in the open interval. Hence
\[
\frac{gE_1}{2zH}<\frac{gd}8(1-z_0/z)
       \le \frac{gd}8(1-2z_0)\le g^2/4=C.
\]

After these two estimates, the lower bound is a concave quadratic in \(h\). It suffices to check \(0,h_+\).

For \(h=0\) first eliminate \(p\). Set \(y=1-a\in(0,1)\). Compare the remaining two-by-two block with that obtained from \eqref{eq:A6.3} after eliminating \(p\). The first diagonal entry remains \(R(g)>0\). The off-diagonal entry decreases from \((g+C)s\) to \(g(s-y)+C(s+y)>0\). The second diagonal entry increases by
\[
g^2y\{(2-y)/\alpha-(2s+y)/4\}>0.
\]

Since \(F_g(s_*)\ge F_{g_*}(s_*)=0\), the original block is positive semidefinite and the modified block is positive definite. Strict positivity persists at the threshold itself because \(y>0\).

For \(h=h_+\) set \(c=h-a\). Then
\[
\frac17\le c\le\frac{2+g}{2+3g},\qquad
 |\alpha-c|\le\frac12,\qquad gc^2\le\frac{25}{98}.
\]

The last step uses the monotonic increase of \(g(2+g)^2/(2+3g)^2\) on \(0\le g\le1/2\). Before subtracting the final square the form is
\[
\begin{aligned}
  &\alpha|p-gcW/\alpha|^2+L_0|u_1+g(\alpha-c)W/L_0|^2+gD|W|^2,\\
  &D=1+s-gc^2/\alpha-g(\alpha-c)^2/L_0
         \ge 13/5-(25/98)/(3/5)-1/8>2.
 \end{aligned}
\]

In these three new coordinates the coefficients inside the square to be subtracted are \(h,1+h,-m\), where
\[
m=1+s-a-ghc/\alpha+g(1+h)(\alpha-c)/L_0.
\]

From \(1-a\le4/7,\ gh\le4/7,\ g(1+h)\le15/14\) we obtain \(8/5-(4/7)/(3/5)-15/28\le m\le13/8+4/7+15/28\), so \(0<m<11/4\). By the Cauchy--Schwarz inequality the ratio of the subtracted term to the positive form is at most
\[
C\{h^2/\alpha+(1+h)^2/L_0+m^2/(gD)\}
 \le\frac14\left\{\frac{(4/7)^2}{3/5}+
           (15/14)^2+\frac{(11/4)^2}4\right\}<1.
\]

We have strict positivity at this endpoint too. Thus 1 implies 2, and 2 immediately implies 3.\qed

\Needspace{5.3\baselineskip}

\subsection{Continuation and duality}\label{sec:1.5}

Humpherys~\cite[Appendix~B, Proposition~B.1]{H} continues the limiting Evans function along paths in \((\Gamma,\nu)\). Here we fix \(g,\nu\) and vary the strength of a finite shock through \(z_0\).

Suppose an eigenvalue lies in the open right half-plane at \(z_0=z_1\). Choose \(z_2\in(z_1,z_s)\) so that Lemma~\hyperref[result:1.1]{1.1} applies. On \([z_1,z_2]\), Sections~\hyperref[sec:1.3]{1.3} and \hyperref[sec:1.4]{1.4} confine the nonzero point spectrum in the closed right half-plane to a compact annulus. The local determinants of Section~\hyperref[sec:1.2]{1.2} give relative closedness. For fixed strength their zeros in the open right half-plane are isolated. Otherwise the identity theorem would give point spectrum with nonempty interior, and its interior would be relatively closed there as well. The entire half-plane would then consist of eigenvalues, contrary to the high-frequency bound. Enclose an interior zero in a small disk lying in the open right half-plane with no zeros on the boundary. Continuity in the parameter and the argument principle make the total multiplicity inside the disk locally constant. Thus the set of strength parameters giving unstable eigenvalues is relatively open.

Let \(z_c>z_1\) be its supremum. By relative openness and the choice of \(z_2\) there is no unstable eigenvalue at \(z_c\). Along a sequence of unstable parameters approaching the supremum, extract a convergent subsequence of spectral parameters. Its limit is nonzero and by relative closedness gives a purely imaginary eigenvalue at \(z_c\). Hence \(z_c<z_2\). Since the coefficients are real we may take \(\lambda=i\omega,\ \omega>0\).

Finally, consider the adjoint of \eqref{eq:A4}, \(D'=-\mathcal M^*D\). At \(\xi=0\) the original left and right decaying spaces \(E_-,E_+\) have dimensions \(2,3\), respectively. Since \(D^*Y\) is constant and the adjoint spatial exponents are the negative conjugates of the original exponents, the adjoint decaying spaces are exactly \(E_-^\perp,E_+^\perp\). Thus
\[
\dim(E_-^\perp\cap E_+^\perp)=5-\dim(E_-+E_+)=\dim(E_-\cap E_+).
\]

Put \(D=(B_r,A_r,\psi,-q_r/\lambda,F_r/\lambda)^\top,\ y_0=\nu F_r\). On the imaginary axis \(-\bar\lambda=\lambda\). Substitution in the five rows gives
\begin{equation*}
\begin{aligned}
 A_r'&=-V q_r-gU\psi,&
 B_r'&=-zq_r-E_1 F_r-\lambda B_r,\\
 \psi'&=V F_r,& y_0'&=q_r-VF_r-\lambda\psi,\\
 q_r'&=-(V-z)q_r+(gVz+E_1)F_r+\lambda(A_r+B_r).
\end{aligned}
\tag{A7}\label{eq:A7}
\end{equation*}

This is the system used in \hyperref[sec:4]{Section 4}. The reduction is complete. We have used the nonzero-frequency change of variables only away from zero for the original operator. The argument requires the imaginary-axis multiplier estimates only at nonzero imaginary frequencies.\qed
\manuscriptsection{Profile comparisons and secant slopes}{Profile comparisons}\label{sec:2}

We use the notation of Section~\hyperref[sec:1]{1}. Until Section~\hyperref[sec:2.4]{2.4} we assume \(\nu>1+g\). Throughout, set
\[
\epsilon=1/\nu,\quad G=g/2,\quad B=\frac{g}{2+g},\quad
 b=1-Z=B+z_0,\quad D=Z-b,\quad L=Z-z_0=D+B.
\]

Write \(E=E_1,\ H=P_z,\ p=P/V,\ \delta=1-2z,\ e=\epsilon V,\ \varphi=H+e\). Here \(E\) denotes the difference in \eqref{eq:A1}, and \(p\) is the dimensionless pressure. For \(z_0<z<Z\) we have
\begin{equation*}
\begin{aligned}
 U&=zV-P,\quad U_z=\delta-H,\quad E_z=H-gz,\quad UH=eE,\quad p_z=(p+H)/V,\\
 H'&=(\varphi-\delta-U/V)H-egz,\qquad 0<H\le\varphi\le V.
 \end{aligned}
\tag{B1}\label{eq:B1}
\end{equation*}

By \eqref{eq:A2}, the limit at \(z_0\) of \(H\) is the positive root of \(H_-^2-(1-2z_0-e_-)H_- - e_- g z_0=0\). At \(Z\) the limit \(n>0\) satisfies
\[
n(D+n)=\epsilon b(gZ-n),\qquad \rho_*=D+n>0.
\]

Indeed, at each equilibrium the right-hand side of the equation for \(H'\) has exactly one positive root. The relation \(\rho_*=\lim_{z\to Z}U/(Z-z)>0\) also follows from the representation of \(U\) as \(J_0/(1+\rho)\).

\Needspace{8\baselineskip}

\subsection{Convexity of a secant slope}\label{sec:2.1}

\begin{statement}{B.1}{Lemma B.1}
Define
\[
h=Z-z,\quad T=U/h,\quad \bar H=(bZ-P)/h,\qquad d_h=1-T_z.
\]

Then
\begin{equation*}
\boxed{T_{zz}>0,\quad 0<T_z<1,\qquad n\le\bar H\le n+h.}
\tag{B2}\label{eq:B2}
\end{equation*}

The sign of \(D\) is unrestricted.

\end{statement}

\proofstart{Proof}
By \eqref{eq:B1},
\[
T=D-h+\bar H,\quad \bar H_z=-d_h,\quad H=\bar H+hd_h,\quad
 TH=e\{G(Z+z)-\bar H\}.
\]

Since \(H\) is nonincreasing, \(d_h\ge0\). The identity \(T=(1+G)(z-z_0)/(1+\rho)\) and the sign \(\rho'\le0\) give \(T_z>0\). To prove strict convexity, temporarily put \(d=d_h,\ A=U/V,\ \eta=H/V,\ M=(V+b)d-\bar H\). Substitute \(H_z=-2d+hd_z\) into \eqref{eq:B1} and eliminate \(TH\) using the preceding identity. This gives
\[
A d_z=(\eta+\epsilon)(d-1)+(1+G)\epsilon+TM/V^2,\quad
 M_z=(V+b)d_z,\quad V^2\eta_z=-M+hVd_z.
\]

Differentiation once more yields
\[
\begin{gathered}
 M_{zz}=c M_z+q M,\qquad
 c=\frac{\eta+\epsilon-A_z-h(1-d)/V+T(V+b)/V^2}{A}-\frac1{V+b},
 \\
 q=\frac{2(V+b)(1-d+T/V)}{AV^2}>0.
\end{gathered}
\]

To determine the sign near the right endpoint, return to the spatial equation
\[
d'=\{\varphi+(1+b/V)T\}d-H+eG-T\bar H/V.
\]

Here \(d\) is bounded and its coefficient tends to \(n+\epsilon b+2\rho_*>0\). Integration from the right gives
\[
d_+=\frac{n-\epsilon bG+\rho_* n/b}{n+\epsilon b+2\rho_*},\qquad
 (n+\epsilon b+2\rho_*)M_+=n-g\epsilon b>0.
\]

The last identity uses \(n(n+D+\epsilon b)=\epsilon b gZ\). Substitution of \(g\epsilon b\) makes the left-hand side of this quadratic equation strictly smaller than the right-hand side because \((1+g)\epsilon<1\). Also \(A/h\to\rho_*/b,\ A_z\to-\rho_*/b\), so \(hc\to3+(n+\epsilon b)/\rho_*>1\). Sufficiently far to the right we therefore have \(M>0,\ c\ge c_0/h,\ c_0>1\). If \(M_z\ge0\) at one such point, then \(M_z>0\) farther to the right and eventually \(M_z\ge C h^{-c_0}\), contradicting finiteness of \(M_+\). Thus \(M_z<0\) on this interval. Continuing to the left, a first point with \(M>0,\ M_z=0\) would have \(M_{zz}>0\), incompatible with \(M_z<0\) immediately to its right. Consequently \(d_z<0\) throughout, so \(T_{zz}>0\). The other two bounds follow from \(\bar H_z=-d\) and \(0<d<1\).\qed

\Needspace{5.3\baselineskip}

\subsection{Dimensionless variables}\label{sec:2.2}

Set
\[
\begin{gathered}
 x=(z-z_0)/L,\quad y=1-x,\quad q=L/(1-B),\quad t=B/b,\quad \mathfrak a=B/L,\\
 S=\frac{P-z_0(1-z_0)}{BL},\quad a=S_x,\quad
 J=\frac{S-x}{y},\quad r=J/x,\quad \gamma=1-\mathfrak a r ,\\
 F_p=x-qxy,\qquad R_s=S-F_p=y(J+qx),\quad \chi=J+qx,\quad
 W=U/e.
 \end{gathered}
\]

In this section \(\gamma\) denotes a profile function. The identities \(bZ-z_0(1-z_0)=BL\) and \(G(Z+z_0)=B\) give
\begin{equation*}
\begin{aligned}
  H&=Ba,\qquad P=bZ-BL(1-S),\qquad E=BLR_s,\quad W=LR_s/a,\\
  \bar H&=B(1-J),\quad T=Lx-BJ,\quad
  U=L^2xy\gamma,\qquad (1-B)\gamma=\frac1{1+\rho},\\
  N&=e/a=T/\chi=L\gamma/(q+r),\qquad
  (F_p)_x=\frac{2z}{1-B}.
 \end{aligned}
\tag{B3}\label{eq:B3}
\end{equation*}

In particular, the denominator in the last identity contains \(1-B\). By \eqref{eq:B2}, \(J\) is increasing and concave with \(J(0)=0,\ J(1)=1-n/B\). It follows that \(r\) is nonincreasing, \(\gamma\) is nondecreasing, \(0\le J\le1\) and
\begin{equation*}
\begin{gathered}
 T\le x\rho_*,\qquad 0\le hT_z\le \rho_*-T,\qquad
 \delta+2T-\rho_*\le H\le\delta+T,\qquad H\le n+2h,\\
 1-J\le a=1-J+yJ_x\le 1+(1-2x)r,\qquad
 a=\frac{\epsilon m_x(q+r)}{\gamma},\quad m_x=b/L+1-x.
 \end{gathered}
\tag{B4}\label{eq:B4}
\end{equation*}

Here the subscript in \(m_x\) indicates the value of \(x\). Equation \eqref{eq:B1} also gives \(H_z=-2d_h+h(d_h)_z<0\). The endpoint values are
\[
\begin{gathered}
 a(0)=H_-/B,\quad a(1)=n/B,\quad r(0)=a(0)-1,\quad r(1)=1-a(1),\\
 \gamma(1)=\rho_*/L,\qquad
 \gamma(0)=\frac{2e_-}{(1-B)\{1-2z_0+e_-+\sqrt{(1-2z_0-e_-)^2+4e_-g z_0}\}}.
 \end{gathered}
\]

The endpoint values of \(a\) follow from \(S_x=H/B\). Difference quotients yield the limits of \(r\). The last identity uses \(\gamma=e/((1-B)\varphi)\).

If \(D>0\), then \(0<\mathfrak a<1\). At \(x=\mathfrak a\) we have \(a\ge1-J=\gamma\), hence
\[
J(\mathfrak a)\ge J_*=
 \left(1-\sqrt{\epsilon m_{\mathfrak a}(q+1/\mathfrak a)}\right)_+.
\]

For \(x<\mathfrak a\) concavity gives \(a\ge1-J+y(J_*-J)_+/(\mathfrak a-x)\).

\Needspace{5.3\baselineskip}

\subsection{Bounds on subintervals without solving the profile equation}\label{sec:2.3}

Assume \(D>0\). Subscripts 1 and 2 denote values at \(0<x_1<x_2\le1\). Let
\[
\Delta=x_2-x_1,\qquad M=\Delta/y_1,\qquad
 \Psi(v)=\frac1{(1-B)v}-1,\qquad
 \mathcal B(x,v)=\mathfrak a+(1-2x)(1-v)-\epsilon m_x\Psi(v).
\]

Equations \eqref{eq:B1} and \eqref{eq:B3} imply \(xy\gamma_x=\mathcal B(x,\gamma)\). Write \(Q=x\gamma=T/L\), so \(Q_x=\gamma+\mathcal B(x,\gamma)/y\). By \eqref{eq:B2}, \(0<Q_x\le1,\ Q_{xx}>0\).

\begin{statement}{B.2}{Lemma B.2}
Suppose \(0\le l\le\gamma_2\le u\le1\). Then \(\gamma_1\le u\), and \(\gamma_1\) is bounded above by the positive root of
\begin{equation*}
x_1(1+M)v^2+\{M(\mathfrak a+1-2x_1+\epsilon m_1)-x_2u\}v
       -M\epsilon m_1/(1-B)=0.
\tag{B5}\label{eq:B5}
\end{equation*}

If \(l>0\) and \(x_2<1\), define
\[
\begin{aligned}
 P_2&=\mathcal B(x_2,l),\qquad k=\frac{\epsilon m_2}{(1-B)x_2 l^2},\\
 d&=\min\left\{1-l,\ \max\left(0,\frac{P_2}{y_2},
       \frac{P_2+\Delta(2(1-l)-\epsilon\Psi(l))}{y_2+\Delta(2+k)}\right)\right\}.
 \end{aligned}
\]

Otherwise set \(d=1-l\). Then \(\gamma_1\ge l-\Delta d/x_1\).

\end{statement}

\proofstart{Proof}
Convexity gives \(Q_1+\Delta Q_x(x_1)\le x_2 u\). Substitute the expression for \(Q_x\) and multiply by \(\gamma_1\) to obtain \eqref{eq:B5}. When \(d=1-l\) the lower bound follows directly from \(Q_x\le1\). In the other case put \(v=l+d,\ c=x_2d,\ Q_l=vx-c\). On the interval where \(Q_l>0\), a backward comparison gives \(Q\ge Q_l\) provided
\[
R(x)=1+\mathfrak a-2x+Q_l-\epsilon m_x\Psi(Q_l/x)-yv\le0.
\]

This is the right-hand side of the differential equation evaluated at \(Q_l\), minus the slope of the line, all multiplied by the positive factor \(y\). Differentiation gives
\[
R'=-2(1-v)+\epsilon\Psi(Q_l/x)+\frac{\epsilon m_x c}{(1-B)Q_l^2}.
\]

The last two terms are nonincreasing, so \(R\) is concave. Its tangent at \(x_2\) takes the values \(P_2-y_2d\) and \(P_2+\Delta(2(1-l)-\epsilon\Psi(l))-(y_2+\Delta(2+k))d\) at \(x_2,x_1\), respectively. Both values are nonpositive. The tangent can be evaluated on the full interval even if the comparison line fails to be positive at \(x_1\). The scalar comparison principle now gives the lower bound.\qed

\begin{statement}{B.3}{Lemma B.3}
Suppose \(0\le J_{\min}\le J_2\). Any proposed lower bound may first be replaced by its positive part, since \(J\ge0\). Set
\[
k=x_1(1+M),\quad D_0=M+J_{\min},\quad E_0=M\epsilon m_1,\quad
 c_0=(D_0-E_0 q)_+,\quad n_0=k+\mathfrak a D_0+E_0.
\]

Then
\begin{equation*}
r_1\ge \frac{2c_0}{n_0+\sqrt{n_0^2-4k\mathfrak a c_0}}.
\tag{B6}\label{eq:B6}
\end{equation*}

In evaluating this bound one may replace \(E_0,q,\mathfrak a\) by their respective upper bounds. If \(r_2\le u\), then \(r_1\le x_2u/x_1\). If in addition \(\mathfrak a u<1,\ x_2<1\), we have
\begin{equation*}
\begin{aligned}
 \chi_u&=(q+u)/(1-\mathfrak a u),\quad F=1+(1-2x_2)u-\epsilon m_2\chi_u,\quad
 K=\frac{\epsilon m_2}{(1-B)x_2(1-\mathfrak a u)^2},\\
 r_1&\le u+\frac{\Delta}{x_1}
 \max\left\{0,\frac{F}{y_2},
 \frac{F+\Delta(2u-\epsilon\chi_u)}{y_2+\Delta(2+K)}\right\}.
 \end{aligned}
\tag{B7}\label{eq:B7}
\end{equation*}

\end{statement}

\proofstart{Proof}
Concavity gives \(J_{\min}\le J_1+\Delta J_x(x_1)\). Using \(a=1-J+yJ_x\) in \eqref{eq:B4}, we obtain
\[
k r_1+E_0(q+r_1)/(1-\mathfrak a r_1)\ge D_0.
\]

The left side is strictly increasing on \([0,1/\mathfrak a)\) and tends to infinity at the pole. Since \(D_0\ge M>0\), we have \(n_0>0\). If \(D_0\le E_0q\), the right side of \eqref{eq:B6} is zero. Otherwise the unique equality point below the pole is the smaller root of
\[
 k\mathfrak a r^2-n_0r+c_0=0 .
\]
Indeed this polynomial is positive at zero and negative at \(1/\mathfrak a\). Rationalizing that root gives \eqref{eq:B6}. Increasing \(E_0,q,\mathfrak a\) increases the left side of the comparison, so long as \(r_1\) remains below the new pole. If \(r_1\) reaches or exceeds that pole, the new lower bound lies below it anyway.

The first upper bound follows from \(J_1\le J_2\). For \eqref{eq:B7} apply the lower bound of Lemma~\hyperref[result:B.2]{B.2} with \(l=1-\mathfrak a u\), use \(\Psi(l)=\mathfrak a\chi_u\) and divide by \(\mathfrak a\).\qed

Starting at \(x=1\) and moving to the left, enclose \(r,\gamma\) by \eqref{eq:B5}--\eqref{eq:B7} and the global bounds from the two endpoints. Intersect with the restrictions from \(J=xr\), monotonicity of \(J\) and \(J\ge1-a\). Within each subinterval use monotonicity to enclose \(J,r,\gamma\), apply \eqref{eq:B4} to \(a\) and intersect with \(\gamma=e/((1-B)(e+Ba))\). If a denominator interval contains zero, retain only the finite bounds already obtained. These enclosures hold along every profile solving \eqref{eq:A1} and require no choice of a numerical trajectory.

\Needspace{5.3\baselineskip}

\subsection{Comparing profiles with different endstates}\label{sec:2.4}

We now allow any \(\nu>0\). Compare two profiles at the same value of \(z=1-V\), which removes the freedom to translate either one. Write
\[
P=P(z;\mathfrak c),\qquad
   0<z<2/(2+g),\qquad 0<\mathfrak c<zV-gz^2/2.
\]

Here \(g,\nu\) are fixed. By \eqref{eq:A1} the quadratic in \(z\) on the right takes the value \(\mathfrak c\) at \(z_0,Z\). Thus the stated domain is precisely the region of comparison in the open profiles.

\begin{statement}{B.4}{Proposition B.4}
Let \(\Pi=\partial_{\mathfrak c}P\). On the open domain above,
\begin{equation*}
0<\Pi<1,\qquad
  \operatorname{sgn}\Pi_z
    =-\operatorname{sgn}\Pi_{\mathfrak c}
    =\operatorname{sgn}(\nu-1-g).
\tag{B8}\label{eq:B8}
\end{equation*}

In particular, for fixed \(z\), the function \(P\) is strictly increasing in the endstate parameter \(\mathfrak c\). It is strictly concave for \(\nu>1+g\) and strictly convex for \(\nu<1+g\). At equality, \(P=zV-J_0/(1+g)\).

\end{statement}

\proofstart{Proof}
Fix \(\mathfrak c_1<\mathfrak c_2\) and write
\[
\begin{gathered}
 P_i=P(z;\mathfrak c_i),\quad U_i=zV-P_i,\quad
 J_i=zV-gz^2/2-\mathfrak c_i,\quad Q_i=U_i/J_i,\quad
 \varphi_i=e/Q_i,\\
 \Delta=\mathfrak c_2-\mathfrak c_1,\qquad
 D_{12}=(P_2-P_1)/\Delta.
 \end{gathered}
\]

The second open profile interval is contained in the first. Since \((P_i)_z=e(J_i/U_i-1)\), on the common interval we have
\begin{equation*}
(D_{12})_z=\frac{eJ_1}{U_1U_2}(D_{12}-Q_1)
           =\frac{eJ_2}{U_1U_2}(D_{12}-Q_2).
\tag{B9}\label{eq:B9}
\end{equation*}

Denote the right endpoint of the second profile by \(Z_2\). Since \(U_2(Z_2)=0,\ J_1(Z_2)=\Delta\), we have \(D_{12}(Z_2)=Q_1(Z_2)\). Integrating the first equation from the right expresses \(D_{12}(z)\) as a positively weighted average of \(Q_1\) on \([z,Z_2]\). More precisely, put \(k=eJ_1/(U_1U_2)\) and first integrate from \(a<Z_2\) to obtain
\[
D_{12}(z)=e^{-\int_z^a k}D_{12}(a)+
          \int_z^a e^{-\int_z^s k}k(s)Q_1(s)\,ds.
\]

The two weights have total mass one. Now let \(a\uparrow Z_2\). By \eqref{eq:A2}, \(0<Q_i<1\) and \((Q_i)_z\) has the sign of \(\nu-1-g\). Hence \(0<D_{12}<1\) and \((D_{12})_z\) has the sign of \(\nu-1-g\).

Let the two parameters tend to the same interior value \(\mathfrak c\). By \eqref{eq:B9} and continuous dependence from Section~\hyperref[sec:1]{1}, the difference quotients are uniformly bounded and equicontinuous on each compact interior subinterval. Every locally uniform limit \(\Pi\) is a bounded solution of
\begin{equation*}
(\varphi-U\partial_z)\Pi=e,\qquad
  \Pi(z(\xi))=\int_\xi^\infty
        \exp\left(-\int_\xi^s\varphi\right)e(s)\,ds.
\tag{B10}\label{eq:B10}
\end{equation*}

Here \(\varphi=e+H=eJ_0/U\) has a positive lower bound on the profile, so the bounded solution is unique. All the difference quotients converge and yield the desired partial derivative. This formula expresses \(\Pi\) as a positively weighted average of downstream values of \(Q=U/J_0\). Thus \(0<\Pi<1\). For \(\nu\ne1+g\) the difference \(\Pi-Q\) has the strict sign of \(\nu-1-g\), and so does \(\Pi_z\).

For the second partial derivative write \(\Pi_i=\Pi(z;\mathfrak c_i)\). Subtract the two equations \eqref{eq:B10} to obtain
\[
(\varphi_2-U_2\partial_z)\frac{\Pi_2-\Pi_1}{\Delta}
                       =-(D_{12}\Pi_1)_z.
\]

The right-hand side is uniformly bounded from any fixed interior point to \(Z_2\). Indeed, near each right endpoint \(U_i\ge c_*(Z_i-z)\). The integral representation in \eqref{eq:A2} and the bounded derivative of \(r_+(X)\) give \(\left|\rho_i-r_+(X)\right|\le C_*(Z_i-z)\). Hence \((Q_i)_z\) is uniformly bounded. The constants can be chosen on a compact neighborhood of the endstate parameter in question. By the averaging formula \(|D_{12}-Q_1|\le C_*(Z_2-z)\), while \(eJ_1/(U_1U_2)\le C_*/(Z_2-z)\). Equation \eqref{eq:B9} therefore bounds \((D_{12})_z\). The same argument bounds \((\Pi_1)_z\).

Each fixed difference quotient is bounded at the right endpoint. Integration from the right and the preceding estimates give a bound uniform in \(\Delta\) as well. Taking locally uniform limits again and using convergence of the derivatives in \eqref{eq:B9} and uniqueness of the bounded solution, we obtain
\[
\Pi_{\mathfrak c}(z(\xi))=-2\int_\xi^\infty
       \exp\left(-\int_\xi^s\varphi\right)
            (\Pi\,\Pi_z)(z(s))\,ds.
\]

Since \(\Pi>0\), this proves \eqref{eq:B8}.\qed

\begin{statement}{B.5}{Corollary B.5}
Fix \(z_a<z_b\) and vary the endstate parameter over the open interval where \(z_0(\mathfrak c)<z_a<z_b<Z(\mathfrak c)\). Let \(\xi_a,\xi_b\) be the positions where the profile takes these values. Then the distance \(\mathcal L(\mathfrak c)=\xi_b-\xi_a\) is strictly increasing in \(\mathfrak c\). Thus the distance between the two sections increases as the shock weakens. For \(\nu\le1+g\) the function \(\mathcal L\) is also strictly convex.

\end{statement}

\proofstart{Proof}
By \eqref{eq:B8},
\[
\partial_{\mathfrak c} U=-\Pi<0,\qquad
 \partial_{\mathfrak c} E=\Pi-1<0,\qquad
 \partial_{\mathfrak c}(U/J_0)=(U/J_0-\Pi)/J_0.
\]

Both quantities therefore decrease, but the fraction contributed by \(U\) decreases for \(\nu>1+g\) and increases for \(\nu<1+g\). For the distance itself, \(z'=U>0\) gives
\[
\mathcal L=\int_{z_a}^{z_b}\frac{dz}{U},\qquad
 \mathcal L'=\int_{z_a}^{z_b}\frac{\Pi}{U^2}\,dz,\qquad
 \mathcal L''=\int_{z_a}^{z_b}\frac{2\Pi^2+U\Pi_{\mathfrak c}}{U^3}\,dz.
\]

These derivatives are with respect to \(\mathfrak c\). Locally uniform convergence in the preceding proof gives continuous partial derivatives on the common compact interval, and \(U\) is locally bounded away from zero. We may therefore differentiate under the integral sign. Substitution of \eqref{eq:B8} gives both strict signs.\qed

The two normalized specific volumes \(1-z_a,1-z_b\) are held fixed here. If one instead fixes two percentages of the total change in the profile, the integration limits move and the derivative contains additional endpoint terms.
\manuscriptsection{A direct weighted energy estimate}{The direct energy estimate}\label{sec:3}

We use \eqref{eq:A3} to exclude nonzero eigenvalues in \(\Re\lambda\ge0\). The argument is independent of the flux construction for large heat conductivity. Throughout this section \(x,y\) denote dimensionless quantities.

\Needspace{5.3\baselineskip}

\subsection{Elimination of the mass perturbation from the thermal equation}\label{sec:3.1}

For the limiting profile Humpherys~\cite[Section~4, (4.1) and (4.4)]{H} sets \(h=\varepsilon+cu\) to eliminate the mass derivative. We use the same cancellation, with \(z,w,u_1\) in place of his \(a,\varepsilon,u\). At finite strength the coefficient \(c\) contains the additional term \(-\mathfrak c/(gz)\).

With \(V,z,U,E_1,\mathfrak e\) as in \eqref{eq:A1}--\eqref{eq:A3}, put
\[
d=U/z,\qquad c=E_1/(gz),\qquad q=(1-g/2)z-\mathfrak c/z.
\]

By \eqref{eq:A1},
\[
V'=-zd,\quad d+gc=V-gz/2-\mathfrak c/z,\qquad
 c'=Vc/\nu-(z+c)d.
\]

Set \(h=w+cu_1,\ L=u_1'-d u_1\). Adding \(c\) times the momentum equation to the thermal equation eliminates \(f'\). The momentum equation and the resulting thermal equation take the form
\begin{equation*}
\begin{aligned}
 0={}&\lambda V u_1-L'-qL+z u_1'+g h'-z f',\\
 0={}&\lambda V h+(V+gc)h'-\nu h''+(\nu-1)c L'
               +\{U_0+(\nu-1)cd\}L,\qquad
 U_0=Vz+\nu zd+2\nu c'-gc^2.
\end{aligned}
\tag{3.1}\label{eq:3.1}
\end{equation*}

To verify \eqref{eq:3.1}, compare the derivative terms first. In the first equation use \(d-q+z=V-gc\). In the second the coefficients of \(u_1'',u_1'\) are \((\nu-1)c,U_0\), respectively. The difference remaining in each equation is a multiple of \(u_1\) with a coefficient independent of \(\lambda\). To identify this coefficient substitute \(\lambda=0,\ f=u_1=z,\ w=-E_1/g\) into the differential expressions. Then \(h=L=0\). The original momentum equation vanishes by \(z''=(V-z)z'-g\mathfrak e'\). The thermal equation reduces to \(-V(E_1/g)'+z'E_1/g+\nu\mathfrak e''=0\) since \(\nu\mathfrak e'=VE_1/g\). This substitution serves only to check the identity.

Let \(\omega\in C^1\) be real with a positive lower bound, and suppose that \(\omega,\omega'\) are bounded. Write
\[
\phi=u_1/z,\quad \Phi=L/\sqrt z,\quad
 \zeta=h/\sqrt{z\omega},\quad \delta=(\log(z\omega))',\quad
 \beta=(\nu-1)c/(2\sqrt\omega).
\]

Define
\begin{equation*}
\begin{aligned}
 I&=1-\beta^2/\nu,\qquad
 P_1=zd/2+V\delta/2-(\nu\delta-gc)^2/(4\nu),\\
 2\sqrt\omega\, M
 &=V\{z+(\nu+1)c/\nu\}-zd-2cd
  -g(\nu+1)c^2/(2\nu)+(\nu-1)c\delta/2-g\omega.
\end{aligned}
\tag{3.2}\label{eq:3.2}
\end{equation*}

\begin{statement}{3.1}{Lemma 3.1}
Suppose that \(0<g\le2\) and that, in the interior of the profile,
\[
\mathcal H_0=\begin{pmatrix}I&M\\M&P_1\end{pmatrix}\succeq0.
\]

Then the only solution of \eqref{eq:A3} in the prescribed spaces for \(\Re\lambda\ge0,\ \lambda\ne0\) is the zero solution. In particular, the matrix condition follows from \(I>0,\ IP_1-M^2\ge0\).

\end{statement}

\proofstart{Proof}
Write \([a,b]=\Re(a\bar b)\). All integrals are taken over the real line with respect to \(\xi\). Testing the mass equation and the two equations in \eqref{eq:3.1} against \(f,\phi,h/(z\omega)\), respectively, gives
\begin{equation*}
\begin{aligned}
 0={}&\Re\lambda\int (|f|^2+V|u_1|^2/z+V|\zeta|^2)\\
 &+\int\left\{(1-g/2)zU|\phi|^2+
 \nu\left|\zeta'+\frac{gc}{2\nu}\zeta-\frac{\beta}{\nu}\Phi\right|^2+
 I|\Phi|^2+2M[\Phi,\zeta]+P_1|\zeta|^2\right\}.
\end{aligned}
\tag{3.3}\label{eq:3.3}
\end{equation*}

The completed square in \eqref{eq:3.3} has the same form as in \cite[Proposition~5.1, (5.11)]{H}. Indeed, the mass term combines with \(-zf'\) to give a total derivative, and \([z u_1',\phi]=(|u_1|^2)'/2\). Since \(L=z\phi'\), the terms \(-L'-qL\) contribute \(\int(|\Phi|^2+(zq)'|\phi|^2/2)\). The term \(gh'\) yields \(-\int g\sqrt\omega[\Phi,\zeta]\). Using \(h'=\sqrt{z\omega}(\zeta'+\delta\zeta/2)\), we find that the terms involving \(h',h''\) in the modified thermal equation contribute
\[
\int\left\{\nu|\zeta'|^2+gc[\zeta',\zeta]+
  (zd/2+(V+gc)\delta/2-\nu\delta^2/4)|\zeta|^2\right\}.
\]

Integrate the term \(cL'\) by parts. Combining the remaining terms involving \(L\) with the contribution of \(gh'\) gives the cross terms
\[
\int\{-2\beta[\Phi,\zeta']+N[\Phi,\zeta]\},\qquad
 \sqrt\omega N=U_0+(\nu-1)(cd-c'+c\delta/2)-g\omega.
\]

Completing the square gives \(2M=N+gc\beta/\nu\). Substitution for \(c'\) yields \eqref{eq:3.2}. For fixed positive endstates, \(z,V\) are bounded below by positive constants. By the regularity in \eqref{eq:A3}, the boundary terms are products of \(H^1\) functions and bounded coefficients and hence vanish at infinity. For \(\Re\lambda>0\), identity \eqref{eq:3.3} forces \(f=u_1=h=0\). Thus \(w=0\), and \eqref{eq:A3} gives the result for the original variables.

Now suppose that \(\lambda\ne0,\ \Re\lambda=0\). Each nonnegative summand of the integrand vanishes almost everywhere, so \(\mathcal H_0(\Phi,\zeta)^\top=0\). The first row of this equation and the square in \eqref{eq:3.3} give
\[
I\Phi+M\zeta=0,\qquad
 \zeta'+\frac{gc}{2\nu}\zeta-\frac{\beta}{\nu}\Phi=0.
\]

For each fixed shock, \(c\) decays exponentially at the right end. The assumptions on the weight imply that \(M\) is bounded, \(\beta=O(c)\) and \(I\to1\). Thus we can choose \(\xi_0\) so that on \([\xi_0,\infty)\) we have
\[
\zeta'=-a\zeta,\qquad
 a=\frac{gc}{2\nu}+\frac{\beta M}{\nu I}\in L^1(\xi_0,\infty).
\]

If \(\zeta(\xi_0)\ne0\), then \(\zeta\) tends to \(\zeta(\xi_0)\exp(-\int_{\xi_0}^{\infty}a)\ne0\), contrary to square integrability. Hence \(\zeta=\Phi=0\) on the right tail. Since \(\Phi=\sqrt z(u_1/z)'\), the ratio \(u_1/z\) is constant there. Square integrability of \(u_1\) forces this constant to vanish. It follows that \(w=0\), and \(f'+\lambda f=0\) implies \(f=0\). Uniqueness for the first-order system associated with \eqref{eq:A3} extends the vanishing to the whole line. This argument includes \(g=2\) and requires no division by \(I\) in the interior.\qed

In each parameter range below we use
\begin{equation*}
\begin{gathered}
 x=z/V,\quad y=d/V,\quad u=1-y,\quad j=c/V,\\
 p=\rho=gj/y,\quad k=py,\quad gx/2+k<u,\quad
 \mathfrak e/V^2=xu/g.
\end{gathered}
\tag{3.4}\label{eq:3.4}
\end{equation*}

The strict inequality follows from \(\mathfrak c>0\). Each weight is the sum of \(\mathfrak e\) and a bounded nonnegative correction and has the regularity required in Lemma~\hyperref[result:3.1]{3.1}.

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{The range \(0<\nu\le1/3\)}{The range 0<ν≤1/3}}\label{sec:3.2}

Take \(\omega=\mathfrak e,\ \ell=p/(\nu gx),\ r=py/(\nu u)\). By \(x'/x=Vy(1+x)\) and \eqref{eq:A2},
\[
(p/x)'/V=(p/x)\{(1+p)/\nu-1+x-y(1+x)\}-g
      \ge (1/\nu-2)p/x-g.
\]

Since \(p/x\) is bounded and \(V\ge b>0\), this differential inequality implies \(\ell\le1/(1-2\nu)\). By \eqref{eq:3.4},
\[
0<r\le\frac{2\ell y}{1+2\nu\ell y}\le
 \frac{2y}{1-2\nu+2\nu y}\le2.
\]

We obtain \(\delta/V=y+r,\ c^2/\mathfrak e=\nu^2\ell yr\). Substitution in \eqref{eq:3.2} gives
\[
\begin{aligned}
 I&=1-\nu(1-\nu)^2\ell yr/4\ge1-2y/9,\\
 4P_1/V^2&=2y(1+x)+2r-\nu y^2(1+r)^2,\\
 2\sqrt{\mathfrak e}\, M&=VcH_1/\nu,\quad
 H_1=1+\nu-\nu(5-\nu)y/2-\nu r\{2-(1+\nu)y\}/2.
\end{aligned}
\]

The first inequality uses \(\nu(1-\nu)^2\le4/27\). Moreover,
\[
\frac{4P_1}{V^2r}\ge\frac{2y-\nu y^2}{r}+2-2\nu y^2-\nu y^2 r
     \ge 2+y-3y^2/2.
\]

As a function of \(r\), \(H_1\) is decreasing. Its value at \(r=2\) is \((1-\nu)(1-3\nu y/2)>0\). For an upper bound we may thus take \(r=0\). The resulting nonnegative numerator \(H_1\) is convex in \(\nu\). By the Cauchy--Schwarz inequality, \(H_1^2/(1-2\nu)\) on \([0,1/3]\) is bounded above by the larger of its endpoint values. Hence
\[
\frac{4(IP_1-M^2)}{V^2r}
 \ge(1-2y/9)(2+y-3y^2/2)-y\max\{1,(12-7y)^2/27\}>0.
\]

When we subtract \(y\), a lower bound is \(7/6-1\). For the other choice the right-hand side is \(2-43y/9+9y^2/2-40y^3/27\), which decreases on \([0,1]\) to \(13/54\).

\Needspace{5.3\baselineskip}

\subsection{A correction to the temperature weight}\label{sec:3.3}

We continue to assume \(0<g\le2\). Choose \(\omega=\mathfrak e+\alpha Vc/\nu\) with \(\alpha>0\) fixed. Write
\[
\begin{gathered}
 t=\nu xu/(\alpha k),\quad T=ty,\quad J=j/\alpha,\quad
 R_0=\nu\delta/V,\quad h_0=\nu x(g-p)/p,\\
 C=1+\nu-\alpha g-2\nu y-k,\quad w_0=1-\nu,\quad
 W=(1+t)(R_0-k),\quad U_1=(1+t)R_0+\nu xy.
 \end{gathered}
\]

The identities \(V'=-zd,\ c'=Vc/\nu-(z+c)d,\ \nu\mathfrak e'=Vzc\) give
\[
\nu\omega\delta=\nu\mathfrak e d+Vzc+
       \alpha\{-zdc+V^2c/\nu-Vzd\},\qquad
 \omega/V^2=\alpha j(1+t)/\nu.
\]

Consequently,
\begin{equation*}
\begin{aligned}
 U_1&=1-h_0+\nu T+\nu x(1/\alpha-1),\\
 W&=1-k+T(\nu-\alpha g/u)+\nu xy(1/\alpha-1),\\
 I&=1-w_0^2J/\{4(1+t)\},\\
 2\sqrt\omega M&=(V^2j/\nu)\mathcal H,\quad
 \mathcal H=C-w_0(R_0-k)/2,\\
 Z_1&=4\nu(1+t)P_1/V^2=2(U_1+\nu xyt)-W^2/(1+t).
 \end{aligned}
\tag{3.5}\label{eq:3.5}
\end{equation*}

Substituting these expressions cancels the two terms involving \(w_0^2W^2\) and yields
\begin{equation*}
\mathcal D=\frac{4\nu(1+t)(IP_1-M^2)}{V^2}
 = I Z_1-J\mathcal H^2
 =2I(U_1+\nu xyt)-JC^2-\frac{W^2-w_0 JCW}{1+t}.
\tag{3.6}\label{eq:3.6}
\end{equation*}

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{The range \(1/3\le\nu\le1\)}{The range 1/3≤ν≤1}}\label{sec:3.4}

Choose \(\alpha=\min(1,\nu/g)\). Equation \eqref{eq:A2} gives
\[
0<p\le\min(g,1),\quad j\le y,\quad 0\le h_0\le p+w_0,
 \quad k\le\min(y,u)\le1/2.
\]

Indeed, \(p\) increases to the positive root of the quadratic in braces in \eqref{eq:A2} at the right end. At \(p=1\) this quadratic is nonnegative, since \((2-\nu)/\nu\ge1,\ x(g-1)\le1\). The last bound is immediate for \(g\le1\). For \(1<g\le2\) use \(x\le2/g\).

Set \(b_0=1-k\). By \(\nu T\ge h_0u\) and \eqref{eq:3.5},
\begin{equation*}
U_1\ge1-h_0y\ge b_0-w_0y\ge\nu b_0\ge1/6,\qquad W\le b_0(1+t).
\tag{3.7}\label{eq:3.7}
\end{equation*}

For the last bound, when \(g\le\nu\) use \(W\le b_0+\nu T\) and \(y\le b_0\). When \(g\ge\nu\) write \(W=b_0-y r_1+(g-\nu)xy,\ r_1=\nu xg/p=h_0+\nu x\) and use \(gxy/t=ky/u\le y\). In \eqref{eq:3.6} we may drop the nonnegative term \(2I\nu xyt\) throughout this range.

\Needspace{4.6\baselineskip}

\subsubsection{\texorpdfstring{The case \(\nu\le g\)}{The case ν≤ g}}\label{sec:3.4.1}

Here \(J=k/\nu\le3k,\ I\ge1-k/3,\ C=b_0-2\nu y,\ |C|\le b_0\). For \(W\ge0\) we have \(W^2/(1+t)\le b_0W,\ W\le U_1-k\), so
\[
\begin{aligned}
 \mathcal D&\ge (2-2k/3)U_1-3k b_0^2-b_0(1+2k)(U_1-k)\\
 &\ge b_0(1/3-23k/9+17k^2/3)>0.
 \end{aligned}
\]

The second inequality uses \(1-5k/3+2k^2>0\) and \eqref{eq:3.7}. Both quadratic polynomials have negative discriminant and positive leading coefficient.

For \(W<0\) we have
\[
b_0<y r_1\le2\nu y^2(b_0-y)/k\le8 b_0^3/(27k).
\]

This forces \(k<1/4\) since otherwise \(8b_0^2/(27k)\le2/3\). The bound \(r_1\le p+w_0+2(u-k)\) gives
\[
|W|\le k-\nu y+2y(u-k).
\]

If \(y\le1/2\), use \(k\le y\) to bound the right-hand side by \(y(8/3-4y)\le4/9\). If \(y\ge1/2\), drop \(k(1-2y)\) to obtain the upper bound \(y(5/3-2y)\le1/3\). Since \(|1-2\nu|\le\nu\), convexity on \([0,1]\) gives \(|1-2\nu v|\le1-w_0v\). Taking \(v=y/b_0\) yields \(|C|\le U_1,\ C^2\le b_0U_1\). Thus \(U_1\ge1/4\) and
\[
\mathcal D/U_1\ge 2-2k/3-3kb_0-4(4/9)^2-2k(4/9)
 \ge2-1/6-9/16-64/81-2/9>0.
\]

\Needspace{4.6\baselineskip}

\subsubsection{\texorpdfstring{The case \(g\le\nu\)}{The case g≤ν}}\label{sec:3.4.2}

Here \(J=j,\ I\ge1-j/9\ge8/9\). We first show that \(W<0\) implies \(|W|\le1/4\). By \eqref{eq:3.5}, \(W=b_0-(h_0+\nu x)(1-v)\) with \(v=\nu u/g\ge u\). Negativity forces \(v<1\). Using \(gx\le2(u-k)\) gives
\[
|W|\le(p+w_0)y-b_0+2v(1-v)(u-k)/u
 \le 1/2-u-\nu y+2k-k/(2u).
\]

If \(u\le1/4\), the terms containing \(k\) have nonpositive sum, leaving an upper bound of \(1/6\). If \(u\ge1/4\), use \(\nu y\ge k\) to obtain \(1/2-u+k(1-1/(2u))\). This is at most \(1/4\) for \(u\le1/2\) and is nonpositive for \(u\ge1/2\) by \(k\le u\).

If \(C<0\), the inequality \(C\ge b_0-2\nu y\) implies \(\nu>1/2,\ |C|\le(2\nu-1)b_0\). Both \(W^2/(1+t)\) and \(|W|/(1+t)\) are then bounded above by \(U_1\). For nonnegative \(W\) use \eqref{eq:3.7} and \(W\le U_1\), and for negative \(W\) use \(1/4\le\nu b_0\). Hence
\[
\mathcal D/U_1\ge 2I-1-j(2\nu-1)\{(2\nu-1)/\nu+w_0\}>0.
\]

The expression in braces satisfies \(3-\nu-1/\nu\le1\), so the last expression is at least \(1-j+j(2w_0-w_0^2/2)>0\).

If \(C\ge0\), then
\[
C\le1+\nu-2\nu y,\qquad C\le2U_1,\qquad
 jC^2\le16/27,\qquad jC\le2/3.
\]

The second bound follows from \(C-2(b_0-w_0y)=-w_0-g+k+(2-4\nu)y\le0\). For the last two use \(j\le y\) and maximize \(y(1+\nu-2\nu y)^2,\ y(1+\nu-2\nu y)\) where the factor in parentheses is nonnegative. The respective maxima are \(2(1+\nu)^3/(27\nu),\ (1+\nu)^2/(8\nu)\). Both reach their largest values on \(1/3\le\nu\le1\) at an endpoint.

Suppose \(U_1\ge1/2\). If \(W\ge0\), then \(\mathcal D\ge16U_1/9-16/27-\min(U_1^2,U_1)>0\). On \([1/2,1]\) it suffices to test the endpoints by concavity. On \([1,\infty)\) the bound is affine and increasing. If \(W<0\), then \(\mathcal D\ge8/9-16/27-1/16-1/9>0\).

Suppose \(U_1<1/2\). Then \(0<h_0\le p+w_0\le1,\ p<g\). The inequalities
\[
U_1=1-h_0\{1-\nu u/(g-p)\}\ge\nu u/(g-p)\ge\nu j/(1-j)
\]
give \(j\le3/5\). The last inequality uses \(u\ge gj,\ p\ge gj\). For \(W\ge0\) we obtain \(\mathcal D/U_1\ge16/9-(4j+1)U_1\ge16/9-17/10>0\). For \(W<0\) we obtain
\[
\mathcal D/U_1\ge16/9-4jU_1-1/(16U_1)-j/3
 \ge16/9-6/5-3/8-1/5=1/360.
\]

This proves the required positivity.

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{The range \(1\le\nu\le1+g\)}{The range 1≤ν≤1+g}}\label{sec:3.5}

Take \(\alpha=1\) and put \(a=k/u,\ q_0=\nu-1\). Equations \eqref{eq:A2} and \eqref{eq:3.4} yield
\begin{equation*}
\begin{gathered}
 0\le q_0\le p\le g\le2,\quad j\le y,\quad 0<a<1,\quad
 k\le\min(2y,1-y)\le2/3,\\
 0\le h_0\le p-q_0,\qquad h_0p/\nu\le(u-k)(2-p),
 \qquad T(g-p)=uh_0.
 \end{gathered}
\tag{3.8}\label{eq:3.8}
\end{equation*}

The middle inequality on the second line uses \(2(g-p)/g\le2-p\). If \(p\le\nu\) then \(h_0\le1\), while if \(p>\nu\) then \(h_0\le\nu(2-p)/p\le1\). Consequently \(p\ge q_0+h_0\ge\nu h_0,\ u-k\ge h_0^2/(2-h_0)\).

From \eqref{eq:3.5} we obtain
\[
R_0=\frac{1-h_0+T(\nu-a)}{1+t},\qquad
 \mathcal H=2u-k-g+q_0(1-2y-k/2+R_0/2).
\]

Since \(R_0\) is a convex combination of \(1-h_0\) and \(y(\nu-a)\), we have \(0\le R_0\le1\) by \(y\le1/(1+p)\le1/\nu\). Also \(I\ge1-q_0^2/(4\nu)\ge2/3\).

\paragraphhead{Lower bound for the thermal diagonal entry}
Substituting \(tk^2=Tpk,\ \nu xy=Ta\) in \eqref{eq:3.5} gives
\[
Z_1=2Ta(1+t)+(2+2k-R_0)\{1-h_0+T(\nu-a)\}-k^2-Tpk.
\]

Put
\[
B_0=1+2k,\quad C_1=2a+B_0(\nu-a)-pk
 =\nu+(2\nu-p)k+(1-2k)a,\quad L_0=B_0h_0-TC_1.
\]

Then \(Z_1\ge B_0-k^2-L_0\). Since \(\nu+(1-2k)a\ge2/3,\ 2\nu-p\ge g-p,\ g-p\le2-h_0\), it follows from \eqref{eq:3.8} that
\[
TC_1\ge\frac{h_0\{u+(1-2k)k\}}{2-h_0}+uh_0k
 \ge 2k(1-k)s+h_0s^2+h_0k^2,\qquad s=h_0/(2-h_0).
\]

Substitution of \(h_0=2s/(1+s)\) yields
\[
L_0\le 2s(1-s)+2ks\{1-(1-k)s\}/(1+s)\le1/2+2k/3.
\]

The last step uses \(3s-s^2\le1+s\) and \(k\le2/3\). We conclude that
\begin{equation*}
Z_1\ge1/2+4k/3-k^2.
\tag{3.9}\label{eq:3.9}
\end{equation*}

\paragraphhead{Nonnegative cross coefficient}
For \(\mathcal H\ge0\) the inequalities \(g\ge q_0,\ k=gj\ge q_0j,\ y\ge j\) give
\[
0\le\mathcal H\le2+q_0/2-(2+3q_0+q_0^2/2)j.
\]

For \(a_1,a_2>0\) the maximum of \(j(a_1-a_2 j)^2\) on \(0\le j\le a_1/a_2\) is \(4a_1^3/(27a_2)\). Thus
\[
\frac{j\mathcal H^2}{I}\le
 \frac{4(4+q_0)^3(1+q_0)}
      {27(4+6q_0+q_0^2)(4+4q_0-q_0^2)}<2/3.
\]

After clearing denominators it suffices to show \(16+136q_0+96q_0^2-44q_0^3-11q_0^4>0\). The left-hand side is at least \(16+136q_0-36q_0^2\). For \(k\ge1/3\), \eqref{eq:3.9} already gives \(Z_1\ge5/6\). For \(k<1/3\) we have \(C_1\ge\nu\). Since \(\mathcal H\ge0,\ R_0\le1,\ p\ge q_0+h_0\),
\[
g-p\le2u+q_0(2u-3/2)-h_0
       \le u(2+q_0/2-h_0)\le\nu u(2-h_0).
\]

Hence \(TC_1\ge h_0/(2-h_0)\), so \(L_0\le2k+h_0-h_0/(2-h_0)\le2k+1/5\), where the last step uses \(5h_0^2-6h_0+2>0\). It follows that \(Z_1\ge4/5-k^2>2/3\).

\paragraphhead{Negative cross coefficient}
Suppose that \(\mathcal H<0\) and put
\[
A_0=2u-k+q_0(1-2y-k/2),\qquad q_1=k/(1-k).
\]

Then \(0<-\mathcal H\le g-A_0\). We claim that
\[
A_0\ge k^2/(2(1-k)),\qquad A_0\ge q_0^2 k/4.
\]

If \(q_0\le q_1\), we use \(y\le1-k\) to obtain \(A_0\ge k-q_0(1-3k/2)\ge k^2/(2(1-k))\ge q_1^2 k/4\). If \(q_0\ge q_1\), then \(y=k/p\le k/q_0\) gives
\[
A_0\ge 2-k+q_0(1-k/2)-2(1+q_0)k/q_0.
\]

At \(q_1\) this lower bound equals \(k^2/(2(1-k))\) and its derivative is at least \(1-k/2\ge q_0k/2\). This proves both assertions. Thus \(I\ge1-q_0^2k/(4g)\ge(g-A_0)/g\) and
\[
j\mathcal H^2/I\le k(g-A_0)\le2k-k^3/(2(1-k)).
\]

Subtracting this upper bound from the lower bound in \eqref{eq:3.9} and multiplying by \(6(1-k)\) gives \(3-7k-2k^2+9k^3\). With \(v=k-3/5\) this becomes \(3/125+8v/25+(71/5+9v)v^2\ge3/125+8v/25+8v^2>0\). Thus \eqref{eq:3.6} is strictly positive in both cases.

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{The range \(1+g\le\nu\le3/2\)}{The range 1+g≤ν≤3/2}}\label{sec:3.6}

For the next two subsections write
\[
v=\nu-1,\qquad a=k/u,\qquad h_*=\nu x(1-g/p).
\]

Equation \eqref{eq:A2} gives \(g\le p\le v,\ 0\le h_*\le v-p\), and \eqref{eq:3.4} gives \(0<y<1/(1+p),\ 0<a<1\). Choose
\[
\omega=\mathfrak e+Vc^2/d,\quad t=\mathfrak e d/(Vc^2),\quad
 R=\nu\delta/V.
\]

Since \(c^2/d=cp/g\), both the weight and its derivative are bounded. The profile equation gives \(ta=xg/p\) and
\[
\frac{\nu}{V}\{\log(z\mathfrak e)\}'=\nu y+a,\qquad
 \frac{\nu}{V}\{\log(zVc^2/d)\}'=2+p-\nu-2\nu xg/p+\nu xu.
\]

Here \(d'/d=V-z-d-Vp/\nu\). Taking the weighted average with weights \(t,1\), respectively, gives
\begin{equation*}
R=(B_1+t b_1)/(1+t),\qquad
 B_1=1-v+p+h_*u,\qquad b_1=\nu y-a(v+\nu y).
\tag{3.10}\label{eq:3.10}
\end{equation*}

Thus \(1-v+p\le B_1\le1,\ -v\le R\le\nu\), and for \(y\le1/\nu\) we have \(R\le1\). By \eqref{eq:3.2},
\[
\begin{aligned}
 I&=1-v^2 y/\{4\nu(1+t)\}\ge23/24,\\
 H_1&=\frac{2\nu\sqrt\omega M}{Vc}
    =\nu+1-\nu p-2\nu y-(\nu+1)k/2+vR/2,\\
 Z_1&=4\nu(1+t)P_1/V^2=(1+t)\{2\nu xy+2R-(R-k)^2\},\\
 4\nu(1+t)(IP_1-M^2)/V^2&=IZ_1-yH_1^2/\nu.
\end{aligned}
\]

Concavity of \(2r-(r-k)^2\) in \(r\) and the bound \(x\ge ta\) give
\[
Z_1\ge 2B_1-(B_1-k)^2+t\{2\nu y-2av-(b_1-k)^2\}.
\]

The first term is at least \(1-v^2\). If \(y\le1/\nu\), then \(a\le\nu y\) and
\[
(1-\nu^2)y\le y-a(v+\nu y)+(v-p)y=b_1-k\le\nu y.
\]

Since \(\nu^2-1\le\nu\), the expression in braces is at least \(2\nu y(1-v)-\nu^2y^2\ge0\). If \(y\ge1/\nu\), substitute \(k=au\). The resulting expression is concave in \(a\). It is nonnegative at \(a=0\) and is at least \(2-1-(5/6)^2>0\) at \(a=1\). Hence \(IZ_1\ge23/32\).

If \(H_1\ge0,\ y\le1/\nu\), then \(H_1\le 2+3v/2-2\nu y\), so
\[
yH_1^2/\nu\le2(2+3v/2)^3/(27\nu^2)\le1331/1944.
\]

The first step maximizes a cubic. The second uses monotonicity of the bound on \(0\le v\le1/2\). If \(H_1\ge0,\ y\ge1/\nu\), then \(H_1\le v(1+\nu/2)\) and hence \(yH_1^2/\nu\le49/96\). If \(H_1<0\), we use \(R\ge-v,\ y\le1/(1+p)\) to obtain
\[
-H_1\le v+v^2/2+p\{\nu-(3\nu-1)/(2(1+p))\}
 \le5/8+1/6=19/24,
\]
since the expression in braces is at most \(\nu-3/2+1/(2\nu)\le1/3\). In all three cases the subtracted term is strictly smaller than \(23/32\).

\Needspace{8\baselineskip}

\subsection{\texorpdfstring{The range \(3/2\le\nu\le2,\ \nu\ge1+g\)}{The range 3/2≤ν≤2, ν≥1+g}}\label{sec:3.7}

\Needspace{4.6\baselineskip}

\subsubsection{A common weight for the three equations}\label{sec:3.7.1}

Multiply each test function in Lemma~\hyperref[result:3.1]{3.1} by \(\alpha>0\) satisfying \(\alpha'/\alpha=-nd\). Here \(\alpha\) is a function, and \(n\) is bounded, nonnegative and piecewise smooth with at most one jump, necessarily upward. Normalize by \(\alpha(0)=1\). Integrability of \(d=(\log z)'\) gives positive upper and lower bounds for \(\alpha\). Take a positive continuous, piecewise smooth temperature weight \(\omega\) and assume that \(\alpha,\omega\) have bounded one-sided derivatives. Set
\[
\delta=(1+n)d+\omega'/\omega,\qquad
 C_*=(2-g-2n)x+n'/V+n\{2-p/\nu-(1+n+p)y\}.
\]

Continue to define \(I,M,P_1\) by \eqref{eq:3.2}. A sufficient condition is now
\begin{equation*}
C_*>0,\qquad I>0,\qquad
 I\left(P_1-\frac{n^2g^2\omega d}{2VC_*}\right)-M^2>0.
\tag{3.11}\label{eq:3.11}
\end{equation*}

Condition \eqref{eq:3.11} already bounds \(\omega\) above and away from zero. Indeed, \(P_1>0\) bounds \(\delta\) by the negative quadratic term in \eqref{eq:3.2}, hence bounds \(P_1\) and \(|M|\le\sqrt{P_1}\). In \(2\sqrt\omega M=A-g\omega\) the remaining terms \(A\) are bounded and tend to \(V_\pm z_\pm>0\) at the two ends. This excludes sequences with \(\omega\to\infty\) or \(\omega\to0\), using positivity and continuity on compact intervals.

To prove sufficiency, multiply the spectral integrand in \eqref{eq:3.3} by \(\alpha\) and rescale \(\Phi,\zeta\) by \(\sqrt\alpha\). The mass and momentum equations give the additional term \(\alpha nd|f-u_1|^2/2\). Since
\[
\{\alpha z(q+nd)\}'=\alpha dz V C_*,
\]
integration by parts in \(-\alpha z(q+nd)[\phi',\phi]\) gives \(\alpha dVC_*|u_1|^2/(2z)\) and, at the jump, the additional term \(\alpha zd[n]|\phi|^2/2\ge0\). Here \([n]\) denotes the right limit minus the left limit. We used \(q=z+d+gc-V\). The term \(gh'\) also contributes \(gn\alpha d[h,u_1]/z\). Completing the square with the preceding potential term costs exactly the quantity subtracted from \(P_1\) in \eqref{eq:3.11}. All other changes are absorbed in the new \(\delta\) because \(\{\log\sqrt{\alpha/(z\omega)}\}'=-\delta/2\). The remaining boundary terms are continuous.

More generally, let \(g>0\) and assume also that \(\omega\) is bounded above and bounded away from zero. Along with the squares, the mass correction and the jump term already displayed, it suffices to require on each smooth piece that
\[
\begin{pmatrix}
 I&M&0\\
 M&P_1&gnd\sqrt\omega/2\\
 0&gnd\sqrt\omega/2&dVC_*/2
 \end{pmatrix}\succeq0.
\]

This form acts on \((\sqrt\alpha\Phi,\sqrt\alpha\zeta,\sqrt{\alpha/z}\,u_1)\). Completing the square in the last component shows that \eqref{eq:3.11} suffices. On the imaginary axis, the first row of the matrix and the squared modulus give the two equations of Lemma~\hyperref[result:3.1]{3.1} with \(\Phi,\zeta\) replaced by \(\sqrt\alpha\Phi,\sqrt\alpha\zeta\). The same argument on the right tail excludes nonzero imaginary eigenvalues. This criterion imposes no upper bound on \(g\). The existence of appropriate weights is a separate question.

\Needspace{4.6\baselineskip}

\subsubsection{Matching the weights}\label{sec:3.7.2}

Use \(p=\rho\) to distinguish two cases and set
\[
\begin{array}{c|ccc}
 &\omega&t&n\\\hline
 p\ge1/4&\mathfrak e+3Vc/(4g\nu)&4g\nu\mathfrak e/(3Vc)&0\\
 p<1/4&\mathfrak e+3Vc^2/(\nu d)&\nu\mathfrak e d/(3Vc^2)&n_0/(1+t)
\end{array}
\quad n_0=\frac{8(v-p)}{5\nu}.
\]

Since \(c/d=p/g\), the weight \(\omega\) is continuous at the junction. The function \(p\) is nonincreasing in \(\xi\) and is strictly decreasing unless it is constant. Thus \(n\) can jump only upward. If \(p\) is identically \(1/4\), use the first row throughout. In the second row \(1/(1+t)=3Vcp/(g\nu\omega)\). The required regularity holds on each fixed profile.

In the first row \(C_*=(2-g)x>0\). In the second write \(J=1+t,\ \tau=t/J\). Then \(ta=\nu xg/(3p)\), and the two logarithmic derivatives preceding \eqref{eq:3.10} give
\[
(\log t)'/V\le y+a/\nu+2x,\qquad n'/V\ge-n\tau(y+a/\nu+2x).
\]

Substituting \(\tau a/\nu\le x/(3J)\) shows that the coefficient of \(x\) in the lower bound for \(C_*\) is at least
\[
2-g-n\{2+2\tau+(1-\tau)/3\}\ge2-p-7n_0/3
 \ge2/15+13p/15.
\]

Here we used \(n_0\le4(1-p)/5,\ (1-\tau)(7+5\tau)\le7\). Since \(x\ge3\tau a/2,\ n\le4/5\),
\[
C_*/n\ge2-p/\nu-\{1+p+n_0+(1-n_0)\tau\}y+(1/4+13p/8)a\tau
 \ge(12/5)n_0p.
\]

For the last inequality, the middle expression is affine in \(\tau\). At \(\tau=0\) the bound \(y\le1/(1+p)\) gives \(1-p/\nu-n_0/(1+p)\). This lower bound decreases with \(v\). At \(v=1\) subtract \(48(1-p)p/25\) and multiply by \(1+p\) to obtain \(1/5-31p/50-p^2/2+48p^3/25>0\). At \(\tau=1\) set \(j_*=1/4+13p/8\). The expression becomes
\[
(2+p)u+j_*p/u-(1+1/\nu+j_*)p
 \ge p\{2\sqrt{2j_*/p}-1-2/3-21/32\}>48p/25,
\]
where we used \(j_*/p\ge21/8\). This also proves \(C_*>0\).

\Needspace{4.6\baselineskip}

\subsubsection{Reduction of the remaining conditions to cubic inequalities}\label{sec:3.7.3}

On both pieces write \(J=1+t,\ R=\nu\delta/V,\ Z_1=4\nu JP_1/V^2\). Set
\[
W=J(R-k),\quad U_*=J(R+\nu xy),\qquad
 H_1=2\nu\sqrt{\omega}M/(Vc).
\]

Then \(Z_1=2U_*-W^2/J\). All coefficients below are local to this calculation. Write \(W=W_0+tW_1,\ U_*=U_0+tU_1+t^2U_2\).

For \(p\ge1/4\), we have \(\nu x=h_*+3ty/(4u)\). The identity \(\nu\{\log(zVc)\}'/V=1-\nu xy-\nu xg/p\) yields
\[
JR=1-h_*y+t\{\nu y+a-3y(1+y)/(4u)\}.
\]

Take
\[
\begin{aligned}
 C&=\nu+1/4-2\nu y-k,\quad E_*=0,\quad Q=4\min(vy,u)/3,\\
 W_0&=1-h_*y-k,\qquad W_1=\nu y+ay-3y(1+y)/(4u),\\
 U_0&=1,\quad U_1=(\nu+h_*)y+a-3y/(4u),\qquad U_2=3y^2/(4u).
\end{aligned}
\]

For \(p<1/4\), we have \(\nu x=h_*+3ta\). The logarithmic derivatives preceding \eqref{eq:3.10} and the correction \(\nu ny\) yield
\[
b_2=1+(v-p)(8y/5-1),\qquad
 JR=b_2+h_*u+t\{\nu y-a(2+3y)\}.
\]

Take
\[
\begin{aligned}
 C&=\nu+1-3p-2\nu y-k,\quad E_*=5py^2/2,\quad Q=y/3,\\
 W_0&=b_2-k+h_*u,\qquad W_1=\nu y-(3+2y)a,\\
 U_0&=b_2+h_*,\quad U_1=(\nu+h_*)y-2a,\qquad U_2=3ay.
\end{aligned}
\]

In both cases \eqref{eq:3.2} gives \(H_1=C+vW/(2J)\). Let \(Q_0=4k/3\) in the first case and \(Q_0=y/3\) in the second. Then \(I=1-Q_0v^2/(4J)\) and \(4\nu JM^2/V^2=Q_0 H_1^2\). In the second case \(g^2\omega/V^2=3p^2yJ/\nu\), so after multiplication by \(4\nu J/V^2\) the loss in the thermal diagonal entry of \eqref{eq:3.11} is \(6n_0^2 k^2/C_*\le JE_*\). There is no loss in the first case. Since \(0<Q_0\le Q,\ 1-Qv^2/(4J)>0\), it suffices to verify
\begin{equation*}
\begin{aligned}
 G(t)&=J\left\{(1-Qv^2/(4J))(Z_1-JE_*)-QH_1^2\right\}\\
 &= (2J-Qv^2/2)U_*-W^2-Q(JC^2+vCW)-(J-Qv^2/4)JE_*>0.
 \end{aligned}
\tag{3.12}\label{eq:3.12}
\end{equation*}

Indeed, the inequality first implies \(Z_1-JE_*>0\) and then permits a decrease of \(Q\) to \(Q_0\).

\Needspace{4.6\baselineskip}

\subsubsection{Reduction to vertices in three parameters}\label{sec:3.7.4}

To prove \eqref{eq:3.12} consider the matrix
\[
\mathcal M_Q=
 \begin{pmatrix}
 2U_*-JE_* & W & C\\
 W&J&-v/2\\
 C&-v/2&1/Q
 \end{pmatrix},\qquad Q\det\mathcal M_Q=G(t).
\]

The lower right two-by-two block is positive definite. Increasing \(Q\) decreases only the last diagonal entry. In the first case replace \(Q\) by \(4\min(y,u)/3\). In the second retain \(Q=y/3\). Both choices give \(J>Qv^2/4\).

For fixed \(y,t\), the matrix \(\mathcal M_Q\) is affine in \((v,p,h_*)\). In the first case \(p\ge1/4\) implies \(y\le4/5\). For these values of \(y\) enlarge the domain to \(1/4\le p\le v,\ 0\le h_*\le v-p\). In the second case take \(0\le p\le\min(1/4,u/y),\ 0\le h_*\le v-p\). In each case it suffices to test \(v=1/2,1\) with the following vertices,
\begin{equation*}
\begin{array}{c|l}
  & (p,h_*)\\\hline
  p\ge1/4 & (1/4,0),\ (1/4,v-1/4),\ (v,0)\\
  p\le1/4 & (0,0),\ (0,v),\ (p_*,0),\ (p_*,v-p_*),
      \quad p_*=\min(1/4,u/y).
 \end{array}
\tag{3.13}\label{eq:3.13}
\end{equation*}

Indeed, for fixed \(v\) we first take the vertices of the triangle or trapezoid. Each vertex depends affinely on \(v\), so its two endpoint values suffice. Convex combinations preserve positive definiteness.

Write \(D=Qv^2/4,\ G(t)=\sum_{i=0}^3 G_i t^i\). Expansion gives
\begin{equation*}
\begin{aligned}
 G_0&=(1-D)(2U_0-W_0^2-E_*)-Q(C+vW_0/2)^2,\\
 G_1&=2U_0-QC^2+2(1-D)U_1-(2W_0+QvC)W_1-(2-D)E_*,\\
 G_2&=2U_1+2(1-D)U_2-W_1^2-E_*,\qquad G_3=2U_2.
 \end{aligned}
\tag{3.14}\label{eq:3.14}
\end{equation*}

Since \(G_3=2U_2\ge0\), the conditions
\[
G_0>0,\qquad G_1\ge0,\qquad 2G_1+G_2\ge0,\qquad 2G_3+G_2\ge0,
\]
imply \(G(t)>0\) for all \(t\ge0\). Indeed, with \(m_*=\min(G_1,G_3)\) we have \(G_1+G_2 t+G_3 t^2\ge m_*(1-t)^2\).

\paragraphhead{Constant term in the first case for \(0<y\le1/2\)}
Here \(0\le W_0\le1-y/4\) and
\[
0\le C+vW_0/2=5/4+3v/2-\{2\nu+p+v(p+h_*)/2\}y
                \le11/4-35y/8.
\]

For the lower bound, \(p+h_*\le v\) and \(y\le1/2\) give \((1-v^2)/4\). For the upper bound first set \(p=1/4,\ h_*=0\), then \(v=1\). Equation \eqref{eq:3.14} with \(s=y-1/5\) gives
\[
\begin{aligned}
 48G_0&\ge48-476y+1529y^2-1224y^3\\
      &=521/125-(282/25)s+(3973/5-1224s)s^2>0,
 \end{aligned}
\]
since \(s\le3/10\).

\paragraphhead{Coefficients of the remaining polynomials}
Write \(w=y/u\). Choose \(X\ge0,\ Y,Z\) as in the table below and set \(d_1=Y+Z,\ w=Y/Z,\ y=Y/d_1\). Multiply the following vector by \(D_1\),
\[
(G_0,G_1,2G_1+G_2,2G_3+G_2).
\]

The first two rows use all six vertices of the first case in \eqref{eq:3.13}. Each of the last three rows uses the specified value of \(p\) and \(h_*=0,v-p\) in the second case, giving four vertices per row. Values at infinity are taken by continuity.

\begin{datatable}{3.1}{Changes of variable and positive factors for the five coefficient tests.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
Row & \(w\) & \(p\) & \(Y\) & \(Z\) & \(D_1\) \\
\midrule
A & \([0,1]\) & First case & \(X\) & \(1+X\) & \(48d_1^3 Z^2\) \\
B & \([1,4]\) & First case & \(1+4X\) & \(1+X\) & \(48d_1^3 Z^2\) \\
C & \((0,\infty)\) & \(0\) & \(X\) & \(1\) & \(1200d_1^3\) \\
D & \([0,4]\) & \(1/4\) & \(4X\) & \(1+X\) & \(1200d_1^3 Z^2\) \\
E & \([4,\infty)\) & \(1/w\) & \(4(1+X)\) & \(X\) & \(1200d_1^3Y^2\) \\
\bottomrule
\end{tabular}
\end{datatable}

The next table gives the minimum coefficient in each column over all vertices and powers after expansion. We have already treated the first entry in row A. In row C the linear coefficient of \(D_1G_0\) is at least \(240\) and \(X>0\). In rows B, D and E both the constant and the leading coefficient of degree five in \(D_1G_0\) are positive, which includes both endpoints. This proves all four inequalities.

\begin{datatable}{3.2}{Minimum coefficients after expansion at the vertices.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Row & Degree bound & \(D_1G_0\) & \(D_1G_1\) & \(D_1(2G_1+G_2)\) & \(D_1(2G_3+G_2)\) \\
\midrule
A & 5 & See above & 96 & 192 & 0 \\
B & 5 & 314 & 1084 & 2684 & 1020 \\
C & 3 & 0 & 0 & 0 & 0 \\
D & 5 & 525 & 600 & 1200 & 0 \\
E & 5 & 704512 & 12267200 & 3318400 & 1824000 \\
\bottomrule
\end{tabular}
\end{datatable}

For completeness, the degree bounds for \(d_1C,d_1Q,d_1^2E_*\) and \(d_1 Z U_*,d_1 Z W\) in rows A, B and D are \(1,1,2,2,2\), respectively. In row E use \(a=1\) and replace these products by \(d_1 Y C,d_1Q,d_1^2 E_*,d_1 Y U_*,d_1 Y W\), with respective bounds \(2,1,2,2,2\). In row C we have \(a=E_*=0\) and need only \(d_1 C,d_1 Q,d_1U_*,d_1 W\), each of degree at most one. The degree bounds in the table now follow from \eqref{eq:3.12} or \eqref{eq:3.14}.

For instance, row A with \(v=1/2,\ p=1/4,\ h_*=0\) gives
\[
\begin{aligned}
     d_1 C&=(7+X)/4,\quad d_1 Q=4X/3,\quad W_0=1-X/(4d_1),\\
     D_1G_1&=96+596X+2136X^2+4002X^3+3486X^4+1120X^5.
 \end{aligned}
\]

Each product uses \([X^j](ab)=\sum_{k=0}^j a_k b_{j-k}\). As a separate check, \suppfile{1}{the coefficient calculation} forms the matrix directly from \(JR,\nu x\) and recovers \suppfile{2}{all coefficients} by finite differences using the degree bounds above. There are 544 coefficients in 24 groups. This proves \eqref{eq:3.11}.

\paragraphhead{Interval check}
For the original \(Q\) one can instead fix \(v,y,t\), take vertices in \((p,h_*)\) and use intervals for \(v,y\). The \suppfile{3}{two-variable check} with \suppfile{4}{three parameter rows} does this at vertices with \(p\ne0\). It retains the upper bound \(\min(v,u/y)\) in the first case. The three rows use 194, 68 and 34 subboxes, respectively. The preceding coefficient argument is independent of this check.

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{The range \(1\le v=\nu-1,\ g\le v\le2g,\ g\le2\)}{The range 1≤ v=ν-1, g≤ v≤2g, g≤2}}\label{sec:3.8}

In \eqref{eq:3.5} take \(\alpha=v/g\). Thus \(1\le\alpha\le2,\ g\le p\le v\le4\). Write \(K=p/(1+p),\ r=(1+p)y,\ a=k/u\), so that \(k=rK\le4/5,\ 0<r<1,\ gx\le2(1-r)\). Using \(ta=\nu x/\alpha\) yields
\[
\begin{gathered}
 R_0=(1+t B_7)/(1+t),\qquad B_7=\nu y+a-\alpha a(y+g/p),\\
 I=1-vk/\{4(1+t)\},\quad
 \mathcal H=2-\{2\nu+(\nu+1)p/2\}y+vR_0/2,\quad
 \mathcal D=IZ_1-k\mathcal H^2/v.
 \end{gathered}
\]

\paragraphhead{Logarithmic derivative}
We claim that \(k\le R_0\le\max(1,\nu y)\). The upper bound follows from \(\alpha g/p\ge1\). Put \(B_8=\{\nu+(\alpha-1)p\}/(1+p)\). Then
\[
B_7-k=y(1-B_8r)/u,\quad
 (1+t)(R_0-k)=1-k+\nu x(1-B_8r)/(\alpha p).
\]

For the lower bound we need only consider \(B_8 r>1\). Using \(B_8\le1+v/(1+p)\) and writing \(z_1=1-r\), we obtain
\[
(1+p)(1+t)(R_0-k)
 \ge1+pz_1+2\nu z_1\{(\nu+p)z_1-v\}/(vp)>0.
\]

Even after dropping \(pz_1\) the quadratic has negative discriminant, since \(\nu v<2p(\nu+p)\).

For \(v\ge3,\ k>63/100,\ p\le9/4\) we also have \(R_0-k>1/10\). Indeed, \(p>63/37,\ B_8\le7/3\) by \(v\le\min(2p,4)\), and
\[
r=k/K>91/100,\qquad t\le(2\nu/v)(1-r)/a<2/5.
\]

For \(p\le2\) we have \(r>189/200,\ k\le2/3,\ 2\nu/(vp)\le8/5\) and therefore \((1+t)(R_0-k)\ge1/3-(8/5)(11/200)(4/3)>7/50\). For \(p\ge2\) the same estimate gives the lower bound \(4/13-(4/3)(9/100)(4/3)>7/50\). Dividing both bounds by \(1+t\) proves the assertion.

\paragraphhead{Secant bound}
Define \(f_6(w)=2w-(w-k)^2\). Then
\[
Z_1=(1+t)\{2\nu xy+f_6(R_0)\}\ge f_6(1)=1+2k-k^2.
\]

Indeed, for \(R_0\ge1\) we have \(R_0\le1+2k\), so we may use \(f_6(R_0)-f_6(1)=(R_0-1)(1+2k-R_0)\). On \([k,1]\) we have \(f_6(w)\ge(1+k)w+k(1-k)\). By \(\nu x=\alpha ta\) it suffices to verify
\[
\frac{(1+k)B_7+k(1-k)+2\alpha ay}{y}
 =(1+k)\{\nu+(p-v)/u\}+p(1-k)+(1-k)\alpha a\ge0.
\]

Decrease \(\alpha\) to \(v/p\). The resulting right-hand side is affine in \(v\) with slope \(-2ky/u\). At \(v=2p\) it equals \(1+2p+k+a(1-3k)>0\). Consequently
\[
IZ_1\ge G(k)=(1-k)(1+2k-k^2).
\]

The function \(G\) is concave on \([0,4/5]\) and decreasing for \(k\ge63/100\).

\paragraphhead{Estimate of the cross term}
If \(\mathcal H\ge0\), then
\[
\mathcal H\le\max(C_1-D_1y,C_2-D_2y),\qquad
 \begin{array}{ll}
 C_1=2+v/2,&D_1=2\nu+(\nu+1)p/2,\\
 C_2=2,&D_2=(2-v/2)\nu+(\nu+1)p/2.
 \end{array}
\]

On each interval where the corresponding linear function is nonnegative, \(y(C_i-D_i y)^2\le4C_i^3/(27D_i)\). Since \(p/D_i\) is nondecreasing in \(p\), we may set \(p=v\). The derivative of \((2+v/2)^3/(2+3v+v^2/2)\) has the sign of \(-3+v+v^2/4\). Hence
\[
k\mathcal H^2/v\le(4/27)\max\{(5/2)^3/(11/2),64/22,8/(9/2)\}<1/2.
\]

If \(k\le7/10\), then \(G(k)>1/2\). Otherwise \(D_1/p\ge3+v/2+2/v\ge5,\ D_2/p\ge5/2+2/v\ge3\), so \(\mathcal H\le1/2,\ k\mathcal H^2/v\le1/4<G(4/5)\).

If \(\mathcal H<0\), then
\[
-\mathcal H=(2\nu/p+1)k-2-v(R_0-k)/2
 \le(2v-p)/(1+p)-v(R_0-k)/2.
\]

Consequently
\[
k\mathcal H^2/v\le p(2v-p)^2/\{v(1+p)^3\}
 \le 9p^2/\{2(1+p)^3\}\le2/3.
\]

Here we used \(v\le2p\) and then maximized the last rational function at \(p=2\). When \(v\le3\) we have \(k\le3/4\), and the concave function \((1-3k/4)(1+2k-k^2)\) is a lower bound for \(IZ_1\) exceeding \(2/3\) at both endpoints. It remains to treat \(v>3\). If \(k\le63/100\) then \(G(k)>2/3\). If \(k>63/100,\ p\le9/4\) then \(R_0-k>1/10,\ (2v-p)/(1+p)\le27/13\). It follows that
\[
k\mathcal H^2/v\le(2/3)\{1-(3/20)(13/27)\}^2<G(9/13)\le G(k).
\]

Finally, if \(k>63/100,\ p\ge9/4\), use \(v\le4\) to obtain
\[
k\mathcal H^2/v\le p(8-p)^2/\{4(1+p)^3\}<G(K)\le G(k).
\]

The strict inequality is equivalent to \(p(8-p)^2<4\{2(1+p)^2-1\}\). This holds at \(9/4\) and the ratio of the left-hand side to the right-hand side decreases on \([9/4,4]\).

\begin{statement}{3.2}{Proposition 3.2}
If \(0<g\le2,\ 0<\nu\le\max(2,1+2g)\), then every admissible shock satisfies
\[
\sigma_{\rm p}(L_S)\cap\{\lambda\ne0,\ \Re\lambda\ge0\}=\varnothing.
\]

\end{statement}

\proofstart{Proof}
Sections~\hyperref[sec:3.1]{3.1}--\hyperref[sec:3.5]{3.5} cover \(0<\nu\le1+g\), and Sections~\hyperref[sec:3.6]{3.6} and \hyperref[sec:3.7]{3.7} cover \(1+g\le\nu\le2\) whenever this interval is nonempty. For \(\nu\ge\max(2,1+g)\) and \(\nu\le1+2g\) use Section~\hyperref[sec:3.8]{3.8}. In each case \eqref{eq:3.3} or \eqref{eq:3.11} gives the result directly for \eqref{eq:A3}.\qed
\manuscriptsection{A monotone quadratic form for the adjoint system}{The adjoint flux}\label{sec:4}

We work at \(\lambda\in i\mathbb R\setminus\{0\}\) in the coordinates of \eqref{eq:A7}. Except for the identities in Section~\hyperref[sec:4.1]{4.1} we use the profile notation of Section~\hyperref[sec:2]{2} and assume \(\nu>1+g\). Write \([a,b]=\Re(a\bar b)\). The weights are real and piecewise differentiable on a finite partition. At each discontinuity of the quadratic form one must also verify that the jump is nonnegative.

\Needspace{5.3\baselineskip}

\subsection{A primitive and a flux identity}\label{sec:4.1}

Set
\[
\mathcal D=A_r+B_r-H\psi,\quad
 R=\frac{U}{\lambda}(q_r+H y_0),\quad
 d_U=U/V,\quad W=U/e,\quad y_0=\nu F_r.
\]

Then \(R_z=\mathcal D\) and \([R,q_r+H y_0]=0\). For the first identity differentiate using \eqref{eq:A7}. The coefficients of \(q_r,y_0\) vanish by the respective identities
\[
(\delta-H)-\delta+H=0,\qquad
 (\delta-H)H+egz+\epsilon E+H'-eH=0.
\]

The orthogonality relation uses the fact that the frequency is purely imaginary.

\begin{statement}{4.1}{Lemma 4.1}
For arbitrary real weights define
\begin{equation*}
\begin{aligned}
 \Phi={}&[R,\alpha A_r+\beta B_r+s_p\psi+\ell y_0]-c_R |R|^2/2\\
 &+(m_0|A_r|^2-2m[A_r,B_r]+n_B|B_r|^2)/2\\
 &+[X A_r+C y_0,\psi]+f|\psi|^2/2-m[A_r,q_r].
 \end{aligned}
\tag{4.1}\label{eq:4.1}
\end{equation*}

Put
\[
\begin{aligned}
 d_q&=\{(m-m_0)/d_U-m_z\}A_r+\{\beta+(Vm-zn_B)/U\}B_r
                 +\{gm+\ell+(C/V-X)/d_U\}\psi,\\
 d_y&=\{(X-gzm)/W+\ell\}A_r+
       \{\ell+(\beta-n_B/V)H\}B_r+\{(f-C)/W+C_z\}\psi,\\
 D_\ell&=\ell_z+\{H(\alpha V+\beta z)+e s_p-\varphi\ell-\epsilon\beta E\}/U,\\
 d_R&=(\alpha_z-c_R)A_r+(\beta_z-c_R)B_r+
          ((s_p)_z-g\alpha+c_R H)\psi+D_\ell y_0.
 \end{aligned}
\]

Then
\begin{equation*}
\begin{aligned}
 \Phi_z={}&(m_0)_z |A_r|^2/2-m_z[A_r,B_r]+(n_B)_z|B_r|^2/2\\
   &+(X_z-gm_0)[A_r,\psi]+gm[B_r,\psi]+(f_z/2-gX)|\psi|^2\\
   &+[\mathcal D,\alpha A_r+\beta B_r+s_p\psi]+[R,d_R]-(c_R)_z|R|^2/2\\
   &+(m/d_U)|q_r|^2+[q_r,d_q]+(C/W)|y_0|^2+[y_0,d_y].
 \end{aligned}
\tag{4.2}\label{eq:4.2}
\end{equation*}

\end{statement}

\proofstart{Proof}
In differentiating the last two lines of \eqref{eq:4.1}, the terms \(-m[A_r,B_r]\) and \(-m[A_r,q_r]\) produce cancelling contributions \(\pm m[A_r,\lambda B_r]/U\), and \([-\lambda\psi,\psi]=0\). Use \(z+\delta=V\) in the coefficient of \([A_r,q_r]\) and \(\epsilon E/U=H/V\) in the coefficient of \([A_r,y_0]\). Together these two lines give the first, second and fourth lines of \eqref{eq:4.2} with \(\ell=\beta=0\) in \(d_q,d_y\) for the moment.

For the first line we use
\[
[R,-\lambda(\beta B_r+\ell\psi)]/U=[q_r+H y_0,\beta B_r+\ell\psi].
\]

The term \(\ell H[y_0,\psi]\) on the right cancels the corresponding term in \([\mathcal D,\ell y_0]\). The remaining contributions involving \(q_r,y_0\) are precisely the terms with \(\ell,\beta\) in \(d_q,d_y\). In the pairing with the primitive, using \([R,q_r]=-[R,H y_0]\) gives \(D_\ell\).\qed

\Needspace{5.3\baselineskip}

\subsection{The auxiliary equation and pointwise bounds}\label{sec:4.2}

Let \(k,\beta_0,c\) be real constants along each profile, with \(\beta_0>0,\ c\ge0\). Take
\[
\alpha=kz,\qquad \beta=\beta_0-kV,\qquad s_p=-cg-kE,\qquad
 A_H=H/g,\qquad s_1=-s_p/g.
\]

Choose \(d_s=0\) or \(d_s=(z-b)_+\). Set \(l=\ell/g\) and require
\begin{equation*}
(\varphi+d_s)l-l'=\beta_0 A_H p-ce.
\tag{4.3}\label{eq:4.3}
\end{equation*}

On the full profile select the solution bounded at the right end. For a cutoff at \(z_c<Z\) impose \(l(z_c)=0\). Both solutions are given by integration to the right with a positive, exponentially decaying kernel since \(\varphi\ge\epsilon b>0\).

\paragraphhead{The source term}
From \(\alpha_z=\beta_z=k,\ (s_p)_z=g\alpha-kH\) and \(V+z=1\) we obtain
\[
H(\alpha V+\beta z)+e s_p-\epsilon\beta E
  =\beta_0(Hz-\epsilon E)-cge=\beta_0 Hp-cge.
\]

Thus \(D_\ell=d_s\ell/U\) in \eqref{eq:4.2}. For example, writing \(\beta\) as \(0.84+bz\) with \(k=b\) requires \(\beta_0=0.84+b\). The choice \(\alpha=\beta=kz,\ s_p=-kE\) requires \(\beta_0=k\).

\Needspace{4.6\baselineskip}

\subsubsection{The auxiliary weight as a profile derivative}\label{sec:4.2.1}

In \eqref{eq:A1} replace \(V=1-z\) by \(V=A-z\), keeping the other parameters fixed. For \(A\) near one denote the resulting profile by \(P^{[A]}\). Scaling gives
\[
P^{[A]}(z;\mathfrak c)=A^2P(z/A;\mathfrak c/A^2).
\]

Indeed, the right-hand side satisfies \(P_z=\epsilon(A-z)(P-gz^2/2-\mathfrak c)/(z(A-z)-P)\) and maps the endstates to the corresponding roots. By Proposition~\hyperref[result:B.4]{B.4},
\[
\left.\partial_A P^{[A]}\right|_{A=1}=2P-zH-2\mathfrak c\,\Pi.
\]

Let \(\mathcal L=\varphi-\partial_\xi\). By \eqref{eq:B1}, \(\mathcal L(2P-zH)=Hp+2\mathfrak c e\), and by \eqref{eq:B10}, \(\mathcal L\Pi=e\). Thus for \(d_s=0\) the weight defined by the bounded solution of \eqref{eq:4.3} on the whole line is precisely
\[
\ell=\left.\beta_0\partial_A P^{[A]}\right|_{A=1}-cg\partial_{\mathfrak c}P
     =\beta_0(2P-zH)-(2\beta_0\mathfrak c+cg)\Pi.
\]

In particular, \(\ell\) is a directional derivative with respect to the two constants at fixed \(z\).

For a finite cutoff with \(\ell(z_c)=0\) or an added term \(d_s\ge0\), put \(A_*=2P-zH,\ L_*=2\beta_0\mathfrak c+cg,\ Z_\ell=\beta_0 A_*-\ell\). We still have
\[
\begin{gathered}
  (\mathcal L+d_s)Z_\ell=L_* e+\beta_0 d_s A_* ,\\
  Z_\ell(z)\ge\min\{L_*U(z)/J_0(z),\ \beta_0 A_*(z)\}>0.
 \end{gathered}
\]

Indeed, \(H\) is nonincreasing and \(P(z_0)=z_0(1-z_0)\ge z_0 H_-\). Hence \(P\ge zH\) and \((A_*)_z=H-zH_z>0\). The integral to the right gives a weighted average with positive weights of \(L_*U/J_0,\ \beta_0 A_*\) and, when present, the terminal value \(\beta_0 A_*(z_c)\). The lower bound follows by monotonicity in \eqref{eq:A2}. This representation motivates \eqref{eq:4.3}. In what follows we use the equation directly.

\Needspace{4.6\baselineskip}

\subsubsection{Comparison bounds for the auxiliary weight}\label{sec:4.2.2}

Set \(j=l/a,\ A_0=(1-B)/2\). The formula for \(H'\) gives
\begin{equation*}
(K_j+d_s)j-j'=\beta_0 A_0 p-cN,\qquad
 N=e/a=\frac T\chi,\qquad K_j=V-p+\frac{zN}{A_0}.
\tag{4.4}\label{eq:4.4}
\end{equation*}

Choose \(d_s=(z-b)_+\). Throughout the open profile we have
\begin{equation*}
-c\le l,\qquad gl\le\beta_0 b,\qquad
 j\ge -c A_0/z.
\tag{4.5}\label{eq:4.5}
\end{equation*}

For the first inequality compare with the constant \(-c\) in \eqref{eq:4.3}. For \(z\ge b\) we have \(p-b=(bd_s-h\bar H)/V\), hence
\[
b(\varphi+d_s)-Hp=be+bd_s(1-H/V)+Hh\bar H/V\ge0.
\]

For \(z<b\) use \(p\le z\) directly. Comparison in \eqref{eq:4.3} gives the second inequality. The third follows from \(V-p+d_s=2h-D+d_s+U/V\ge0\). At a fixed observation point all values of \(z\) to the right are at least the value of \(z\) at that point, so the same negative constant is a lower barrier for \eqref{eq:4.4} throughout that interval.

If \(2z\ge b\), we also have
\begin{equation*}
j\le\beta_0 A_0\min\left\{\frac Z{\max(h,\rho_*)},
       \frac b{\max(h,\rho_*)}+\sqrt{T/\rho_*}\right\}.
\tag{4.6}\label{eq:4.6}
\end{equation*}

Indeed, \(E/h\le g(Z+z)/2\), so
\[
K_j=1-2z+U/V+egz/H\ge1-2z+T\{h/V+2z/(Z+z)\}
    \ge h+\bar H.
\]

The last step uses \(Z+z\ge V\). Set \(\mathcal D=K_j+d_s-\partial_\xi\). Then
\[
\mathcal D(1/\rho_*)\ge1,\qquad
  \mathcal D(1/h)=(K_j+d_s-T)/h\ge1,\qquad
  \mathcal D\sqrt{T/\rho_*}\ge(\rho_*+T)\sqrt{T/\rho_*}/2\ge T.
\]

The first two inequalities use \eqref{eq:B3}, and the third uses \eqref{eq:B2}--\eqref{eq:B4}. Compare in \eqref{eq:4.4} with \(p\le Z\) and \(p\le b+T\), respectively, to obtain \eqref{eq:4.6}. Since \(n>0\) at the right end, the ratio for the bounded solution stays bounded there. Comparison at a finite cutoff requires no limiting argument.

A further bound is \(j\ge-c/q\). From \(N=L\gamma/(q+r)\le1-B\) we obtain
\[
K_j+d_s-qN=V-p+d_s+(2z-L)N/(1-B)\ge0.
\]

For \(2z<L\) the right-hand side is at least \(1-2z+2z-L=1-L\). In the complementary case it is nonnegative term by term. Thus \(-c/q\) is a constant lower barrier for \eqref{eq:4.4}.

Finally, since \(H\) is nonincreasing and \(d_s\) is nondecreasing, to the right of any point \(\xi\) we have
\[
\frac{\beta_0 H p}{H+e+d_s}(\xi')\le
  \frac{\beta_0 ZH(\xi)}{H(\xi)+\epsilon b+d_s(\xi)}
  \qquad(\xi'\ge\xi).
\]

Integration in \eqref{eq:4.3} gives
\begin{equation*}
gl\le \frac{\beta_0 Z H}{H+\epsilon b+d_s}.
\tag{4.7}\label{eq:4.7}
\end{equation*}

This bound holds also for \(d_s=0\).

\Needspace{5.3\baselineskip}

\subsection{Positivity conditions for the flux derivative}\label{sec:4.3}

Write \(A_r,B_r,\psi,q_r,F_r\) for the components of the five-dimensional adjoint solution and let \(y_0=\nu F_r,\ R=U(q_r+Hy_0)/\lambda\). We continue to assume \(\lambda\in i\mathbb R\setminus\{0\}\). Take
\[
\begin{gathered}
 m=z-(1-\mu)p,\quad n_B=V\mu,\quad
 \Lambda^2=2gb,\quad u=g^2/\Lambda^2,\\
 C=\Lambda^2 C_s,\quad f=\Lambda^2 F_s,\quad
 X=\{C+U(gm+\ell)\}/V.
\end{gathered}
\]

Choose \(0<\mu\le1\), so \(m>0\). In \eqref{eq:4.2} set \(m_0=m\) and take the coefficient of the squared primitive to be \(k-w_0\sigma/h,\ \sigma=d_s/T\), where \(w_0>0\) is constant on each smooth piece. For \(d_s=0\) always take \(\sigma=0\). The flux is
\begin{equation*}
\begin{aligned}
 \Phi={}&[R,\alpha A_r+\beta B_r+s_p\psi+\ell y_0]
     -\tfrac12(k-w_0\sigma/h)|R|^2\\
 &+\tfrac12(m|A_r|^2-2m[A_r,B_r]+n_B|B_r|^2)
    +[X A_r+C y_0,\psi]+\tfrac12 f|\psi|^2-m[A_r,q_r].
\end{aligned}
\tag{4.8}\label{eq:4.8}
\end{equation*}

Suppose all weights are bounded except for a possible simple pole in the coefficient of the squared primitive. Then \(\Phi\) tends to zero at both ends along a solution decaying there. Indeed, \(R/h=T(q_r+H y_0)/\lambda\to0\) at the right end, and the singular coefficient stays bounded at the left end. With a finite cutoff we must prove \(\Phi<0\) there separately.

\Needspace{4.6\baselineskip}

\subsubsection{Elimination of two variables}\label{sec:4.3.1}

By \eqref{eq:4.2} and \eqref{eq:4.3} the terms involving \(R\) combine to give
\[
\frac{\sigma}{h}[R,w_0(A_r+B_r-H\psi)+\ell y_0]
       +\frac{w_0(\sigma+h\sigma_z)}{2h^2}|R|^2.
\]

Where \(d_s>0\) we have \(\sigma_z=(1-\sigma T_z)/T\ge0\). Substituting \(T=d_s+\bar H\) and using \eqref{eq:B2}--\eqref{eq:B4} yields
\[
K_s=\frac{\sigma^2}{\sigma+h\sigma_z}
     =\frac{d_s^2}{d_s(d_s+H)+h\bar H}
     \le\frac{d_s}{d_s+H}.
\]

Elsewhere put \(K_s=0\). Thus in forming a lower bound we may subtract
\begin{equation*}
\frac{K_*}{2w_0}|w_0(A_r+B_r-H\psi)+\ell y_0|^2,\qquad K_*\ge K_s.
\tag{4.9}\label{eq:4.9}
\end{equation*}

Next, \((Vm-zn_B)/U=1-\mu\) and \(X-C/V=(U/V)(gm+\ell)\). From \eqref{eq:4.2} the exact loss on eliminating \(q_r\) is
\[
\frac{U}{4Vm}|m_z A_r-(\beta+1-\mu) B_r|^2.
\]

\Needspace{4.6\baselineskip}

\subsubsection{The remaining four-by-four matrix}\label{sec:4.3.2}

Let \(P_*,Y_*\) denote the real columns below and set \(Q(U_1,U_2)=U_1^\top M^{-1}U_2\). Write
\[
\begin{gathered}
 C_D=C_s-Pm/(2b),\quad X_g=X/g=zm+(2b C_D+Ul)/V,\\
 w=U/(Vm),\quad k_d=w_0K_*,\quad {\bf1}=(1,1)^\top,\\
 \begin{aligned}
 M={}&
 \begin{pmatrix}
 m_z/2+\alpha &(\alpha+\beta-m_z)/2\\
 (\alpha+\beta-m_z)/2&\beta+(V\mu_z-\mu)/2
 \end{pmatrix}\\
 &{}-\frac w4\binom{m_z}{-\beta-1+\mu}
          (m_z,-\beta-1+\mu)-\frac{k_d}2{\bf1}{\bf1}^\top.
\end{aligned}
\end{gathered}
\]

Using \(U l_z=(\varphi+d_s)l-\beta_0 A_H p+ce\) and \(1-2z+U/V=V-p\) in the differentiation gives
\begin{equation*}
\begin{aligned}
 P_{*,1}&=(X_g)_z-m-s_1-\alpha A_H+k_d A_H\\
   &=zm_z-s_1-\alpha A_H+
    \{2b((C_D)_z+C_D/V)-\beta_0 A_Hp\}/V\\
   &\qquad+\{1+\epsilon+(d_s-p)/V\}l+c\epsilon+k_d A_H,\\
 P_{*,2}&=m-s_1-(\beta-k_d)A_H,\\
 Y_{*,1}&=2b C_D/(VW)+(1+\epsilon-K_*)l,\qquad
 Y_{*,2}=(1-K_*)l+(\beta-\mu)A_H.
\end{aligned}
\tag{4.10}\label{eq:4.10}
\end{equation*}

In particular, the factor \(\beta_0\) in \(P_{*,1}\) is exactly the source coefficient in \eqref{eq:4.3}. With thermal variables \((\Lambda\psi,\Lambda y_0)\), equations \eqref{eq:4.2} and \eqref{eq:4.9} bound \(\Phi_z\) below by the form with matrix
\begin{equation*}
\begin{pmatrix}
  M&\sqrt u P_*/2 &\sqrt u Y_*/2\\
  *& (F_s)_z/2-u(X_g-A_H s_1+k_d A_H^2/2)&
        \{(F_s-C_s)/W+(C_s)_z+uK_*A_Hl\}/2\\
  *&*& C_s/W-u K_*l^2/(2w_0)
 \end{pmatrix}.
\tag{4.11}\label{eq:4.11}
\end{equation*}

The asterisks denote entries determined by real symmetry. Completing squares first in the acoustic block \(M\) and then in the last thermal variable shows that positive definiteness is equivalent to
\begin{equation*}
\begin{aligned}
 M&>0,\qquad D_y=4 C_s/W-u\{Q(Y_*,Y_*)+2K_*l^2/w_0\}>0,\\
 T_y&=(F_s-C_s)/W+(C_s)_z+u\{K_* A_Hl-Q(P_*,Y_*)/2\},\\
 L_x&=u\{2X_g-2A_Hs_1+k_d A_H^2+Q(P_*,P_*)/2\},\\
 (F_s)_z&> L_x+2T_y^2/D_y. 
\end{aligned}
\tag{4.12}\label{eq:4.12}
\end{equation*}

If these conditions hold piecewise and \(\Phi\) has only nonnegative jumps at the finitely many junctions, the flux is nondecreasing from zero on the left. On the whole line, if the right limit also vanishes, the four components vanish identically. The completed square then gives \(q_r=0\). At a finite cutoff a strictly negative flux also rules out any nontrivial solution.

\Needspace{4.6\baselineskip}

\subsubsection{Formulas that avoid cancellation}\label{sec:4.3.3}

In the coordinates \(A_r-B_r,B_r\) the column \((P_1,P_2)^\top\) becomes \((P_1,P_1+P_2)^\top\). Set \(r_b=\beta+1-\mu,\ m_z=1-(1-\mu)p_z+p\mu_z\). The three entries after congruence are
\begin{equation*}
\begin{aligned}
 m_{11}&=m_z/2+\alpha-w m_z^2/4-k_d/2,\\
 m_{12}&=(3\alpha+\beta)/2-wm_z(m_z-r_b)/4-k_d,\\
 m_{22}&=2(\alpha+\beta)+\{(V-p)\mu_z-\mu-1+(1-\mu)p_z\}/2
           -w(m_z-r_b)^2/4-2k_d.
\end{aligned}
\tag{4.13}\label{eq:4.13}
\end{equation*}

Write \(i=1/m_{11},\ s_2=m_{22}-i m_{12}^2\). For \(i,s_2>0\) we have
\[
Q(P,P)=\frac{P_\Sigma^2}{m_{22}}+
  \frac{i m_{22}}{s_2}
     \left(P_1-\frac{m_{12}}{m_{22}}P_\Sigma\right)^2,\qquad
 P_\Sigma=P_1+P_2.
\]

Use polarization of this formula to evaluate \(Q(P,Y)\). Rechecking the full matrix with a larger positive value of \(i\) amounts to decreasing the first diagonal entry in \eqref{eq:4.11}, so the resulting condition is sufficient.

\Needspace{5.3\baselineskip}

\subsection{A vertex criterion}\label{sec:4.4}

Fix the remaining data, including \(S,z,p,U,F_s,(F_s)_z,w_0\). Vary \(a,l\) in a polygon in \(a\ge0\) containing the actual pair. Set \(H=Ba,\ 1/W=a/(LR_s)\). We apply the following criterion when \(\mu,C_s\) are prescribed functions of \(S,z,p\) and \(\mu_z,(C_s)_z\) are affine in \(a\). In the thermal cross term we may also enclose \((C_s)_z/a\) independently in a fixed interval and freeze the ratio at any value in that interval.

\begin{statement}{4.2}{Lemma 4.2}
It suffices to check \eqref{eq:4.12} at the vertices. At vertices with \(a=0\) and \(l=0\), positive semidefiniteness of \eqref{eq:4.11} suffices. Each vertex may use its own bound \(K_*\) satisfying \eqref{eq:4.9}, with no continuity requirement between vertices.

\end{statement}

\proofstart{Proof}
Fix a test vector. Before completing the square in \(q_r\), minimize the terms of \eqref{eq:4.2} involving \(R\). The result is affine in \((a,l)\) minus a nonnegative quantity. Where \(d_s>0\) the subtracted quantity is \(d_s^2/(2w_0)\) times
\[
\frac{|w_0(A_r+B_r-Ba\psi)+g l\,y_0|^2}
      {d_s(d_s+Ba)+h\bar H}.
\]

The denominator is positive and affine. The identity \(|v|^2/q=\sup_{w\in\mathbb C}(2[v,w]-q|w|^2)\) shows joint convexity of this quotient. Where \(d_s=0\) the loss vanishes. Completing the square in \(q_r\) subtracts a fixed nonnegative multiple of the squared modulus of an affine function. The exact matrix is therefore concave in \((a,l)\). Testing with a larger \(K_*\) at a vertex gives a lower bound for the exact matrix there by \eqref{eq:4.9}. On the actual profile \(a>0\), so every convex representation uses at least one vertex with \(a>0\) and positive weight. This proves the claim.\qed

The polygon used below is given by
\begin{equation*}
a_-\le a\le a_+,\qquad l_-\le l\le l_+,\qquad
                     j_-a\le l\le j_+a.
\tag{4.14}\label{eq:4.14}
\end{equation*}

One may drop the last pair of inequalities and use the enclosing rectangle, or extend the vertical sides to \(j=j_\pm\) before testing. The vertices consist of the endpoints on the vertical sides and the intersections of horizontal and oblique sides. When \(j=0\) coincides with the horizontal side \(l=0\), the vertical sides already account for its endpoints.
\manuscriptsection{A downstream trace estimate and a cutoff criterion}{The downstream trace estimate}\label{sec:5}

In \eqref{eq:A7} write \(A=A_r,\ B=B_r,\ Q=q_r,\ y_0=\nu F_r\). In this section \(B\) denotes an adjoint component and \(x,p\) are positive scalars at a frozen right endstate. Use \([u,v]=\Re(u\bar v)\). For a Hermitian matrix \(\mathsf H\) write \(\mathsf H[u]=u^*\mathsf H u,\ \mathsf H(u,v)=\Re(u^*\mathsf H v)\). Freeze the coefficients at a state with \(z+V=1\) and put
\[
\epsilon=1/\nu,\quad e=\epsilon V,\quad x=z/V,\quad
 p=\sqrt{(1+g)x}>1,\quad \delta=V-z,\quad g>0.
\]

Let \(\zeta=-\lambda\), with \(\Re\zeta\ge0,\ \zeta\ne0\). Section~\hyperref[sec:4]{4} corresponds to \(\Re\zeta=0\). Section~\hyperref[sec:16]{16} uses \(\zeta=\bar\Lambda\). We consider solutions decaying at the right end of a half-line. The frozen adjoint equations are
\[
\psi'=e y_0,\quad A'=-V Q,\quad B'=-zQ-\lambda B,\quad
 Q'=-\delta Q+egz y_0+\lambda(A+B),\qquad
 y_0'=Q-e y_0-\lambda\psi.
\]

Let \(t_+>1\) be the root of \((1-x-\epsilon t)(1-t)=gx\). Set
\[
S_\epsilon=\frac1{t_+}+\frac{\epsilon+g/(1+g)}{2(p-1)},\qquad
 \mathcal F=\tfrac12|A|^2-[A,Q+B]+\tfrac V{2z}|B|^2
     +gz[A+V y_0,\psi]+\tfrac{gzV}2|\psi|^2.
\]

\begin{statement}{frozen}{Proposition (frozen trace estimate)}
Every right-decaying solution satisfies, at each cutoff \(\xi_0\),
\begin{equation*}
\boxed{\quad
  2\mathcal F(\xi_0)\le
   -\frac{\epsilon|A(\xi_0)|^2+g z V |\psi(\xi_0)|^2}{S_\epsilon}.
 \quad}
\tag{5.1}\label{eq:5.1}
\end{equation*}

\end{statement}

The only downstream restriction is the strict inequality \(p>1\). We first prove \eqref{eq:5.1} and \eqref{eq:5.5} simultaneously for the frozen problem and then estimate the error incurred by freezing the coefficients of the profile at the right end.

\Needspace{5.3\baselineskip}

\subsection{Trace comparison in an indefinite inner product}\label{sec:5.1}

Let \(J\) be an invertible Hermitian matrix with positive index \(r\). Given an \(r\)-dimensional \(J\)-positive subspace \(S\), choose a matrix \(T\) whose columns span \(S\) and satisfy \(T^*JT=I_r\). Define
\[
\operatorname{tr}_{J,S} M=\operatorname{tr}(T^*MT).
\]

This number is independent of the basis. In the comparison argument below we keep the full complex value of \(M(y,w)=y^*Mw\).

\begin{statement}{5.1}{Lemma 5.1}
Let \(D,M\) be positive semidefinite Hermitian matrices. Let \(S_0,S\) be \(r\)-dimensional \(J\)-positive subspaces satisfying
\[
D(S_0^{\perp_J},S_0)=0,\qquad
       J^{-1}(D+\zeta M)S\subseteq S.
\]

If \(\Re\zeta\ge0,\ \zeta\ne0\), then
\begin{equation*}
\boxed{\ \operatorname{tr}_{J,S} M\le
               \operatorname{tr}_{J,S_0}M .\ }
\tag{5.2}\label{eq:5.2}
\end{equation*}

For \(\Re\zeta=0\) it suffices that \(D\) be Hermitian.

\end{statement}

\proofstart{Proof}
Equip \(S_0\) and \(P_0=S_0^{\perp_J}\) with the inner products \(J\) and \(-J\), respectively. Since \(P_0\) is negative definite, projection from \(S\) onto \(S_0\) along \(P_0\) is an isomorphism. Thus \(S\) is the graph of a linear map from \(S_0\) to \(P_0\). Positivity implies that every singular value of this map is less than one.

Let \(s\) be a positive singular value with corresponding unit right and left singular vectors \(u\in S_0,\ v\in P_0\). Then \(w=u+sv\in S,\ y=v+su\in S^{\perp_J}\). It follows that
\[
D(y,w)=s(D[u]+D[v]),\qquad
 \Re M(y,w)=-s\Re(1/\zeta)(D[u]+D[v]).
\]

Expanding the second equality and eliminating \(\Re M(u,v)\) gives
\[
M\left[\frac w{\sqrt{1-s^2}}\right]=
 \frac{M[u]-s^2M[v]}{1+s^2}
 -\frac{2s^2\Re(1/\zeta)}{1-s^4}(D[u]+D[v])
 \le M[u].
\]

For a zero singular value take \(w=u\). The normalized vectors \(w\) form a \(J\)-orthonormal basis of \(S\). Summing over this basis proves the lemma.\qed

\Needspace{5.3\baselineskip}

\subsection{Two comparisons on the same subspace}\label{sec:5.2}

Suppose that \(D,M\) are positive definite on complementary orthogonal coordinate subspaces, respectively, and that each vanishes on the other subspace. Define \(D^+,M^+\) by inverting the positive blocks and setting all other entries to zero. Put
\begin{equation*}
\mathcal A=J^{-1}(D+\zeta M),\qquad
 \mathcal B=(M^++\zeta D^+)J,\qquad
 \mathcal A\mathcal B=\mathcal B\mathcal A=\zeta I.
\tag{5.3}\label{eq:5.3}
\end{equation*}

For \(\zeta\ne0\) every \(\mathcal A\)-invariant subspace is also \(\mathcal B\)-invariant. If both \(D\) and \(JM^+J\) have vanishing cross terms relative to \(S_0\oplus S_0^{\perp_J}\), we may apply Lemma~\hyperref[result:5.1]{5.1} to \(M\) and \(JD^+J\), respectively.

We can also select the limiting subspace at \(\zeta=0\). Suppose the restriction of \(J\) to \(\ker D\) is nondegenerate. For \(\Re\zeta\ge0\) we have
\[
\frac{J(\mathcal A+\mathcal B)+(\mathcal A+\mathcal B)^*J}{2}
    =D+JM^+J+(\Re\zeta)(M+JD^+J)>0.
\]

Indeed, if \(Dx=0,\ M^+Jx=0\) then \(x\in\ker D\) and \(Jx\) is orthogonal to \(\ker D\), so \(x=0\). Hence \(\mathcal A+\mathcal B\) has no purely imaginary eigenvalues. Denote by \(S_+\) the sum of its generalized eigenspaces for eigenvalues with positive real part, and define \(S_-\) analogously for negative real part. Along \(Y'=(\mathcal A+\mathcal B)Y\) differentiate \(J[Y]\) and integrate toward the respective end of decay. This shows that \(S_+\) is positive definite and \(S_-\) negative definite. Their dimensions add up to the ambient dimension, so each attains its corresponding index of inertia. Both are invariant under \(\mathcal A,\mathcal B\) and admit local holomorphic bases obtained from spectral projections near every such \(\zeta\), including zero.

If \(\zeta\ne0\) and \(\mathcal A\) has no purely imaginary eigenvalues, then \(S_+\) is precisely the right-decaying subspace for \(Y'=-\mathcal A Y\). Indeed, for \(\mathcal A u=j u\),
\[
(\Re j)J[u]=D[u]+(\Re\zeta)M[u]\ge0.
\]

Taking eigenvectors in the two invariant subspaces determines the sign of \(\Re j\). The argument covers repeated eigenvalues without numbering the individual spatial exponents.

\Needspace{5.3\baselineskip}

\subsection{The two traces at the frozen right end}\label{sec:5.3}

Write \(u=(A,\psi,B,Q,y_0)^\top,\ \mathsf H[u]=2\mathcal F\), with square brackets denoting the associated Hermitian form. Let
\[
\mathsf D[u]=V|Q|^2+gzVe|y_0|^2,\qquad
 \mathsf M[u]=|A|^2+gzV|\psi|^2+x^{-1}|B|^2.
\]

The frozen matrix \(L\) satisfies
\begin{equation*}
\mathsf H L=\mathsf D-\lambda\mathsf M.
\tag{5.4}\label{eq:5.4}
\end{equation*}

The full matrix identity retains the imaginary part of the frequency. In the given component order,
\[
\mathsf H=
 \begin{pmatrix}
  1&gz&-1&-1&0\\
  gz&gzV&0&0&gzV\\
  -1&0&V/z&0&0\\
  -1&0&0&0&0\\
  0&gzV&0&0&0
 \end{pmatrix}.
\]

Multiplication yields
\[
\mathsf H L u=(-\lambda A,-\lambda gzV\psi,-\lambda VB/z,VQ,gzVe\,y_0)^\top.
\]

Set \(J=-\mathsf H,\ D=\mathsf D,\ M=\mathsf M\). Then \(L=-\mathcal A\). In the restriction of \(\mathsf H\) to \(\ker D\), completing squares in \(\psi,B\) leaves \((1-p^2)|A|^2\), so the restriction is nondegenerate when \(p\ne1\). If \(\mathcal A\) has a purely imaginary eigenvalue for \(\zeta\ne0\), its eigenvector satisfies \(Q=y_0=0\). By \eqref{eq:5.3} the eigenvalue is nonzero. The last two rows of \((D+\zeta M)u=jJu\) force \(A=\psi=0\), and the first then gives \(B=0\). Section~\hyperref[sec:5.2]{5.2} therefore applies.

Write \(S=S_+,\ P=S^{\perp_J}\). Let \(t=t_+,\ m=t-1,\ d=x-1+\epsilon t\), so that \(dm=gx>0\). Take
\[
u=(-Vp,1,-z,0,0)^\top,\qquad
     v=(Vm,1,zm,etm,-t)^\top.
\]

Direct multiplication gives
\[
Du=0,\qquad Dv=etJv,\qquad
      M^+Ju=(p-1)u,\qquad M^+Jv=0.
\]

Thus \(u,v\) are \(J\)-orthogonal. At \(\zeta=0\) they are eigenvectors of \(\mathcal A+\mathcal B\) for the two positive eigenvalues \(p-1,et\), respectively. By Section~\hyperref[sec:5.2]{5.2}, \(S_0=\operatorname{span}\{u,v\}\) is exactly the zero-frequency limit of \(S\) and satisfies the first hypothesis of Lemma~\hyperref[result:5.1]{5.1} for both \(D,JM^+J\).

Set \(K=eJD^+J\). Then \(K[Y]=\epsilon|A|^2+gzV|\psi|^2\). The table gives the values of the three forms on the two vectors, divided by \(V^2\).
\[
\begin{array}{c|cc}
      &u&v\\\hline
  J   &2p^2(p-1)&t(\epsilon m^2+gx)\\
  M   &2p^2&(1+x)m^2+gx\\
  K   &\epsilon p^2+gx&\epsilon m^2+gx
 \end{array}
\]

Dividing each third-row entry by its first-row counterpart and adding gives \(S_\epsilon\). Applying \eqref{eq:5.2} to \(\mathcal B\) yields \(\operatorname{tr}_{J,S}K\le S_\epsilon\). The largest eigenvalue of a positive semidefinite matrix is at most its trace, hence \(K[Y]\le S_\epsilon J[Y]\) for \(Y\in S\). This proves \eqref{eq:5.1}.

Taking the same ratios for the second row gives
\[
L_*=\frac1{p-1}+
       \frac{(1+x)(t_+-1)+d}{t_+\{\epsilon(t_+-1)+d\}}.
\]

Applying \eqref{eq:5.2} to \(\mathcal A\) gives \(\operatorname{tr}_{J,S} M\le L_*\). Both trace bounds tend to equality as \(\zeta\to0\). The passage from trace to operator norm may lose sharpness. Let the columns of \(T\) be a \(J\)-orthonormal basis of \(S\) and those of \(R\) a \(-J\)-orthonormal basis of \(P\). From \(\mathsf H^{-1}=RR^*-TT^*\) and \(\operatorname{tr}(\mathsf H^{-1}\mathsf M)=1\) we obtain
\[
\operatorname{tr}(R^*\mathsf M R)
   =1+\operatorname{tr}(T^*\mathsf M T)\le1+L_*.
\]

Consequently,
\begin{equation*}
\boxed{\quad
 \mathsf M[u]\le
 \begin{cases}
    L_*(-\mathsf H[u]),&u\in S,\\
    (1+L_*)\mathsf H[u],&u\in P.
 \end{cases}\quad}
\tag{5.5}\label{eq:5.5}
\end{equation*}

For fixed \(x>1,\ g>0\) the constant \(L_*\) stays bounded as \(\epsilon\downarrow0\). The coefficient of \(|A|^2\) in \eqref{eq:5.1} then tends to zero, while \eqref{eq:5.5} still controls both \(A,B\).

Here \(P\) denotes the orthogonal complement and need not equal \(S_-\). These estimates concern frozen coefficients. Even near the right end the coefficients on the actual profile vary, and we now estimate the resulting error.

\Needspace{5.3\baselineskip}

\subsection{Passage from the frozen state to the profile}\label{sec:5.4}

In Sections~\hyperref[sec:5.4]{5.4}--\hyperref[sec:5.6]{5.6} we first take \(\Re\zeta=0,\ \zeta\ne0\). Section~\hyperref[sec:16.6]{16.6} shows that the two additional terms for \(\Re\zeta>0\) have the required signs. Assume \(Z>1/2,\ b=1-Z,\ D=Z-b,\ h=Z-z,\ V=1-z=b+h\). A subscript \(+\) indicates evaluation at \((Z,b)\). Compute \(S,P,L_*,S_\epsilon\) at this endstate. Along the profile denote the adjoint solution by \(Y=(A,\psi,B,Q,y_0)^\top\). For brevity write
\[
\beta(Y)=\sqrt{gZb}\,\psi,\quad k(Y)=\sqrt{b/Z}\,B,\quad
 q(Y)=\sqrt b Q,\quad v(Y)=b\sqrt{\epsilon gZ}\,y_0.
\]

Then \(\mathsf M_+=|A|^2+|\beta|^2+|k|^2,\ \mathsf D_+=|q|^2+|v|^2\).

\begin{statement}{trace}{Theorem (trace estimate along the profile)}
Let \(\nu>1+g\). By Section~\hyperref[sec:2]{2}, \(\rho_*=D+n\) and \(n\rho_*=\epsilon b(gZ-n)\). These give \(d=(\rho_*+\epsilon b)/b,\ t_+=1+n/(\epsilon b)=1+gx/d\) with \(x=Z/b\). Fix \(\eta_0>1\), choose \(0<h_0<\rho_*\) and set
\[
\begin{gathered}
  a_0=\sqrt{L_*}+2\eta_0\sqrt{1+L_*},\qquad
  b_0=\sqrt{S_\epsilon}\,(1+\eta_0^{-1}),\\
  K^2=\frac{1+gZ^2+\epsilon g\{(b+h_0)^2+b Z\}}{b^2 Z},\\
  C_1=\sqrt{\frac{g(1+gZ)}{Z b^2}}a_0 b_0,\qquad
  C_2=K a_0+\frac{2\eta_0\sqrt{gZ}}b b_0.
 \end{gathered}
\]

Suppose that
\begin{equation*}
2\eta_0 h_0\le b,\qquad
     \frac1{2h_0}>C_1+\frac{C_2^2}{2(\rho_*-h_0)}.
\tag{5.6}\label{eq:5.6}
\end{equation*}

Then every right-decaying solution satisfies, for \(0<h\le h_0\),
\begin{equation*}
\boxed{\quad
 -\mathsf H_+[Y]\ \ge\
 \max\left\{
 \frac{\eta_0-1}{\eta_0+1}\frac{|\beta(Y)|^2}{S_\epsilon},
 \ \frac{\eta_0^2-1}{(\eta_0\sqrt{L_*}+\sqrt{1+L_*})^2}
               \mathsf M_+[Y]\right\}.
 \quad}
\tag{5.7}\label{eq:5.7}
\end{equation*}

\end{statement}

\proofstart{Proof}
We have \(P_{\rm prof}=zV-U\) and \((P_{\rm prof})_z=H\). By \eqref{eq:B2}, \(n\le H\le V\). Hence
\[
h(\rho_*-h)\le U=h(D-h)+\int_z^Z H\,dz\le Zh,\qquad
  0<E=\int_z^Z(gz-H)\,dz\le gZh.
\]

The notation \(P_{\rm prof}\) distinguishes the profile from the subspace \(P\). Write \(Y=Y_s+Y_p\) for the decomposition in \(S\oplus P\) and put \(s_1^2=-\mathsf H_+[Y_s],\ p_1^2=\mathsf H_+[Y_p]\). By \eqref{eq:5.1} and \((\mathsf H_+^{-1})_{\psi\psi}=0\) the two subspaces satisfy
\[
|\beta(Y_s)|\le\sqrt{S_\epsilon}\,s_1,\qquad
    |\beta(Y_p)|\le\sqrt{S_\epsilon}\,p_1.
\]

Indeed, the matrices \(T,R\) of Section~\hyperref[sec:5.3]{5.3} satisfy \(\|\beta T\|^2=\|\beta R\|^2\).

Write \(Y'=L_+Y+\Delta L Y\). Polarizing the Hermitian form using the real part and substituting the five equations term by term gives
\begin{equation*}
\begin{aligned}
 \mathsf H_+(R_1,\Delta L Y)
  ={}&\frac h b\,\mathsf D_+(R_1,Y)
   +\frac h{b\sqrt Z}[q(Y),k(R_1)-\sqrt g Z\beta(R_1)]\\
   &+\frac{\sqrt{\epsilon g} h V}{b\sqrt Z}[v(Y),A(R_1)]
       -\frac{\sqrt\epsilon E}{\sqrt g Z\sqrt b}[v(Y),k(R_1)]\\
   &-\sqrt{\frac g{Zb}}U[\beta(Y),
         A(R_1)-\sqrt{Z/b}\,k(R_1)-q(R_1)/\sqrt b
                         +\sqrt{gZ/b}\,\beta(R_1)].
\end{aligned}
\tag{5.8}\label{eq:5.8}
\end{equation*}

For verification, the components of \(\Delta L Y\) in order are \(-hQ-gU\psi,\ \epsilon h y_0,\ hQ-\epsilon E y_0,\ -2hQ+\epsilon\{gh(z-b)+E\}y_0,\ -\epsilon h y_0\). Here \(L_+\) denotes the matrix and \(L_*\) the scalar. Multiplication by the displayed matrix gives
\[
\mathsf H_+\Delta L Y=
 \begin{pmatrix}
 -gU\psi+\epsilon g h V y_0\\
 -gZhQ-g^2 ZU\psi\\
 hQ/Z+gU\psi-b\epsilon E y_0/Z\\
 hQ+gU\psi\\
 \epsilon gZbh y_0
 \end{pmatrix}.
\]

Set \(\eta=\eta_0(2-h/h_0),\ \tau=\eta^2-1,\ R_1=Y+\tau Y_p\) and consider
\[
F=\mathsf H_+[Y]+\tau\mathsf H_+[Y_p]=\eta^2 p_1^2-s_1^2.
\]

Since \(S\) is invariant under \(L_+\), we have \(\mathsf H_+(Y_p,L_+Y_s)=0\). Thus
\[
\tfrac12 F'=L_0^2+\mathsf H_+(R_1,\Delta L Y)+\eta\eta' p_1^2,\qquad
      L_0^2=\mathsf D_+[Y]+\tau\mathsf D_+[Y_p].
\]

Consider a nonzero solution only at a point where \(F=0\). There \(p_1=s_1/\eta\) and
\[
\sqrt{\mathsf M_+[R_1]}\le a_0s_1,\quad |\beta(Y)|\le b_0s_1,\quad
 \sqrt{\mathsf D_+[R_1]}\le\eta L_0,\qquad
 \eta\eta'p_1^2\ge U s_1^2/(2h_0).
\]

The bound \(h\sqrt\tau/b\le1\) implies
\[
L_0^2+\frac h b\mathsf D_+(R_1,Y)\ge L_0^2/2.
\]

Omitting the first term and last line of \eqref{eq:5.8}, the sum of the squares of the coefficients coupling \(q(Y),v(Y)\) to \(A(R_1),\beta(R_1), k(R_1)\), divided by \(h^2\), is
\[
\frac{1+gZ^2+\epsilon gV^2}{b^2Z}+
        \frac{\epsilon E^2}{gZ^2b h^2}\le K^2.
\]

The sum of the absolute values of these cross terms is therefore at most \(h K a_0 L_0 s_1\). In the last line the three coefficients of terms independent of \(q(R_1)\) have squared sum \((1+gZ)/b\). For the term containing \(q(R_1)\) use \(U\le Zh\). Thus
\[
\tfrac12 F'\ge L_0^2/2-h C_2 L_0s_1+
            U(1/(2h_0)-C_1)s_1^2>0
\]
by \(U\ge h(\rho_*-h_0)\) and \eqref{eq:5.6}.

Finally, for each fixed nonzero imaginary frequency any nontrivial right-decaying solution satisfies \(\operatorname{dist}(Y,S)=o(|Y|)\). To see this, use the ordinary spectral projections \(\Pi_-,\Pi_+\) of the frozen matrix onto the exponents in the left and right half-planes. The latter projection has kernel \(S\). Variation of constants gives, for \(x\ge\xi\),
\[
Y(x)=e^{(x-\xi)L_+}\Pi_-Y(\xi)
 +\int_\xi^x e^{(x-r)L_+}\Pi_- \Delta L(r)Y(r)\,dr
 -\int_x^\infty e^{(x-r)L_+}\Pi_+ \Delta L(r)Y(r)\,dr.
\]

The two integral operators have norm \(O(\sup_{t\ge\xi}\|\Delta L(t)\|)\) in the supremum norm because their kernels decay exponentially in the respective directions. The supremum norm of the solution on the tail is thus at most \(C|Y(\xi)|\), and at \(\xi\) the component transverse to \(S\) is \(o(|Y(\xi)|)\). Since \(P\) is a fixed complement, \(F<0\) sufficiently far to the right. If \(F\ge0\) anywhere in the interval, this would contradict \(F'>0\) at every zero. Combining \(p_1<s_1/\eta\) with the estimates on the two subspaces gives \eqref{eq:5.7}. For fixed \(Z>b\) both constants in \eqref{eq:5.1} and \eqref{eq:5.5} have finite limits as \(\epsilon\downarrow0\), and \eqref{eq:5.6} holds for sufficiently small \(h_0>0\).\qed

\Needspace{5.3\baselineskip}

\subsection{The cost of the primitive at the cutoff}\label{sec:5.5}

Put
\[
\theta=\frac{1+\eta_0^{-1}}{1-\eta_0^{-1}} S_\epsilon,\qquad
 L_c=\frac{(\eta_0\sqrt{L_*}+\sqrt{1+L_*})^2}{\eta_0^2-1},\qquad
 r_c=\sqrt{3}\,h_0
       \left(\sqrt{\frac{L_c}{b}}+H_c\sqrt{\frac{\theta}{g Z b}}\right),
\]
where \(H_c\) may be taken equal to \(H(Z-h_0)\) or any upper bound for it. Under \eqref{eq:5.6} and \(\eta_0\ge2\) we have on the same right tail
\begin{equation*}
\boxed{|R|\le r_c\sqrt{-\mathsf H_+[Y]},\qquad
      R=U(Q+H y_0)/\lambda .}
\tag{5.9}\label{eq:5.9}
\end{equation*}

\proofstart{Proof}
Since \(\eta_0\ge2\), we have \(\sqrt{L_c}/a_0\le (1+\eta_0^{-1})/(2\eta_0\sqrt{1-\eta_0^{-2}})\le1/2\) and \(\sqrt\theta/b_0\le2/\sqrt3\). Taking \(R_1=Y\) in \eqref{eq:5.8} and applying \eqref{eq:5.7} gives
\[
\tfrac12 E_0'\le-\mathsf D_+[Y]+h C_2\sqrt{E_0\mathsf D_+[Y]}+C_1 U E_0
             \le U E_0/(2 h_0),\qquad E_0=-\mathsf H_+[Y].
\]

The two factors of \(C_1\) are multiplied by at most \(1/2,2/\sqrt3\), respectively, and the second term of \(C_2\) no longer requires the factor \(2\eta_0\). Integration gives \(E_0(t)\le \exp(1) E_0(\xi)<3 E_0(\xi)\) for \(t\ge\xi\) and nonzero solutions. By the primitive identity in Section~\hyperref[sec:4]{4}, \(R(z)=-\int_z^Z(A+B-H\psi)\,dz\). Using \(|A+B|\le b^{-1/2}\sqrt{\mathsf M_+[Y]}\) and \(H\le H_c\) proves \eqref{eq:5.9}.\qed

\Needspace{5.3\baselineskip}

\subsection{The cutoff criterion}\label{sec:5.6}

Assume \eqref{eq:5.6} and \(\eta_0\ge2\) as in Section~\ref{sec:5.5}. In \eqref{eq:4.8} take \(k\ge0,\ \sigma\le1,\ z_c=Z-h_0\) and require at the cutoff that
\[
m>0,\quad \ell=0,\qquad C=gZb m.
\]

Let \(\beta\) denote the weight in \eqref{eq:4.8} and take \(\theta,L_c,r_c\) as above. Set
\[
\begin{aligned}
 \mathcal C={}&h_0 L_c/b+2h_0m\sqrt{g L_c\theta/(Zb)}\\
 &+2r_c\{\sqrt{L_c(\alpha^2+Z\beta^2/b)}
                       +|s_p|\sqrt{\theta/(gZb)}\}
 +\mathbf 1_{\{d_s>0\}}w_0r_c^2/h_0.
 \end{aligned}
\]

If
\begin{equation*}
\boxed{\quad \mathcal C<m,\qquad
 F_s(z_c)<\frac Z2\left(m+\frac{m-\mathcal C}{\theta}\right),\quad}
\tag{5.10}\label{eq:5.10}
\end{equation*}
then every nontrivial right-decaying solution satisfies \(\Phi(z_c)<0\).

\proofstart{Proof}
Subtract \(m\mathsf H_+[Y]\) from \(2\Phi\). At the cutoff we have
\[
n_B-bm/Z=h_0/Z+(1-\mu)(bp/Z-V)\le h_0/Z,\qquad
 X-gZm=gm h_0(\bar H-V)/V.
\]

Here \(p=P/V\) again denotes the pressure of Section~\hyperref[sec:2]{2}. Since \(0<\bar H\le V\), applying \eqref{eq:5.7} to the two terms and dividing by \(-\mathsf H_+[Y]\) gives exactly the first line of \(\mathcal C\) as an upper bound. Estimate \eqref{eq:5.9} and Cauchy--Schwarz applied to the linear and quadratic terms in \(R\) give the second line. Only \((f-gZb m)|\psi|^2\) remains. Thus
\[
\frac{2\Phi(z_c)}{-\mathsf H_+[Y]}
 \le -m+\mathcal C+\theta(2F_s/Z-m)_+<0.
\tag*{\qedsymbol}
\]

If \eqref{eq:4.12} holds from the left end to this cutoff, monotonicity of \(\Phi\) and its zero limit at the left end contradict the strict negativity just proved.

\Needspace{5.3\baselineskip}

\subsection{Trace bounds and the largest eigenvalue at zero frequency}\label{sec:5.7}

This subsection is independent of the parameter checks below. Under the hypotheses of Lemma~\hyperref[result:5.1]{5.1} consider the compressions to \(S_0,S\) of \(M\) with respect to the \(J\) inner product. Denote their eigenvalues in decreasing order by \(\mu_1\ge\cdots\ge\mu_r\) and \(\lambda_1\ge\cdots\ge\lambda_r\), respectively. The lemma gives \(\lambda_1\le\sum_j\mu_j\). We improve this bound and show that \(\lambda_1\le\mu_1\) can fail.

\begin{statement}{5.2}{Corollary 5.2}
For \(1\le k\le r\) we have
\begin{equation*}
\boxed{\quad
   2\sqrt{\sum_{j=1}^k\lambda_j}
    \ \le\ \sqrt{\sum_{j=1}^k\mu_j}
                  +\sqrt{\sum_{j=1}^r\mu_j} .
  \quad}
\tag{5.11}\label{eq:5.11}
\end{equation*}

More precisely, factor \(M=B^*B\) and let \(T_0,T\) be matrices of \(J\)-orthonormal bases for the two spaces. For any orthogonal projection \(P_1\) on the target space, with \(\|N\|_F^2=\operatorname{tr}(N^*N)\), we have
\[
2\|P_1BT\|_F\le\|P_1BT_0\|_F+\|BT_0\|_F.
\]

\end{statement}

\proofstart{Proof}
Use the singular directions of Lemma~\hyperref[result:5.1]{5.1}. Since \(sy=w-(1-s^2)u\),
\[
M[w]-(1-s^2)\Re M(u,w)
   =-s^2\Re(1/\zeta)(D[u]+D[v])\le0.
\]

Put \(c=\sqrt{1-s^2}\) and denote the two corresponding columns by \(a=Bu,\ n=Bw/c\). The last inequality is equivalent to
\[
\|2n-ca\|^2\le c^2\|a\|^2.
\]

For \(s=0\) take \(n=a,\ c=1\). Thus for each column \(2\|P_1 n\|\le c\|P_1 a\|+c\|a\|\). The triangle inequality over the column index and \(c\le1\) give the projection estimate. Its two sides are invariant under the respective choices of orthonormal basis. Take \(P_1\) to be the orthogonal projection onto the first \(k\) left singular directions of \(BT\), or onto the full image if the rank is smaller. The singular value decomposition gives \(\|P_1BT_0\|_F^2\le\sum_{j=1}^k\mu_j\), proving \eqref{eq:5.11}.\qed

\paragraphhead{Improved bounds for the frozen problem}
For \(C=M\) or \(K\) let \(c_1(C)\) denote the larger eigenvalue of the two-by-two matrix \(T_0^*CT_0\). The columns of \(T_0\) are the vectors \(u,v\) of Section~\hyperref[sec:5.3]{5.3} divided by their respective \(J\)-norms. Thus we may use the two constants
\[
L^\sharp=\frac{(\sqrt{L_*}+\sqrt{c_1(M)})^2}{4},\qquad
 S^\sharp=\frac{(\sqrt{S_\epsilon}+\sqrt{c_1(K)})^2}{4}
\]
in place of \(L_*,S_\epsilon\) in \eqref{eq:5.5} and \eqref{eq:5.1}, respectively. Both improvements are strict. The projections of \(u,v\) onto the first two coordinates are linearly independent, so both compressions are positive definite. For \(P=S^{\perp_J}\) with basis matrix \(R\), solving the last two rows of the matrix \(\mathsf H\) displayed after \eqref{eq:5.4} gives \(\operatorname{diag}(0,0,z/V)\) as the leading three-by-three block of its inverse. It follows that
\[
M^{1/2}RR^*M^{1/2}
    =M^{1/2}TT^*M^{1/2}+e_3e_3^*.
\]

Here \(e_3\) is the third coordinate vector. Thus the corresponding bound on \(P\) is \(1+L^\sharp\). Replacing \(M\) by \(K\) removes the last term, and the same \(S^\sharp\) applies on both spaces.

If only the temperature coordinate \(\sqrt{gzV}\,\psi\) is needed we may further replace \(c_1(K)\) by
\[
\frac{g}{2(1+g)(p-1)}+
    \frac{gx}{t(\epsilon m^2+gx)}.
\]

This is exactly \(\|P_1BT_0\|_F^2\) when \(B=K^{1/2}\) and \(P_1\) projects onto the second coordinate. The smaller constants are therefore available in \eqref{eq:5.6}--\eqref{eq:5.10}. We retain the original constants in the rest of the proof for direct comparison with the integer calculations.

\paragraphhead{Counterexample}
Even when \(S_0\) is the actual zero-frequency limit, it is possible to have \(\lambda_1>\mu_1\). Take
\[
\begin{aligned}
 J&=\operatorname{diag}(1,1,-1,-1),&
 D&=\operatorname{diag}(1,0,2,0),\\
 X&=\begin{pmatrix}1&1\\1&0\end{pmatrix},&
 M&=\binom{I_2}{X^\top}(I_2,X).
 \end{aligned}
\]

Set \(S_0=\mathbb C^2\times\{0\}\), so that \(\mu_1=\mu_2=1\). The forms \(D,M\) are positive semidefinite of rank two and their sum is positive definite. To obtain support on complementary orthogonal coordinate subspaces, apply simultaneous congruence to all three forms by \((D+M)^{-1/2}\). The transformed positive semidefinite forms sum to the identity and their ranks sum to four. They are therefore complementary orthogonal projections, which can be put in coordinate form by a unitary change of basis. The generalized eigenvalues and the compression quotients are unchanged.

Take \(\Re\zeta\ge0,\ \zeta\ne0\). A purely imaginary eigenvalue of \(J^{-1}(D+\zeta M)\) would have an eigenvector in \(\ker D\) of the form \((0,a,0,b)^\top\). Since \(M(0,a,0,b)^\top=(b,a,a+b,b)^\top\), the first and third rows give \(a=b=0\), a contradiction. Write \(D_+=\operatorname{diag}(1,0), D_-=\operatorname{diag}(2,0)\). Invariance of the graph \(\{(v,Fv)\}\) is equivalent to
\[
D_-F+FD_++\zeta(X^\top+X^\top X F+F+FXF)=0.
\]

First divide the lower right equation by \(\zeta\). At \(\zeta=0,F=0\) the derivative with respect to \(F_{11},F_{12},F_{21},F_{22}\) is lower triangular with diagonal \(3,2,1,2\). The implicit function theorem gives a holomorphic solution with \(F(0)=0\). Differentiating the first three equations and the reduced fourth equation gives
\[
F'(0)=\begin{pmatrix}-1/3&-1/2\\-1&1/4\end{pmatrix}.
\]

For sufficiently small nonzero frequencies the graph is \(J\)-positive. By the sign argument of Section~\hyperref[sec:5.2]{5.2} it is precisely the subspace corresponding to eigenvalues in the open right half-plane, and its limit at zero is \(S_0\).

Let \(\zeta=i\tau\) with \(\tau\) real. The normalizing factor \((I-F^*F)^{-1/2}\) multiplying the graph basis on the right is \(I+O(\tau^2)\). Thus as \(\tau\to0\),
\[
T^*MT=I_2+i\tau\{XF'(0)-F'(0)^\top X^\top\}+O(\tau^2)
       =I_2+\frac{i\tau}{12}\begin{pmatrix}0&1\\-1&0\end{pmatrix}+O(\tau^2).
\]

The larger eigenvalue is \(1+|\tau|/12+O(\tau^2)>1\), whereas the trace is at most two. Thus Lemma~\hyperref[result:5.1]{5.1} does not imply monotonicity of the largest eigenvalue. The example concerns the abstract matrix family only.
\manuscriptsection{Multipliers on a finite interval}{Multipliers on a finite interval}\label{sec:6}

This section gives a common criterion for the finite cutoff in the range \(0<g<2,\ 0<\epsilon<\min(1/2,1/(1+2g)),\ B<b<1/2\). We use Sections~\hyperref[sec:2]{2}, \hyperref[sec:4]{4} and \hyperref[sec:5]{5}. Take \(h_c=L2^{-j_c},\ z_c=Z-h_c,\ x_c=1-2^{-j_c}\). All decimals denote rational numbers. The proof uses real inequalities throughout. The integer calculations require neither numerical integration of the profile nor a frequency grid.

\Needspace{5.3\baselineskip}

\subsection{Choice of weights}\label{sec:6.1}

Write \(d=3/8,\ \mu_b=d+(1-d)S,\ k_b=1-\mu_b,\ m_b=z-k_b p\). We allow a continuous nonnegative piecewise affine correction \(f_b(h)\) to the acoustic weight. Require that it vanish at \(h_c\) and that \(\mu=\mu_b-f_bS>0\). Take
\begin{equation*}
\begin{aligned}
 m&=m_b+\Delta m,\qquad \Delta m=-f_b S p,\qquad n_B=V\mu,\\
 K&=\frac{(1-B)LZ}{2(Z+z)}(1-3bk_b/2),\\
 D_0&=\left.\frac{tL(1-S)m_b/2-KR_s}{S}\right|_{x=x_c},\\
 N_c&=K R_s+D_0 S,\qquad
 C_s=\frac{P m_b}{2b}+N_c,\quad
 F_s=F_-+F,\quad F_-=\frac{d(1-t)(1-z_0)z_0}{2}.
 \end{aligned}
\tag{6.1}\label{eq:6.1}
\end{equation*}

We shall choose \(F\) piecewise affine with \(F(0)=0\). We have \(C_s(0)=F_-\). At the cutoff \(P/b=Z-tL(1-S)\), so \(C_s(x_c)=Zm(x_c)/2\), that is, \(C=gZbm\).

Define the auxiliary weight by \eqref{eq:4.3} with \(l(z_c)=0\). For \(f_b=0\), formula \eqref{eq:4.10} gives
\begin{equation*}
\begin{aligned}
 X_g&=z m_b+(2b N_c+U l)/V,\\
 P_1&=z(m_b)_z-s_1-\alpha A_H+
      \{2b((N_c)_z+N_c/V)-\beta_0 A_Hp\}/V\\
   &\hspace{14mm} +\{1+\epsilon+(d_s-p)/V\}l+c\epsilon+k_dA_H,\\
 P_2&=m_b-s_1-(\beta-k_d)A_H,\\
 Y_1&=2ba(K+D_0 S/R_s)/(VL)+(1+\epsilon-K_*)l,\\
 Y_2&=(1-K_*)l+(\beta-\mu_b)A_H.
 \end{aligned}
\tag{6.2}\label{eq:6.2}
\end{equation*}

Here \(P_i,Y_i\) are the components of the two columns \(P_*,Y_*\) in Section~\hyperref[sec:4]{4}. For \(f_b\ne0\) add the following quantities to the five right-hand sides, in order,
\begin{equation*}
\frac U V\Delta m,\qquad
 \frac U V(\Delta m)_z-p_z\Delta m,\qquad
 \Delta m,\qquad -p\Delta m/W,\qquad f_b S A_H.
\tag{6.3}\label{eq:6.3}
\end{equation*}

Indeed, \(C_D=N_c-P\Delta m/(2b)\) and \(z-p=U/V\). The second increment follows from \((P/V)_z=p_z\). Use the modified values of \(m,\mu\) in \eqref{eq:4.13}. At the cutoff, in addition to \eqref{eq:5.6} require \(2h_c<\rho_*\). This ensures that both of the following choices of \(f_b\) vanish there,
\[
f_b(h)=\eta\min\{r_2-r_1,(h/\rho_*-r_1)_+\},\qquad
 (r_1,r_2)=(1/2,3)\quad\text{or}\quad(3/4,5/4).
\]

On the middle linear piece \(\mu_z=(1-d-f_b)a/L+\eta S/\rho_*\). Omit the last term on the other pieces. When an interval crosses a breakpoint take the hull of the two slopes.

\paragraphhead{Two derivative formulas}
By \eqref{eq:B3},
\begin{equation*}
\begin{aligned}
 K_z&=\{3b(1-B)LZ(\mu_b)_z/4-K\}/(Z+z),\\
 (N_c)_z&=K_z R_s+\{K(a-2z/(1-B))+D_0a\}/L,\\
 (C_s)_z&=\{t a m_b+(P/b)(m_b)_z\}/2+(N_c)_z.
 \end{aligned}
\tag{6.4}\label{eq:6.4}
\end{equation*}

On the other hand, \(R_s=h(Z+z)/((1-B)L)-(1-S)\). Substituting in \eqref{eq:6.1} gives
\begin{equation*}
\begin{aligned}
 C_s&=Z^2/2-(1-S)R_0+D_0 S,\\
 R_0&=K+\{tLz+(1-d)(P/b)p+3(1-d)bZh/2\}/2,\\
 (R_0)_z&=K_z+\{tL+(1-d)(tap+(P/b)p_z)-3(1-d)bZ/2\}/2,\\
 D_c&=(C_s)_z/a=(R_0+D_0)/L-y(1-J)(R_0)_z/a.
 \end{aligned}
\tag{6.5}\label{eq:6.5}
\end{equation*}

Note that \(0\le(1-J)/a\le1\). Alternatively, split \((R_0)_z\) into terms constant and linear in \(a\). Their respective coefficients are
\[
-K/(Z+z)+\{tL+(1-d)((P/b)p/V-3bZ/2)\}/2,\qquad
 (1-d)\{3b(1-B)Z/(4(Z+z))+tp\}.
\]

This removes the division from the second term of \((1-J)(R_0)_z/a\). On an interval of the actual profile, the derivative enclosure in \eqref{eq:6.4} must intersect that for \(aD_c\) from \eqref{eq:6.5}. In the vertex test we still use \((N_c)_z\) from \eqref{eq:6.4} in \eqref{eq:6.2}. We allow a separate interval for \(D_c\) only in the thermal cross term in \eqref{eq:4.12}.

\Needspace{5.3\baselineskip}

\subsection{Two weights obtained by backward integration}\label{sec:6.2}

Let \(j=l/a\). On a subinterval in \(x\), equations \eqref{eq:4.3} and \eqref{eq:4.4} both take the form
\[
m\,v_x=k(v-\theta),\qquad m=Lxy\gamma,\quad k>0.
\]

Here \(m,k\) are local to the scalar equation in this subsection. The two choices are
\[
\begin{array}{c|cc}
 v& k& k\theta\\\hline
 l &\varphi+d_s &\beta_0 A_H p-ce\\
 j & K_j+d_s &\beta_0(1-B)p/2-cN.
 \end{array}
\]

In the first row \(\theta\) also equals
\[
\frac{\varphi}{\varphi+d_s}
 \left\{\frac{\beta_0(1-B)p}2(1+r/q)-c(1-B)\gamma\right\}.
\]

Expanding with \(\gamma=1-\mathfrak a r\) gives a second enclosure to intersect with the first. The coefficient in the second row satisfies
\[
K_j=h+\bar H+
 T\left(\frac hV-\frac h{Z+z}+
       \frac{2z}{Z+z}\frac{1-J}{J+qx}\right).
\]

By \eqref{eq:4.4} we may use \(K_j\ge h+\bar H\) where \(2z\ge b\) and \(K_j\ge1-2z\ge Z\) elsewhere.

Let the right endpoint value be \(v_2\). Set \(I=\int_{x_1}^{x_2} k/m\,dx,\ w=\exp(-I)\). By variation of constants the left endpoint value belongs to
\[
wv_2+(1-w)[\inf\theta,\sup\theta].
\]

For any point in the subinterval it suffices to replace \(w\) by \([w,1]\). For \(I\ge0\) use
\[
(1-I/64)_+^{64}\le e^{-I}\le(1+I/64)^{-64}.
\]

The lower bound follows from \(1-u\le e^{-u}\) and the upper bound from \(e^u\ge1+u\). If the lower bound on \(m\) is zero, take zero as a lower bound on \(w\). An upper bound on \(I\) used to bound \(w\) from below may be capped at 4096, since the left-hand expression already vanishes there. If \(m\ge m_*>0\) we may also use
\[
v_1-wv_2\in[0,(x_2-x_1)/m_*]\,[\inf(k\theta),\sup(k\theta)].
\]

On each subinterval intersect the bounds using \(l=aj\) and \eqref{eq:4.5}--\eqref{eq:4.7} whenever applicable. At the right endpoint \(l=j=0\). On the first subinterval at the left it suffices to require strict positive definiteness in the interior.

\Needspace{5.3\baselineskip}

\subsection{Formulas near the two ends}\label{sec:6.3}

\paragraphhead{Inlet}
For \(0<x\le1/2\) put
\[
s_x=S/x=1+yr,\qquad R_x=R_s/x=(q+r)y,\qquad
 \Delta_m=L+(1-d)\{s_x(p-LB/V)-Lz_0/V\}.
\]

Since \(p-z_0=Lx(z_0+Bs_x)/V\), we have \(\Delta_m=(m_b-m_b(0))/x\). Thus
\[
\Delta_P=\frac{Pm_b-P(0)m_b(0)}{2bx}
          =\frac{tL s_xm_b+(1-t)(1-z_0)\Delta_m}{2}.
\]

Temporarily write \(\mathcal H=K_*A_H l-Q(P_*,Y_*)/2\). Then
\begin{equation*}
\begin{aligned}
 T_y&=\frac a{L R_x}\{F/x-\Delta_P-D_0s_x\}
    +\frac{ta m_b+(P/b)(m_b)_z}{2}
    +K_zR_s-\frac{2z K}{(1-B)L}+\frac{D_0a}L+u\mathcal H,\\
 C_s/W&=\frac aL\left(K+\frac{D_0s_x}{R_x}+\frac{P m_b}{2bR_s}\right).
 \end{aligned}
\tag{6.6}\label{eq:6.6}
\end{equation*}

If the denominator of the last term has lower bound zero, use only nonnegativity of that term. To compute \(w=U/(Vm)\) set \(r_U=U/(Vz)\). Since \(z=z_0+Lx\),
\[
0\le r_U\le\gamma h/V\le1,\qquad
 w=\frac{r_U}{\mu+(1-\mu)r_U}.
\]

Increasing the upper bound on \(w\) only enlarges the square subtracted in \eqref{eq:4.11}. Another upper bound is the uncorrected value \(w_b=U/(Vm_b)\) multiplied by \(1+f_b S/\mu\), since \(m_b/m=1+f_b S p/m\le1+f_b S/\mu\).

\paragraphhead{Outlet}
For \(x\ge1/2\) use
\[
\widetilde D=WD_y,\qquad
 \widetilde T=WT_y=F_s-C_s+W\{(C_s)_z+u\mathcal H\}.
\]

Then \(2T_y^2/D_y=2\widetilde T^2/(W\widetilde D)\). This avoids subtracting two terms after magnifying each by \(1/W\) near the outlet.

\paragraphhead{Small slopes}
Put \(j=l/a,\ Y_j=Y_*/a\) and cancel \(a\) directly in \eqref{eq:6.2}--\eqref{eq:6.3}. Set
\[
\begin{aligned}
 D_j&=4C_s/(LR_s)-ua\{Q(Y_j,Y_j)+2K_*j^2/w_0\},\\
 T_j&=(F_s-C_s)/(LR_s)+D_c
                +u\{K_*A_H j-Q(P_*,Y_j)/2\}.
 \end{aligned}
\]

Then \(D_y=aD_j,\ T_y=aT_j\). At the inlet use the following identity in \(T_j\),
\[
(F_s-C_s)/(LR_s)=(F/x-\Delta_P-D_0s_x)/(LR_x)-K/L.
\]

At the outlet use \(\widetilde D=LR_sD_j,\ \widetilde T=LR_sT_j\). At a vertex where \(a=0\) we have \(l=0\), and we use \(aD_c\) for the derivative in the cross term. The last row and column of the matrix vanish, so positive definiteness of the remaining three-by-three block suffices.

\Needspace{5.3\baselineskip}

\subsection{A second scaling near the sonic limit}\label{sec:6.4}

Let \(M_0=\max(h,\rho_*),\ v=h/M_0,\ w_H=H/M_0\) and write
\[
w_-=\min(1,w_H),\quad w_+=\max(1,w_H),\quad
 \Omega=E/(gh)=(Z+z)/2-\bar H/g.
\]

Here \(w_H\) is distinct from \(w=U/(Vm)\) in Section~\hyperref[sec:6.3]{6.3}. Since \(H\le n+2h\), we have \(w_H\le3\). With this scaling take \(\beta_0=1,\ k=0,\ d_s=(z-b)_+\). If \(x\ge3/4\) then \(z\ge3Z/4\) and \(2z\ge b\). By \eqref{eq:4.5}--\eqref{eq:4.6},
\[
-cg\le gl\le b,\qquad
 -cM_0/z\le gl/w_H=2M_0j/(1-B)\le Z.
\]

Thus in \eqref{eq:4.14} we may replace \(a,l,j\) by \(w_H,gl,gl/w_H\), each change being a positive rescaling. Set \(\ell_0=gl/w_-,\ Y_0=gY_*/w_-,\ K_N=(K+D_0S/R_s)/((1-B)L)\). Using \(W=g v\Omega/w_H\) and \eqref{eq:6.2}--\eqref{eq:6.3} gives
\begin{equation*}
\begin{aligned}
 Y_{0,1}&=(1+\epsilon-K_*)\ell_0+
     w_+\left(\frac{4bM_0 K_N}V+\frac{f_b p^2 S}{v\Omega}\right),\\
 Y_{0,2}&=(1-K_*)\ell_0+(1-\mu)M_0w_+,\\
 \widetilde D&=4C_s-\frac{\Omega v w_-}{2bw_+}
                \{Q(Y_0,Y_0)+2K_*\ell_0^2/w_0\},\\
 \widetilde T&=F_s-C_s+LR_sD_c+
     \frac{\Omega g v}{2bw_+}\{K_*A_H\ell_0-Q(P_*,Y_0)/2\}.
 \end{aligned}
\tag{6.7}\label{eq:6.7}
\end{equation*}

For \(f_b=0\) set the corresponding terms containing \(f_b/v\) to zero. For \(f_b>0\) we have \(v\ge1/2\). Note that \(d_s/M_0=(D/\rho_*-h/\rho_*)_+\). When \(d_s>0\) we necessarily have \(h<\rho_*\). Thus each term in \eqref{eq:4.9} may be divided by \(M_0^2\). At \(w_H=0\) use the finite extension of \eqref{eq:6.7} and set the factor \(1/W\) in the required slope to zero.

When \(\rho_*/B\) is small we also use
\[
\delta-\rho_*+\frac{2C_*}{e+H}\le H\le
 \delta+\frac{C_*}{e+H},\qquad C_*=eLx/(1-B).
\]

This follows by substituting \(T=C_* /(e+H)\) in \eqref{eq:B4}. Equality on either side gives a quadratic in \(H\). The larger roots yield the respective lower and upper bounds. The smaller roots are at most \(-e\).

\Needspace{8\baselineskip}

\subsection{From finitely many inequalities to a weight on the interval}\label{sec:6.5}

\begin{statement}{6.1}{Lemma 6.1}
On a partition \(0=x_0<\cdots <x_m=x_c\) choose a continuous piecewise affine function \(F,\ F(0)=0\). Assume that \(1/2\) is a partition point and the flux has no negative jumps. Set \(\sigma_i=1\) for \(x_i<1/2\) and take \(1-x_i\) otherwise. Require the acoustic block and the thermal diagonal entry to satisfy the corresponding conditions of \eqref{eq:4.12} on every piece. Suppose that for each position and each admissible vertex some real coefficients within common enclosures for the whole piece satisfy
\begin{equation*}
\sigma_i L\{L_x+2T_y^2/D_y\}
       \le H_i+K_i\{T_i+R_i(F/x-O_i)\}^2,\qquad K_i\ge0.
\tag{6.8}\label{eq:6.8}
\end{equation*}

Then it suffices to use the same interval bounds at both endpoints of the piece to check that the right-hand side is strictly smaller than \(\sigma_i F_x\). At \(a=l=0\) use the three-by-three test of Section~\ref{sec:6.3}, omitting the quotient in \eqref{eq:6.8}. On the first piece only the right endpoint is needed. Under the cutoff hypotheses of Section~\ref{sec:5.6}, including \eqref{eq:5.6}, \(\eta_0\ge2\) and \eqref{eq:5.10}, no nontrivial solution decays at both ends.

\end{statement}

\proofstart{Proof}
At each position and vertex, the left-hand side is bounded by the right-hand side for some admissible choice of coefficients. The endpoint tests give a common strict upper bound for all such choices. An affine function divided by \(x\) is monotone or constant on the piece, and constant on the first piece. For fixed coefficients the right-hand side is convex in \(F/x\). Hence the strict upper bound holds at every interior point. Lemma~\hyperref[result:4.2]{4.2} and \(z=z_0+Lx\) yield \eqref{eq:4.12}. Nonnegative jumps preserve monotonicity, and \eqref{eq:5.10} excludes decay on the right.\qed

In every representation of Sections~\hyperref[sec:6.3]{6.3} and \hyperref[sec:6.4]{6.4} we take \(H_i=\sigma_i L L_x\). At the unscaled inlet take \(K_i=2\sigma_i L/D_y\) with \(T_y\) from \eqref{eq:6.6} in braces. At the inlet scaled by \(j\) take \(K_i=2\sigma_i L a/D_j\) with \(T_j\) in braces. At the outlet always take \(K_i=2\sigma_i L/(W\widetilde D)\) with \(\widetilde T\) in braces, writing \(F\) as \(x(F/x)\). Each coefficient is enclosed independently on the interval in use.

\paragraphhead{Implementation}
The algorithm proposes \(p_i\) and rounds \(F_i+p_i(x_{i+1}-x_i)/\sigma_i\) upward to obtain \(F_{i+1}\). The proposed value may be negative. With the two actual endpoint values it tests that the upper bound in \eqref{eq:6.8} is strictly below \(p_i\). The rounding direction ensures \(\sigma_i F_x\ge p_i\). If a test fails, it tries another slope or bisects a parameter interval for the coefficients or shock strength. Iteration serves only to find candidate values. Acceptance of each piece depends solely on the two strict endpoint tests.
\manuscriptsection{Uniform estimates as the downstream slope vanishes}{Vanishing downstream slope}\label{sec:7}

\begin{statement}{7.1}{Proposition 7.1}
Assume \(0<g<2,\ 0<\epsilon<\min(1/2,1/(1+2g)),\ B<b<1/2\). In the range
\begin{equation*}
1/8\le t=B/b<1,\qquad 0<\rho_*=D+n\le B/1024
\tag{7.1}\label{eq:7.1}
\end{equation*}
there is no nontrivial solution of \eqref{eq:A7} decaying at both ends for \(\lambda\in i\mathbb R\setminus\{0\}\).

\end{statement}

\proofstart{Proof}
Choose
\[
\begin{gathered}
 h_s=L/256,\quad h_c=\rho_*^2/4096,\quad
 k=0,\quad\beta_0=1,\\
  d_s=(z-b)_+,\quad w_0=0.43 ,
\quad f_b=0.04\min\{(h/\rho_*-1/2)_+,5/2\}.
\end{gathered}
\]

Define the remaining weights by \eqref{eq:6.1} and \eqref{eq:4.3}, with \(l(Z-h_c)=0\). Use the following three groups. At a common endpoint either group suffices. The value \(F_s^0\) is attained by an upward jump at \(h=h_s\).

\begin{datatable}{7.1}{Parameter groups and bounds for the thermal weight at the cutoff.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lccccc@{}}
\toprule
Group & \(t\) & Enclosure of \(B\) & \(c\) & \(F_s^0\) & Upper bound for \(F_s\) \\
\midrule
I & \([1/8,3/4]\) & \([0.0624,0.375]\) & 0.32 & 0.125 & 0.2135 \\
II & \([3/4,7/8]\) & \([0.3748,0.4375]\) & 0.25 & 0.170 & 0.260 \\
III & \([7/8,1]\) & \([0.4372,0.5]\) & 0.25 & 0.210 & 0.2815 \\
\bottomrule
\end{tabular}
\end{datatable}

\Needspace{4.6\baselineskip}

\subsection{Targets at the cutoff}

Since \(D\le B/1024\), we have \(b\ge0.49975,\ Z\le0.50025,\ g>0.133\) and \(\rho_*\le1/2048\). As \(gZ\ge B\),
\[
\epsilon=\frac{n\rho_*}{b(gZ-n)}
 \le\frac{(B/1024)^2}{b(B-B/1024)}<10^{-6}.
\]

Take \(\eta_0=5\) in Section~\hyperref[sec:5]{5}. The formulas \(t_+=1+n/(\epsilon b)\), \(d=(\rho_*+\epsilon b)/b\) and \(p_+=\sqrt{(1+g)Z/b}\) give
\[
\begin{aligned}
 1/t_+&\le\rho_* /(gZ-n)\le1/1023,\\
 L_*&\le 1/(p_+-1)+(1+Z/b)/d+1/t_+<1.01/\rho_*,\\
 S_\epsilon&\le\frac1{1023}+\frac{\sqrt{1+g}+1}{2(1+g)}
              +\frac{\epsilon}{2(\sqrt{1+g}-1)}.
 \end{aligned}
\]

Thus \(\theta=(3/2)S_\epsilon\) has respective upper bounds \(1.4,0.86,0.78\) in the three groups. Substitution in the definitions preceding \eqref{eq:5.6} gives
\[
a_0\sqrt{\rho_*}<11.1,\quad b_0<1.2,\quad
 C_1\sqrt{\rho_*}<80,\quad C_2\sqrt{\rho_*}<41,\quad
 L_c\rho_*<1.53,
\]
where \(K^2\le(1+2\cdot0.50025^2+2\cdot10^{-6}(0.501^2+0.251))/(0.49975^2\cdot0.5)<3.5^2\). By \(H_c\le n+2h_c\) we may take \(r_c<3.05h_c/\sqrt{\rho_*}\). Hence \(2h_c C_1+h_c C_2^2/(\rho_*-h_c)<0.42\) and \eqref{eq:5.6} holds. At the cutoff \(1-S=(h_c/L)(\bar H/B)\) and \(\bar H/B\le (\rho_*+h_c)/B\), so \(m_c\ge Z-2h_c\). By the expression preceding \eqref{eq:5.10},
\[
\mathcal C\le20h_c/\rho_*<10^{-5}.
\]

The upper thresholds for \(F_s\) at the cutoff strictly exceed \(0.214,0.269,0.284\), respectively.

\Needspace{4.6\baselineskip}

\subsection{Enclosures on the tail}

For \(h_c\le h\le h_s\) we have \(T\le\rho_*,\ \bar H\le n+h,\ H\le n+2h,\ h_s\le1.001B/256\) and therefore
\begin{equation*}
\begin{gathered}
 0.498\le p\le z\le0.50025,\quad 0.99\le p_z\le1.015,\quad
 a\le0.00881,\quad 1-S\le0.000020,\\
 0.495\le\Omega=(Z+z)/2-\bar H/g\le0.50025,\qquad
 0.249\le K/((1-B)L)\le0.252,\quad |K_z|<0.08.
 \end{gathered}
\tag{7.2}\label{eq:7.2}
\end{equation*}

For example, \(p=z-hT/V\) with \(h\le0.001956,\ V\ge0.49975\) here. Also \(R_s=2h\Omega/((1-B)L)\). Thus
\[
D_0/h_c=\left.\frac{t(1-J)m_b/2-2\Omega K/((1-B)L)}{S}\right|_{h_c}
 \in[-0.26,0],\qquad
 |K_N|\le 0.252.
\]

For the last formula use \(h_c/h\le1\) and \(K_N=(K+D_0S/R_s)/((1-B)L)\). Equation \eqref{eq:6.5} gives \(0<R_0<0.270,\ |(R_0)_z|<0.31\), whence
\[
0.4995\le4C_s\le0.501,\qquad
 |LR_sD_c|\le R_s(0.270+|D_0|+0.31h)<0.0031.
\]

For the cross term containing \(F_s-C_s\) we use \([0.12490,0.12540]\), tightening the lower bound and rounding the upper bound outward. The upper bound follows from the preceding display and the lower bound directly from
\[
C_s=Z^2/2-(1-S)R_0+D_0S
 \ge 1/8-0.000020\cdot0.270-0.26/(4096\cdot2048^2)>0.12499.
\]

Moreover, \(N=T/(J+qx)<0.00050\), so the source in \eqref{eq:4.4} is nonnegative. The zero terminal value and \eqref{eq:4.6} give \(0\le gl\le Z\min(1,H/M_0)\). Thus \(0\le\ell_0\le Z\) in \eqref{eq:6.7}. Since \(\Delta m\le0\),
\[
2X_g\le 2\left(z^2+\frac{2b\cdot 0.252\cdot 2h\Omega+U Z/g}{V}\right)<0.505.
\]

\Needspace{4.6\baselineskip}

\subsection{Joining the interior interval to the tail}

For \(h\ge h_s\) we have \(h\ge4\rho_*,\ d_s=0,\ f_b=0.10\). By \eqref{eq:B4},
\[
0<\gamma\le B/(1024L),\qquad
 2h-D+2T-\rho_*\le H\le 2h-D+T,\qquad H\ge1.5h.
\]

Take \(D_0\in[-(B/1024)^2/4096,0]\) and at the right endpoint \(h=h_s\) use only \(0\le gl\le Z\). Since \(a\ge1.5h/B\ge y\), the bounding rectangle for \(a,l\) suffices. Also \(e/\varphi=(1-B)\gamma\), so the right-hand side of \eqref{eq:4.3} divided by \(\varphi\) equals \(p(1-(1-B)\gamma)/g-c(1-B)\gamma\). The \suppfile{5}{interior calculation} uses Lemma~\hyperref[result:6.1]{6.1} and \eqref{eq:6.4} with the first two rows of the \suppfile{6}{parameter table}. Divide the range of \(t\) into intervals of length \(1/8\) and take \(b\in[511/1024,1/2]\). Discard only boxes on which \(D>B/1024\) holds strictly. The parameter \(\epsilon\) uses the upper bound at the start of this proof without independent subdivision. On the seven intervals in \(t\) the calculation verifies \eqref{eq:4.12} together with \(F_s(h_s)<F_s^0\). Raising the initial value on the right to \(F_s^0\) increases the flux by \(gb(F_s^0-F_s(h_s))|\psi|^2\ge0\). All other weights are continuous.

\Needspace{4.6\baselineskip}

\subsection{Slopes on the tail}

In the notation of \eqref{eq:6.7} set \(r_0=\rho_*/M_0,\ \tau=T/M_0\). Then
\[
\begin{gathered}
 \max(v,r_0)=1,\quad 0\le\tau\le r_0,\quad
 (2v-2r_0)_+\le w_H\le 2v+r_0,\\
 0<M_0/B\le \min(1.001/256,1/(1024r_0)),\\
 K_s\le(1-v)/(1-v+w_H).
 \end{gathered}
\]

The first upper bound for \(M_0/B\) may be sharpened to \(1025/(1024\cdot256)\). In the last inequality use zero for \(v=1\) since \(d_s=0\). For \(v<1\) the bound follows from \eqref{eq:4.9} and \(d_s/M_0\le1-v\). Set \(d_1=0.04/r_0\) when \(1/2<h/\rho_*<3\) and zero on the other open pieces. Define
\[
m'_0=1-(1-\mu)p_z+p(1-d-f_b)a/L,\qquad
 m_z=m'_0+p S d_1/M_0.
\]

In evaluating \eqref{eq:4.13} rewrite each term \(U(m_z-i)(m_z-j)/(Vm)\) as
\[
\frac{v\tau}{Vm}
  \{M_0(m'_0-i)+p S d_1\}\{M_0(m'_0-j)+p S d_1\}.
\]

Also \((V-p)/M_0=2v-D/M_0+M_0 v\tau/V\). When \(d_1>0\), compute \(1/m_{11}\) by multiplying numerator and denominator by \(M_0\) first. The scaled formulas require no uniform positive lower bound on \(M_0\). In \eqref{eq:6.2} use
\[
0\le 1+\epsilon+(d_s-p)/V\le \epsilon+(2h+U/V)/V,\qquad
 -0.00001\le D_0/L\le0.
\]

The \suppfile{7}{tail calculation} uses \eqref{eq:7.2} to verify the inequalities below. Split the range of \(h/\rho_*\) into four intervals, using \(v\) on the first two and \(r_0\) on the last two. Bisect also in \(B,w_H\). For \(\ell_0\) use the two endpoints \(0,0.50025\), since for fixed \(w_H\) the matrix \eqref{eq:4.11} is concave in \(l\). In each box choose \(K_*\) to be the interval upper endpoint of the last bound above. For the range of \(F_s\) specified in each group, the strict tests are
\[
m_{11}>0,\quad m_{22}-m_{12}^2/m_{11}>0,\quad
 \widetilde D>0,\qquad L_x<1.2u,\qquad
 2\widetilde T^2<K_i\Omega\widetilde D.
\]

In \(L_x\) we have dropped \(-2A_Hs_1\le0\). The constants \(K_i\) are given below.

\begin{datatable}{7.2}{Constants \(K_i\) on the four intervals for \(h/\rho_*\).}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Group & \([0,1/2]\) & \([1/2,1]\) & \([1,3]\) & \([3,\infty)\) \\
\midrule
I & 1 & 14.5 & 14.5 & 2.6 \\
II & 1 & 17 & 17 & 2.8 \\
III & 1 & 19.2 & 19.2 & 2.9 \\
\bottomrule
\end{tabular}
\end{datatable}

Starting at \(F_s^0\), define a continuous \(F_s\) on the tail by prescribing on each piece
\[
(F_s)_z=1.2u+K_iH/(gh).
\]

Since \(W=gh\Omega/H\), this suffices for \eqref{eq:4.12}. We must still check that the resulting function stays in the prescribed interval for \(F_s\) throughout. Integrating with \(H\le\rho_*+2h\) gives
\[
\begin{aligned}
 F_s(z_c)-F_s^0
 &\le1.2u h_s+\frac{\rho_*}g
     \{1+\log(2048/\rho_*)+K_2(5+\log6)\}
        +\frac{K_4 h_s}g(2+1/(3\exp1)).
 \end{aligned}
\]

Here \(K_2=K_3\). The last term uses \(\rho_*\log(h_s/(3\rho_*))\le h_s/(3\exp1)\). The function \(\rho\mapsto\rho(1+\log(2048/\rho))\) is increasing on the relevant interval. By \(\rho_*\le B/1024,\ h_s/g\le1.001(1-B)/512,\ uh_s<0.004\) the increment is at most
\[
0.0048+(1-B)\left\{\frac{19+6.8 K_2}{2048}
                   +\frac{2.125\cdot1.001 K_4}{512}\right\}.
\]

The logarithmic bounds follow from \(\exp(18)>2048\cdot1024/0.0624,\ \exp(1.8)>6,\ \exp(1)>8/3\). For example, truncate the respective exponential series at degrees 24, 7 and 4. The increments are smaller than \(0.070,0.055,0.054\), respectively. Adding \(F_s^0\) leaves each value strictly below the permitted upper bound. Monotonicity validates the prescribed interval along the whole tail. Equations \eqref{eq:5.10} and \eqref{eq:4.12} now give a contradiction.\qed

\paragraphhead{Reproduction}
Run \suppfile{8}{the verification script} with \texttt{-Section sonic}. Adding \texttt{-FourProducts} recomputes each interval product from the four endpoint products using the same input table. The first line of each log gives the input. The exit code on the last line must be zero.
\manuscriptsection{Uniform estimates as the downstream specific volume vanishes}{Vanishing downstream volume}\label{sec:8}

\begin{statement}{8.1}{Proposition 8.1}
In the range
\[
0<b\le1/512,\qquad 1/16\le t=B/b<1,\qquad 0<\epsilon\le1/2
\]
we have \(\nu>1+g\), and \eqref{eq:A7} has no nontrivial solution decaying at both ends at any nonzero imaginary frequency.

\end{statement}

\proofstart{Proof}
Use \eqref{eq:6.1} again and choose
\[
k=b,\quad\beta_0=0.84+b,\quad c=0.51,\quad d=3/8,\quad f_b=0.
\]

Then \(\alpha=bz,\ \beta=0.84+bz\). In particular the coefficient \(\beta_0\) in \eqref{eq:4.3} includes \(b\). Put
\[
\delta_*=1/128,\quad x_r=511/512,\quad
 h_s=L/512,\quad h_c=2^{-18}b^2,\quad x_c=1-h_c/L,\qquad
 z_c=Z-h_c.
\]

For \(x\le x_r\) set \(d_s=\sigma=0\). For \(x_r<x\le x_c\) take \(d_s=\sigma T,\ \sigma=b/V,\ w_0=0.03\). Integrate backward from \(l(z_c)=0\) throughout. The coefficient \(K_s=\sigma^2/(\sigma+h\sigma_z)\) in Section~\hyperref[sec:4]{4} now equals \(b/(V+h)\), as follows directly from \eqref{eq:4.2} before completing the square in \(R\). At \(x_r\) the term in the flux containing the squared primitive has jump \(w_0\sigma |R|^2/(2h)\ge0\).

\Needspace{5.3\baselineskip}

\subsection{The cutoff and the auxiliary weight}\label{sec:8.1}

Since \(b/8\le g\le2.004b\), the quantities in Section~\hyperref[sec:5]{5} satisfy \(p_+>22,\ d\ge D/b,\ t_+-1\le gZ/D<0.00394\). Choose \(\eta_0=120\). Then
\[
S_\epsilon\le1+0.504/42,\qquad
 L_*\le 1+1/21+(t_+-1)/D<1.052.
\]

Thus \(a_0<346,\ b_0<1.015,\ K_{\mathrm{tail}}b<1.004\), where \(K_{\mathrm{tail}}\) denotes \(K\) of Section~\hyperref[sec:5]{5}. We obtain \(C_1\sqrt b<510,\ C_2 b<364\), so \(2h_c C_1+h_c C_2^2/(\rho_*-h_c)<0.51\) and \(2\eta_0 h_c<b\). By \(H\le V\) we can take \(H_c=b+h_c\), giving
\[
\theta<1.030,\quad L_c<1.078,\quad r_c\sqrt b/h_c<2.05.
\]

Substituting \(\alpha\le b,\ \beta<0.843,\ s_1=c+b E/g<0.512\) into the cost in \eqref{eq:5.10} gives \(\mathcal C<9h_c/b\). Here \(E/g=(1-B)LR_s/2\le1/2\).

For \(x\ge x_r\) we have
\[
T\ge D-h>0.994,\quad V\le1/256,\quad z>0.996,\quad
 N=\frac{Lx-BJ}{J+qx}\ge\frac{Lx-B}{1+x}>0.496.
\]

Hence \(a\le1.01V<0.004\) and \(1-S\le ya\). Conversely, \(N\le1/(1-a+qx)<0.503\). At the cutoff \(a<0.002,\ 1.99<R_s/y\le2,\ 0.248<K<0.251\), whence \(-h_c\le D_0\le0,\ m_c\ge Z-2h_c\). It follows that
\begin{equation*}
\frac Z2\{m_c+(m_c-\mathcal C)/\theta\}
 \ge\frac{511}{1024}\left\{\frac{511}{512}-2h_c+
        \frac{511/512-2h_c-9h_c/b}{1.030}\right\}>0.981.
\tag{8.1}\label{eq:8.1}
\end{equation*}

On the tail the source of \eqref{eq:4.3} is \(\epsilon V(\beta_0(1-B)p/(2N)-c)\), which lies in \([-0.51,0.340]\epsilon V\). Since \((\varphi+\sigma T-\partial_\xi)V=(\varphi+T)V\), comparison gives
\begin{equation*}
-0.514\epsilon V\le l\le0.344\epsilon V,\qquad -0.260\le j=l/a\le0.175.
\tag{8.2}\label{eq:8.2}
\end{equation*}

\Needspace{5.3\baselineskip}

\subsection{The auxiliary weight at the inlet}\label{sec:8.2}

Set \(\mathfrak a=B/L\le1/511,\ X=x/S,\ \chi_e=(S-F_p)/S\). For \(x\ge\delta_*\) the bounds \(\chi_e\le 1-F_p=(1+qx)y,\ \gamma\ge1-\mathfrak a/x\) yield
\[
(\log S)_x\le\epsilon\frac{(b/L+y)(1+qx)}{x-\mathfrak a}
         \le\epsilon\frac{1+2b/L}{x-\mathfrak a}.
\]

Integration gives \(S(\delta_*)\ge\exp(-5.2\epsilon)\) since \(\log((1-\mathfrak a)/(\delta_*-\mathfrak a))<5.15\). By concavity of \(S\), for \(0<x\le\delta_*\) we have
\begin{equation*}
X\le\delta_* \exp(5.2\epsilon)\le27/256,\qquad
 \chi_e=1-X(1-qy)>0.998,\qquad V>0.990.
\tag{8.3}\label{eq:8.3}
\end{equation*}

First we prove \(l(\delta_*)\le0\). For \(x\ge\delta_*\) we have \(p/N\le bZ(1+x)/((Lx-B)V)\). The function \((Lx-B)V\) is concave on \([\delta_*,1-4b]\) and exceeds \(2.9b\) at both endpoints. Hence the source is nonpositive on this interval and is at most \(-0.48\epsilon V\) on \([1/4,1/2]\). The positive kernel in the rightward integral is nonincreasing in the direction of integration. Temporarily remove this kernel. The negative contribution from the middle interval has magnitude at least \(0.48\epsilon\log 2\), since \(d\xi=dx/(Lxy\gamma)\) and \(V\ge Ly\). On the final interval of length \(4b\) we have \(x\ge0.992,\ N>0.493,\ \gamma>0.998\), so the positive contribution is at most \(0.9\epsilon b\log(4bL/h_c)<0.48\epsilon\log 2\). Reinstating the kernel preserves the comparison.

On the other hand,
\[
\int_{\delta_*}^{x_c}\frac{V\,dx}{Lxy\gamma}
 \le \log\frac{1-\mathfrak a}{\delta_*-\mathfrak a}
 +\frac b{L(1-\mathfrak a)}
  \left(\log\frac{1-\mathfrak a}{\delta_*-\mathfrak a}
             +\log\frac{L}{h_c}\right)<5.3.
\]

Here we used \(\gamma\ge1-\mathfrak a/x\) and the monotonicity of \(b(5.15+\log(2^{18}/b^2))\) on the interval under consideration. Comparing with the constant \(-c\) in \eqref{eq:4.3} and using \(\epsilon/a=N/V\le X/0.988\) gives
\[
j(\delta_*)\ge-0.51\,\delta_*e^{5.2\epsilon}
      \min(1/\epsilon,5.3)/0.988>-0.12.
\]

Only the values at \(1/5.3,1/2\) need be compared for the maximum. At the inlet \(K_j\ge0.98,\ N\le X/0.998,\ p\le b/0.990\), so comparison with constants in \eqref{eq:4.4} gives
\[
-0.12\le j\le0.44 b,\qquad -c\le l=aj.
\]

One can also bound the kernel in \eqref{eq:4.3} above by one and retain only the negative contribution. Since \(V\epsilon\,d\xi=a\,dx/(S-F_p)\), with \(a\) nonincreasing and \(S\) nondecreasing,
\begin{equation*}
j(x)\ge -c\left(\frac{\delta_*}{0.998 S}+\frac{5.3X}{0.988}\right).
\tag{8.4}\label{eq:8.4}
\end{equation*}

\Needspace{5.3\baselineskip}

\subsection{Rational inequalities at the inlet and in the interior}\label{sec:8.3}

At the inlet take
\[
F_s=F_-+k_1 x-0.10\,t S,\qquad k_1=0.4+1.8t.
\]

Use \(r_a=1/(1+a),\ s_a=1-r_a,\ v_a=ba\) to remove the potentially large factor \(a\). Set \(\eta=L X y-B(1-X)\). By \eqref{eq:B3},
\begin{equation*}
\begin{gathered}
 z-p=SL\eta/V,\qquad \eta\ge0,\qquad N=\eta/\chi_e,\qquad
 r_a v_a= b s_a,\qquad r_a\epsilon V\chi_e=s_a\eta,\\
 Xs_a\le r_a,\quad (1-J)r_a\le s_a,\quad
 s_a Xy\le r_a(1-2x+xX),\quad H=t v_a\le V(1-\epsilon).
 \end{gathered}
\tag{8.5}\label{eq:8.5}
\end{equation*}

The first slope inequality follows from \(a\le S/x\) and the other two from \eqref{eq:B4}. Take \(E_*=(1-5.2\epsilon/256)^{256}\le S(\delta_*)\). Then \(X E_*\le\delta_*\) and \(r_a(E_*-S)\le s_a\delta_*\), the latter by the tangent bound for \(S\).

In the original coordinates of \eqref{eq:4.11} denote the acoustic block by \(M\) and set \(Y_j=Y_*/a\). Define
\[
\begin{aligned}
 B_2&=r_a(M_{22}-M_{12}^2/M_{11}),\\
 P_B&=r_a(P_2-M_{12}P_1/M_{11}),\qquad
 Y_B=Y_{j2}-M_{12}Y_{j1}/M_{11}.
 \end{aligned}
\]

Then
\[
\begin{aligned}
 r_a Q(P_*,P_*)&=r_aP_1^2/M_{11}+P_B^2/B_2,\\
 Q(P_*,Y_j)&=P_1Y_{j1}/M_{11}+P_BY_B/B_2,\\
 a Q(Y_j,Y_j)&=Y_1Y_{j1}/M_{11}+s_aY_B^2/B_2.
 \end{aligned}
\]

In these formulas use \(r_aP_2=r_a(m-s_1)-s_a\beta(1-B)/2\) and \(a p=v_a(P/b)/V\), where \(P/b=(1-t)(1-z_0)+tL S\). In the acoustic block we may increase \(w=(z-p)/m\) to \(\min(w_{\max},1/m_z)\). Indeed, \(V\mu_z\ge1-\mu,\ H\le V\) gives \(m_z\ge\mu>0\) and
\[
(z-p)m_z\le(z-p)+(1-d)p\epsilon(S-F_p)\le m
\]
since \(m=(z-p)+\mu p,\ \mu\ge(1-d)S\).

Set
\[
\begin{aligned}
 \Delta_P^S&=\tfrac12\{tLm+(1-t)(1-z_0)
       [LX+(1-d)(p-L(B+z_0X)/V)]\},\\
 D_j^-&=4(K+D_0/\chi_e)/L-u a Q(Y_j,Y_j),\\
 T_j&=(k_1X-0.10t-\Delta_P^S-D_0)/(L\chi_e)
              +D_c-K/L-uQ(P_*,Y_j)/2.
 \end{aligned}
\]

Here \(\Delta_P^S=(Pm-P(0)m(0))/(2bS)\) and \(D_j^-\) omits \(2Pm/(bLR_s)\ge0\). Thus it suffices to verify
\begin{equation*}
\begin{aligned}
 M_{11},B_2,D_j^-&>0,\\
 (k_1r_a-0.10t s_a)/L&>
 u\{2r_a X_g-(1-B)s_a s_1+r_a Q(P_*,P_*)/2\}
                          +2s_a T_j^2/D_j^-.
 \end{aligned}
\tag{8.6}\label{eq:8.6}
\end{equation*}

The \suppfile{9}{inlet calculation} uses the variables \(b,t,S,X,r_a,v_a\). The first three have the respective ranges of \(b,t\) in this section and \([0,1]\). The remaining three lie in \([0,27/256],[0,1],[0,16]\), the last bound following from \(t v_a\le V\). First intersect the enclosures using \eqref{eq:8.3}--\eqref{eq:8.5}. Check \eqref{eq:8.6} at both endpoints for \(j\) with the corresponding value \(aj\) for \(l\). More precisely, let \(M_*\) bound the expression following the minus sign in \eqref{eq:8.4} from above on the box. Take \(j_-=\max(-0.12,-c/a,-M_*),\ j_+=0.44b\), omitting the third term if no finite upper bound is available. Also enclose \(l_-\) by \(\max(-0.12a,-c,-M_*a)\) and set \(l_+=0.44v_a\). If the lower endpoint of \(r_a\) is zero, let \(L_*\) be a lower bound for \(0.12s_a/r_a\). For \(\min(c,0.12s_a/r_a)\) start with \([\min(c_-,L_*),c_+]\) and tighten according to whether saturation occurs. Here \(c_\pm\) are the rational endpoints enclosing \(c\). When needed we may enlarge the interval for \(l_-\) to \([-c,0]\). For fixed \(a\) the matrix \eqref{eq:4.11} is affine in \(l\), so the two endpoints suffice.

The \suppfile{10}{interior calculation} uses Lemma~\hyperref[result:6.1]{6.1}. On \(\delta_*\le x\le x_r\) we have \(a\le S/x\le128,\ r=J/x\le128,\ \gamma\ge\epsilon/(1-B)\). Start the backward integration at \(x_r\) with the interval in \eqref{eq:8.2}. Take \(F(\delta_*)\) at the upper endpoint of the enclosure of \(k_1\delta_*-0.10tS(\delta_*)\), so the jump in the flux is nonnegative. The terminal requirement is \(F_s(x_r)<0.958\). The \suppfile{11}{parameter table} gives all inputs for both calculations. Use \texttt{-Section inlet} to reproduce them.

\Needspace{5.3\baselineskip}

\subsection{The tail estimate}\label{sec:8.4}

Raise the matching value to \(0.958\). On \(h_c\le h\le h_s\) we have \(1-S\le ya,\ k_b/V<0.00124,\ k_b<0.000005,\ 0.9987<m_z<1.0026,\ 0.248<K<0.251,\ |K_z|<0.13\) and \(1.98y<R_s\le2y\). Write
\[
N_c=Zh(1-3bk_b/2)/2-(1-S)K+D_0 S.
\]

Using \(\sigma=b/V\) and differentiating gives
\[
\begin{aligned}
 |2\sigma((N_c)_z+N_c/V)+Z\sigma^2|
 &\le 3Zb(k_b+h\mu_z)/2 +2a(K+|D_0|)/L\\
 &\quad +2(1-S)(|K_z|+K/V)+2h_c/V<0.005.
 \end{aligned}
\]

We also use
\[
-0.340\epsilon\le c\epsilon-\beta_0 A_H p/V\le0.51\epsilon,\qquad
 0\le 1+\epsilon+(d_s-p)/V\le1.5.
\]

By \eqref{eq:6.2}, \eqref{eq:8.2} and \(|K+D_0 S/R_s|\le0.258\),
\[
-0.705<P_1<0.77,\quad 0.48<P_2<0.5,\qquad
 |Y_{j1}|<0.92,\quad |Y_{j2}|<0.342.
\]

Increase \(w,K_*\) to one in the original acoustic block of \eqref{eq:4.11} alone, retaining the original values elsewhere. This subtracts a positive semidefinite matrix. The resulting block satisfies
\[
M_{11}>0.234,\quad 0<M_{12}<0.119,\quad M_{22}>0.147,
 \quad M_{12}/M_{11}<0.51,\quad M_{22}-M_{12}^2/M_{11}>0.086.
\]

The first bound uses \(m_z(2-m_z)=1-(1-m_z)^2\). For the second first combine the terms as
\[
M_{12}=0.42+bz-(2-0.84-bz-k_b)m_z/4-0.015.
\]

We also have \(1+\epsilon+(d_s-p)/V=\epsilon+(h+\bar H)/V\), where \(\bar H\le B\le b\). Hence
\[
\begin{aligned}
 Q(P_*,P_*)&<\frac{0.77^2}{0.234}+
        \frac{(0.5+0.51\cdot0.705)^2}{0.086}<11.3,\\
 Q(Y_j,Y_j)&<\frac{0.92^2}{0.234}+
        \frac{(0.342+0.51\cdot0.92)^2}{0.086}<11.4.
\end{aligned}
\]

By \eqref{eq:6.5} and \(y/V\le1/L\) we have \(0.498<C_s\le0.5,\ |D_c|<1.41\). Here \(R_0<1.066\) and \(y|(R_0)_z|<0.319\). Moreover \(W a=LR_s\le2h,\ X_g<1.003,\ u<1.002\), so for \(0.958\le F_s\le0.981\) we obtain
\[
L_x<8,\quad WD_y>1.99,\quad
 |WT_y|\le 0.483+2h\{1.41+1.002(0.002\cdot0.260+\sqrt{11.3\cdot11.4}/2)\}<0.53.
\]

Indeed, \(Y_*=aY_j,\ l=aj\) gives
\[
WD_y\ge 4(0.498)-1.002\,(2/512)(0.004)
             \{11.4+2(0.260)^2/0.03\}>1.99.
\]

Since \(2(0.53)^2/1.99<0.30\), it suffices to choose \((F_s)_z=8+0.30/W\). The resulting total increment is at most
\[
8h_s+\frac{0.30\epsilon}{0.994}\{h_s+b\log(h_s/h_c)\}<0.022.
\]

The last inequality uses the monotonicity of \(b\log(512/b^2)\) on this interval and \(\log2<0.694\). Thus \(F_s<0.980\) throughout, as required for the enclosure, and \eqref{eq:8.1} holds strictly. The conclusion follows from \eqref{eq:4.12} and \eqref{eq:5.10}.\qed
\manuscriptsection{\texorpdfstring{Three regimes with \(B\) small relative to \(b\)}{Three regimes with B small relative to b}}{Three small-parameter regimes}\label{sec:9}

\begin{statement}{9.1}{Proposition 9.1}
Under the high-conductivity assumptions of Section~\hyperref[sec:2]{2}, suppose \(0<b<1/2\) and \(t=B/b\) satisfy the bounds in the table. Then \eqref{eq:A7} has no nontrivial solution decaying at both ends at a nonzero imaginary frequency. The only conductivity bounds needed here are \(\epsilon\le1/2,\ \nu>1+g\).

\begin{datatable}{9.1}{Three ranges of \(b\) and the corresponding multiplier parameters.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lccc@{}}
\toprule
\(b\) & Upper bound on \(t\) & \(d\) & \(\beta\) \\
\midrule
\((0,1/4]\) & \(1/16\) & \(3/8\) & \(21/25\) \\
\([1/4,3/8]\) & \(1/32\) & \(1/2\) & \(22/25\) \\
\([3/8,7/16]\) & \(1/64\) & \(3/5\) & \(9/10\) \\
\bottomrule
\end{tabular}
\end{datatable}

\end{statement}

\Needspace{5.3\baselineskip}

\subsection{Thermal weights and matching}\label{sec:9.1}

Let \(\Delta=S-F_p,\ j_1=1-J,\ \eta=S_z=a/L,\ A_0=(1-B)L/2,\ \Theta=J/(J+qx)\). In particular \(H/g=A_H=A_0\eta,\ W=\Delta/\eta\). In \eqref{eq:4.1} choose
\begin{equation*}
\begin{gathered}
 \alpha=s_p=0,\quad \mu=d+(1-d)S,\quad k_\mu=1-\mu,\quad
 m_0=m=z-k_\mu p,\quad n_B=V\mu,\quad w=U/(Vm),\\
 \Lambda^2=2gb,\quad u=g^2/\Lambda^2=t/(1-B),\quad
 c_0=d(1-t)z_0(1-z_0)/2,\quad c_1=Z^2/2-c_0,\\
 C_s=c_0+c_1 S,\qquad F_s=c_0+c_1\{S/2+(x+F_p)/4\},\\
 C=\Lambda^2 C_s,\quad f=\Lambda^2 F_s,\quad
 C_D=C_s-Pm/(2b),\quad X_g=X/g=zm+(2b C_D+Ul)/V,\quad l=\ell/g.
 \end{gathered}
\tag{9.1}\label{eq:9.1}
\end{equation*}

At both ends \(f=C=gPm\). Since \((F_p)_x=2z/(1-B)\),
\begin{equation*}
f_1=(F_s)_z=c_1\left\{\frac\eta2+\frac{1+2z/(1-B)}{4L}\right\},\qquad
 \frac{F_s-C_s}{W}+(C_s)_z=c_1\eta(3-\Theta)/4.
\tag{9.2}\label{eq:9.2}
\end{equation*}

Write \(s_m=m_z=1-k_\mu(p+H)/V+p\mu_z\). By \(a\ge j_1,\ V\ge Ly\) we have \(V\mu_z\ge k_\mu\), and \(H/V\le1\) implies \(s_m\ge\mu\). Using \((z-p)\eta=\epsilon\Delta,\ \epsilon\le1/2,\ \Delta\le S\) yields
\begin{equation*}
0\le w\le1,\qquad w s_m\le
 \frac{z-p+(1-d)p\Delta/2}{m}\le1.
\tag{9.3}\label{eq:9.3}
\end{equation*}

Set \(z_m=z_0+L/2\). On the left, where \(z<z_m\), set \(c_R=0\) and use \eqref{eq:4.3} with \(c=k=d_s=0,\ \beta_0=\beta,\ l(z_m)=0\). Then
\begin{equation*}
0\le l\le 2\beta b Z(1-B)\eta.
\tag{9.4}\label{eq:9.4}
\end{equation*}

Indeed, \(z\ge b/2\). By the estimates in \eqref{eq:4.4}--\eqref{eq:4.6} the leading coefficient in the rightward integral for \(\ell/H\) is at least \(h\ge L/2\). Moreover \(V\ge1/2,\ P\le bZ\). Thus \(\ell/H\le4\beta bZ/L\), which gives \eqref{eq:9.4}.

On the right, where \(z>z_m\), set \(\ell=0,\ c_R=-\omega/h,\ \omega=1/40+b/2\). Since \(T=Lx-BJ\ge(D-B)/2>0\), the remaining term in \eqref{eq:4.2} satisfies \(hD_\ell=\beta Hp/T\). Write \(\Psi=\Lambda\psi,\ Y=\Lambda y_0,\ L_y=\beta A_0p/T\). The exact loss on eliminating \(R\) is
\begin{equation*}
\frac1{2\omega}
 \left|\omega(A_r+B_r-\sqrt u A_H\Psi)+\sqrt u\,\eta L_y Y\right|^2.
\tag{9.5}\label{eq:9.5}
\end{equation*}

At \(z_m\) the flux increases by \(\omega|R|^2/(2h)\). It still vanishes at both ends by the argument following \eqref{eq:4.8}.

\Needspace{5.3\baselineskip}

\subsection{Pointwise positivity}\label{sec:9.2}

First take
\[
M_0=\begin{pmatrix}
 s_m/2 &(\beta-s_m)/2\\
 *&\beta+(V\mu_z-\mu)/2
 \end{pmatrix}
 -\frac w4\binom{s_m}{-\beta-k_\mu}(s_m,-\beta-k_\mu).
\]

Use the normalization of \eqref{eq:4.11} for the four-dimensional form, writing the two cross columns as \(\sqrt u\,P_*/2,\ \sqrt u\,\eta Y_*/2\).

\Needspace{4.6\baselineskip}

\subsubsection{The left interval}\label{sec:9.2.1}

Take \(M=M_0,\ I=l/(b\eta)\). By \(U\eta=e\Delta\) and \eqref{eq:4.10},
\begin{equation*}
\begin{aligned}
 X_g&=zm+2b C_D/V+b\epsilon\Delta I,\\
 P_1&=2b C_D/V^2+(z-p)s_m+
          b\eta\{(2c_1-tLm-\beta(p/b)A_0)/V+(1+\epsilon-p/V)I\},\\
 P_2&=m-\beta A_0\eta,\\
 Y_1&=b\{2 C_D/(V\Delta)+(1+\epsilon)I\},\qquad
 Y_2=bI+(\beta-\mu)A_0.
 \end{aligned}
\tag{9.6}\label{eq:9.6}
\end{equation*}

The matrix is affine in \(I\). It suffices to test \(I=0\) and the upper endpoint in \eqref{eq:9.4}, which may be rounded upward.

\Needspace{4.6\baselineskip}

\subsubsection{The right interval}\label{sec:9.2.2}

Take \(M=M_0-\omega{\bf1}{\bf1}^{\top}/2,\ {\bf1}=(1,1)^\top\). Here \(l\) vanishes identically and direct differentiation gives \((X_g)_z-m=(z-p)s_m+(2bc_1\eta-Hm)/V+2b C_D/V^2\). By \eqref{eq:9.5},
\begin{equation*}
\begin{aligned}
 D_*&=C_D/y=ZL/2+j_1\{(1-d)Zp/2+tLm/2-c_1\},\\
 X_g&=zm+2b C_D/V,\\
 P_1&=2(b/V)\{(1-b/V)D_*/L+c_1\eta\}-(H/V)m+(z-p)s_m+\omega A_H,\\
 P_2&=m+(\omega-\beta)A_H,\quad
 Y_1=2b D_*/\{V(J+qx)\}-L_y,\qquad Y_2=(\beta-\mu)A_0-L_y.
 \end{aligned}
\tag{9.7}\label{eq:9.7}
\end{equation*}

\Needspace{4.6\baselineskip}

\subsubsection{A common criterion}\label{sec:9.2.3}

Let \(Q(v,w)=v^\top M^{-1}w\). On the left set \(L_y,\omega A_H^2\) to zero in the following expressions, retaining the positive denominator \(\omega\). Completing squares as in \eqref{eq:4.12} gives the sufficient conditions
\begin{equation*}
\begin{aligned}
 M&>0,\quad D_y=2C_s/\Delta-u\eta\{L_y^2/\omega+Q(Y_*,Y_*)/2\}>0,\\
 D_{xy}&=c_1(3-\Theta)/4+u\{A_H L_y-Q(P_*,Y_*)/2\},\\
 f_1&>u\{2X_g+\omega A_H^2+Q(P_*,P_*)/2\}+\eta D_{xy}^2/D_y.
 \end{aligned}
\tag{9.8}\label{eq:9.8}
\end{equation*}

\Needspace{5.3\baselineskip}

\subsection{Coverage by rational intervals}\label{sec:9.3}

The nine integers in each row of the \suppfile{12}{parameter table} give, in order, the numerator and denominator of the upper limit on \(t\), the two endpoint numerators and common denominator for \(b\), and \(1000d,1000\beta,25,500\). The last two entries specify \(1000\omega=25+500b\). The closed intervals for \(b,t\) may contain zero. Positivity is used only in the physical interior. Both calculations test the leading entry and the determinant of \(M\) before the two scalar inequalities in \eqref{eq:9.8}. Increasing \(w\) subtracts another positive semidefinite term from \(M\).

The four additional coordinates in the \suppfile{13}{left interval calculation} are \(S,X_*=x/S,r_0=(1+\eta)^{-1},r_1=(1+b\eta)^{-1}\), all in \([0,1]\). Set \(s_i=1-r_i,\ k_*=r_0/r_1=r_0+bs_0,\ v=L X_*y-B(1-X_*),\ \chi_0=\Delta/S=1-X_*+qX_*y\). We use
\[
\begin{aligned}
 (m-m_-)/S&=L X_*+(1-d)\{p-L(B+z_0 X_*)/V\},\qquad m_-=dz_0,\\
 C_D/S&=c_1-\{tLm+(1-t)(1-z_0)(m-m_-)/S\}/2,\\
 z-p&=SLv/V,\qquad \epsilon=\eta Lv/(V\chi_0),\qquad
 H/V=tL s_1/(V r_1).
 \end{aligned}
\]

Concavity gives \(LX_*s_0\le r_0,\ Ly s_0\ge(1-S)r_0\), and \eqref{eq:B1} gives \(H/V+\epsilon\le1\). Choose \(w_*\) as the minimum of the box bound \(\min(1,\sup(z-p)/\inf m)\) and the two bounds from \eqref{eq:9.3} divided by \(s_m\). If a denominator interval contains zero, omit that refinement. We still have \(w_*\ge w\). For \(M_{22}\) the calculation uses only the minimum \(\widetilde w\) of the box bound and \(1/s_m\). Thus \(M_{11},M_{12}\) use \(w_*s_m\), while in \(M_{22}\) we may also subtract \((\widetilde w-w_*)(\beta+k_\mu)^2/4\ge0\).

The calculation proceeds in the following order,
\[
\begin{gathered}
 A_1=r_1 M_{11},\quad B_1=r_1 M_{12},\quad
 A_2=r_0M_{22}-k_*B_1^2/A_1,\qquad
 P_A=r_1P_1,\quad P_B=r_0P_2-k_* B_1P_A/A_1,\\
 Y_B=Y_2-B_1Y_1/A_1,\qquad
 r_0 Q(P_*,P_*)=k_*P_A^2/A_1+P_B^2/A_2,\\
 Q(P_*,Y_*)=P_A Y_1/A_1+P_B Y_B/A_2,\qquad
 \eta Q(Y_*,Y_*)=b s_1(Y_1/b)^2/A_1+s_0Y_B^2/A_2.
 \end{gathered}
\]

Multiply both sides of the last inequality of \eqref{eq:9.8} by \(r_0\) before testing. The program variable \texttt{Y1} denotes \(Y_1/b\) above.

The \suppfile{14}{right interval calculation} uses \(x\in[1/2,1],\ j_1\in[0,1],\ \epsilon\in[0,1/2],\ b/V\in[0,1]\). We impose
\[
\begin{gathered}
 a=\epsilon V(J+qx)/T,\\
  j_1\le a\le1+(1-2x)J/x,\qquad
 s_m=1-k_\mu H/V+(1-d)p\{a-j_1(1-b/V)\}/L.
\end{gathered}
\]

These bounds follow from \eqref{eq:B4} and \(r_x\le0\). Both calculations use only lower bounds for the nonnegative ratios \(C_s/\Delta\) or \(c_0/S\). After downward rounding these bounds may be capped at 32. The full table verifies \eqref{eq:9.8}. Identity \eqref{eq:4.2} and the nonnegative jump at the junction prove Proposition~\hyperref[result:9.1]{9.1}.\qed

\Needspace{5.3\baselineskip}

\subsection{A stronger thermal weight on the right}\label{sec:9.4}

\begin{statement}{9.2}{Proposition 9.2}
Under the conductivity assumptions of Proposition~\hyperref[result:9.1]{9.1}, \eqref{eq:A7} also has no nontrivial solution decaying at both ends at any nonzero imaginary frequency in the region
\[
1/512\le b\le1/128,\qquad 1/16\le t\le1/8,\qquad 0<\epsilon\le1/16.
\]

\end{statement}

\proofstart{Proof}
Take \(d=3/8,\ \beta=0.905,\ \omega=0.014+b/2\). On both intervals replace the thermal weight in \eqref{eq:9.1} by
\[
F_s=c_0+c_1\{(1-\zeta)S+\zeta(x+F_p)/2\},\qquad \zeta=0.85.
\]

The only changes in \eqref{eq:9.8} are
\[
f_1=c_1\{(1-\zeta)\eta+\zeta(1+2z/(1-B))/(2L)\},\qquad
 \frac{(F_s-C_s)/W+(C_s)_z}{\eta}
   =c_1\{1-\zeta+\zeta(1-\Theta)/2\}.
\]

The second expression replaces \(c_1(3-\Theta)/4\).

For an additional restriction on \(X_*\) set \(\delta_*=1/128,\ \mathfrak a=B/L\). Then \(\mathfrak a\le1/1008,\ b/L\le1/126\). Repeating the logarithmic derivative estimate preceding \eqref{eq:8.3} gives
\[
S(\delta_*)\ge
 \exp\left\{-\epsilon(1+2b/L)\log\frac{1-\mathfrak a}{\delta_*-\mathfrak a}\right\}
 >7/10.
\]

Indeed, the argument of the logarithm is below 148 and the logarithm below \(51/10\). The absolute value of the exponent is therefore less than \(1/3\), and \(\exp(1/3)<10/7\). The exponential series gives these bounds by truncation at degree twelve for the lower bound and a geometric tail after degree three for the upper bound. Thus for \(x\ge\delta_*\) we have \(S\ge7/10\), while for \(x\le\delta_*\) concavity gives \(X_*\le\delta_*/S(\delta_*)<1/80\).

With \(v,\chi_0\) from Section~\hyperref[sec:9.3]{9.3} we have \(v+B\chi_0=qX_*y\). By \(H/V+\epsilon\le1,\ 2\epsilon\le1\) and \eqref{eq:B4},
\[
\begin{aligned}
 r_1&\ge tL/(V+tL),\quad r_0\ge BL/(V+BL),\\
 r_0&\ge\max\{2Lv/(V\chi_0+2Lv),\ LqX_* y/(V\chi_0+LqX_*y)\},\\
 s_0L X_* y&\le r_0(1-2x+xX_*).
 \end{aligned}
\]

Intersect the enclosures of the two ratios using the inverse formulas \(r_0=br_1/(1-r_1+br_1)\) and \(r_1=r_0/(r_0+b(1-r_0))\). These constraints are necessary for every actual profile.

The first nine integers in each row of the \suppfile{15}{supplementary table} have the previous meanings. The last is \(1000\zeta\). The \suppfile{16}{left interval calculation} uses the two boxes just obtained, imposing \(X_*\le1/80\) and \(S\ge7/10\), respectively. Both tests cover \(1/16\le t\le1/8,\ \epsilon\le1/16\). The \suppfile{17}{right interval calculation} covers the larger range \(0\le t\le1/8,\ 0\le\epsilon\le1/2\). Equations \eqref{eq:9.4}--\eqref{eq:9.8} establish positivity and matching without any change of \(F_s\) at the junction.\qed
\manuscriptsection{\texorpdfstring{Downstream specific volume near \(1/2\) and small \(t\)}{Downstream specific volume near 1/2 and small t}}{Downstream volume near one half}\label{sec:10}

We verify \eqref{eq:4.12} in the notation of Section~\hyperref[sec:4]{4}. Every terminating decimal denotes a rational number.

\begin{statement}{10.1}{Proposition 10.1}
Assume \(0<\epsilon\le1/2,\ \nu>1+g\). At a nonzero imaginary frequency, \eqref{eq:A7} has no nontrivial solution decaying at both ends in either of the following regions,
\[
7/16\le b<1/2,\quad 0<t\le1/8,\qquad\text{or}\qquad
 31/64\le b<1/2,\quad 1/8\le t\le1/4.
\]

\end{statement}

\Needspace{5.3\baselineskip}

\subsection{Scales determined by the profile}\label{sec:10.1}

Write
\[
s=B/L,\quad N=1-B,\quad q=L/N,\quad A_0=N/2,\quad
 \chi=J+qx,\quad R_s=y\chi,\quad \vartheta=J/\chi.
\]

Here \(s\) denotes only a ratio of lengths. Equations \eqref{eq:B1}--\eqref{eq:B4} and convexity of the secant give
\begin{equation*}
\begin{gathered}
 D=L(1-s),\quad T=L(x-sJ),\quad H=Ba,\qquad
 \epsilon=\frac{aT}{V\chi},\\
 xJ_+\le J\le J_+,\qquad
 1-J\le a,\qquad xa\le x+(1-2x)J,\qquad
 2\bar H-n\le H\le\bar H+h.
 \end{gathered}
\tag{10.1}\label{eq:10.1}
\end{equation*}

The lower bound in the last line uses \(hT_z\le\rho_*-T,\ H=\bar H+h(1-T_z)\). In the first region \(D\le1/8\), so for \(s\le1/8\) we have \(L\le1/7<5/32\). For \(s\ge1/8\) we have \(L=D+bt\le3/16<1/5\). In the second region \(D\le1/32,\ B\ge31/512\), hence \(s\ge31/47>1/2,\ L\le5/32<1/6\). Both regions satisfy \(2z\ge b\).

\Needspace{5.3\baselineskip}

\subsection{Weights and thermal terms}\label{sec:10.2}

Take \(k=0,\ \beta=\beta_0,\ d_s=(z-b)_+\) and the bounded solution of \eqref{eq:4.3} on the line. Set
\[
A=(1-t)V_0,\quad V_0=1-z_0,\quad
 c_0=dAz_0/2,\quad c_1=Z^2/2-c_0,\quad
 \mu=d+(1-d-f_0)S.
\]

In the following table \(f_0\) is a correction to \(\mu\). The coefficient of \(|\psi|^2\) in the flux is still determined by \(F_s\).
\[
\begin{array}{c|ccccc}
 &d&\beta&w_0& c& f_0\\\hline
 s\le1/8&0.75&0.98&0.24&0&0\\
 s\ge1/8&0.70&1&0.25&(1+\rho_*/L)/4&
 0.095 J_+\min\{5/2,(h/\rho_*-1/2)_+\}
 \end{array}
\]

Both choices satisfy \(0<d\le\mu\le1\). Take
\[
C_s=c_0+c_1 S,\qquad
 F_s=c_0+c_1\{S/2+(x+F_p)/4\}.
\]

Put \(\bar P=P/b=A+tLS,\ \Delta=LS/\chi=N(1-\vartheta)+h\vartheta\). Then
\begin{equation*}
\begin{aligned}
 D_1={}&L\{Z\vartheta+tN(1-\vartheta)(1-J)\}\\
 &+(1-d)(1-J)\{\Delta(t p+AB/V)+Az_0N(1-\vartheta)/V\},\\
 2C_D={}&R_sD_1+f_0\bar PpS,\qquad
 F_s-C_s=-c_1R_s(1+\vartheta)/4,\\
 L(F_s)_z={}&c_1\{a/2+(1+2z/N)/4\}.
\end{aligned}
\tag{10.2}\label{eq:10.2}
\end{equation*}

To derive the first formula, use \(Z^2-Az_0=L(Z+t z_0)\) to obtain \(Z^2 S+A z_0(1-S)-\bar Pz=L\{Z(S-x)+t Lx(1-S)\}\). Substituting \(p-z_0=L(BS+z_0 x)/V\) into the remaining term \((1-d)(1-S)(\bar Pp-A z_0)\) gives \eqref{eq:10.2}.

\Needspace{5.3\baselineskip}

\subsection{A positivity criterion for both calculations}\label{sec:10.3}

In this section \(m_0\) denotes a scale factor only. The first acoustic weight in \eqref{eq:4.1} is always \(m\). Choose two positive numbers \(m_0,v_0\) and set \(M_0=Lm_0,\ j_M=M_0l/a\). Write \(M_{\rm ac}\) for the two-by-two acoustic block of \eqref{eq:4.11} and take \(K\ge K_s,\ k_d=w_0 K\). In the original acoustic coordinates put
\[
\widehat M=v_0 M_{\rm ac},\qquad
 \Pi=L v_0P_*,\quad \mathcal Y=M_0Y_*/a,\qquad
 \widehat Q(X,Y)=X^\top\widehat M^{-1}Y.
\]

The calculation transforms the matrix and both columns together as in \eqref{eq:4.13}. Before this change of coordinates the entries expand as follows.
\begin{equation*}
\begin{aligned}
 \mathcal Y_1&=b m_0D_1/V+m_0 f_0 p^2 S/R_s+(1+\epsilon-K)j_M,\\
 \mathcal Y_2&=(1-K)j_M+(\beta-\mu)A_0 M_0,\\
 \Pi_1&=L v_0\{2b C_D/V^2+U m_z/V-c(1-\epsilon)\}\\
  &\quad+v_0a\{(2bc_1-L B m-L\beta A_0p)/V+L k_d A_0\}\\
  &\quad+(v_0a/m_0)\{(V-p+d_s)/V+\epsilon\}j_M,\\
 \Pi_2&=L v_0\{m-c-(\beta-k_d)a A_0\}.
\end{aligned}
\tag{10.3}\label{eq:10.3}
\end{equation*}

Here \(m=z-(1-\mu)p\), so \(2b(C_D)_z=2bc_1a/L-Hm-Pm_z\). This cancellation puts a factor \(U\) in the coefficient of \(m_z\) in \(\Pi_1\).

Multiplying \(D_y,T_y,(F_s)_z-L_x\) by \(W,M_0/a,L v_0\), respectively, gives
\begin{equation*}
\begin{aligned}
 \mathcal D={}&4 C_s-\frac{sa R_s}{bN m_0^2}
       \{v_0\widehat Q(\mathcal Y,\mathcal Y)+2Kj_M^2/w_0\},\\
 \mathcal T={}&m_0 c_1(3-\vartheta)/4+
       \frac{s}{bN}\{L K A_Hj_M-\widehat Q(\Pi,\mathcal Y)/2\},\\
 \mathcal P={}&L v_0(F_s)_z-
 \frac{s}{bN}\{L^2v_0(2X_g-2A_Hc+k_d A_H^2)+\widehat Q(\Pi,\Pi)/2\}.
\end{aligned}
\tag{10.4}\label{eq:10.4}
\end{equation*}

Thus \eqref{eq:4.12} is equivalent to
\begin{equation*}
\widehat M>0,\qquad \mathcal D>0,\qquad
 \mathcal P-\frac{2v_0aR_s}{m_0^2\mathcal D}\mathcal T^2>0.
\tag{10.5}\label{eq:10.5}
\end{equation*}

With all other coefficients fixed, the first-order dependence in \eqref{eq:4.11} on \(l,\epsilon l\) is affine, and the only quadratic term is \(-uK l^2/(2w_0)\) in the last diagonal entry. We may therefore enclose \(j_M,\epsilon j_M\) by a rectangle and test its four corners. If their ratio is retained, just the two endpoints suffice. Only matrix concavity of \eqref{eq:4.11} is used. No concavity property of the rational expressions in \eqref{eq:10.5} is needed.

\Needspace{8\baselineskip}

\subsection{Compactification and bounds on the entries}\label{sec:10.4}

\Needspace{4.6\baselineskip}

\subsubsection{\texorpdfstring{The case \(0<s\le1/8\)}{The case 0<s≤1/8}}\label{sec:10.4.1}

The \suppfile{18}{first calculation} takes \(m_0=1,\ v_0=1/(1+a)\) and subdivides in \(L,s,x,J,v_0\). Write
\[
\tau=x-sJ,\quad A_p=sa,\quad X_1=x+(1-2x)J.
\]

By \eqref{eq:10.1},
\[
\begin{gathered}
 \max\left\{\frac{x}{x+X_1},\frac{s}{2s+(1-2x)_+}\right\}
 \le v_0\le\frac1{2-J},\\
 s(1-J)\le A_p\le s+(1-2x)_+,\quad
 (1-J)\tau\le a\tau\le X_1-A_pJ.
\end{gathered}
\]

Here \(sJ\le x\). With \(d_s=L(x-s)_+\) take \(K=d_s/(d_s+H)\), using the interval upper endpoint when necessary. After multiplication by \(v_0\) compute the acoustic loss from \(v_0 U m_z^2=y(\tau+a\tau)(L v_0 m_z)^2\). Since \(c=0\), equations \eqref{eq:4.3}, \eqref{eq:4.6} and \eqref{eq:4.7} give
\[
0\le j_M\le\frac{\beta A_0 Z}{1-s},\qquad
 0\le\epsilon j_M\le L\beta A_0 Z/b.
\]

On each interval take the smaller of the second upper bound and the first multiplied by an upper bound for \(\epsilon\). This verifies \eqref{eq:10.5} at the four corners.

\Needspace{4.6\baselineskip}

\subsubsection{\texorpdfstring{The case \(1/8\le s<1\)}{The case 1/8≤ s<1}}\label{sec:10.4.2}

The \suppfile{19}{second calculation} takes \(v_0=1,\ m_0=\max(y,\rho_*/L)\). Put
\[
v=h/M_0,\quad r=\rho_*/M_0,\quad u=D/M_0,\quad
 j=\bar H/M_0,\quad w=H/M_0,\quad \tau=T/M_0.
\]

The following four pieces cover \(\max(r,v)=1\).
\[
\begin{array}{c|c|c|c}
 &r&v&f_0/(0.095 J_+)\\\hline
 1&1&[0,1/2]&0\\
 2&1&[1/2,1]&v/r-1/2\\
 3&[1/3,1]&1&v/r-1/2\\
 4&[0,1/3]&1&5/2
\end{array}
\]

The variable \texttt{i} in the code denotes the entry in the two middle columns that is free to vary. The piecewise function is continuous, so its derivative need only be checked on the open pieces. Denote the nonnegative difference by \(e_m=r-u=n/M_0\). From \eqref{eq:10.1} we have
\[
\begin{gathered}
 0\le u\le r,\quad s=1-m_0u,\quad J_+=(1-m_0r)/s,\quad
 0\le\tau=u-v+j\le xr,\\
 e_m\le j\le e_m+sv,\qquad 2j-e_m\le w\le j+v,\quad
 J=1-m_0 j/s,\quad a=m_0w/s.
\end{gathered}
\]

Thus we may use \(0\le j\le2,\ 0\le w\le3\) as enclosures. Set \(\chi_+=J_++q\). The equation for \(n\) at the right end and \eqref{eq:10.1} give
\[
\epsilon=\frac{Lm_0^2 e_mr}{sb\chi_+},\qquad
 w\tau=e_mr\,\frac Vb\,\frac{\chi}{\chi_+},\qquad
 x\le\chi/\chi_+\le1.
\]

The first formula also follows from \(B\chi_+=gZ-n\). For \(m_0\le1/2\) we have \(s\chi_+\ge1/2\) and \(b\ge2/5,\ L\le1/5\). For \(m_0\ge1/2\) we have \(\epsilon\le1/2\le m_0\). In both cases \(\epsilon/m_0\le1\). Set \(\omega_s=(u-v)_+\) and take \(K\) to be an upper bound for \(\omega_s/(\omega_s+w)\). By \eqref{eq:4.5}--\eqref{eq:4.7},
\[
-M_0 cA_0/z\le j_M\le \beta A_0\min\left\{
 Z,\ \frac{Z}{w+\omega_s+m_0 e_mr/(s\chi_+)},\
 b+M_0\sqrt{\tau/r},\ \frac b w\right\}.
\]

Omit any upper bound whose denominator has lower bound zero. To compute \(m_0 f_0p^2 S/R_s\) in \eqref{eq:10.3} use \(J_+S/\chi\le(1+yJ_+)\vartheta\). The first piece has zero correction and requires no division by \(v\). Write the acoustic loss using \(U m_z^2=v\tau(M_0m_z)^2\). These tests remain valid without a uniform positive lower bound on \(L\) or \(m_0\).

\Needspace{5.3\baselineskip}

\subsection{Details of the scaling and coverage}\label{sec:10.5}

In the first calculation \(a\tau\le X_1-A_pJ\le 1\) because \(X_1=(1-J)x+J(1-x)\). Equation \eqref{eq:4.6} and \(\rho_*\ge D=L(1-s)\) give the upper bound for \(j_M\). Replacing the denominator in \eqref{eq:4.7} by \(\epsilon b\) gives the upper bound for \(\epsilon j_M\). For the off-diagonal entry and the second diagonal entry of \(\widehat M\) use
\[
v_0 U/(Lv_0)^2=y(\tau+a\tau),\qquad
 (V-p)/L=2y-1+s+Ly\tau/V.
\]

In the second calculation \(j\le e_m+sv\) follows from \(J\ge xJ_+\), and \(J_+S/\chi\le(1+yJ_+)\vartheta\) from \(J_+x\le J\). Since \(\rho_*\le L\), we have \(0<m_0\le1\). The function \(\mu\) is continuous across the four pieces, with derivative given by
\[
M_0\mu_z=m_0(1-d-f_0)a+
 \begin{cases}
   0.095 J_+S/r,&\text{segments 2 and 3},\\
   0,&\text{segments 1 and 4}.
 \end{cases}
\]

Thus \(M_0m_z=M_0(1-(1-\mu)p_z)+p M_0\mu_z\). Also \(d_s/M_0=(u-v)_+\) and \((V-p)/M_0=2v-u+M_0 v\tau/V\). Using \(\epsilon b/M_0=m_0 e_mr/(s\chi_+)\) in \eqref{eq:4.7} gives the second upper bound for \(j_M\). The other bounds follow from \eqref{eq:4.5} and \eqref{eq:4.6}. Both calculations use only an upper bound for the reciprocal of the first pivot in \eqref{eq:4.13}, which amounts to decreasing that pivot. Quotients used as positive lower bounds may be rounded down and capped at \(4096\).

The first two integers in the \suppfile{20}{input table} bound the bisection depth and the number of bisections in millions. In the first row the next four integers specify \(L_{\max}=5/32,\ t_{\max}=1/8,\ s_{\max}=1/8\) and the final three give \(1000(d,\beta,w_0)\). In the other rows entries three and four specify the first and last pieces and entries five through seven give the reciprocals of \(L_{\max},t_{\max},s_{\min}\). The first region uses \((1/5,1/8,1/8)\) and the second uses \((1/6,1/4,1/2)\). The final seven entries are \(1000(d,0.095,\beta,w_0,1/4,1/4,1/2)\). The two values \(1/4\) specify \(c=(1+\rho_*/L)/4\). The final value \(1/2\) is the mixing coefficient in \(F_s\) for \(S\) and \((x+F_p)/2\). To impose \(t\le t_{\max}\) use
\[
L\{2s+t_{\max}(1-s)\}\le t_{\max},\qquad
 Ls\le 1/8.
\]

The second bound holds since \(B=bt\le1/8\).

The complete table verifies \eqref{eq:10.5}. Along any fixed profile the formulas change only at the junctions of the piecewise weights. The flux remains continuous. Equation \eqref{eq:4.12} and vanishing of the flux at both ends prove the proposition.\qed
\manuscriptsection{Parameter coverage and finite verification}{Parameter coverage}\label{sec:11}

\begin{statement}{11.1}{Proposition 11.1}
In the region
\[
0<g<2,\qquad \nu>\max(2,1+2g),\qquad Z>1/2
\]
there is no nontrivial solution of \eqref{eq:A7} decaying at both ends for any \(\lambda\in i\mathbb R\setminus\{0\}\).

\end{statement}

\proofstart{Proof}
Section~\hyperref[sec:2]{2} encloses the entire profile. Section~\hyperref[sec:4]{4} reduces the spectral problem on each profile to a matrix inequality. Section~\hyperref[sec:5]{5} permits us to stop the verification at a finite cutoff, and Section~\hyperref[sec:6]{6} constructs multipliers on the resulting finite interval. Sections~\hyperref[sec:7]{7}--\hyperref[sec:10]{10} treat several limiting regimes separately. We prove that a common finite test covers the remaining region and give the discrete steps needed to reproduce it.

\Needspace{5.3\baselineskip}

\subsection{Regions and interfaces}\label{sec:11.1}

Put \(b=1-Z,\ B=g/(2+g),\ t=B/b,\ \epsilon=1/\nu\). From \(z_0>0\) and the hypotheses,
\begin{equation*}
0<b<1/2,\quad 0<t<1,\quad 0<\epsilon<1/2,\qquad
               \epsilon(1+3B)<1-B.
\tag{11.1}\label{eq:11.1}
\end{equation*}

Intersect each row of the following table with \eqref{eq:11.1}. Adjacent rows may check a common boundary twice. When a closed enclosure includes zero or one, only points in the open physical region need correspond to actual profiles.

\begin{datatable}{11.1}{Cover of the \((b,t)\) plane and assignment of the conductivity intervals.}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lll@{}}
\toprule
\(b\) & \(t\) & Ranges of \(\epsilon\) and tests \\
\midrule
\([0,1/512]\) & \([1/16,1]\) & Proposition~\hyperref[result:8.1]{8.1} \\
\([1/512,1/128]\) & \([1/16,1/8]\) & Proposition~\hyperref[result:9.2]{9.2} up to \(1/16\), then border \\
\([1/512,1/128]\) & \([1/8,1]\) & ratio4, ratio3 \\
\([1/128,1/16]\) & \([1/16,1]\) & ratio2, ratio1 \\
\([1/16,1/4]\) & \([1/16,1]\) & ratio0 \\
\([1/4,3/8]\) & \([1/32,1]\) & band (a) and mid \\
\([3/8,7/16]\) & \([1/64,1/8]\) & band (b) \\
\([3/8,7/16]\) & \([1/8,1]\) & band (c, d) up to \(1/32\), then regular (a, b) \\
\([7/16,1/2]\) & \([1/8,1]\) & regular from \(1/512\) upward \\
\([7/16,31/64]\) & \([1/8,1]\) & narrow (a) up to \(1/512\) \\
\([31/64,1/2]\) & \([1/4,1]\) & narrow (b) on \([1/8192,1/512]\), Section~\hyperref[sec:11.2]{11.2} below it \\
\bottomrule
\end{tabular}
\end{datatable}

The names refer to the corresponding input files in the \suppfile{21}{checks directory}. The three lower limits on \(t\), namely \(1/16,1/32,1/64\), meet Proposition~\hyperref[result:9.1]{9.1} in the respective ranges \(b\le1/4,\ 1/4\le b\le3/8,\ 3/8\le b\le7/16\). For \(7/16\le b<1/2,\ t\le1/8\) and for \(31/64\le b<1/2,\ 1/8\le t\le1/4\) use Proposition~\hyperref[result:10.1]{10.1}.

In the tables using the original coordinates we may assign \(\rho_*=D+n\le B/1024\) to Proposition~\hyperref[result:7.1]{7.1}. In this case \(t\ge1/8\), since the rows with \(t<1/8\) satisfy \(b\le7/16\) and thus \(D\ge1/8>B/1024\). Elsewhere use
\[
n=\frac{\sqrt{(D+\epsilon b)^2+4\epsilon b gZ}-(D+\epsilon b)}{2}
   =\frac{\epsilon b gZ}{\rho_*+\epsilon b},\qquad
 \rho_*\ge\max(D,B/1024).
\]

If the two enclosures for the same \(n\) are disjoint, the box contains no parameters to check. Together with the last inequality of \eqref{eq:11.1} this accounts for every parameter exclusion in the original coordinates.

\Needspace{5.3\baselineskip}

\subsection{Two simultaneous small parameters}\label{sec:11.2}

Consider
\[
31/64\le b<1/2,\quad t\ge1/4,\quad
 0<\epsilon\le1/8192,\qquad \rho_*>B/1024.
\]

Here \(D/B\le8/31\), and \(n^2\le\epsilon b gZ\) gives
\[
n/B\le\sqrt{2\epsilon Z/(t(1-B))}\le1/\sqrt{992}.
\]

We may thus take
\[
v=\rho_*/B\in[1/1024,1/2],\qquad u=D/\rho_*\in[0,1].
\]

The variables \(u,v\) in this subsection are used only for the parameter transformation. Since \(D=1-2b,\ B=bt,\ n\rho_*=\epsilon b(gZ-n)\),
\begin{equation*}
b=\frac1{2+tvu},\qquad B=\frac1{2/t+vu},\qquad
 \epsilon=\frac{tv^2(1-u)}{2Z/(1-B)-v(1-u)}.
\tag{11.2}\label{eq:11.2}
\end{equation*}

The last denominator is at least \(1-1/2>0\). From \(b\ge31/64,\ Z\le33/64,\ 1-B\ge1/2\) we obtain the necessary conditions
\[
1-\frac{33/16}{8192\, t v^2}\le u\le\frac{2}{31\,t v}.
\]

First intersect the range of \(u\) with these bounds. Then intersect the results of \eqref{eq:11.2} with the original ranges of \(b,\epsilon\). Split the region into three parts.

\begin{datatable}{11.2}{Input tables and weights in the transformed coordinates.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
\(v\) & \(t\) & Input table & \(w_0\) & \((\eta,r_1,r_2)\) \\
\midrule
\([1/1024,1/16]\) & \([1/4,7/8]\) & \suppfile{22}{outlet} & 0.43 & \((0.067,1/2,3)\) \\
\([1/1024,1/16]\) & \([7/8,1]\) & \suppfile{23}{fast} & 0.43 & \((0.067,1/2,3)\) \\
\([1/16,1/2]\) & \([1/4,1]\) & \suppfile{24}{transition} & 0.25 & \((0.20,3/4,5/4)\) \\
\bottomrule
\end{tabular}
\end{datatable}

All three use \(k=0,\ \beta_0=1,\ d_s=(z-b)_+\). The value of \(c\) is the penultimate integer in the corresponding input divided by 1000. For the endpoint values of \(J,\gamma\) we can also use
\[
\mathfrak a=(1+vu)^{-1},\qquad n/B=v(1-u),\qquad
 2+vu-e_-/B\le H_-/B\le2+vu.
\]

The last two bounds follow from the quadratic at the left end and \(1-2z_0\ge gz_0\). In the quadratic root bounds of Section~\hyperref[sec:6.4]{6.4} use \(\delta/B=2(1+vu)y-vu\) as well. In the first two regions switch to \eqref{eq:6.7} for \(x\ge3/4\), with
\[
M_0/B=\max\{v,(1+vu)y\},\quad
 d_s/M_0=(u-y(1/v+u))_+,\qquad
 \Omega=(1-B)(J+qx)/2.
\]

These transformations involve only the known parameters and secants. No numerical trajectory is used.

\Needspace{5.3\baselineskip}

\subsection{Reproducing a row of the calculation}\label{sec:11.3}

Each input row for the \suppfile{25}{original coordinates}, the \suppfile{26}{transformed coordinates} or the \suppfile{27}{small-slope calculation} starts with the row and program names, followed by integers \(p_0,p_1,\ldots\) indexed from zero.

\begin{itemize}
\item The endpoints of the three axes are \((p_1,p_2),(p_3,p_4),(p_5,p_6)\) divided by \(p_0\). In the original coordinates the first two axes are \(b,t\). For the third axis \(s\) use \(\epsilon=s,s^2/32\) according to \(p_{17}=0,32\), respectively. The other two programs use \(v,t,u\). The initial widths on the three axes are \(p_{12},p_{13},p_{14}\) divided by \(p_0\).
\item The value \(p_7\) bounds the bisection depth. The entries \(p_8,p_9,p_{10}\) determine the number of profile subintervals in each attempt, and \(p_{11}\) is \(\eta_0\) of Section~\hyperref[sec:5]{5}. The entry \(p_{15}\) sets the thread limit. Each initial box counts steps in the backward sweep. After a failed test the program refuses to bisect if this count exceeds \(10^6 p_{16}\) or the depth limit has been reached. Such a row remains open.
\item In the original coordinates set \((\eta,c,\beta_{\min},w_0)=(p_{19},p_{20},p_{21},p_{22})/1000\). Always use \(\beta_0=\beta_{\min}+k,\ \beta=\beta_{\min}+kz\). The entry \(p_{18}\) selects a row below. In the other programs \(p_{18}=1024\) and \(p_{19},p_{20},p_{21}\) specify \(1000\eta,1000c,1000\beta_0\).
\end{itemize}

\begin{datatable}{11.3}{Weight parameters selected by \(p_{18}\) in the original coordinates.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lccc@{}}
\toprule
\(p_{18}\) & \(k\) & \(d_s\) & \(f_b\) \\
\midrule
0 & 0 & 0 & 0 \\
1, 4 & \(b\) & 0 & 0 \\
2 & 0 & \((z-b)_+\) & 0 \\
3 & 0 & \((z-b)_+\) & \(\eta\min\{1/2,(h/\rho_*-3/4)_+\}\) \\
\bottomrule
\end{tabular}
\end{datatable}

Choices 4 and 1 differ only in their inlet partitions. The program and weight prescription may change across parameter ranges. A fixed parameter value uses the weights from a single row throughout the profile.

\paragraphhead{Verification of a single parameter box}

\begin{enumerate}[label=\textup{(\arabic*)}]
\item Obtain the endpoint values and global bounds from \eqref{eq:B3}--\eqref{eq:B4}. In the notation of Section~\hyperref[sec:5]{5} use \(t_+=1+g(Z/b)/d,\ d=(\rho_*+\epsilon b)/b\). For \(j_c=4,\ldots,35\) search for \(h_c=L2^{-j_c}\) such that \(2h_c<\rho_*,\ 2\eta_0h_c\le b\) and \eqref{eq:5.6} holds. Test the last inequality in the equivalent form \((2h_c C_1-1)(\rho_*-h_c)+h_c C_2^2<0\).
\item At \(x=1\) start from \(r=J=1-n/B,\ \gamma=\rho_*/L\) and first reach \(x_c=1-2^{-j_c}\). Compute \(D_0\) from \eqref{eq:6.1} and bound the right-hand side of \eqref{eq:5.10} from below. Then propagate the endpoints to the left by \eqref{eq:B5}--\eqref{eq:B7}. On each piece bound the interior using nondecreasing \(J,\gamma\) and nonincreasing \(r\), then apply \eqref{eq:B3}--\eqref{eq:B4}. For example, \(J\ge1-a\) only improves \(J\ge0\), so one may cap the upper bound on \(a\) at one before forming \(1-a\).
\item Starting at \(l=j=0\) enclose the two weights to the left as in Section~\hyperref[sec:6.2]{6.2}. Intersect using \(l=aj\). Use \eqref{eq:4.5}--\eqref{eq:4.6} only for \(d_s=(z-b)_+\). The bound \(m_{b,z}\ge\mu_b\) follows from \(V(\mu_b)_z\ge1-\mu_b,\ H\le V\). To bound \(w_b\) above, use the fact that \(r_U/(\mu_b+(1-\mu_b)r_U)\) is nondecreasing in \(r_U\in[0,1]\) and nonincreasing in \(\mu_b\).
\item Test the vertices of \eqref{eq:4.14} as in Section~\hyperref[sec:6]{6}. First take the interval endpoints on \(a=a_\pm\), then intersect \(l=l_\pm\) with \(l=j_\pm a\). Coincident horizontal edges require no further intersection. For small denominators extend the vertical sides to the oblique sides or, if \(a_->0\), switch to a rectangle. For \(K_*\) the fraction in \eqref{eq:4.9} is nondecreasing in \(d_s\ge0\), so the upper endpoint of \(d_s\) suffices. Use \eqref{eq:4.11} or \eqref{eq:4.13} according to the acoustic basis, and \eqref{eq:6.2}--\eqref{eq:6.7} for the thermal columns. For example, enclose \(D_c\) on the profile using \eqref{eq:6.5} and check that \(aD_c\) intersects \eqref{eq:6.4}. At the vertices retain the quotient only in the thermal cross term containing \(aD_c\). Recompute the derivative in \(P_{*,1}\) at each vertex.
\item The partition points are dyadic rationals. Check strict increase and both endpoints. The construction includes \(1/2\). For each subinterval and vertex store enclosures of the five coefficients on the right of \eqref{eq:6.8}. Starting with \(F=0\) choose \(p_i\) from left to right as in Lemma~\hyperref[result:6.1]{6.1}. Check only the right endpoint on the first piece. On each subsequent piece the initial \(p_i\) is at least the upper bound at the left endpoint plus \(128\cdot2^{-37}\). Later candidates are nondecreasing. Before acceptance retest the right endpoint with the actual \(F_{i+1}\) and the same margin \(128\cdot2^{-37}\). Finally check that \(F_-+F(x_c)\) is strictly below the right-hand side of \eqref{eq:5.10}.
\end{enumerate}

For the \suppfile{10}{interior interval of Section 8} replace the interval by \([1/128,511/512]\). Use \(a,r\le128,\ \gamma\ge\epsilon/(1-B)\), the right endpoint data in \eqref{eq:8.2}, the corresponding matching condition and a margin of \(128\cdot2^{-35}\).

\Needspace{5.3\baselineskip}

\subsection{Integer arithmetic and conclusion}\label{sec:11.4}

Take the unit \(s^{-1}=2^{-K}\) and represent an interval \([l/s,h/s]\) by an integer pair \(l,h\). Compute sums and differences at the endpoints. For multiplication take the minimum and maximum of the four endpoint products, divide by \(s\) and round down and up, respectively. The programs select the extrema by sign, or evaluate all \suppfile{28}{four products}. A square has lower bound zero if the interval crosses zero. For division by a positive interval select endpoints by sign and use the same outward rounding. The lower square root is the greatest nonnegative integer \(m\) satisfying \(m^2\le ls\), with the analogous upward rule for the upper bound. Products of two 64-bit integers use 128-bit intermediates. Arithmetic checks for overflow except in rounding by right shifts and products known by bit length to fit. A lower bound may be weakened by truncating downward. Capping an upper bound at a finite value requires an a priori bound. Otherwise the refinement is discarded when the cap is reached.

Bisection gives two closed subintervals sharing their midpoint. A box is certified in one of three ways. The inequalities hold on it, a proved necessary condition excludes it or assigns it to an established case, or both children are certified. A failed choice of weights or an arithmetic overflow cannot exclude parameters. Lemmas~\hyperref[result:4.2]{4.2} and \hyperref[result:6.1]{6.1} justify the first test of Section~\hyperref[sec:11.3]{11.3}, and Sections~\hyperref[sec:11.1]{11.1} and \hyperref[sec:11.2]{11.2} justify the second. Induction up each subdivision tree proves the result for its root.

The \suppfile{8}{verification script} reads the complete tables. The \suppfile{29}{coverage check} partitions the enclosing box of \eqref{eq:11.1} and the transformed box of \eqref{eq:11.2} at all interfaces. Each closed cell must lie entirely in a verified region. In the transformed coordinates 16 blocks cover 27 closed cells. In the original coordinates 46 blocks cover 704 closed cells. The \suppfile{30}{summary} and \suppfile{31}{row logs} record the inputs, source hashes, initial box identifiers and completion status. The \suppfile{32}{comparison of three arithmetic modes} also checks the terminal counts, bisection counts, maximum depth and smallest recorded margin for each initial box with a subdivision record. The second mode evaluates all four endpoint products. The third additionally checks division rounding, neighboring squares for each square root and empty intervals. Coverage and the row checks prove \eqref{eq:4.12} and the corresponding right endpoint condition. Sections~\hyperref[sec:4]{4} and \hyperref[sec:5]{5} now rule out a nontrivial solution.\qed

The finite calculations involve only algebraic inequalities on real intervals and rigorous exponential bounds. The flux and trace estimates already treat all \(\lambda\in i\mathbb R\setminus\{0\}\) simultaneously.
\manuscriptsection{\texorpdfstring{An adjoint flux for \(Z\le1/2,\ 0<g\le2\)}{An adjoint flux for Z≤1/2, 0<g≤2}}{Flux below the volume threshold}\label{sec:12}

\begin{statement}{12.1}{Proposition 12.1}
Assume
\[
0<g\le2,\qquad \nu\ge\max(2,1+2g),\qquad Z\le1/2.
\]

Then \eqref{eq:A7} has no nontrivial solution decaying at both ends for \(\lambda\in i\mathbb R\setminus\{0\}\).

\end{statement}

This section uses only \eqref{eq:A1}--\eqref{eq:A2} and \eqref{eq:4.1}--\eqref{eq:4.2}. In particular, \(t\) below is a profile coordinate. All quantities refer to fixed positive endstates. We make no extension of the spectral problem to an endstate of zero pressure.

\Needspace{5.3\baselineskip}

\subsection{Two lower bounds along the profile}\label{sec:12.1}

Let
\[
\begin{gathered}
 G=g/2,\quad a=1-G,\quad t=2z,\quad \delta=1-t,\quad
 J=J_0,\quad E=E_1,\quad q=U/J=1/(1+\rho),\\
 e=\epsilon V,\quad \epsilon=1/\nu,\quad
 H=e\rho,\quad \varphi=e+H=e/q,\\
 P_*=\varphi-\delta,\quad c=U_z=\delta-H,\qquad W=U/e=J/\varphi.
\end{gathered}
\]

In the open profile \(0<t<1\). Write \(J=z\delta(1-w)\). From \(\mathfrak c=Z(1-(1+G)Z)\ge a/4\) we have
\[
1>w\ge\chi=\frac{a(1+t)}{2t}\ge a,\qquad J\le Gz\delta.
\]

The first step uses the decrease of the corresponding quadratic on \(Z\in[1/(2+2G),1/2]\). By \eqref{eq:A2}, \(q\) is nondecreasing. Increasing \(Z/(1-Z)\) to one in the equilibrium root at the right end gives
\[
\epsilon\le q\le Q_R,\qquad 2G Q_R^2=\epsilon(1-Q_R),\qquad Q_R\le1/(1+2G).
\]

The last step uses \(\epsilon\le1/(1+2G)\).

\begin{statement}{12.2}{Lemma 12.2}
In the open profile we have
\begin{equation*}
G\epsilon z\le P_*\le z,\quad
 L=(1-q)P_*/t\in[0,Gq],\quad
 H=(1-q)\delta+tL,\quad c=q\delta-tL,\quad W\le Gz.
\tag{12.1}\label{eq:12.1}
\end{equation*}

\end{statement}

\proofstart{Proof}
The bound \(P_*\le z\) follows from \(\varphi\le V\), and \(\rho'=\rho P_*-gz\le0\) gives \(L\le Gq\). By \eqref{eq:A1},
\[
P_*'=HP_*-egz+U(2-\varphi/V).
\]

At \(P_*=0\) we have \(P_*'=q(J/V-gz\delta)<0\) since \(V>1/2\). At the right end \(P_{*,+}=gZ/\rho_+>0\). Hence \(P_*>0\) in the interior. More precisely, set \(\eta=G\epsilon\). At \(P_*=\eta z\) we have
\[
(P_*-\eta z)'/(ez)
 =H\eta/e-g+J(1-\eta)/(V\varphi z)
 <(G/V)(\varphi+\delta/\varphi-2V)\le0.
\]

The last step uses \(\delta\le\varphi\le1,\ 1+\delta=2V\). At the right end \(P_{*,+}\ge g\epsilon Z\). The same strict sign of the derivative at a crossing gives \(P_*\ge\eta z\). Finally \(W\le Gz\) follows from \(J\le Gz\delta\).\qed

\Needspace{5.3\baselineskip}

\subsection{Solving the auxiliary equation}\label{sec:12.2}

Set
\begin{equation*}
\begin{gathered}
 k=(1+t)/4,\qquad C_0=\{1+a(t^2+2t-1)-3a^2\}/8,\\
 \alpha=\beta=k,\quad c_R=1/2,\quad s_p=-k\delta-C_0+U/2,\\
 \ell'=\varphi\ell-kH-es_p+\epsilon kE,\qquad b_1=k-\ell.
 \end{gathered}
\tag{12.2}\label{eq:12.2}
\end{equation*}

Since \((C_0)_z=(2-g)k\), we have \((s_p)_z=gk-H/2\). Thus \(d_R=0,\ (c_R)_z=0\) in \eqref{eq:4.2}. For bounded \(F\) write
\[
\mathcal K[F](\xi)=\int_\xi^\infty
       \exp\!\left(-\int_\xi^\zeta\varphi(\theta)\,d\theta\right) F(\zeta)\,d\zeta,
 \qquad \mathbb E[F]=\mathcal K[\varphi F].
\]

Since \(\varphi\ge\epsilon b>0\), we have \(\mathbb E[1]=1\). Take the bounded solution of \eqref{eq:12.2} given by integration to the right. Substituting \(k'=U/2\) gives
\[
\begin{aligned}
 b_1&=\mathbb E[qN],\quad N=K+W\{kH/V-(1+e)/2\},\\
 K&=2Vk+C_0=K_*+t\{1+a-(1+G)t/2\}/4,\qquad
 K_*=(5-a-3a^2)/8.
 \end{aligned}
\]

Since \(H/V\le1,\ k\le1/2,\ V+2k=3/2\),
\[
0\le K-N=W/2+J(3q/4-k)/V
 \le Gz\{1+(3Q_R/2-1/2)_+\}/2\le z/2.
\]

The last step follows from \(G(2+G)\le1+2G\). Thus \(N\ge K_*+(3a/2-1)t/4>0\). This lower bound is concave in \(a\) and affine in \(t\), and is positive at all four corners.

The identity \(H'=(\varphi-\delta-U/V)H-egz\) gives
\[
\mathbb E[q]-(1-H)=\mathcal K[(g-2\rho)ez+HU/V]\le0,
\]
since \(\rho\ge g,\ U/V\le z\). Also \(t'/\varphi=2qW\le GQ_Rt\) gives
\[
0\le\mathbb E[t]-t\le GQ_Rt/(1-GQ_R)\le t/2.
\]

Let \(Q_0\) be the positive root of \(2GQ_0^2=\min(q,1/(1+4G))(1-Q_0)\). Then \(Q_R\le Q_0\le1/(1+2G)\), where the last bound uses \(1/(1+4G)\le1/(1+2G)\). Put
\[
\begin{gathered}
 B_-=K_*+\{(3a/2-1)t-(1-3a/2)_+\min(1-t,t/2)\}/4,\\
 m_q=\min(Q_0,t+q\delta),\qquad D_q=GQ_0/(1-GQ_0).
 \end{gathered}
\]

By monotonicity of \(q\), the lower bound on \(N\), the estimate \(1-H\le t+q\delta\) and concavity of \(K\),
\begin{equation*}
q B_-\le b_1\le\min\{m_q K+(K_t)_+Q_0tD_q,\quad
                    m_q(K+(K_t)_+\delta)\}.
\tag{12.3}\label{eq:12.3}
\end{equation*}

The first upper bound uses the tangent to \(K\) at \(t\) and the estimate \(\mathbb E[q(t(\zeta)-t)]\le Q_0(\mathbb E[t]-t)\).

\Needspace{5.3\baselineskip}

\subsection{The four-by-four matrix}\label{sec:12.3}

Take \(T=gz^2=Gt^2/2,\ j=J/z=\delta(1-w)\) and in \eqref{eq:4.1} choose
\[
\begin{gathered}
 m=m_0=z^2,\quad n_B=zV+kU/z,\quad X=zT+kJ,\qquad
 C=VX-U(T+\ell),\\
 l=(1-2t^4)/4,\quad l_1=(1-10t^4)/4,\quad r=\delta^2/4,\quad
 f=VzT+E(s_p-T+zl)+Ur.
 \end{gathered}
\]

Here \(l\) is a specified polynomial distinct from \(\ell\). Equation \eqref{eq:4.2} gives \(d_q=-2zA_r\). Completing the square in \(q_r\) costs \(U|A_r|^2/V\). In coordinates \((A_r+Vy_0,B_r,\psi,y_0)\) the remaining four-dimensional form is bounded below by a matrix with the following upper triangular entries.
\begin{equation*}
\begin{aligned}
 M_{11}&=k+z-U/V,\quad M_{12}=k-z,\quad
 M_{22}=k+\delta/2+q\delta/4-kL,\\
 2M_{13}&=2T-C_0-kH-kGt+(J+U)/2,\qquad 2M_{23}=T+s_p-kH,\\
 2M_{33}&=T(3-4z)+(H-Gt)(s_p-T+zl)+E(gk-H/2-2Gt+l_1)\\
 &\qquad+cr+2U r_t-2Gt(T+j k)-2Hs_p,\\
 2M_{14}&=kP_*-b_1-2Vz+2U,\quad 2M_{24}=z-b_1-(k-z)c-\epsilon k(1-q)j,\\
 2M_{34}&=z(C_0+\delta l+k\delta w)-zU/2+P_*s_p-c(zl+k)
          +e(r+T-Vk)+\delta b_1-2GtU-\epsilon k E,\\
 M_{44}&=V\{(\varphi/\delta)\,G t^2/(2(1-w))+z(V-k)-U+b_1-\epsilon(T+k-b_1)\}.
\end{aligned}
\tag{12.4}\label{eq:12.4}
\end{equation*}

To check the expansion let \(\widehat M\) be the matrix before the change of coordinates. In entry \((2,2)\) we drop \(q\delta w/(4t)\ge0\) from \(k+(n_B)_z/2\). The remaining entries outside the last column follow from \(J_z=\delta-Gt,\ X_z=3T+k(\delta-Gt)+J/2,\ (zl)_z=l_1\). The last column is
\begin{equation*}
\begin{aligned}
 2\widehat M_{14}&=k\varphi+\ell,\quad
 2\widehat M_{24}=\ell+(k-z)H-\epsilon k(1-q)j,\\
 2\widehat M_{34}&=H(s_p-T+zl)+e(r+T+s_p)-V\varphi k+V X_z-X-cT-\delta\ell
             -2GtU+Hk-\epsilon kE,\\
 \widehat M_{44}&=V\{\varphi T/j+\varphi k-\epsilon(T+\ell)\}.
 \end{aligned}
\tag{12.5}\label{eq:12.5}
\end{equation*}

In particular, after using \eqref{eq:12.2} in \(2\widehat M_{34}=(f-C)/W+C_z\), the net coefficient of \(\ell\) is \(e-c-\varphi=-\delta\). For \(i\le3\) take \(M_{i4}=\widehat M_{i4}-V\widehat M_{i1}\) and also take \(M_{44}=\widehat M_{44}-2V\widehat M_{14}+V^2\widehat M_{11}\) to obtain \eqref{eq:12.4}.

\Needspace{5.3\baselineskip}

\subsection{Reduction to three interval variables}\label{sec:12.4}

Both calculations first remove the nonlinearity in \(1/(1-w)\). Its tangent at \(w=\chi\) is a lower bound with values \(1/(1-\chi),2/(1-\chi)\) at \(w=\chi,1\), respectively. The common factor in these two values may be decreased further. Both calculations complete squares first in row two and then in row one. Write the remaining two-by-two block as \(\left(\begin{smallmatrix}F&K_r\\K_r&Y\end{smallmatrix}\right)\). Test positivity of the first two pivots and of \(F,Y,FY-K_r^2\).

\Needspace{4.6\baselineskip}

\subsubsection{\texorpdfstring{The range \(1/4\le G\le1\)}{The range 1/4≤ G≤1}}\label{sec:12.4.1}

Use coordinates \(t,\chi,q\) on \([0,1]^2\times[0,5/8]\). Recover \(G\) from \(G=1-2t\chi/(1+t)\). Set \(p=P_*/t,\ E_m=1/(1+4G)\) and let \(Q\) denote the positive root of \(2GQ^2=E_m(1-Q)\). By \eqref{eq:12.1}, \(\epsilon=q(\delta+tp)/V\) and \(q\le Q_R\),
\begin{equation*}
\begin{gathered}
 q\le Q\le5/8,\qquad
 \max\left\{\frac{Gq\delta}{2V-Gqt},\ \frac{2GVq/(1-q)-\delta}{t}\right\}
 \le p\le\min\left\{\frac12,\frac{Gq}{1-q},\frac{E_m V-q\delta}{qt}\right\}.
 \end{gathered}
\tag{12.6}\label{eq:12.6}
\end{equation*}

For instance, the second lower bound follows from \(2Gq^2\le\epsilon(1-q)\). The root \(Q\) is nonincreasing in \(G\) and at \(1/4\) equals \((\sqrt5-1)/2\).

Substitute \(L=(1-q)p,\ c=q\delta-tL,\ H=\delta-c\). In the last entry of \eqref{eq:12.4} use interval lower bounds for
\[
\frac{G}{1-\chi}\ge1,\qquad \frac{\varphi}{\delta}=1+\frac{tp}{\delta}.
\]

The quotient in the first formula and the added term in the second may both be capped at eight. At each endpoint for \(p\) use its own lower bound for \(\varphi/\delta\). Interpolate these two bounds affinely at interior points. The resulting lower matrix is separately affine in \(p,w,b_1\), so it suffices to test the eight combinations from \eqref{eq:12.3}, \eqref{eq:12.6} and \([\chi,1]\). The two values of \(p\) may be the common lower and upper endpoints for the box.

When the interval for \(s=t+q\) contains zero, first divide the last diagonal entry and the three mixed entries in column four by \(s\). By \(t/s,q/s\in[0,1]\) and \eqref{eq:12.3},
\[
\begin{aligned}
 b_1/s&\le K+(K_t)_+Q_0D_q,\\
 M_{44}/(Vs)&\ge
 \min\{(V-k-qj)/2,\ B_- -\varphi(T+k)/V\}.
 \end{aligned}
\]

The second bound uses \(U=qzj\), discards the positive first term and \(\epsilon b_1\), and takes the smaller of the coefficients of \(t,q\). Multiply the square arising from the mixed entries back by \(s\). \suppfile{33}{Program A} uses \eqref{eq:12.4}. \suppfile{34}{Program C} computes column three using the unexpanded \(X_z,f_z\). It uses \eqref{eq:12.5} directly when \(s\ge1/32\) throughout the box and otherwise uses the last column of \eqref{eq:12.4}.

\Needspace{4.6\baselineskip}

\subsubsection{\texorpdfstring{The range \(0<G\le1/4\)}{The range 0<G≤1/4}}\label{sec:12.4.2}

Take
\[
x=\frac{(1+G)\delta}{2G},\quad u=\frac{2x}{1+G},\quad
 t=1-Gu,\quad w=1-Gv,\quad v_m=\frac{1-x}{t}.
\]

From \(\chi\le w<1\) we obtain \(0\le x<1,\ 0<v\le v_m\le1,\ t\ge3/5\). Use coordinates \(x,G,q\) on \([0,1]\times[0,1/4]\times[0,1]\) with the additional restriction \(q\le 1/(1+2G)\). Set
\[
\begin{gathered}
 L=G l_0,\quad 0\le l_0\le q,\quad H=G H_0,\quad H_0=(1-q)u+tl_0,
 \quad c=G(u-H_0),\qquad j=G^2uv,\\
 C_0/G=1/2-3G/8-au/2+aGu^2/8,\qquad
 s_p/G=-ku-C_0/G+q z G u v/2,\\
 0\le P_*\le z,\quad \varphi=\delta+P_*,\qquad e=q\varphi,\qquad\epsilon=e/V.
 \end{gathered}
\]

Since \(K\) is nondecreasing and \(3a/2-1>0\), we may take
\[
q\{K_*+(3a/2-1)t/4\}\le b_1\le K(1)=1/2+G(1/2-3G/8).
\]

Treat \(l_0,P_*\) as independent interval variables. In \eqref{eq:12.4} evaluate \(H,c\) using only the first, and \(\varphi,e,\epsilon\) using only the second. The actual profile still satisfies \(H+e=\varphi\). At \(v=v_m,0\) use the respective lower values \(1/v_m,2/v_m\) for \(1/v\). Test the endpoints of each of \(l_0,P_*,b_1\) as well, giving sixteen combinations. The matrix remains separately affine in all four variables.

Take \(F/G\) as the thermal entry. The first term in braces in \(M_{44}\) is \(t^2(1+P_*/(Gu))/(2v)\). At \(P_*=0\) check
\[
(F/G)Y-G(K_r/G)^2>0.
\]

At \(P_*=z\) check \((F/G)(GY)-K_r^2>0\). Here we use \(1/v_m\ge1,\ 1/(uv_m)\ge2(1+G)t\). The latter bound follows from \(x(1-x)\le1/4\). For both quotients we may also take interval lower bounds capped at eight and retain the larger of the two available lower bounds.

\suppfile{35}{Program B} uses \eqref{eq:12.4}. \suppfile{36}{Program D} first rewrites \(H(s_p-T+zl)+e(r+T+s_p)-V\varphi k\) as \(H(-T+zl)+e(r+T)+\varphi s_p-V(e+H)k\) in \eqref{eq:12.5}. The same change of coordinates then relates this expression to \eqref{eq:12.4} even after \(l_0,P_*\) are chosen independently. In particular \(X_0=X/G=zT/G+kJ/G\), and the contribution to the doubled \((3,3)\) entry after division by \(G\) satisfies
\[
-2gX/G=-4GX_0=-2t(T+jk).
\]

The left-hand side is the contribution of \eqref{eq:4.2} to \(2M_{33}/G\). Program D uses the middle expression and program B the last.

\Needspace{5.3\baselineskip}

\subsection{Conclusion}\label{sec:12.5}

Each of the four rows of the \suppfile{37}{input table} uses its entire initial box as specified above. With rounding unit \(2^{-30}\), programs A through D verify 303,718, 1,848, 916,050 and 2,187 subboxes, respectively, excluding boxes discarded by necessary conditions. The two matrix calculations share \eqref{eq:12.1}--\eqref{eq:12.3} and cross-check only the algebraic expansion and changes of variables. Positive definiteness of \eqref{eq:12.4} makes \eqref{eq:4.2} strictly positive on nontrivial solutions, since when the four variables vanish the remaining term is \(Vm|q_r|^2/U\). This contradicts vanishing of the flux at both ends.\qed
\manuscriptsection{\texorpdfstring{Four polynomial comparisons for \(g\ge2\) and \(\nu\ge3\)}{Four polynomial comparisons for g≥2 and ν≥3}}{Four polynomial comparisons}\label{sec:13}

\begin{statement}{13.1}{Proposition 13.1}
Suppose \(g\ge2,\ \nu\ge3\). Then \eqref{eq:A7} has no nontrivial solution decaying at both ends for \(\lambda\in i\mathbb R\setminus\{0\}\).

\end{statement}

A single family of fluxes covers four parameter ranges. We eliminate the derivative of the auxiliary weight and use \eqref{eq:A2} to restrict the simultaneous values of the matrix entries. Finitely many integer comparisons determine the signs of the four leading principal minors.

\Needspace{5.3\baselineskip}

\subsection{Profile coordinates and weights}\label{sec:13.1}

In this and the next two sections we use the local notation
\begin{equation*}
\begin{gathered}
 d=4/(2+g),\quad G=2-d,\quad g=2G/d,\quad t=2z/d,\quad h=1-t,\\
 V=1-z,\quad\delta=1-2z,\quad
 J=J_0=zh-\mathfrak c=zj,\quad j=h(1-w),\qquad w=\mathfrak c/(zh),\\
 q=U/J=1/(1+\rho),\quad E=E_1=(1-q)J,\quad
 \epsilon=1/\nu,\quad e=\epsilon V,\quad H=e\rho,\quad\eta=H/V,\\
 \varphi=e+H=e/q,\qquad W=U/e=J/\varphi,\qquad
 P_*=\varphi-\delta,\quad c=\delta-H=e-P_*,\quad L=(1-q)P_*/t.
\end{gathered}
\tag{13.1}\label{eq:13.1}
\end{equation*}

In the open profile \(0<d\le1,\ 0<t<1,\ 0<w<1\). By \eqref{eq:A1}--\eqref{eq:A2},
\[
t'=qtj,\qquad U_z=c,\qquad E_z=H-Gt,\quad
 \rho'=\rho P_*-Gt=t(L/q-G),\qquad P_*'=e\rho'+U(2-\varphi/V).
\]

In \eqref{eq:4.1} choose
\[
\begin{gathered}
 k=(1+t)/4,\quad \alpha=\beta=k,\quad c_R=1/(2d),\qquad
 C_0=\{1+(1-d)^2\}/8-(1-d)(2t+t^2)/4,\\
 s=s_p=-k\delta-C_0+U/(2d),\qquad b_1=k-\ell,\\
 \ell'=\varphi\ell-kH-es+\epsilon kE,\quad K_0=1/2+\{1+(1-d)^2\}/8.
\end{gathered}
\]

Then \((C_0)_z=(2-g)k,\ s_z=gk-H/(2d)\), so \(d_R=0,\ (c_R)_z=0\) in \eqref{eq:4.2}. Take the bounded solution given by integration to the right as in Section~\hyperref[sec:12]{12}. Since \(2Vk+C_0=K_0+t(d-t)/4\),
\begin{equation*}
b_1'=\varphi(b_1-qN),\qquad
 N=K_0+t(d-t)/4+W\{k\eta-(1+e)/(2d)\}.
\tag{13.2}\label{eq:13.2}
\end{equation*}

We use the following comparison rule. If a bounded function \(a\) satisfies \(a-a'/\varphi\le qN\), then \(a\le b_1\). Reversing the inequality gives an upper bound. Indeed, \(\varphi\ge\epsilon(1-Z)>0\), so the boundary term vanishes on integrating from the right.

Also take
\begin{equation*}
\begin{gathered}
 m=m_0=z^2/(dG),\qquad n_B=zV/(dG)+kU/z,\qquad T=gm=t^2/2,\\
 X=zT+kJ,\qquad C=VX-U(T+\ell),\quad
 l=(1-2t^4)/4,\quad l_1=(zl)_z=(1-10t^4)/4,\\
 f=VzT+E(s-T+zl)+Ur.
\end{gathered}
\tag{13.3}\label{eq:13.3}
\end{equation*}

Here \(l\) is a polynomial and \(\ell\) is the integral solution above. The choice of \(r\) will depend on the parameter range.

\Needspace{5.3\baselineskip}

\subsection{A common matrix}\label{sec:13.2}

Write \(J_d=J/d=tj/2,\ U_d=qJ_d,\ B_0=T+\delta k+C_0-zl\). Let \(\Gamma=q\) and take \(\tau\le\epsilon b_1\). In coordinates \(D=(A_r+Vy_0,B_r,\psi,y_0)\) we have
\[
\Phi_z\ \ge\ \frac{Vm}{U}\left|q_r-\frac{U A_r}{Vz}\right|^2+D^*\mathcal M D.
\]

The upper triangular entries of the real symmetric matrix \(\mathcal M\) are
\begin{equation*}
\begin{aligned}
 M_{11}&=k+t/(2G)-U_d/(GV),&M_{12}&=k-t/(2G),\\
 M_{22}&=k+\delta/(2dG)+q(\delta+1-d)/(4d)-kL/d,\\
 2M_{13}&=2T-(\delta+Gt)k-C_0+J_d/2+kc+U_d/2,\\
 2M_{23}&=T-2k\delta-C_0+kc+U_d/2,\\
 2M_{14}&=-Vt/G+kP_*-b_1+2U_d/G,\\
 2M_{24}&=t/(2G)-b_1-c(k-t/(2G))-\epsilon(1-\Gamma)kj,\\
 2M_{33}&=T(3-4z)-(\delta-Gt)B_0-Gt^3+2\delta(\delta k+C_0)\\
 &\quad-J_d(2t+2Gk+\delta/2-dl_1)+c(T-\delta k-C_0-zl+r+J_d/2)\\
 &\quad+U_d(dt-G/2-dl_1+2r_t),\\
 2M_{34}&=z(C_0+\delta l)+kz(\delta-j)+\delta b_1-c(2kz-C_0+zl)\\
 &\quad+e(T-k(\delta+V)-C_0+r)+\epsilon J_d(V/2-dk)
              +\epsilon\Gamma dJ_dk-U_d(V/2+2t),\\
 M_{44}&=V\{\varphi T(1+w)/h+t(V/G-dk)/2-U_d/G-\epsilon(T+k)+b_1+\tau\}.
\end{aligned}
\tag{13.4}\label{eq:13.4}
\end{equation*}

\paragraphhead{Derivation}
In \eqref{eq:4.2} we have \(d_q=-2zA_r/(dG)\). Completing the square costs \(U_d|A_r|^2/(GV)\). In entry \((2,2)\) use \(k-zk_z=1/4,\ c=q\delta-tL\) and drop \(qhw/(4dt)\). Before expansion twice entry \((3,3)\) is
\[
\begin{aligned}
 &T(3-4z)+(H-Gt)(s-T+zl)+(J_d-U_d)(2Gk-H/2-2t+dl_1)\\
 &\qquad{}+cr+2U_d r_t-2Gt(T+jk)-2Hs.
\end{aligned}
\]

Substitution for \(s\) cancels the three terms involving \(HU_d\). Then use \(2t-2Gk-Gt/2=dt-G/2\).

Before the change of coordinates, twice entries \((1,4)\) and \((2,4)\) are \(k\varphi+\ell,\ \ell+(k-t/(2G))H-\epsilon k(1-q)j\), respectively. Twice entry \((3,4)\) is
\[
H(s-T+zl)+er-V\varphi k+e(T+\ell)+VX_z-X-c(T+\ell)
 -2tU_d-\varphi\ell+Hk+es-\epsilon kE.
\]

Subtracting \(V(X_z-T+s-kH)\) gives
\[
z(C_0+\delta l+k\delta)-kJ-zU_d/2+P_*s-c(zl+k)
   +e(r+T-Vk)+\delta b_1-2tU_d-\epsilon k E.
\]

Substituting \(P_*U_d=eJ_d-\delta U_d\) yields \eqref{eq:13.4}. For the last diagonal entry start from \(C/W\), subtract \(V(k\varphi+\ell)\) and add \(V^2 M_{11}\). Finally use \(1/(1-w)\ge1+w\) and \(\epsilon b_1\ge\tau\).

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{Two ranges with \(\nu\ge1+g\)}{Two ranges with ν≥1+g}}\label{sec:13.3}

By \eqref{eq:A2}, \(g\le\rho\le\nu-1,\ q'\ge0,\ \varphi\le V\). At the right end
\[
\rho_+(1+\rho_+)=\nu\{\rho_+(1-X_+)+gX_+\}\ge g\nu,\quad X_+=Z/(1-Z)\le1.
\]

Thus \(g q^2/(1-q)\le\epsilon\). We also have
\begin{equation*}
\epsilon z\le P_*\le z,\quad \epsilon\le q\le d/(4-d),\quad
             0\le L\le Gq,\quad W\le zh/\delta\le z.
\tag{13.5}\label{eq:13.5}
\end{equation*}

For the first inequality evaluate at \(P_*=\epsilon z\) to find
\[
(P_*-\epsilon z)'/(ez)
    =\epsilon\rho-g+J(1-\epsilon)/(V\varphi z)
    <(\varphi+\delta/\varphi)/V-2\le0.
\]

Here we used \(J\le z\delta,\ \delta\le\varphi\le1,\ g\ge2\). The right equilibrium root gives \(P_{*,+}=gZ/\rho_+>\epsilon Z\). Thus a crossing is impossible. The other identities and bounds follow from \(\rho'\le0\) and the definitions.

Since \(k\eta\ge kg\epsilon\ge e/(2d)\),
\[
K_0+t(d-t-h/\delta)/4\le N\le K_0+1/16.
\]

The upper bound uses \(\eta\le1\). The lower bound is at least \(K_0-t/4\) because \(\delta\ge th\).

\paragraphhead{Range A}
For \(\nu\ge\max(1+g,65/9)\) take
\begin{equation*}
Q=\min\{d/(4-d),3/13\},\quad r=h^2/4,\qquad
 \epsilon(K_0-t/3)\le b_1\le\epsilon K_0+t/8,\qquad\tau=0.
\tag{13.6}\label{eq:13.6}
\end{equation*}

The inequality \(2q^2/(1-q)\le9/65\) gives \(q\le Q\). For the lower comparison function use \(t'/\varphi\le qt\) and \((1-q)/3\ge1/4\). For the upper one we need \(2\{q(N+W/(4d))-\epsilon K_0\}/t\le1/4\). Set
\[
p=P_*/z,\quad D_0=(q-\epsilon)/z=q(1-p)/V.
\]

Then \(\delta D_0\le\epsilon(1-\epsilon)<0.12,\ zD_0\le q-2q^2/(1-q)<0.102\). The second strict inequality is equivalent to \(3q^2-1.102q+0.102>0\). Using \(\eta=1-\epsilon-(1-p)z/V\) and \(W\le z\), we bound the desired left-hand side by
\[
dK_0D_0+q(d-t)/2+d\max\{0,qt/4-kzD_0\}.
\]

If the maximum is zero the bound becomes \(0.625m+0.116\delta\) with \(m=\min\{0.12/\delta,0.102/z\}\). Otherwise \(d(K_0-kz)\le0.625-(1+2z)z/4,\ d-t+dt/2\le V\) gives the bound
\[
(0.625-(1+2z)z/4)m+0.116V.
\]

The first bound is convex on each piece and below \(1/4\) at all three points \(0,\ 0.102/0.324,\ 1/2\). The second increases to the left of the breakpoint since \(\{(0.625-(1+2z)z/4)/\delta\}_z=(1-z+z^2)/\delta^2\ge1\). It decreases to the right and is at most \(0.5(0.324)+0.116(0.686)<1/4\) at the breakpoint. This proves \eqref{eq:13.6}.

\paragraphhead{Range B}
For \(1+g\le\nu\le8\) we have \(4/9\le d\le1\). Take
\begin{equation*}
Q=d/(4-d),\quad r=h^2/4+(1-2t^2)/8,\qquad
 q(K_0-3t/8)\le b_1\le Q(K_0+1/16),\qquad\tau=b_1/8.
\tag{13.7}\label{eq:13.7}
\end{equation*}

The lower bound follows from \(q'\ge0,\ t'/\varphi\le qt,\ 3q/8\le1/8\) and \(N\ge K_0-t/4\). The upper bound uses \(q\le Q\). Since \(\epsilon\ge1/8\) and \(b_1>0\), this choice of \(\tau\) is admissible.

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{Two ranges with \(3\le\nu\le 1+g\)}{Two ranges with 3≤ν≤ 1+g}}\label{sec:13.4}

Here \(\rho'\ge0,\ q'\le0,\ d/(4-d)\le q\le\epsilon\le1/3\). Set \(\chi=\epsilon/q-1\ge0,\ \Lambda=L/q\). Then
\[
\eta=1-\epsilon+\chi,\quad \varphi=V(1+\chi),\quad
 \rho'=V\rho\chi-z(g-\rho)=t(\Lambda-G).
\]

The right root satisfies \(\eta_+(\eta_+-1+\epsilon+X_+)=g\epsilon X_+\) with \(X_+=Z/(1-Z)\le d/G\). Hence \(\eta\le5/4\) since \(\eta_+(\eta_+-1+\epsilon)\le2\epsilon\). For \(d\ge4/5\), replace \(X_+\) by its upper bound \(d/G\ge2/3\). By the monotonicity in \eqref{eq:A2} this can only increase the positive root, which is at most one even at this upper bound. Thus \(k\eta\le1/(2d)\). On the other hand, \(k\eta\ge(1+t)(1-\epsilon)/4\) and \(W\le zh/V\). Substituting in \eqref{eq:13.2} and using \((1+t)(1-\epsilon)\ge t\) gives
\begin{equation*}
K_0-t(1-d+\epsilon h)/4\le N\le K_0+1/16,\qquad
 b_1\le q(K_0+1/16).
\tag{13.8}\label{eq:13.8}
\end{equation*}

The last step uses the fact that \(q\) is nonincreasing.

\paragraphhead{Range C}
For \(4\le\nu\le 1+g\) we have \(0<d\le4/5\). We claim that
\begin{equation*}
\begin{gathered}
 0\le\Lambda-G\le (1-5d/4)h/V,\qquad
 q\le Q_*=\frac{9V+4Gt}{36\delta+28Gt}\le 1/4,\\
 A=2/3-31d/48,\quad q\{K_0-At(1-t/2)\}\le b_1,\quad
 r=h^2/4-(3/4-5d/8)t^2,\quad \tau=b_1d/(4-d).
 \end{gathered}
\tag{13.9}\label{eq:13.9}
\end{equation*}

For the first inequality, when \(\nu=1+g\) use \(\rho=g\) directly. Otherwise set \(D_\rho=V\rho'/((g-\rho)U)\). The identity
\[
\rho''=(P_*+H-U/V)\rho'-(g-\rho)U/V
\]
gives \(D_\rho'=K_\rho D_\rho-1\), where
\[
K_\rho=P_*+H-c-2U/V+\rho'/(g-\rho),\qquad
 P_*+H-c=V(1-2\epsilon+3\chi)+2z.
\]

Since \(U/V\le\epsilon z\), we have \(K_\rho\ge1-2\epsilon\). With the integrals starting at any fixed point, \(D_\rho\exp(-\int K_\rho)\) is proportional to \(\rho'\exp(-\int(P_*+H-U/V))\) and tends to zero at the right end. Hence \(D_\rho\le1/(1-2\epsilon)\), so
\[
0\le\Lambda-G\le\frac{((4-d)q-d)h(1-w)}{2V(1-2\epsilon)}
    \le (1-5d/4)h/V.
\]

Using \(V/4\ge q\delta+Gt q^2/(1-q)\) and \(q^2/(1-q)\ge(7q-1)/9\) now gives the bound \(Q_*\). The estimate by \(1/4\) uses precisely \(d\le4/5\).

For the lower comparison function \(b_-\) in \eqref{eq:13.9}, use \(q'=-q^2t(\Lambda-G)\) and \(h/V^2\le1-(1-d)t\) to obtain
\[
\frac{-b_-'}{\varphi qt}\le Ah/4+\frac{3(1-5d/4)}{16}(1-(1-d)t)
 \le A(1-t/2)-(5/4-d-t/4)/4.
\]

In the last step the constant terms agree, and comparison of the linear terms reduces to \(16-50d+45d^2\ge0\). By \eqref{eq:13.8} we may apply the comparison rule for \eqref{eq:13.2}. The resulting lower bound is strictly positive.

\paragraphhead{Range D}
For \(3\le\nu\le\min(4,1+g)\) put
\[
\begin{gathered}
 D_0=1-d,\quad M=1+3t/2,\quad N_1=M/3+D_0th,\\
 D_3=M(1-V/4)+2VD_0t,\qquad B=((4-d)\epsilon-d)/2,\\
 A=(1+21D_0)/8,\quad C_*=1+7D_0/2,\quad L_b=K_0-At/(1+C_*t).
 \end{gathered}
\]

Then \(0\le B\le2D_0/3,\ L_b>0\), the latter inequality following from \(K_0(1+C_*)>A\). The required bounds are
\begin{equation*}
\begin{gathered}
 \chi=BtR,\qquad M/D_3\le R\le1/N_1,\qquad b_1\ge\epsilon L_b,\qquad
 r=h^2/4+1/8-(d+3D_0)t^2/4.
 \end{gathered}
\tag{13.10}\label{eq:13.10}
\end{equation*}

We use three scalar inequalities. Section~\hyperref[sec:13.4.1]{13.4.1} gives quantitative lower bounds, and Section~\hyperref[sec:13.6]{13.6} independently checks the signs.
\begin{equation*}
\begin{aligned}
 &D_3-MN_1>0,\\
 &\{(1-\epsilon V-N_1)N_1+VBt\}(N_1+Bt)
           -\epsilon h(1/3+D_0t^2)N_1>0,\\
 &(M+2D_0t)\left\{L_b+\frac{Ath}{3V(1+C_*t)^2}\right\}
         \le M\{K_0-t(D_0+h/3)/4\}.
\end{aligned}
\tag{13.11}\label{eq:13.11}
\end{equation*}

The first and third involve only \(t,d\). The second is used for \(\epsilon\in[d/(4-d),1/3]\).

By \eqref{eq:A2}, \(\chi'=\chi(1-\epsilon V+V\chi)-Bt\ge0\). If \(B=0\) then \(\chi=0\). For \(B>0\) set \(\chi_*=Bt/N_1\). At a crossing,
\[
(\chi-\chi_*)'N_1(N_1+Bt)/\chi_*
\]
is at least the left-hand side of the second inequality in \eqref{eq:13.11}, since \(N_1-t(N_1)_t=1/3+D_0t^2,\ t'=qtj\). Strict positivity persists at the right end since fixed positive endstates give \(0<t_+<1\). The nonnegative root of the right endpoint equation is thus below \(\chi_{*,+}\), and \(\chi\le\chi_*\) throughout the open profile. Substitution of \(\chi\le3Bt/M\le2D_0t/M\) and \(\epsilon\ge1/4\) into \(\chi'\ge0\) gives the lower bound for \(R\). Finally, \(q\ge\epsilon M/(M+2D_0t),\ t'/\varphi\le th/(3V)\) together with \eqref{eq:13.8} and the third inequality in \eqref{eq:13.11} gives \(\epsilon L_b-(\epsilon L_b)'/\varphi\le qN\). This proves \eqref{eq:13.10}.

\Needspace{4.6\baselineskip}

\subsubsection{Sharp constants for the three scalar comparisons}\label{sec:13.4.1}

\begin{statement}{13.2}{Lemma 13.2}
Assume \(0<t<1,\ 0<d\le1,\ d/(4-d)\le\epsilon\le1/3\). Denote the left-hand sides of the first two inequalities in \eqref{eq:13.11} by \(I_1,I_2\) and the right-hand side minus the left-hand side of the third by \(I_3\). Define
\[
P_1=I_1,\qquad P_2=(4-d)I_2,\qquad P_3=3V(1+C_*t)^2I_3.
\]

Then
\begin{equation*}
P_1\ge\frac5{48},\qquad P_2\ge\frac{t(1-t)}6,\qquad
 P_3\ge\frac{3t^2}{16}.
\tag{13.12}\label{eq:13.12}
\end{equation*}

Each constant is optimal on the indicated domain for the corresponding scalar polynomial.

\end{statement}

\proofstart{Proof}
Put \((4-d)\epsilon=d+4(1-d)u/3,\ 0\le u\le1\), so \(B=2(1-d)u/3\). Subtract the respective lower bounds in \eqref{eq:13.12} and multiply the three differences by \(16,216,64\), respectively. For each resulting polynomial \(Q\) choose the variables \(x\) and degrees \(n\) in the order given in the table. For \(Q=\sum_k a_k x^k\) compute
\[
b_i=\sum_{k\le i}a_k\prod_j\binom{n_j-k_j}{i_j-k_j},\qquad
 Q(x)=\sum_{0\le i\le n}b_i\prod_j x_j^{i_j}(1-x_j)^{n_j-i_j}.
\]

This inserts \(1=(x_j+1-x_j)^{n_j-k_j}\) in each monomial. For \(i_1=0,1,\ldots,n_1\) in order, the last column of the table gives the minimum of \(b_i\) over the remaining indices with \(i_1\) fixed.
\[
\begin{array}{c|c|c|l}
 &x&n&\min_{i_2,\ldots} b_i\\ \hline
 1&(t,d)&(3,2)&5,\ 19,\ 14,\ 0\\
 2&(t,d,u)&(7,4,2)&0,\ 0,\ 54,\ 216,\ 324,\ 216,\ 16,\ 0\\
 3&(t,d)&(6,6)&0,\ 0,\ 0,\ 30,\ 116,\ 146,\ 48
 \end{array}
\]

Thus all three differences are nonnegative. Before taking minima we check \(12+120+49=181\) integers in the \suppfile{38}{coefficient table}. To see sharpness, set \(d=1,\ \epsilon=1/3\). As \(t\uparrow1\) we have \(P_1\to5/48\). Keeping these parameters fixed gives
\[
P_2=th(1/6+t/4),\qquad
 P_3=t^2(6+15t+13t^2+2t^3-6t^4)/32.
\]

Letting \(t\downarrow0\) proves optimality of the other two constants.\qed

\Needspace{5.3\baselineskip}

\subsection{Reduction of positive definiteness to bivariate polynomial inequalities}\label{sec:13.5}

\paragraphhead{Ranges A--C}
In \eqref{eq:13.4} put
\[
\theta=q/(1-q),\qquad
 P_*=(1+\theta)Lt,\quad e=q\delta+\theta Lt,\quad
 \epsilon=e/V,\quad c=q\delta-Lt,\quad \varphi=\delta+P_*.
\]

Enlarge the ranges of \(\theta,\Gamma\) independently. Test both endpoints in every column below. For the pair \(q\) and \(L\) first take endpoints in \(L\) and then in the resulting dependence on \(q\). Write \(Q_0=d/(4-d)\).

\begin{datatable}{13.1}{Endpoint tests for the first three parameter ranges.}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lcccc@{}}
\toprule
Range & \(q\) & \(L\) & \(\theta\) & \(\Gamma\) \\
\midrule
A & \(0,Q\) & \(0,Gq\) & \(0,Q/(1-Q)\) & \(0,Q\) \\
B & \(1/8,Q\) & \(0,Gq\) & \(1/7,Q/(1-Q)\) & \(1/8,Q\) \\
C & \(Q_0,Q_*\) & \(Gq,(G+(1-5d/4)h/V)q\) & \(d/(4-2d),1/3\) & \(Q_0,1/4\) \\
\bottomrule
\end{tabular}
\end{datatable}

In addition, take \(w=0,1\) and the upper and lower comparison functions for \(b_1\). In C enlarge the upper bound in \eqref{eq:13.8} to \(q(K_0+5/64)\). Since \(5/64\ge1/16\) the interval still contains all actual values. Separate affinity makes every matrix a convex combination of these endpoint matrices. For \(w=1\) the choice of \(\Gamma\) is immaterial. For \(L=0\) the choice of \(\theta\) is immaterial. In A, when \(q=0\) we also have \(L=e=0\), and both choices are immaterial. Split the range of \(d\) in A at \(3/4\) so the formula for \(Q\) is fixed on each part. The resulting counts in A, B and C are 44, 36 and 48, respectively.

\paragraphhead{Range D}
Again take \(w=0,1\). For \(b_1\) take the endpoints in \eqref{eq:13.8} and \eqref{eq:13.10}. At the upper endpoint set \(\tau=\epsilon q(K_0+1/16)\), and at the lower endpoint take
\[
\tau=(7\epsilon/12-49/576)L_b.
\]

This replaces \(\epsilon^2\) by its tangent at \(7/24\). It suffices to prove positive definiteness of the two lower matrices at the endpoints since with the exact value \(\epsilon b_1\) the matrix is affine in \(b_1\).

Let
\[
p_v=1+BtR,\quad q=\Gamma=\epsilon/p_v,\quad P_*=Vp_v-\delta,\qquad
 c=\epsilon V-P_*,\qquad L=(q\delta-c)/t.
\]

Multiplying \eqref{eq:13.4} by \(p_v\) gives degree at most \((2,2)\) in \(\epsilon,R\). On \([1/4,1/3]\times[M/D_3,1/N_1]\) it suffices to check nine Bernstein coefficient matrices. The rectangle may contain points with \(\epsilon<d/(4-d)\). The multiplier \(p_v\) need only be positive on the actual profile, where \(p_v\ge1\).

For separately affine functions \(a,b\) denote their corner values by \(a_{ij},b_{ij}\). The quadratic Bernstein coefficients of their product are
\[
\langle ab\rangle_{uv}=
 \frac{\displaystyle\sum_{\substack{i+i'=u,\ j+j'=v\\ i,i',j,j'\in\{0,1\}}}
              a_{ij}b_{i'j'}}{\binom 2u\binom 2v}.
\]

For a linear term take \(b=1\). Thus, on factoring \(\langle p_v\rangle\) out of each coefficient of \(p_v\mathcal M\), the respective replacements for \(q,\epsilon,\epsilon\Gamma,P_*\) in \eqref{eq:13.4} are
\[
\frac{\langle\epsilon\rangle}{\langle p_v\rangle},\quad
 \frac{\langle p_v\epsilon\rangle}{\langle p_v\rangle},\quad
 \frac{\langle\epsilon^2\rangle}{\langle p_v\rangle},\quad
 V\frac{\langle p_v^2\rangle}{\langle p_v\rangle}-\delta.
\]

Rewrite \(\epsilon q\) in the upper bound together with \(\epsilon\Gamma\). The quotient notation is used only at interpolation nodes with nonzero denominators. Multiplying back by \(\langle p_v\rangle\) removes this denominator from the coefficient. There are \(2\cdot2\cdot9=36\) cases.

\Needspace{5.3\baselineskip}

\subsection{Integer verification and conclusion}\label{sec:13.6}

Set \(x=t\) and use \(y\in[0,1]\) to parametrize \(d\). In each case of Section~\hyperref[sec:13.5]{13.5} multiply the full matrix by the factor in the table, then multiply its fourth row by \(h\). This row scaling is only for determinant evaluation and preserves the signs of all four leading principal minors. Put \(S_0=dGV(4-d)^2(4-2d)\).

\begin{datatable}{13.2}{Parametrizations and positive factors for the leading principal minors.}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lclc@{}}
\toprule
Range & \(d\) & Factor & Degree bound \\
\midrule
A & \(3y/4,(3+y)/4\) & \(S_0\) & 48 \\
B & \((4+5y)/9\) & \(S_0\) & 48 \\
C & \(4y/5\) & \(S_0 V\), with the extra factor \(36\delta+28Gt\) for \(q=Q_*\) & 48 \\
D & \(y\) & \(dGV(1+C_*t)D_3^2N_1^2\) & 64 \\
\bottomrule
\end{tabular}
\end{datatable}

\paragraphhead{Degree bounds}
In A, B and C the factors have bidegree at most \((3,8)\). In each term the numerator degrees of \(q,\theta,\Gamma\) do not exceed the corresponding denominator degrees. The excess is at most \((0,1)\) for \(L\) and \((1,1)\) for \(P_*,e,c\). The highest powers of \(t\) come from terms such as \(\delta zl,\ J_d l_1\). In \eqref{eq:13.4} the increase in bidegree is at most \((6,4)\) per term, with another \((1,0)\) in the last row. The common factors contain \(V\) to clear \(e/V\), and C has an additional \(V\) to clear the denominator in \(L\). There are at most two factors of \(4-d\) in the denominator, coming from \(q,\Gamma\) or \(q,Q_0\), and one factor of \(4-2d\) from \(\theta\). Each matrix entry thus has degree at most twelve in each variable.

In D, writing \(p_v\) over \(D_3N_1\) gives a numerator of bidegree at most \((4,3)\). The numerator of \(tL\) vanishes identically at \(t=0\), so \(t\) still cancels after coefficient extraction. The clearing factor has bidegree at most \((10,10)\). In \eqref{eq:13.4} the four rows increase the degrees in \(t\) by at most \(3,3,6,7\), respectively, including \(h\) in the last row. Each row increases the degree in \(d\) by at most four. Thus the determinant has degree at most 64 in either variable. For the second inequality of \eqref{eq:13.11} form the three quadratic Bernstein coefficients using endpoints \(\epsilon=d/(4-d),1/3\) and multiply by \((4-d)^2\). Multiply the first expression by the same factor. Subtract the left-hand side of the third from the right-hand side and multiply by \(V(1+C_*t)^2\). The five polynomials have degree at most twelve in either variable.

\paragraphhead{Verification by interpolation}
For a polynomial \(P\) of bidegree at most \((m,m)\) use the interpolation nodes \(x_i=-2-2i,\ y_j=-16-2j,\ 0\le i,j\le m\). All calculations use exact rational and integer arithmetic. Define
\[
T_{ki}(a)=[X^k]\,(-1)^i\binom mi(1+X)^{n-m}
       \prod_{0\le j\le m,\ j\ne i}\{a+2j+(a+2j+1)X\}.
\]

By Lagrange interpolation the sum
\[
\sum_{i,j=0}^m T_{ki}(2)P(x_i,y_j)T_{lj}(16)
\]
equals the coefficient of \(X^kY^l\) in \((1+X)^n(1+Y)^nP(X/(1+X),Y/(1+Y))\) multiplied by \((2^m m!)^2\). Its sign is therefore the sign of the corresponding Bernstein coefficient. The calculation also multiplies by fixed positive integers to make each division exact and checks exact divisibility at every step. It uses \(n=128\) for matrices and \(n=32\) for scalars.

In the \suppfile{39}{integer calculation}, \texttt{matrix} implements \eqref{eq:13.4}, \texttt{abc} and \texttt{fourth} implement Section~\hyperref[sec:13.5]{13.5}, and \texttt{slope1} and \texttt{slope2} implement \eqref{eq:13.11}. The four leading principal minors are computed by the permutation formula. The counts are as follows.

\begin{datatable}{13.3}{Coefficient counts from integer interpolation.}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Log & Cases & Polynomials per case & Coefficients per polynomial & Negative \\
\midrule
\suppfile{40}{A} & 44 & 4 & 16641 & 0 \\
\suppfile{41}{B} & 36 & 4 & 16641 & 0 \\
\suppfile{42}{C} & 48 & 4 & 16641 & 0 \\
\suppfile{43}{D} & 36 & 4 & 16641 & 0 \\
\suppfile{44}{Scalars} & 1 & 5 & 1089 & 0 \\
\bottomrule
\end{tabular}
\end{datatable}

Each calculation also verifies a positive entry in column \(l=n\). Where \(y=0\) is needed, in the second part of A, in B and for the scalars, column \(l=0\) also has a positive entry. Since \(0<x<1\), this gives the required strict sign.

\Needspace{4.6\baselineskip}

\subsubsection{A direct calculation before the change of basis}\label{sec:13.6.1}

The \suppfile{45}{second integer calculation} starts from \eqref{eq:4.2}, eliminates \(q_r\) and applies the congruence in Section~\hyperref[sec:13.2]{13.2}. It uses addition and convolution of integer coefficient arrays with a separate common positive denominator. Put \(s_0=-k\delta-C_0\). Before the change of basis the entries at positions \((2,2),(3,4),(4,4)\) can be computed as follows. Tildes include the lower bounds of Section~\hyperref[sec:13.2]{13.2}.
\[
\begin{aligned}
 \widetilde M_{22}&=k+\frac{\delta}{2dG}+\frac{(1+t)c-qh}{4dt},\\
 2\widetilde M_{34}&=H(-T+zl)+e(r+T)+\varphi s_0+eJ_d/2-V\varphi k\\
 &\quad+VX_z-X-cT-\delta\ell-2tU_d+Hk-kdJ_d(\epsilon-\epsilon\Gamma),\\
 h\widetilde M_{44}&=V\{\varphi T(1+w)+h(\varphi k-\epsilon(T+k)+\tau)\}.
\end{aligned}
\]

In the first formula the constant term of the numerator at \(t=0\) cancels. The second uses \(\varphi U_d=eJ_d\) before enlarging the ranges of \(\theta,\Gamma\). The third follows directly from \(C/W\). For entry \((3,3)\) first insert \(s=s_0+U_d/2\) and cancel all terms containing \(HU_d\) before collecting terms.

In D write \(R=(1-\xi)M/D_3+\xi/N_1\) and put
\[
D_*=D_3N_1,\qquad p_N=D_*+Bt\{(1-\xi)MN_1+\xi D_3\}.
\]

To clear denominators multiply by \(dGV(1+C_*t)D_*p_N\). This is the factor in row D of the table multiplied by \(p_v\). Rescale each of \(\epsilon,\xi\) linearly to \([0,1]\). Before taking principal minors, extract coefficients of the quadratic matrix polynomial \(P\) along the two axes in succession using
\[
P(0),\quad 2P(1/2)-(P(0)+P(1))/2,\quad P(1).
\]

Write the minors after clearing denominators as \(\sum a_{ij}x^iy^j\). Test directly that
\[
\sum_{i\le k,\ j\le l}\binom{n-i}{k-i}\binom{n-j}{l-j}a_{ij}\ge0
\]
and check strict positivity in the two columns specified above. This method reads the actual degrees directly from the coefficient arrays. Each algorithm checks \(10\,921\,941\) coefficients. The \suppfile{46}{identity check} also puts both expressions over the same fixed positive factor and tests equality at every interpolation node above. By the degree bounds, counting polynomial zeros first in one variable and then in the other proves the identity.

\begin{datatable}{13.4}{Degree bounds and comparison counts for the independent expansion.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lcrr@{}}
\toprule
Range & Bidegree bound & Zero coefficients & Integer comparisons \\
\midrule
\suppfile{47}{A} & \(19,31\) & 21044 & \suppfile{48}{422576} \\
\suppfile{49}{B} & \(19,31\) & 12 & \suppfile{50}{345744} \\
\suppfile{51}{C} & \(27,38\) & 43488 & \suppfile{52}{460992} \\
\suppfile{53}{D} & \(55,47\) & 32508 & \suppfile{54}{608400} \\
\suppfile{55}{Scalars} & \(6,6\) & 73 & \suppfile{56}{845} \\
\bottomrule
\end{tabular}
\end{datatable}

Both calculations establish the same signs, so \eqref{eq:13.4} is positive definite. All weights are bounded on any fixed physical profile. The flux tends to zero at both ends, contradicting strict positivity of its derivative on a nontrivial decaying solution. The four ranges cover all parameters of Proposition~\hyperref[result:13.1]{13.1} since \(65/9<8\).\qed
\manuscriptsection{\texorpdfstring{Auxiliary integrals and a flux for \(g\ge2,\ 1/3\le\nu\le3\)}{Auxiliary integrals and a flux for g≥2, 1/3≤ν≤3}}{Intermediate conductivity}\label{sec:14}

\begin{statement}{14.1}{Proposition 14.1}
For \(g\ge2,\ 1/3\le\nu\le3\) there is no nontrivial solution of \eqref{eq:A7} decaying at both ends for \(\lambda\in i\mathbb R\setminus\{0\}\).

\end{statement}

Retain \eqref{eq:13.1}. Since \(\nu\le1+g\), the function \(\eta=\epsilon\rho\) is nondecreasing, \(q\) is nonincreasing and \(\varphi\ge V,\ q\ge d/(4-d)\). We choose new weights \(\alpha,\beta\) to remove the term \(U/z^2\) from \((n_B)_z\).

\Needspace{5.3\baselineskip}

\subsection{A comparison for the logarithmic derivative}\label{sec:14.1}

Set
\[
M=\rho'/\rho,\qquad
 b_0=\epsilon-1+d/G,\qquad
 \eta_R=(\sqrt{b_0^2+8\epsilon}-b_0)/2,\quad
 q_R(\epsilon,d)=\epsilon/(\epsilon+\eta_R).
\]

Increasing \(Z/(1-Z)\) to \(d/G\) at the right end in \eqref{eq:A2} gives
\[
0<\eta\le\eta_R<2,\qquad q\ge q_R(\epsilon,d),\qquad
 \epsilon=q_R(1-d/G)+2q_R^2/(1-q_R).
\]

The positive root \(\eta_R\) increases with \(\epsilon\) because the partial derivative of the quadratic with respect to \(\epsilon\) is \(\eta_R-2<0\). The last identity shows that \(q_R\) increases with both \(\epsilon,d\). In particular, for \(\epsilon\ge1/3\) we have \(q\ge 1/6\), as can be checked at the limit \(d=0,\epsilon=1/3\).

\begin{statement}{14.2}{Lemma 14.2}
The following constants hold throughout the corresponding closed intervals.
\begin{equation*}
0\le M\le a_m qh,\qquad
 \begin{array}{c|ccc}
  \epsilon&[1/3,1]&[1,5/4]&[5/4,3]\\ \hline
  a_m&3/5&3/4&1
 \end{array}
\tag{14.1}\label{eq:14.1}
\end{equation*}

\end{statement}

\proofstart{Proof}
From \eqref{eq:13.1},
\[
M=\varphi-\delta-Gt/\rho,\quad q'=-q(1-q)M,\quad
 M'=(H+Gt/\rho)M+qtj\{d-d\varphi/(2V)-G/\rho\}.
\]

Write \(a=a_m\). At \(M=aqh\) we have
\[
(M-aqh)'\ge aqh(H+Gt/\rho)+qtj\{aq+d-d\varphi/(2V)-G/\rho\}.
\]

If the expression in braces is nonnegative, the derivative is strictly positive. Otherwise use \(j\le h\) followed by \(Gt/\rho=V(\eta+\epsilon-1)+z-aqh\) and \(V=h+tG/2\). Dividing the resulting lower bound by \(qh\) gives \(hA+tB/2\), where
\[
\begin{aligned}
 A&=(2a-1)\eta+(1-a)(1-\epsilon+aq),\\
 B&=2aq+(2a-1)G\eta+(1-a)G(1-\epsilon)+d(1+a-\eta-\epsilon).
 \end{aligned}
\]

For \(a=3/5\) we have \(A\ge0,\ 5B\ge6q+(2-6d)\eta+3d\). If \(d\le1/3\) the right-hand side is positive. If \(d>1/3\) substitute \(\eta\le1+2(1-d)/3,\ q\ge d/4\) to obtain the lower bound \((10-41d/2+12d^2)/3>0\). The estimate on \(\eta\) follows from the root at \(\epsilon=1\). Substituting the bound in the quadratic and multiplying by \(G\) gives \((1-d)^2(10+4(1-d))/9\).

For \(a=3/4\) we have \(\eta\le3/2,\ q>1/3\), hence \(A\ge0\) and
\[
B/2\ge 1/4+(1/2-3d/4)\eta-G/32+d/4>0.
\]

The last step fixes \(\eta\) and tests \(d=0,1\). For \(a=1\) we have \(hA+tB/2=\delta\eta+t(q+d(1-\epsilon/2))>0\), since \(q>1/2\) when \(\epsilon>2\). Thus the derivative at a crossing is strictly positive, whereas at the right end \(M\to0,\ q_+h_+>0\). This proves the lemma.\qed

Section~\hyperref[sec:20]{20} improves the second entry of \eqref{eq:14.1} to \(3/5\). We retain the weaker constants in the table so the argument here is independent of that improvement.

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{Simultaneous bounds on \(q,\varphi\)}{Simultaneous bounds on q,φ}}\label{sec:14.2}

Choose an interval \([E_0,E_1^*]\) for \(\epsilon\), with \(E_1^*\) denoting only its numerical upper endpoint. From \eqref{eq:14.1} and \(q\ge q_R\),
\begin{equation*}
\begin{gathered}
 q\ge\max\{q_R(E_0,d),d/(4-d)\},\\
 \max\{V,E_0V/q,\delta+Gtq/(1-q)\}\le\varphi,\\
 \varphi\le\min\{E_1^*V/q,\ V(1-d/G+2q/(1-q)),\
                  \delta+Gtq/(1-q)+a_m qh\}. 
\end{gathered}
\tag{14.2}\label{eq:14.2}
\end{equation*}

We can also exploit a condition along the upstream part of the profile. Set \(\chi=\varphi/V-1,\ B_0=((4-d)\epsilon-d)/2\). Equation \eqref{eq:13.1} gives
\[
(\chi/t)'=(z+H-qj)\chi/t-B_0.
\]

To the right of any observation point, \(\eta\) is nondecreasing. Thus \(z+H=z+(1-z)\eta\) stays above the value of \(\min(1,z+H)\) at that point. Moreover \(qh\) is nonincreasing. Consequently,
\[
\chi\{\min(1,z+H)-qh\}\le B_0 t.
\]

If this failed, the expression in braces would be positive. Using this lower bound to the right of the point in the preceding differential equation would force exponential growth of \(\chi/t\), contradicting boundedness. Substituting \(\epsilon=q(1+\chi)\) and using \(\min(1,z+H)\ge1-Vq\) yields, for any known lower bound \(\varphi_-\le\varphi\),
\begin{equation*}
\begin{gathered}
 K_m=\max\{1-2q-(1-d)qt,\ \min(1,z+(1-q)\varphi_-)-qh-(4-d)qt/2\},\\
 K_m>0\quad\Longrightarrow\quad
 \varphi\le V\{1+((4-d)q-d)t/(2K_m)\}.
 \end{gathered}
\tag{14.3}\label{eq:14.3}
\end{equation*}

\Needspace{5.3\baselineskip}

\subsection{An auxiliary weight for this section and the next}\label{sec:14.3}

Let \(a,B,s_0\) be constant along the profile and set
\begin{equation*}
\begin{gathered}
 D=thw=2\mathfrak c/d,\qquad F=(th-D)/V=tj/V,\\
 \alpha=a+\beta,\quad\beta=Bt,\quad c_R=2B/d,\quad S=aV+Bt,\\
 s=s_p=s_0+aGt-Bth+Bqtj=s_0+aGt-BD-B(1-q)tj,\\
 D_1=S-s_0-aGt,\quad L_0=-(D_1)_t=a(G+d/2)-B.
\end{gathered}
\tag{14.4}\label{eq:14.4}
\end{equation*}

Since \(qtj=2U/d\), we have \(s_t=aG+B(Gt-H)\) and hence \(s_z=g\alpha-c_R H\). Take the bounded solution given by integration to the right of the equation
\[
\ell'=\varphi\ell-HS-es+\epsilon\beta E.
\]

Then \(d_R=0\) in \eqref{eq:4.2}. With \(\mathcal K,\mathbb E\) as in Section~\hyperref[sec:12]{12}, put \(\mathcal P=\mathbb E[q],\ p=z-U/V\). We have
\begin{equation*}
\begin{aligned}
 \ell&=\mathbb E[\mathcal C],\quad
 \mathcal C=S-q(D_1+BD)-q(1-q)BF,\\
 \ell&=aH+(a+2B/d)\mathcal K[Hp]+(s_0-BD)\mathcal P.
 \end{aligned}
\tag{14.5}\label{eq:14.5}
\end{equation*}

The first identity follows on dividing \(HS+es-\epsilon\beta E\) by \(\varphi\). The second uses \(\varphi H-H'=(V-p)H+eGt,\ Hp=Hz-\epsilon E\).

For this section and Section~\hyperref[sec:15]{15}, respectively, take
\[
\begin{array}{c|ccc}
 &a&B&s_0\\ \hline
 \text{Section 14}&1/4&1/(2G)&-1/4-(1+(1-d)^2)/8\\
 \text{Section 15}&1/3&1/(3G)&-(2-d/2)/3+(1-d)/32
 \end{array}
\]

Both rows satisfy \(S_t\ge B/2,\ S_t+L_0=aG\ge B/2,\ D_1>B/2\). Along a fixed profile \(0\le F\le1/2\) and
\[
F_t=(1-2t+dt^2/2-dD/2)/V^2,\quad F_{tt}=(-G-d^2D/2)/V^3,\quad -2/G\le F_t\le1.
\]

The lower bound uses \(F_t=(1-2t)/V+dF/(2V)\) and the upper bound uses decreasing tangent slope. Hence \(\mathcal C_q\le-D_1+B/2<0,\ \mathcal C_t\ge B/2-B/4>0\). Since \(q\) is nonincreasing, \(\ell\ge\mathcal C\).

Write \(\Delta=\mathbb E[\bar t]-t\), where a bar indicates a downstream value in the integral. For any common downstream lower bound \(q_R^0\le\bar q\) we have
\begin{equation*}
\begin{aligned}
 \Delta&=\mathcal K[t']=\mathbb E[\bar q^2 F(\bar t)/\epsilon],\\
 \ell&\le S-\mathcal P D_1-BD q_R^0+
    \{S_t+\max(qL_0,q_R^0 L_0)-B\eta\}\Delta.
 \end{aligned}
\tag{14.6}\label{eq:14.6}
\end{equation*}

Indeed, \(S,D_1\) are affine in \(t\), and \(\mathbb E[\bar q(1-\bar q)F(\bar t)]=\mathcal K[\bar\eta\,\bar t']\ge\eta\Delta\). Moreover \(\varphi-U/z=\varphi-qj\ge H\) implies \(\mathcal K[Hp]\le\mathcal K[zH]\le z\).

\Needspace{5.3\baselineskip}

\subsection{Upper comparison functions in the intermediate range}\label{sec:14.4}

Choose \(q_R^0=q_R(E_0,d)\). On a box we may replace \(d\) by its lower endpoint or first improve \(E_0\) using \(\epsilon\ge q\varphi_-/V\). Set
\begin{equation*}
\sigma=(2-gq_R^0/(1-q_R^0))_+,\qquad
 Q=\max\left\{q_R^0,\ 1-H-\sigma z,\ q-\frac{a_m q^2 h(1-q)}{\varphi-a_m q^2 h}\right\}.
\tag{14.7}\label{eq:14.7}
\end{equation*}

Then \(Q\le\mathcal P\). The second term follows from
\[
\mathcal P-1+H=\mathcal K[(g-2\rho)ez+HU/V]\ge-\sigma\mathcal K[zH]\ge-\sigma z.
\]

For \(\epsilon\ge1\) one may take \(\sigma=0\) directly. Indeed, at \(X=d/G,\rho=G/d\) in the endpoint equation we have \(\rho(\epsilon(1+\rho)-1+X)\ge(G/d)^2+1\ge2=gX\), so \(\rho\le g/2\). For the third term use \eqref{eq:14.1} and monotonic decrease of \(q^3h/V\) along the profile to obtain
\[
q-\mathcal P=\mathcal K[-q']\le a_m(q^2h/\varphi)\mathcal K[H]
       =a_m(q^2h/\varphi)(1-\mathcal P).
\]

On a comparison interval we may replace \(H\) in \eqref{eq:14.7} by \((1-q)\varphi_+\) and \(\varphi\) in the denominator by \(\varphi_-\). Omit this term if the lower endpoint of the denominator is nonpositive.

Since \(S_t+\bar q L_0>0\), the two representations in \eqref{eq:14.5} give
\begin{equation*}
\ell\le\min\{G/8+B-QD_1(1),\ H/4+(d/8+B)t+s_0Q\}-BDq_R^0.
\tag{14.8}\label{eq:14.8}
\end{equation*}

We also need \eqref{eq:14.6}. By \(F_t\ge-2/G\) and the tangent bound for \(F\),
\begin{equation*}
(1-w)\Delta_-\le\Delta\le\Delta_+,\quad
 \Delta_-=\frac{(q_R^0)^2th}{(\epsilon+2(q_R^0)^2/G)V},\qquad
 \Delta_+=\frac{qthV}{\varphi V-q(1-2t+dt^2/2)}.
\tag{14.9}\label{eq:14.9}
\end{equation*}

Indeed, \(\Delta\ge (q_R^0)^2(F-2\Delta/G)/\epsilon\) and \(\Delta\le q^2(F+F_t\Delta)/\epsilon\). In the latter inequality increase \(F,F_t\) by setting \(D=0\) and rearrange to obtain the upper bound. The next refinements are used only when the upper-bound denominator is strictly positive.

For \(1/3\le\epsilon\le1\) we use \(L_0\le(1-d)/4\) to obtain
\begin{equation*}
\ell\le S-QD_1+\{B-d/8+q(1-d)/4\}\Delta_+.
\tag{14.10}\label{eq:14.10}
\end{equation*}

We also drop the last nonpositive term of \eqref{eq:14.8} in this case.

For \(1\le\epsilon\le3\) let
\[
\begin{aligned}
 C_1&=B-d/8+\max\{qL_0,q_R^0 L_0\}-B\eta ,\\
 q_0&=\min(q,3/4),\qquad A_0=a_m q_0^3(1-q_0)/\epsilon.
 \end{aligned}
\]

Throughout the downstream interval \(\bar q^3(1-\bar q)\le q_0^3(1-q_0)\). Using the tangent to \(h/V\) gives
\[
q-\mathcal P\le A_0\mathbb E[\bar h/\bar V]\le A_0(h/V-G\Delta/(2V^2)).
\]

Hence \(\ell\le u+C_2\Delta-BDq_R^0\), where we may take
\[
(u,C_2)=(S-QD_1,C_1)
 \quad\text{or}\quad
 (S-qD_1+D_1 A_0h/V,\ C_1-D_1 A_0G/(2V^2)).
\]

Put \(C_+=\max(C_2,0),\ C_-=\min(C_2,0)\). Retain a common term \(-BDq_R^0/2\) in \eqref{eq:14.8} and these two bounds. After using both sides of \eqref{eq:14.9}, the remaining expression involving \(w\) is affine in \(w\). Taking the larger endpoint value gives
\begin{equation*}
\ell\le u+C_+\Delta_++\max\{C_-\Delta_-,-Bthq_R^0/2\}-BDq_R^0/2.
\tag{14.11}\label{eq:14.11}
\end{equation*}

In the calculation \(\varphi_-,\varphi_+\) are common endpoints for the entire box. Use \(\eta\ge(1-q)\varphi_-/V,\ H\le(1-q)\varphi_+\) and intersect the bounds \(q\varphi_\pm/V\) with the given range of \(\epsilon\). Use the lower endpoint to increase \(A_0\), the upper endpoint to decrease \(\Delta_-\), and substitute \(\varphi_-\) into \(\Delta_+\). Increasing \(A_0\) is valid since \(h/V-G\Delta/(2V^2)\ge0\). The comparison functions are therefore independent of the interpolation variable \(\varphi\) and separately affine in \(w\).

\Needspace{5.3\baselineskip}

\subsection{From (4.2) to a four-by-four matrix}\label{sec:14.5}

Retain \(k,C_0,l,l_1,J_d,U_d\) from Section~\hyperref[sec:13]{13} and put \(s_k=-k\delta-C_0+U_d/2\). Take
\[
\begin{aligned}
 m=m_0&=z^2/(dG),\quad T=gm=t^2/2,\quad n_B=(Vz+U)/(dG),\\
 X&=zT+Jx,\qquad C=VX-U(T+\ell),\\
 f&=VzT+Jf_1,\qquad f_1=(1-q)(s_k-T+zl)+qr.
\end{aligned}
\]

The choices of \(x,r\) are given in the table. First define
\[
\begin{aligned}
 x_0&=1/4+d(t/4-1/10),\\
 r_0&=3/8-d/10-dt^2h^2/2-dt^2h/4-(1-d)t^2-d(t/4-t^2/8+t^6/2),\\
 \zeta&=d\{3h^3(1+3t)-1\}/20.
\end{aligned}
\]

\begin{datatable}{14.1}{Piecewise choices of \(x\) and \(r\) for the flux.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lcc@{}}
\toprule
\(\epsilon\) & \(x\) & \(r\) \\
\midrule
\([1/3,1]\) & \(x_0\) & \(r_0\) \\
\([1,5/4]\) & \(x_0\) & \(r_0+\zeta\) \\
\([5/4,2]\) & \(x_0-(1+d)h/32\) & \(r_0+\zeta\) \\
\([2,3]\) & \(x_0-(1+d)h/16\) & \(r_0+\zeta-dt^2/12\) \\
\bottomrule
\end{tabular}
\end{datatable}

By \eqref{eq:14.4}, \(s=s_k-dt(h-qj)/(4G)\). In \eqref{eq:4.2} we have \(d_q=-2zA_r/(dG)\). After eliminating \(q_r\) we work directly in the coordinates \((A_r,B_r,\psi,y_0)\). Using \(1/(1-w)\ge1+w\) for the last diagonal entry gives the lower matrix
\begin{equation*}
\begin{aligned}
 M_{11}&=\alpha+\beta-U_d/(GV),\qquad M_{12}=1/8,\qquad M_{22}=(1+c)/(2dG),\\
 2M_{13}&=2T+(1-2t)x+tjx_t+s-\alpha H,\quad 2M_{23}=T+s-\beta H,\\
 2M_{33}&=T(3-4z)+(H-Gt)(s_k-T+zl)\\
 &\quad +(1-q)J_d(2Gk-H/2-2t+dl_1)+cr+2U_d r_t-2Gt(T+jx)-2Hs,\\
 2M_{14}&=\varphi x+\ell,\qquad 2M_{24}=\ell-\epsilon(1-q)J_d/G,\\
 2M_{34}&=H(s_k-T+zl)+er-V\varphi x+e(T+\ell)+VX_z-X\\
 &\quad -c(T+\ell)-qt^2j-(\varphi\ell-HS-es+\epsilon\beta E),\\
 h M_{44}&=V\varphi\{T(1+w)+hx\}-he(T+\ell).
\end{aligned}
\tag{14.12}\label{eq:14.12}
\end{equation*}

Here \(X_z=3T+(1-2t)x+tjx_t\). For entry \((3,3)\) differentiate \(J f_1=E(s_k-T+zl)+Ur\) using \(E_z=H-Gt\) and \((s_k)_z=gk-H/(2d)\). The last parenthesis in entry \((3,4)\) comes from \(U\ell_z\).

In a second calculation we write entry \((3,3)\) as \(M_{33}\) of \eqref{eq:13.4} plus \(H(s_k-s)+Gt j(k-x)\). The original part independent of \(c,U_d\) is
\[
\frac{3-2t-dt^2(1+12t^3-14t^4)+(1-d)^2(1-4t^2)+2(1-d)^3t
      +D\{3+8t+10dt^4+(1-d)(3+4t)\}}{16}.
\]

Entry \((3,4)\) simplifies to
\[
2M_{34}=\varphi f_1+x\{V(1-2t-\varphi)-J\}+Vtjx_t
    +(2V+\varphi)T-qt^2j-\delta\ell+HS+es-\epsilon\beta E.
\]

The two calculations share the bounds on the profile and the auxiliary integral.

\Needspace{5.3\baselineskip}

\subsection{Testing positive definiteness}\label{sec:14.6}

Subdivide \(t,d\in[0,1],\ q\in[1/6,1]\) by interval bisection. Intersect the ranges for \(\varphi\) from \eqref{eq:14.2}--\eqref{eq:14.3}. Omit optional upper bounds with denominator \(1-q\) if the denominator is not bounded away from zero. Use \eqref{eq:14.5}, \eqref{eq:14.8} and either \eqref{eq:14.10} or \eqref{eq:14.11} to bound \(\ell\). Fix \(t,d,q\) and substitute \(H=(1-q)\varphi,\ e=q\varphi,\ \epsilon=e/V,\ c=\delta-H\) in \eqref{eq:14.12}. The four-by-four matrix is separately affine in \(\varphi,w\) and in the interpolation parameter for \(\ell\). Hence it suffices to test \(\varphi=\varphi_\pm,\ w=0,1\) together with the two comparison functions for \(\ell\), giving eight cases. The comparison values need not correspond to actual points of a profile.

In this section and the next we complete squares in the same order. Write \(R_2=1/M_{22}\) and define
\[
\begin{aligned}
 A&=M_{11}-R_2M_{12}^2,\quad
 u=M_{13}-R_2 M_{12}M_{23},\quad i=M_{14}-R_2 M_{12} M_{24},\\
 F_s&=M_{33}-R_2M_{23}^2-u^2/A,\quad
 K_s=M_{34}-R_2M_{23}M_{24}-ui/A,\\
 Y_s&=\xi_0(M_{44}-R_2M_{24}^2-i^2/A).
 \end{aligned}
\]

Take \(\xi_0=h\) here and \(\xi_0=\nu h\) in Section~\hyperref[sec:15]{15}. Positive definiteness is equivalent to
\begin{equation*}
M_{22}>0,\quad A>0,\quad F_s>0,\quad Y_s>0,\quad
                         F_sY_s-\xi_0 K_s^2>0.
\tag{14.13}\label{eq:14.13}
\end{equation*}

The calculation checks the sign of \(2dG M_{22}\) to avoid division by zero on the enclosing face \(d=0\).

The \suppfile{57}{integer calculation} uses \suppfile{58}{eight rows}. The first four differentiate directly, and the last four use the simplified formulas. Each row gives the numerators and denominators of the endpoints for \(\epsilon\) followed by the switch for direct differentiation. Bisect along the largest of \(3|\Delta t|,|\Delta d|,2|\Delta q|\). When a denominator interval contains zero, drop the corresponding optional upper bound or bisect further. Each terminal box must be excluded by a necessary condition or pass \eqref{eq:14.13} in all eight cases. See Section~\hyperref[sec:11]{11} for interval arithmetic and coverage.

In the order of the four intervals for \(\epsilon\), the numbers of strictly positive terminal boxes from direct differentiation are \suppfile{59}{3,722,980}, \suppfile{60}{1,114,473}, \suppfile{61}{3,840,311} and \suppfile{62}{5,849,670}. The simplified formulas give \suppfile{63}{948,892}, \suppfile{64}{282,952}, \suppfile{65}{728,546} and \suppfile{66}{1,175,650}. Both calculations use only the constants of \eqref{eq:14.1}.

Positive definiteness gives \(\Phi_z>0\) in \eqref{eq:4.2} for a nontrivial solution, since the remaining square is \(Vm|q_r|^2/U\) when the other four components vanish. On each fixed profile with positive endstates the weights are bounded and the flux tends to zero at both ends. This contradiction proves Proposition~\hyperref[result:14.1]{14.1}.\qed
\manuscriptsection{\texorpdfstring{A uniform comparison for \(0<\nu\le 1/3\)}{A uniform comparison for 0<ν≤ 1/3}}{Low conductivity}\label{sec:15}

\begin{statement}{15.1}{Proposition 15.1}
Assume \(g\ge2,\ 0<\nu\le1/3\). Then \eqref{eq:A7} has no nontrivial solution decaying at both ends for \(\lambda\in i\mathbb R\setminus\{0\}\).

\end{statement}

For small \(\nu\) the coefficient \(\varphi=V/\nu+H\) is large. We retain this coefficient in the last thermal diagonal entry, eliminate \(1/\nu\) from the other entries and compare bounded quantities. Retain the notation of \eqref{eq:13.1} and \eqref{eq:14.4}--\eqref{eq:14.6}. In particular \(D=thw,\ j=h(1-w)\). In this section take
\[
a=1/3,\quad B=1/(3G),\quad s_0=-(2-d/2)/3+(1-d)/32.
\]

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{Bounds on the logarithmic derivative in terms of \(H\) and \(q\)}{Bounds on the logarithmic derivative in terms of H and q}}\label{sec:15.1}

By \eqref{eq:A2} we still have \(0<\eta=H/V<2,\ 3/5\le q=1/(1+\nu\eta)\le1\). Put \(M=\rho'/\rho\).

\begin{statement}{15.2}{Lemma 15.2}
Throughout the open profile,
\begin{equation*}
\frac{qj}{2}\le M\le\frac{qh}{V}.
\tag{15.1}\label{eq:15.1}
\end{equation*}

\end{statement}

\proofstart{Proof}
At \(M=qh/V\) the derivative identity in Lemma~\hyperref[result:14.2]{14.2} gives
\[
(M-qh/V)'\ge(qh/V)(H+Gt/\rho)
          +qtj\{d-d\varphi/(2V)-G/\rho+qG/(2V^2)\}.
\]

If the expression in braces is negative, use \(j\le h\) and \(Gt/\rho=\varphi-\delta-M\). The resulting lower bound divided by \(qh\) is \(\eta+z/V+qt(G-dh)/(2V^2)>0\). Otherwise the derivative is positive directly. At the right end \(M\to0,\ h_+>0\), which proves the upper bound.

Set \(R_m=M-qj/2\). Since \(qj=U/z,\ (qj)'=(c-qj)qj\),
\[
R_m'=(H+Gt/\rho)R_m+qj\{H-\delta/2+qj/2-Gt/(2\rho)+dt(1-\varphi/(2V))\}.
\]

When \(R_m\le0\) we have \(M\le h/2\). From \(Gt=H\{1+\nu(H-\delta-M)/V\}\) we obtain
\[
H\le\max\{Gt,\delta+M\}\le2V-h/2\le V/\nu-\delta-M.
\]

Here \(Gt=2V-2h,\ \delta\le V,\ h\le V\). Hence \(Gt/\rho=V/\nu+H-\delta-M\ge2H\). Also \(qj\le h\le\delta,\ \varphi/V\ge3\), so \(R_m'<0\). If \(R_m\le0\) at any point, the function would thereafter decrease strictly, contradicting its zero limit at the right end.\qed

Consequently \(H\) satisfies all the following conditions,
\begin{equation*}
\begin{gathered}
 b_m=1-\nu(\delta+M)/V\ge1-2\nu\ge1/3,\quad
 H=\frac{2Gt}{b_m+\sqrt{b_m^2+4\nu Gt/V}},\\
 H=Gt+(1-q)(1-2t+M),\qquad q=(1+\nu H/V)^{-1}. 
 \end{gathered}
\tag{15.2}\label{eq:15.2}
\end{equation*}

The first line uses \(h\le V^2\). The second identity for \(H\) follows from \((1-q)M=H-(1-q)\delta-qGt\). On \(0\le w\le1/2\) take \(M\in[qh/4,qh/V]\), and on \(1/2\le w\le1\) take \(M\in[0,qh/V]\). The enclosures for \(H,q\) on each half apply at both of its endpoints.

\Needspace{5.3\baselineskip}

\subsection{Affine bounds for the auxiliary weight}\label{sec:15.2}

On the same parameter box and the same half-interval write \(H_0\le H\le H_1,\ \underline q\le q\le\overline q\). Set \(q_0=\min(q,3/4)\). From \eqref{eq:15.1},
\[
q-\mathcal P=\mathcal K[-q']\le\nu q_0^3(1-q_0)h/V^2.
\]

Here we used monotonic decrease of \(h/V^2\). Let \(A_0\) bound the right-hand side from above on the box. Equation \eqref{eq:14.6} and \(F_t\le1\) give
\[
\Delta\le\nu q^2(F+\Delta),\qquad
 \Delta\le\frac{\nu\overline q^2 tj}{V(1-\nu\overline q^2)}.
\]

Since \(L_0=a(G+d/2)-B>0\), equations \eqref{eq:14.5}--\eqref{eq:14.6} yield
\begin{equation*}
\begin{aligned}
 \ell_-&=S-q(D_1+BD)-q(1-\underline q)Btj/V\le\ell,\\
 \ell&\le\ell_+=S-qD_1+D_1 A_0-3BD/5\\
 &\qquad +(B-ad/2+\overline q L_0-BH_0/V)_+
        \frac{\nu\overline q^2 tj}{V(1-\nu\overline q^2)}.
\end{aligned}
\tag{15.3}\label{eq:15.3}
\end{equation*}

The bounds are separately affine in \(q,w\). The ordering \(\ell_-\le\ell_+\) is needed only along the actual profile and need not hold at nonphysical comparison points.

\Needspace{5.3\baselineskip}

\subsection{Choice of flux and completion of squares}\label{sec:15.3}

In \eqref{eq:4.1} use \(\alpha,\beta,s,c_R\) from \eqref{eq:14.4} and \(\ell\) from \eqref{eq:14.5}. Set
\[
\begin{gathered}
 L=1-h/8,\qquad L_*=L+t/16,\\
 m=m_0=z^2 L/(dG),\quad n_B=zVL/(dG)+2BU/d,\quad T=gm=t^2L/2,\\
 x_1=1/4+t/2,\quad x=\nu x_1,\quad \omega=(1-d)t^2/6,\quad f_0=-(1/2+d/8)t^2,\\
 X=zT+Jx,\quad C=VX-U(T+\ell+\omega),\qquad
 f=VzT-U(T+s+\omega)+\nu J f_0.
\end{gathered}
\]

In \eqref{eq:4.2} we have \(d_q=-m_z A_r-\omega\psi,\ m_z=tL_*/G\). The loss on eliminating \(q_r\) is
\[
\frac{qjG}{2VtL}\left|m_z A_r+\omega\psi\right|^2.
\]

Write \(Z_s=T+s+\omega,\ T_t=tL_*,\ s_t=aG+B(Gt-H)\). In coordinates \((A_r,B_r,\psi,y_0)\) a lower bound for the remaining four-dimensional form has matrix
\begin{equation*}
\begin{aligned}
 M_{11}&=\alpha+tL_* /(2G)-qtj L_*^2/(2GVL),\\
 2M_{12}&=a+2\beta-tL_*/G,\qquad
 2dG M_{22}=2dt/3+\delta L+Vt/8+2c/3,\\
 2M_{13}&=t^2L_*+(1-2t)x+tj x_t+s-\alpha H-qj L_* \omega/(VL),\\
 2M_{23}&=T+s-\beta H,\\
 2M_{33}&=\delta T+VtT_t-c Z_s-qtj(Z_s)_t+\nu\{(1-2t)f_0+tj(f_0)_t\}\\
 &\quad-2Gt(T+jx)-2Hs-Gqj\omega^2/(tVL),\\
 2M_{14}&=Vx_1/q+\ell,\qquad
 2M_{24}=\ell+(\beta-tL/(2G))H-\beta(qH)j/V,\\
 2M_{34}&=V(f_0-Vx_1)/q+VX_z-X-c(T+\omega)
               -\delta\ell-qtj(T_t+\omega_t)+HS-\beta(qH)J/V,\\
 \nu h M_{44}&=V^2\{T(1+w)+hx\}/q-Vh(T+\ell+\omega).
\end{aligned}
\tag{15.4}\label{eq:15.4}
\end{equation*}

In entry \((3,3)\) the identity \(2\omega^2/t=\omega\omega_t\) avoids division by \(t\). For entry \((3,4)\) first combine terms as
\[
(f-C)/W=e(\ell-s)+V(f_0-Vx_1)/q,\qquad
 -U\ell_z=-\varphi\ell+HS+es-\epsilon\beta E
\]
and use \(X_z=T+tT_t+(1-2t)x+tjx_t,\ \epsilon E=HqJ/V\). In the last entry use only \(1/(1-w)\ge1+w\).

\Needspace{5.3\baselineskip}

\subsection{\texorpdfstring{Preserving the relation between \(q\) and \(H\)}{Preserving the relation between q and H}}\label{sec:15.4}

Substituting \(s=s_b+Bqtj,\ s_b=s_0+aGt-Bth\) in \eqref{eq:15.4} gives
\[
\delta T-c Z_s-qtj(Z_s)_t-2Hs
 = HT-(\delta+H)s_b-c\omega
   -qtj(B\delta+T_t+aG+BGt+\omega_t).
\]

Thus the terms involving \(qH\) in entry \((3,3)\) cancel. With either bound in \eqref{eq:15.3} the matrix is affine in \(w\). At either endpoint of a half-interval, apart from \(1/q=1+\nu H/V\), the dependence on \(H,q,Hq\) is linear. Set \(p=1+\nu H/V\). Then \(p\mathcal M\) is a quadratic matrix polynomial in \(H\).

Let \(p_i=1+\nu H_i/V\). In the quadratic Bernstein representation on \([H_0,H_1]\) only the middle coefficient needs to be checked in addition to the endpoints. Dividing the middle coefficient by \((p_0+p_1)/2\) gives the matrix obtained by substituting the following values in \eqref{eq:15.4},
\[
H_*=\frac{p_0H_1+p_1H_0}{p_0+p_1},\quad
 q_*=\frac2{p_0+p_1},\quad
 (qH)_*=\frac{H_0+H_1}{p_0+p_1},\quad
 (1/q)_*=1+\nu H_*/V.
\]

In particular entries \((2,4)\) and \((3,4)\) require \((qH)_*\). The two integer calculations use the preceding formulas and the equivalent representation
\[
H_*=\frac{H_0+H_1}{2}-\frac{\nu(H_1-H_0)^2}{2V(p_0+p_1)},\qquad
 (qH)_*=q_*H_*+\frac{\nu(H_1-H_0)^2}{V(p_0+p_1)^2}.
\]

The \suppfile{67}{first calculation} retains \(Z_s\) in entry \((3,3)\) and expands \(VX_z-X\) in entry \((3,4)\). The \suppfile{68}{second calculation} first cancels \(qH\) in entry \((3,3)\), then computes entry \((3,4)\) directly from \eqref{eq:15.4}. Both start with \(t,d\in[0,1],\ \nu\in[0,1/3]\) and use the rounding unit \(2^{-30}\). Starting from \(0\le H\le2,\ 3/5\le q\le1\), perform three intersections with \eqref{eq:15.2} separately on each half of the range of \(w\). For each box and half-interval test \(2\cdot2\cdot3\) matrices by \eqref{eq:14.13} with \(\xi_0=\nu h\). Bisect along the largest of \(2|\Delta t|,|\Delta d|,2|\Delta\nu|\).

The four integers in each of the \suppfile{69}{two input rows} give the numerators and denominators of the endpoints for \(\nu\). The two logs report \suppfile{70}{427,020} and \suppfile{71}{556,429} strictly positive terminal boxes, respectively. The coefficient comparison permits \(\nu=0\). We return to \eqref{eq:14.13} to infer positive definiteness only where \(\nu h>0\). Thus \eqref{eq:4.2} gives a strictly positive derivative on a nontrivial solution, whereas the flux tends to zero at both ends. This proves Proposition~\hyperref[result:15.1]{15.1}.\qed
\manuscriptsection{Direct flux estimates in the open right half-plane}{Flux in the open right half-plane}\label{sec:16}

This section gives a proof independent of continuation in shock strength. Sections~\hyperref[sec:16.1]{16.1}--\hyperref[sec:16.5]{16.5} show directly that the fluxes of Sections~\hyperref[sec:12]{12}--\hyperref[sec:15]{15} remain monotone in the open right half-plane. Section~\hyperref[sec:16.6]{16.6} extends the downstream estimates to the variable-coefficient equations there. Section~\hyperref[sec:16.7]{16.7} gives a common argument for Sections~\hyperref[sec:7]{7}--\hyperref[sec:15]{15} by fixing the shock and varying the cutoff and the right boundary condition. Section~\hyperref[sec:16.8]{16.8} constructs a corrected flux for each wave from matrix inequalities on the imaginary axis. Section~\hyperref[sec:16.9]{16.9} obtains the correction from a quadratic equation assuming only nonnegativity of the flux derivative along solutions on the imaginary axis. Section~\hyperref[sec:16.10]{16.10} gives a family of actual shocks for which an admissible imaginary-axis flux decreases locally at a positive real frequency. The proof by continuation in shock strength requires only the estimates of Sections~\hyperref[sec:1]{1}--\hyperref[sec:15]{15}.

\begin{statement}{16.1}{Proposition 16.1}
In either of the ranges
\[
\begin{aligned}
 &g\ge2,\quad \nu>0,\qquad\text{or}\\
 &0<g\le2,\quad Z\le1/2,\quad \nu\ge\max(2,1+2g),
 \end{aligned}
\]
the quadratic form \eqref{eq:4.1} used on the imaginary axis is strictly increasing along nontrivial adjoint solutions on the same shock for every \(\Re\Lambda\ge0,\ \Lambda\ne0\). Here \(\Lambda\) denotes the normalized spectral parameter of Section~\hyperref[sec:1]{1}.

\end{statement}

\Needspace{5.3\baselineskip}

\subsection{The contribution from the real part of the frequency}\label{sec:16.1}

Let \(r=\Re\Lambda\ge0,\ \lambda=-\bar\Lambda\). In the adjoint equation for \eqref{eq:A4} take
\[
D=(B_r,A_r,\psi,-q_r/\lambda,F_r/\lambda)^\top,\qquad y_0=\nu F_r.
\]

This again gives \eqref{eq:A7} with \(\lambda\) as specified above. The orthogonal complement argument for the original and adjoint decaying spaces at each end requires only \(\Lambda\ne0\) and hyperbolicity at the ends. The dimension count of Section~\hyperref[sec:1.5]{1.5} therefore still applies.

\begin{statement}{16.2}{Lemma 16.2}
Retain all weights in \eqref{eq:4.1} and set \(R=U(q_r+Hy_0)/\lambda\). Then \(\Phi_z\) equals the right-hand side of \eqref{eq:4.2} plus
\begin{equation*}
\frac rU\left\{
 m|A_r|^2+n_B|B_r|^2+C|\psi|^2+
  2[R,\beta B_r+\ell\psi]+\frac{\alpha V+\beta z-\ell}{U}|R|^2
 \right\}.
\tag{16.1}\label{eq:16.1}
\end{equation*}

\end{statement}

\proofstart{Proof}
We still have \(R_z=A_r+B_r-H\psi\). The two substitutions involving \(R\) become
\[
[R,q_r+Hy_0]=-r|R|^2/U,\qquad
 [R,-\lambda X]/U=[q_r+Hy_0,X]+2r[R,X]/U.
\]

The first expression occurs on differentiation with coefficient \((\ell-\alpha V-\beta z)/U\). In the second take \(X=\beta B_r+\ell\psi\). The remaining three terms involving \(r\) come from \(-m[A_r,q_r],\ n_B|B_r|^2/2,\ C[y_0,\psi]\). Collecting them gives \eqref{eq:16.1}.\qed

We prove that the expression in braces in \eqref{eq:16.1} is positive definite. Since \(m,n_B>0\), it suffices to show
\begin{equation*}
C>0,\qquad
 \alpha V+\beta z-\ell>\frac{U\beta^2}{n_B}+\frac{U\ell^2}C.
\tag{16.2}\label{eq:16.2}
\end{equation*}

The positive lower bounds obtained from the right-hand side of \eqref{eq:4.2} in Sections~\hyperref[sec:12]{12}--\hyperref[sec:15]{15} then remain valid. The square completions and matrix inequalities hold for every test vector. Thus a nontrivial solution decaying at both ends would have strictly increasing flux with both limits zero, a contradiction.

We use the following convention for coefficient comparisons. For a variable \(x\) of degree at most \(m\) on \([a/c,b/c]\) make the substitution
\[
x=\frac{a+bX}{c+cX},\qquad\text{then multiply by }(c+cX)^m.
\]

In several variables transform each variable separately. Strict positivity of all resulting coefficients implies strict positivity of the original polynomial on the closed box. The constant and leading terms correspond to the endpoints. The coefficient tables below follow term by term from
\[
[X^j](a+bX)^i(c+cX)^{m-i}
 =c^{m-i}\sum_l \binom i l\binom{m-i}{j-l}a^{i-l}b^l,
\]
where the sum runs over the admissible indices of both binomial coefficients. The \suppfile{72}{integer calculation} and \suppfile{73}{its log} cover the next four subsections.

\Needspace{5.3\baselineskip}

\subsection{A common criterion for Sections 12 and 13}\label{sec:16.2}

Use \(q,t,T,j,k,b_1\) in the notation of the respective sections. In both cases
\[
U=qzj,\quad \alpha=\beta=k,\quad \ell=k-b_1,\quad
 A=V(T/j+k),\quad L=T+k,\quad C/U=A/q-L+b_1.
\]

Let \(\xi=k^2 U/(q n_B),\ F=b_1/q\). Multiply the last inequality in \eqref{eq:16.2} by \(C/U\) and cancel \(b_1^2\) to obtain
\begin{equation*}
F\{A+q(k-T)-q^2\xi\}>k^2+\xi(A-qL).
\tag{16.3}\label{eq:16.3}
\end{equation*}

The two sets of bounds are
\[
\begin{array}{c|cc}
 &\text{Section 12}&\text{Section 13}\\ \hline
 j\text{ upper bound}&G(1-t)&1-t\\
 \xi\text{ upper bound}&k^2j/V&dG k^2j/V\\
 \text{parameter bounds}&qG\le 1/3&q\le 1/3,\ dG\le1
\end{array}
\]

Here \(G=g/2\) in Section~\hyperref[sec:12]{12} and \(G=2-d\) in Section~\hyperref[sec:13]{13}. Since \(V\ge1/2\), both cases give \(q\xi\le (1-t)/6,\ k-T\ge (1-t)(1+2t)/4\). Consequently the single condition
\begin{equation*}
F>\xi+k^2/A,
\tag{16.4}\label{eq:16.4}
\end{equation*}
implies \eqref{eq:16.3} and \(b_1>q\xi\). Now \((b_1-q\xi)C/U>\ell^2\) implies \(C>0\), so this argument requires no prior sign assumption on \(C\).

\paragraphhead{Section 13}
Since \(T/j\ge t^2/(2(1-t))\), the right-hand side of \eqref{eq:16.4} is at most
\[
f_d(t)=\frac{k^2(1-t)}V\left(dG+\frac4{1+t^2}\right).
\]

Both A and B satisfy \(F\ge K_0-3t/8\) by the proof of the lower bound in \eqref{eq:13.7}, which requires only \(q'\ge0,\ q\le1/3,\ N\ge K_0-t/4\). In C divide the lower bound in \eqref{eq:13.9} by \(q\). In D use \(\epsilon\ge q,\ L_b>0\) to obtain \(F\ge L_b\).

Set \(a=1-d\) and write
\[
X_1=(2-t+at)(1+t^2),\qquad
 P=X_1(5+a^2)-(1+t)^2(1-t)\{5-a^2+(1-a^2)t^2\}.
\]

Subtracting \(f_d\) from each of the three lower bounds and clearing positive denominators reduces the proof to
\[
\begin{aligned}
 P_{AB}&=P-3t X_1>0,\\
 P_C&=12P-(1+31a)t(2-t)X_1>0,\\
 P_D&=(2+(2+7a)t)P-2(1+21a)t X_1>0.
 \end{aligned}
\]

For \(t\in[i/2,(i+1)/2]\) use \((i,i+1,2)\), and for \(a\in[0,1]\) use \((0,1,1)\), with degrees \((6,4)\). The table gives the minimum over the first index for each fixed second index \(0,\ldots,4\) in order.

\begin{datatable}{16.1}{Minimum coefficients for each fixed value of the second index.}
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lcc@{}}
\toprule
Expression & \(i=0\) & \(i=1\) \\
\midrule
\(P_{AB}\) & \(42,308,882,1048,432\) & \(42,308,882,1048,432\) \\
\(P_C\) & \(2574,9876,15774,12696,4224\) & \(2574,9876,15774,12696,4224\) \\
\(P_D\) & \(546,1001,18,470,848\) & \(546,1001,217,470,848\) \\
\bottomrule
\end{tabular}
\end{datatable}

\paragraphhead{Section 12}
By \eqref{eq:12.3} we need only prove
\[
B_->\frac{k^2(1-t)}V\left(G+\frac4{1+t^2}\right).
\]

From \(1>\chi\) we have \((1-t)/(1+t)<G\le1\). The left-hand side is concave in \(G\) and the right-hand side affine. At \(G=1\) we have \(B_-\ge5/8-3t/8\), so use \(P_{AB}\) above with \(a=0\). At \(G=(1-t)/(1+t)\) the two half-intervals above give
\[
8(1+t)^2 B_-=5+8t-9t^2+(3-i)t(2t-1)(1+t).
\]

Multiply the difference by \(8(1+t)^2(2-t)(1+t^2)\) and use the same transformations on the two halves at degree seven. The coefficients in ascending order are
\[
\begin{gathered}
 (640,3968,9920,12992,9648,4204,1146,189),\\
 (189,1320,4996,12504,19968,19008,9728,2048).
 \end{gathered}
\]

This proves \eqref{eq:16.2} in both sections.

\Needspace{5.3\baselineskip}

\subsection{A common criterion for Sections 14 and 15}\label{sec:16.3}

In both sections set \(S=\alpha V+\beta z,\ K=S-U\beta^2/n_B\) and write
\[
D_\lambda=V(T/j+x)/q-T-\omega.
\]

In Section~\hyperref[sec:14]{14} take \(\omega=0\). Then \(C/U=D_\lambda-\ell\). After completing the square in \(B_r\) in \eqref{eq:16.1}, it suffices to show
\begin{equation*}
K+D_\lambda>0,\qquad \ell<\frac{K D_\lambda}{K+D_\lambda}.
\tag{16.5}\label{eq:16.5}
\end{equation*}

Indeed, the right-hand side of the second inequality is at most the smaller of \(K,D_\lambda\), and expansion gives \((K-\ell)(D_\lambda-\ell)>\ell^2\). Its partial derivatives are \(D_\lambda^2/(K+D_\lambda)^2,\ K^2/(K+D_\lambda)^2\), so lower bounds for both arguments suffice. In both sections \(n_B\ge2BU/d\), whence \(K\ge S-\beta z=\alpha V>0\).

\Needspace{5.3\baselineskip}

\subsection{Comparison for Section 14}\label{sec:16.4}

Use \(i=0,1\) for the intervals \(\epsilon\in[1/3,5/4]\) and \([5/4,3]\), respectively, with \(q_0=1/5,\ 4/9\) in the same order. These lower bounds hold throughout the downstream interval. At \(d=0\) the two values of \(q_0\) give \(q_0+2q_0^2/(1-q_0)=3/10,\ 52/45\) in the root relation of Section~\hyperref[sec:14]{14}. Each is below the lower endpoint for \(\epsilon\) in the corresponding interval.

We have \(a_m/\varphi\le4/(5V)\) by using \(a_m\le3/4,\ \varphi\ge V\) on the first interval and \(a_m\le1,\ \varphi\ge5V/4\) on the second. The third term of \eqref{eq:14.7} gives
\[
\mathcal P\ge Q_*=\frac{q(5V-4qh)}{5V-4q^2h},\qquad 5V-4q^2h\ge V.
\]

Also \(F\le1/2\) in \eqref{eq:14.4}, so \(\Delta\le q^2/(2\epsilon)\). On the two intervals one may use \(q/2,\ 2q^2/5\), respectively. For each downstream value \(\bar q\le q\), the bounds \(\eta\ge1-q,\ B\le1/2,\ B+L_0\le1/2\) give
\[
S_t+\bar q L_0-B\eta
 \le B(q-\bar q)+(B+L_0)\bar q-d/8\le q/2.
\]

Thus \eqref{eq:14.6} yields
\[
\ell\le S-Q D_1+\frac{q^{2+i}}{4+i},\qquad Q=q_0\quad\text{or}\quad Q=Q_*.
\]

Put
\[
\begin{gathered}
 x_-=x_0-i(1+d)h/16,\qquad p=\frac{2dG(Bt)^2 qh}{V+qh},\\
 K_-=S-p,\qquad Y=V(T+hx_-)/q-hT.
 \end{gathered}
\]

By \(j\le h,\ x\ge x_-\ge1/40\) we may use \(K\ge K_-\ge\alpha V,\ hD_\lambda\ge Y>0\). For \eqref{eq:16.5} it therefore suffices to prove
\begin{equation*}
(QD_1-q^{2+i}/(4+i)-p)(Y+hK_-)-hK_-^2>0.
\tag{16.6}\label{eq:16.6}
\end{equation*}

We give the integer expressions after clearing denominators. Take \(v=2V,\ r_0=v+2qh,\ D_*=8GD_1,\ B_*=8Gr_0,\ X_*=80x_-\) and put
\[
\begin{aligned}
 Y_*&=v(40t^2+hX_*)-80qht^2,\\
 L_*&=8dt^2qh,\qquad K_*=r_0(Gv+4t)-L_*.
 \end{aligned}
\]

Here \(Y_*=160qY,\ L_*=B_*p,\ K_*=B_*K_-\). For \(Q_*\) write \(N=q(5v-8qh),\ M=5v-8q^2h\), and for \(Q=4/9\) write \(N=4,M=9\). With \(Q=N/M\), condition \eqref{eq:16.6} is equivalent to
\[
\begin{aligned}
 &\{(4+i)(N D_*r_0-M L_*)-q^{2+i}M B_*\}
             (B_*Y_*+160qhK_*)\\
 &\hspace{30mm}{}-160qh(4+i)M K_*^2>0.
 \end{aligned}
\]

Both \(t,d\) range over \([0,1]\). The triples in the table give the transformation parameters for \(q\), with degrees ordered as \(t,d,q\).

\begin{datatable}{16.2}{Transformations, degree bounds and coefficient minima on the three boxes.}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cclccr@{}}
\toprule
\(i\) & Range of \(q\) & \(Q\) & Transformation & Degrees & Minimum \\
\midrule
0 & \([1/5,1]\) & \(Q_*\) & \(1,5,5\) & \(8,9,7\) & 560000000 \\
1 & \([4/9,3/5]\) & \(4/9\) & \(20,27,45\) & \(7,8,6\) & 139139926917120 \\
1 & \([3/5,1]\) & \(Q_*\) & \(3,5,5\) & \(8,9,8\) & 4182589440 \\
\bottomrule
\end{tabular}
\end{datatable}

A separate \suppfile{74}{interval calculation} checks \eqref{eq:16.6} before clearing denominators. The \suppfile{75}{driver} gives \suppfile{76}{17,052, 1,039 and 5,164 strictly positive closed boxes} in the three rows, respectively.

\Needspace{5.3\baselineskip}

\subsection{Comparison for Section 15}\label{sec:16.5}

From \(q\ge1/(1+2\nu)\) and \eqref{eq:14.6} we have \(\mathcal P\ge1/(1+2\nu)\) and \(\Delta\le\nu/2\). Since \(L_0>0,\ S_t+L_0=G/3\),
\[
\ell\le S-\frac{D_1}{1+2\nu}+\frac{G\nu}6
 \le \frac{\widehat s+2\nu\bar S}{1+2\nu}+\frac{G\nu}6,\qquad
 \widehat s=s_0+Gt/3,\quad \bar S=(2+t)/6.
\]

The last step uses \(2/(2-d)-d\le1\) to give \(S\le\bar S\). Also \(\alpha V=(1+t/G)V/3\) is concave in \(t\) and has both endpoint values at least \(1/3\). Thus we may use
\[
K\ge1/3,\qquad hD_\lambda\ge D_0=D_b+\nu D_v,\qquad
 D_b=t^2\{GtL/4-(1-d)h/6\},\quad D_v=hVx_1.
\]

Here \(V-h=Gt/2\). Although \(D_b\) may be negative, we still have \(h+3D_b\ge h(1-t^2/2)+3Gt^3L/4>0\). It therefore suffices to show
\[
P(\nu)=(1+2\nu)D_0-(h+3D_0)\{\widehat s+2\nu\bar S+G\nu(1+2\nu)/6\}>0.
\]

The quadratic coefficient is \(D_v(2-6\bar S-G/2)-(h+3D_b)G/3<0\) and the cubic coefficient is \(-G D_v\le0\), so it suffices to check the endpoints of \(0\le\nu\le1/3\).

Let \(A=96D_0,\ M=1440\{\widehat s+2\nu\bar S+G\nu(1+2\nu)/6\}/(1+2\nu)\). Apply the coefficient transformation to \(1440A-(96h+3A)M\) with degrees \((8,2)\) on the unit intervals for \(t,d\). Taking minima at fixed transformed indices \(0,1,2\) for \(d\), we obtain for \(\nu=0\) the values \((62640,135000,51840)\) and for \(\nu=1/3\) the values \((720,37224,18432)\). Thus \eqref{eq:16.2} holds in this case as well, proving Proposition~\hyperref[result:16.1]{16.1}.\qed

\Needspace{5.3\baselineskip}

\subsection{The cutoff estimate in the open right half-plane}\label{sec:16.6}

\begin{statement}{16.3}{Proposition 16.3}
Under the hypotheses of Section~\hyperref[sec:5]{5} take \(\lambda=-\bar\Lambda,\ \Re\Lambda>0\). The frozen trace inequalities \eqref{eq:5.1} and \eqref{eq:5.5} and the variable-coefficient conclusions \eqref{eq:5.7}, \eqref{eq:5.9} and \eqref{eq:5.10} hold with unchanged constants.

\end{statement}

\proofstart{Proof}
Take \(\zeta=\bar\Lambda,\ \lambda=-\zeta\). Sections~\hyperref[sec:5.1]{5.1}--\hyperref[sec:5.3]{5.3} apply throughout the closed right half-plane away from zero. In particular the term containing \(\Re(1/\zeta)\) in the difference in \eqref{eq:5.2} is nonpositive and may still be dropped in the open right half-plane. Thus \eqref{eq:5.1}, \eqref{eq:5.5} and the bound on \(\beta\) in the orthogonal complement retain their constants.

For the variable-coefficient equation \eqref{eq:5.8} is unchanged, and the additional term in \(F'/2\) is
\[
\Re\zeta\{\mathsf M_+[Y]+\tau\mathsf M_+[Y_p]\}\ge0.
\]

In the proof of \eqref{eq:5.9}, \(E_0'/2\) acquires the additional term \(-\Re\zeta\,\mathsf M_+[Y]\le0\). All remaining estimates therefore apply, and \eqref{eq:5.10} gives the same cutoff condition.\qed

This extension gives the sign to the right of the cutoff. We now address the different weights used to the left in Sections~\hyperref[sec:7]{7}--\hyperref[sec:11]{11}.

\Needspace{5.3\baselineskip}

\subsection{An argument on a fixed shock}\label{sec:16.7}

\begin{statement}{16.4}{Proposition 16.4 (a sufficient condition on a fixed wave)}
Fix a strict Lax shock with the normalization of Section~\hyperref[sec:1]{1}. Suppose the wave admits piecewise smooth weights in \eqref{eq:4.1} with the following properties.

\par\smallskip\noindent\textup{Condition 1.}\enspace We have \(m_0=m,\ m,n_B,C,\beta>0\). All weights have finite upstream limits, positive for \(m,n_B,C,\beta\). Up to any finite cutoff there are finitely many junctions with one-sided first derivatives. Only \(f,c_R\) may jump, with \(\Delta f\ge0,\ \Delta c_R\le0\). Sections~\ref{sec:16.7}--\ref{sec:16.9} use both traces separately at interior junctions and the left trace at a finite cutoff.

\par\smallskip\noindent\textup{Condition 2.}\enspace On each smooth piece, at every nonzero imaginary frequency, every local solution of \eqref{eq:A7} satisfies \(\Phi_z\ge0\).

\par\smallskip\noindent\textup{Condition 3.}\enspace The upstream limits satisfy
\[
\begin{gathered}
   n_B=mV/z,\qquad X=gzm,\qquad C=f=gzVm,\qquad c_R\ge0,\\
   \ell=\{H(V\alpha+z\beta)+e s_p\}/(H+e).
 \end{gathered}
\]

\par\smallskip\noindent\textup{Condition 4.}\enspace At the downstream end one of the following alternatives holds.

\begin{enumerate}
\item The weights are given up to a finite cutoff \(z_c=Z-h_0\). In this case \(\nu>1+g,\ Z>1/2\). At the cutoff the coefficients of \eqref{eq:4.1} are as in \eqref{eq:4.8} and satisfy the hypotheses of Sections~\hyperref[sec:5.4]{5.4}--\hyperref[sec:5.6]{5.6}, in particular \(\eta_0\ge2,\ \ell=0,\ C=gZbm\) and \eqref{eq:5.6}, \eqref{eq:5.10}.
\item The weights are given along the entire profile. Downstream \(m\to m_+>0,\ n_B\to m_+b/Z,\ X\to gZm_+,\ C,f\to gZbm_+\) and \(c_R=O(1/(Z-z))\), with all remaining weights bounded. This case permits arbitrary \(\nu>0\).
\end{enumerate}

\par\smallskip\noindent\textup{Conclusion.}\enspace The original operator on this shock has no nonzero eigenvalues in the closed right half-plane. All the weights of Sections~\hyperref[sec:7]{7}--\hyperref[sec:15]{15} satisfy these conditions.

\end{statement}

Condition 2 allows null directions. We fix the wave and deform a two-plane of boundary data. Far upstream this plane excludes left-decaying solutions. We move it with the cutoff to the right, then deform it into the right-decaying plane. No intersection can enter the open right half-plane across the imaginary axis or from infinity.

Continue to take \(\zeta=\bar\Lambda,\ \lambda=-\zeta\). In \eqref{eq:A7} write \(A=A_r,\ B=B_r,\ Q=q_r,\ y=y_0\). At any finite point with \(\zeta\ne0\) introduce
\[
R=-U(Q+Hy)/\zeta
\]
in place of \(Q\). Use \(A,B,\psi,y,R\) also for the zero-frequency limit. Write \(L(\zeta,z),S(\zeta,z)\) for the three- and two-dimensional spaces of data decaying at the left and right ends, respectively. Let \(z_c\) be the finite cutoff or, for full-line weights, a point sufficiently close to \(Z\). For all \(\nu>0\), \eqref{eq:A1} and \eqref{eq:A2} give \(H=P_z=e\rho>0\), positive endpoint roots and \(U=O(Z-z)\).

\Needspace{4.6\baselineskip}

\subsubsection{Zero-frequency limits of the two planes}\label{sec:16.7.1}

In the original adjoint coordinates the frozen spatial exponents are the negatives of those of \eqref{eq:A4} at \(\zeta\). For \(\zeta\ne0\) this follows from the negative transpose and an invertible coordinate change. The identity of characteristic polynomials extends to zero by continuity. By Section~\hyperref[sec:1]{1} the upstream left-decaying space of the original adjoint system is the sum of the three slow branches at small frequencies. At zero the frozen limit consists of arbitrary \(A,B,\psi\) with \(Q=y=0\). This cluster of dimension three is separated from the other two roots and thus has a local analytic basis.

At the frozen downstream end the right-decaying space contains one fast and one slow branch. By Sections~\hyperref[sec:5.2]{5.2} and \hyperref[sec:5.3]{5.3}, with \(\psi=1\) the two branches at zero satisfy
\[
\begin{array}{c|ccc}
      & A&B&(Q,y)\\ \hline
  \text{fast mode}& b(t_+-1)&Z(t_+-1)&(nt_+,-t_+)\\
  \text{slow mode}&-bp_+&-Z&(0,0)
 \end{array}
 \qquad p_+=\sqrt{(1+g)Z/b},\quad n=\lim_{z\uparrow Z}H.
\]

Here \(n=\epsilon b(t_+-1)\). The vectors are \(v,u\) of Section~\hyperref[sec:5]{5}, respectively, corresponding to the positive root \(et_+\) and the zero root of \(\mathcal A(0)\). By \eqref{eq:5.3} the common positive plane downstream admits a holomorphic basis near zero. The two roots on this plane are distinct, so each branch may be chosen analytically. The projections of the two vectors onto \((A,\psi)\) are linearly independent. Transporting the bases to any finite point by the conjugation of Section~\hyperref[sec:1.2]{1.2} gives local analytic extensions of both planes in the original adjoint coordinates.

At zero frequency \((U(Q+Hy))'=0\). Boundedness at the respective ends gives \(Q+Hy=0\), so \(R\) has a removable singularity on both bases. On each tail the conjugating matrices are uniformly bounded in a fixed small disk. The exponential factors of the slow branches may be removed column by column. By the Cauchy estimates, \((Q+Hy)/\zeta\) on the resulting bases is uniformly bounded in a smaller disk, so \(R=O(U)\). Upstream one can also choose a basis of individual slow modes. First choose an analytic basis for the three-dimensional cluster by spectral projection. In this basis the frozen matrix vanishes at zero. After division by \(\zeta\) the three limiting roots are distinct, allowing separate analytic choices.

On any finite interval \(R_z=A+B-H\psi\) extends to zero frequency. The zero-frequency equations are
\begin{equation*}
\begin{aligned}
 y'&=-\varphi y,&\psi'&=e y,\\
 A'&=VH y-gU\psi,& B'&=(zH-\epsilon E)y,\\
 R_z&=A+B-H\psi.
 \end{aligned}
\tag{16.7}\label{eq:16.7}
\end{equation*}

Boundedness at the left end and \(R(z_0)=0\) imply \(y=0\). Thus \(\psi,B\) are constant and \(A_z=-g\psi\). Integration gives the left plane
\begin{equation*}
\begin{gathered}
 L(0,z)=\{y=0,\ \mathcal J=0\},\\
 \mathcal J=R-(z-z_0)(A+B)+\{E+gz_0(z-z_0)\}\psi.
 \end{gathered}
\tag{16.8}\label{eq:16.8}
\end{equation*}

The two constraints are independent and therefore describe the entire three-plane. On the right plane the analytically continued \(R\) is likewise determined by \eqref{eq:16.7} and \(R(Z)=0\).

\Needspace{4.6\baselineskip}

\subsubsection{High-frequency bounds uniform in the cutoff}\label{sec:16.7.2}

Write \(r=\sqrt\zeta,\ \Re r\ge |r|/\sqrt2\). In the closed right half-plane, for sufficiently large \(|r|\),
\begin{equation*}
\begin{array}{c|cc}
   &L(\zeta,z)&S(\zeta,z)\\ \hline
 Q &-rA/\sqrt V+O(M_L)&rA/\sqrt V+O(M_S)\\
 y & r\psi/\sqrt e+O(M_L)&-r\psi/\sqrt e+O(M_S)
 \end{array}
\tag{16.9}\label{eq:16.9}
\end{equation*}
where \(M_L=|A|+|B|+|\psi|,\ M_S=|A|+|\psi|\). On the right plane we also have \(B=O(M_S/|r|)\). The constants depend only on the fixed wave and are uniform on the line.

\proofstart{Proof}
Addition in \eqref{eq:A7} gives \((Q+B)'=-VQ+gze y-\zeta A\). Put
\[
Y=(A,\psi,(Q+B)/r,y/r)^\top,\quad
 TY=(-VY_3,eY_4,-Y_1,Y_2)^\top,\qquad D=(0,0,-z,-\epsilon E).
\]

Then
\[
Y'=rTY+NY+JB,\qquad B'=(r^2+z)B+rDY,
\]
where \(N,J\) are uniformly bounded. More precisely,
\[
NY+JB=(-gU\psi+VB,\ 0,\ -VY_3+gzeY_4+VB/r,\ Y_3-eY_4-B/r)^\top.
\]

Set \(S_1=D/r+DT/r^2,\ \widehat B=B+S_1Y\). Then
\[
\begin{aligned}
 \widehat B'&=(r^2+z+S_1J)\widehat B+E_rY,\\
 E_r&=rD-(r^2+z)S_1+S_1'+S_1(rT+N-JS_1).
 \end{aligned}
\]

On expansion the terms \(rD\) and \(DT\) cancel, so \(E_r=O(1/|r|)\). The scalar coefficient has real part at least \(z_0/2\).

Decompose \(Y\) into coordinates \(X_+,X_-\) in the positive and negative subspaces of \(T\). The corresponding eigenvalues are \(\pm\sqrt V,\pm\sqrt e\), with eigenvector relations \(Y_3=\mp Y_1/\sqrt V,\ Y_4=\pm Y_2/\sqrt e\). The change of basis, its inverse and their derivatives are bounded. The two principal parts are \(\pm r\operatorname{diag}(\sqrt V,\sqrt e)\), and the remaining terms are bounded by \(C_*(|X_+|+|X_-|+|\widehat B|)\).

Let \(M\) be the sum of the three supremum norms to the right of any cutoff. For a right-decaying solution integrate \(X_+\) backward from infinity with kernel bounded in modulus by \(\exp(-c_*|r|\,|\Delta\xi|)\). Do the same for \(\widehat B\). Its kernel is bounded by \(\exp(-z_0|\Delta\xi|/2)\) and its source contains a factor \(1/|r|\). Thus
\[
\|X_+\|_\infty+\|\widehat B\|_\infty\le C_*M/|r|,
 \qquad \|X_-\|_\infty\le C_*|X_-(\xi_c)|+C_*M/|r|.
\]

The second bound comes from forward integration from the cutoff. After absorption, at the cutoff the size of \(X_+\) relative to \(X_-\) is \(O(1/|r|)\), hence \(M\le C_*M_S\). On the left half-line integrate \(X_-\) forward from minus infinity and \(X_+,\widehat B\) backward from the cutoff. This gives \(\|X_-\|_\infty\le C_*M/|r|\) and \(M\le C_*M_L\). Returning to the original variables yields \eqref{eq:16.9}.\qed

In particular, for every cutoff and all sufficiently large frequencies we have \(\mathsf H_+>0\) on the left plane. Substitution of \eqref{eq:16.9} into the form of Section~\hyperref[sec:5]{5} gives the leading terms
\[
2\Re r\left(|A|^2/\sqrt V+gZb|\psi|^2/\sqrt e\right)+(b/Z)|B|^2,
\]
and the remainder, bounded by \(C_*(|A|+|\psi|)M_L\), is absorbed by the leading terms.

\Needspace{4.6\baselineskip}

\subsubsection{Varying the frequency at the right boundary}\label{sec:16.7.3}

Fix \(\tau\in[0,1]\). At \(z_c\) first take \(S(\tau\zeta,z_c)\) in the original coordinates, then change to coordinates containing \(R\) using the current frequency \(\zeta\). Call the resulting plane \(S_\tau(\zeta)\). Then
\begin{equation*}
R_\zeta=\tau R_{\tau\zeta}.
\tag{16.10}\label{eq:16.10}
\end{equation*}

By Section~\hyperref[sec:16.7.1]{16.7.1} this is continuous at \(\zeta=0\) as well and has an analytic extension for each fixed \(\tau\). In particular \(S_0\) is the complexification of a frequency-independent real plane and satisfies \(R=0\).

\paragraphhead{Two signs at the cutoff}
For every \(\Re\zeta\ge0\), the plane \(S_\tau(\zeta)\) satisfies \(\mathsf H_+<0\). For every \(\Re\zeta=0\) we also have \(\Phi<0\) on this plane. Here and below strict signs refer to nonzero vectors. Evaluate \(\mathsf H_+\) with the original \(Q,y\) and \(\Phi\) with \(R_\zeta\) from \eqref{eq:16.10}.

First consider the finite cutoff. For nonzero frequencies the first sign follows from \eqref{eq:5.7} and Proposition~\hyperref[result:16.3]{16.3}. On the zero-frequency limit of the frozen right plane, \(\mathsf M_+\) is strictly positive by the two vectors of Section~\hyperref[sec:16.7.1]{16.7.1}. By \eqref{eq:5.5}, \(\mathsf H_+\) remains strictly negative there. The orthogonal decomposition of Section~\hyperref[sec:5]{5} thus extends continuously to zero frequency, and \(p_1\le s_1/\eta_0\) persists in the limit. Since \(\eta_0>1\), the form is strictly negative also on the actual right plane. Thus \eqref{eq:5.7} and \eqref{eq:5.9} extend to zero. For the second sign note that the proof of \eqref{eq:5.10} uses only an upper bound for \(|R|\). By \eqref{eq:16.10} the same bound holds for all \(\tau\), so \(\Phi<0\).

Now consider weights defined along the entire profile. Here we need only \(p_+>1\). On the frozen right plane at a nonzero frequency in the closed right half-plane, integration of \eqref{eq:5.4} on the right half-line gives \(\mathsf H_+<0\). At zero the slow branch has value \(2b^2p_+^2(1-p_+)<0\), and integration gives strict negativity on the fast branch as well. The two are orthogonal for \(\mathsf H_+\) because \(\mathsf H_+L_+=\mathsf D_+\) at zero, the slow branch corresponds to the zero root and the fast exponent is nonzero.

Put \(\eta=\tau\zeta\). For \(\eta\) in any fixed compact subset of the closed right half-plane, Section~\hyperref[sec:16.7.1]{16.7.1} and the conjugation on the tail give uniform convergence of the right plane in original coordinates to the frozen right plane, with \(R_\zeta=O(U)\) uniformly on unit vectors. Thus the first sign holds sufficiently far to the right, and \(2\Phi\) tends to \(m_+\mathsf H_+\) on the corresponding part of the imaginary axis. For sufficiently large \(|\eta|\), \eqref{eq:16.9} yields
\[
|R_\zeta|\le C_* U M_S/\sqrt{|\eta|},\qquad
 2\Phi=-2\Re\sqrt{\eta}\left(m|A|^2/\sqrt V+
                                  C|\psi|^2/\sqrt e\right)+O(M_S^2).
\]

The same estimate holds for \(\mathsf H_+\) with \(m,C\) replaced by \(1,gZb\), respectively. Here the product \(R_\zeta y\) is \(O(UM_S^2)\) and \(U=O(Z-z)\), so the remainder is uniformly bounded. We can first fix a high-frequency threshold and then choose one cutoff for the remaining compact set. This proves both signs.

\Needspace{4.6\baselineskip}

\subsubsection{The quadratic form at zero frequency}\label{sec:16.7.4}

Substituting \(Q=-Hy-\zeta R/U\) in \eqref{eq:4.1} gives
\begin{equation*}
\begin{aligned}
 2\Phi={}&m|A|^2-2m[A,B]+n_B|B|^2+2X[A,\psi]+f|\psi|^2\\
         &+2[y,Y_*]+2[R,\alpha A+\beta B+s_p\psi]-c_R|R|^2
            +2m[A,\zeta R]/U,\\
 Y_*={}&C\psi+mHA+\ell R.
 \end{aligned}
\tag{16.11}\label{eq:16.11}
\end{equation*}

At zero the final frequency term disappears, leaving the Hermitian extension of a real symmetric form. Identity \eqref{eq:4.2} still holds because it uses \(R_z=A+B-H\psi,\ Q+Hy=0\) and \eqref{eq:16.7}. Thus \(\Phi_z\ge0\) along the zero-frequency equations on each smooth piece. Equivalently, fix all five coordinates at an interior point and let the imaginary frequency tend to zero.

At each jump insert a parameter interval. Hold the position and solution fixed and interpolate \(f,c_R\) linearly. Formula \eqref{eq:16.11} shows that \(\Phi\) remains nondecreasing on the inserted interval.

At \(z=z_0\) interpret the zero-frequency form by its left limit. In the next calculation we suppress upstream subscripts. Take
\[
K=\begin{pmatrix}1&-1&gz\\-1&V/z&0\\gz&0&gzV\end{pmatrix},
  \quad v_1=(H,0,gzV),\qquad v_2=(\alpha,\beta,s_p).
\]

Since \(V>(1+g)z\) we have \(K>0\). Set \(X_1=(A,B,\psi)^\top\). Then
\[
2\Phi=mK[X_1]+2m[y,v_1 X_1]+2[R,v_2 X_1+\ell y]-c_R|R|^2.
\]

At the upstream end \(H(\delta-H)=e(H-gz)\). By Condition 3,
\[
v_1 K^{-1}v_2^\top
 =s_p+\frac{H-gz}{\delta-gz}(V\alpha+z\beta-s_p)
 =\frac{H(V\alpha+z\beta)+e s_p}{H+e}=\ell.
\]

Completing the square in \(X_1\) cancels the remaining cross term exactly. The two diagonal entries \(-m v_1K^{-1}v_1^\top,\ -c_R-v_2K^{-1}v_2^\top/m\) are strictly negative. Thus the upstream limiting form has three positive and two negative directions. It is strictly positive on the left plane \(y=R=0\).

Return to the full finite interval. By \eqref{eq:16.8} and monotonicity the zero-frequency form is strictly positive on the left plane everywhere. Propagating \(S_0\) from the cutoff to the left by \eqref{eq:16.7} gives an everywhere strictly negative two-plane. The inertia is therefore three positive and two negative directions throughout the parameter interval, including the inserted intervals.

\Needspace{4.6\baselineskip}

\subsubsection{A real direction at each cutoff}\label{sec:16.7.5}

In the zero-frequency form of \eqref{eq:16.11}, first impose \(Y_*=0\) to determine \(\psi\), then minimize in \(B\). Thus set
\[
\psi=-(mHA+\ell R)/C,\qquad B=(mA-\beta R)/n_B.
\]

The resulting binary form is \(a|A|^2+2e_*[A,R]+d|R|^2\) with
\begin{equation*}
\begin{aligned}
 a&=m-m^2/n_B-2XmH/C+f(mH/C)^2,\\
 e_*&=\alpha+m\beta/n_B-X\ell/C-s_p mH/C+fmH\ell/C^2,\\
 d&=-c_R-2s_p\ell/C+f(\ell/C)^2-\beta^2/n_B.
 \end{aligned}
\tag{16.12}\label{eq:16.12}
\end{equation*}

Indeed, replacing \(\psi\) by \(Y_*\) gives a block in \((Y_*,y)\) with one positive and one negative direction, and \(y\) pairs only with \(Y_*\). Eliminating this block is therefore equivalent to imposing \(Y_*=0\). Eliminating the positive diagonal entry for \(B\) then gives \(ad-e_*^2<0\).

At the upstream end \(a=m(\delta-2H+H^2/(gz))/V>0\) since the expression in parentheses is \(\delta-gz+(H-gz)^2/(gz)\). At the terminal point \(S_0\) satisfies \(R=0\). Choose a nonzero vector in this plane with \(Y_*=0\). Its form value is strictly negative and stays negative after minimization in \(B\). Thus \(a<0\) there.

We seek a continuous choice of real numbers \((u,v)\) such that
\begin{equation*}
\begin{gathered}
  p(u,v)=au^2+2e_*uv+dv^2<0,\quad v\ge0,\quad v=0\ \Longrightarrow\ u<0,\\
  v(z_0)>0,\qquad (u,v)(z_c)=(-1,0).
  \end{gathered}
\tag{16.13}\label{eq:16.13}
\end{equation*}

On the section determined by the elimination write \(\mathcal J=l_RR-l_A A\). By \eqref{eq:16.8},
\[
\begin{aligned}
  l_A&=(z-z_0)(1+m/n_B)+\{E+gz_0(z-z_0)\}mH/C,\\
  l_R&=1+(z-z_0)\beta/n_B-\{E+gz_0(z-z_0)\}\ell/C.
 \end{aligned}
\]

Upstream \(l_A=0,\ l_R=1\), and elsewhere \(l_A>0\). If we also set \(y=0\), then \(\mathcal J=0\) defines a strictly positive line for the binary form since the corresponding vectors lie in \eqref{eq:16.8}. Put
\[
K_0=p(l_R,l_A)>0,\qquad H_0=a l_R+e_*l_A.
\]

\paragraphhead{Direction of crossing}
At \(a=0\) take
\[
A=1,\quad R=0,\quad B=m/n_B,\quad
   \psi=-mH/C,\quad y=-(X+f\psi)/C.
\]

At this vector the partial derivatives of \(2\Phi\) with respect to the real coordinates \(A,B,\psi,y\) vanish. Its derivative with respect to \(R\) is \(2e_*\). Evaluating the form on this position-dependent choice of vector gives \(a\). Differentiating along the zero-frequency solution through that vector and using \eqref{eq:16.7} and monotonicity yields
\begin{equation*}
a_z+2e_*(1+m/n_B+mH^2/C)\ge0.
\tag{16.14}\label{eq:16.14}
\end{equation*}

At a corner take the right derivative along the physical interval. On an inserted interval \(a\) is nondecreasing.

On the set where \(a\ge0\),
\[
H_0^2=a K_0+(e_*^2-ad)l_A^2>0.
\]

At the upstream end we used \(H_0=a>0\). In fact throughout the set \(a\ge0\) we have \(H_0>0\). If the sign were negative somewhere in this set, take the infimum of the points to its right at which \(a<0\). Such points exist because \(a<0\) at the cutoff. Up to this infimum \(H_0\) cannot change sign. Thus at the infimum \(a=0,\ e_*<0\). If the next interval is physical, \eqref{eq:16.14} gives a strictly positive right derivative, a contradiction. On an inserted interval \(a\) is nondecreasing, again contradicting the existence of points arbitrarily close on the right with \(a<0\).

\paragraphhead{Explicit choice}
Restrict the binary form to the line \(l_Rv-l_Au=1\). The quadratic coefficient along \((l_R,l_A)\) is \(K_0>0\). The minimizer and minimum are
\[
(u_*,v_*)=K_0^{-1}(-e_*l_R-dl_A,\ H_0),\qquad
      p(u_*,v_*)=(ad-e_*^2)/K_0<0.
\]

For \(H_0>0\) take this minimizer. For \(H_0\le0\) we must have \(a<0,\ l_A>0\). Choose instead the point \((-1/l_A,0)\) on the same line, with form value \(a/l_A^2<0\). At \(H_0=0\) the choices agree, giving a continuous direction.

Choose a short interval ending at the cutoff on which \(a<0\). There interpolate the chosen direction continuously to \((-1/l_A,0)\), increasing the interpolation parameter from zero on the left to one on the right. By convexity along the line the form remains strictly negative. Finally multiply both components by the positive constant \(l_A(z_c)\) to obtain \eqref{eq:16.13}.

\Needspace{4.6\baselineskip}

\subsubsection{Moving the plane without creating intersections}\label{sec:16.7.6}

Choose a small constant \(0<\delta_0<2\). With parameters \(s,y\in\mathbb C\) define the two-plane \(N(z)\) by
\begin{equation*}
\begin{gathered}
        A=u s,\qquad R=v s,\qquad B=(mA-\beta R)/n_B,\\
        \psi=-(mHA+\ell R)/C-\delta_0 y.
 \end{gathered}
\tag{16.15}\label{eq:16.15}
\end{equation*}

For all imaginary frequencies \([A,\zeta R]=0\) in \eqref{eq:16.11} since \(u,v\) are real. For \(\delta_0=0\) the form equals \(p(u,v)\) times \(|s|^2\). With positive \(\delta_0\) the coefficient of \(|y|^2\) becomes \(-2C\delta_0+f\delta_0^2\), and the absolute value of the cross term is at most \(C_*\delta_0|s||y|\). Since \(C\) is bounded away from zero and the strict sign in \eqref{eq:16.13} is uniform on the compact parameter interval for the fixed wave, a single choice of \(\delta_0>0\) makes the form strictly negative.

Fix any nonzero imaginary frequency. On the unit sphere in the original variables \(R=O(U/|\zeta|)\), so upstream \(2\Phi\) tends uniformly to \(m_-\mathsf H_-\), where \(m_-\) is the upstream limit of \(m\). The frozen upstream left-decaying plane is strictly positive for \(\mathsf H_-\), as shown below. By conjugation on the tail the left plane is strictly positive for \(\Phi\) sufficiently far to the left. Condition 2 and the jump signs propagate strict positivity along the entire interval. At zero frequency use Section~\hyperref[sec:16.7.4]{16.7.4}. Thus \(L(\zeta,z)\) and \(N(z)\) have trivial intersection on the entire imaginary axis.

\paragraphhead{High frequencies during motion of the cutoff}
Suppose there are nontrivial intersections for \(|r|\to\infty\) and normalize by \(M_L=1\). Since \(u,(mu-\beta v)/n_B\) cannot both vanish, \eqref{eq:16.15} bounds \(s\). Its last equation also bounds \(y\). Thus \eqref{eq:16.9} gives
\[
\psi=O(1/|r|),\qquad R=(U/r)\{A/\sqrt V+O(1/|r|)\}.
\]

It follows that \(|s|\) is bounded away from zero and \(v\to0\). Along a convergent subsequence \eqref{eq:16.13} implies that \(u\) tends to a strictly negative number and \(|A|\) is bounded away from zero. When \(u<0\) we have \(R/A=v/u\le0\), whereas the preceding display gives \(\Re(rR/A)>0\), a contradiction. This excludes high-frequency intersections uniformly in the cutoff.

\paragraphhead{Starting at the left end}
Suppose nontrivial intersections occur at bounded frequencies for cutoffs tending to \(z_0\). Extract a convergent frequency subsequence and normalize the vector of original components \(A,B,\psi,Q,y\) to have length one. On the analytic left basis of Section~\hyperref[sec:16.7.1]{16.7.1} we have \(R=O(U)\). The same bound holds at the intersections since the basis after removal of exponential factors is uniformly independent on the tail. For a nonzero limiting frequency the bound follows directly from the definition. Since \(v(z_0)>0\) we have \(s\to0\). The limit therefore satisfies \(A=B=0,\ \psi=-\delta_0 y\). As \(0<\delta_0<2\), the frozen upstream form \(\mathsf H_-\) is nonpositive on this limiting vector.

However, the limiting vector belongs to the frozen upstream left-decaying plane, which is strictly positive for \(\Re\zeta\ge0\). At nonzero frequency integrate \eqref{eq:5.4} along a left-decaying solution from minus infinity to the cutoff to obtain
\[
\tfrac12\mathsf H_-[Y]=\int_{-\infty}^{\xi_c}
                     (\mathsf D_-[Y]+\Re\zeta\,\mathsf M_-[Y])\,d\xi>0.
\]

Indeed, a zero integral implies \(Q=y=0\). The frozen equations give \(\psi=0,\ A+B=0,\ A'=0\), and decay on the left forces the solution to vanish. At zero frequency use \(K>0\) from Section~\hyperref[sec:16.7.4]{16.7.4}. This contradiction supplies a finite point sufficiently far to the left where the two planes have trivial intersection throughout the closed right half-plane.

\paragraphhead{Continuation to the right}
Move the cutoff to the right along the finite interval, including all inserted intervals. At \(z_c\) we have \(R=0\) on both \(N(z_c)\) and \(S_0\). Projection onto \((A,\psi)\) is invertible on each plane, since when \(A=\psi=R=0\) only \(n_B|B|^2\ge0\) remains in \eqref{eq:16.11}. Write the two planes as graphs over \((A,\psi)\) and interpolate the remaining components linearly. With \(A,\psi,\ R=0\) fixed, the only quadratic term in the free components is \(n_B|B|^2\). Hence strict negativity persists between the two graphs. On each graph \(B,Q=-Hy,y\) are bounded by \(C_*M_S\), so \eqref{eq:16.9} excludes intersections uniformly at high frequency. Finally deform \(S_0\) continuously into \(S_1\). The two signs in Section~\hyperref[sec:16.7.3]{16.7.3} exclude high-frequency and imaginary-axis intersections, respectively.

Each step keeps the equation and wave fixed. At every nonzero frequency the two planes admit local bases continuous in the deformation parameter and holomorphic in \(\zeta\). The same holds near zero provided that the determinant uses the five coordinates containing \(R\). Section~\hyperref[sec:16.7.1]{16.7.1} gives local analyticity, and the scaling at the right boundary uses \eqref{eq:16.10}. For a fixed parameter the intersection frequencies in the open right half-plane are isolated. Otherwise the identity theorem and invertibility of local basis changes would give intersections at arbitrarily large frequencies. The set of parameters admitting an intersection is relatively open by the argument principle on a small disk about an intersection frequency. It is relatively closed by the uniform high-frequency bound and exclusion of intersections approaching the imaginary axis. The deformation starts with trivial intersection, so it remains trivial throughout. The final planes are the left- and right-decaying planes of the original shock. Duality from Section~\hyperref[sec:1.5]{1.5} proves the sufficient condition on the fixed wave.

\Needspace{4.6\baselineskip}

\subsubsection{Verification of the hypotheses}\label{sec:16.7.7}

In Sections~\hyperref[sec:7]{7}--\hyperref[sec:11]{11} the sign \(C>0\) follows from the last diagonal entry of \eqref{eq:4.11} or the corresponding matrix in Section~\hyperref[sec:9]{9}. Section~\hyperref[sec:7]{7} increases \(f\) at \(h_s\). Section~\hyperref[sec:8]{8} increases \(f\) at \(\delta_*,x_r\) and decreases \(c_R\) at \(x_r\). Section~\hyperref[sec:9]{9} decreases \(c_R\) at the midpoint, with \(\ell\) zero on both sides of the junction. All weights in Sections~\hyperref[sec:10]{10} and \hyperref[sec:11]{11} are continuous at the corners. The strict matrix bounds in each section give Condition 2. Upstream \(d_s=0\) on a full neighborhood. The right integral in \eqref{eq:4.3} therefore gives the limit of \(\ell\) as the source divided by \(\varphi\), exactly the value in Condition 3. From \eqref{eq:6.1}, the inlet formula of Section~\hyperref[sec:8]{8}, \eqref{eq:9.1} and the mixed thermal weight of Section~\hyperref[sec:10]{10} we have upstream
\[
m=\mu z_0,\qquad C=f=gb\mu(1-t)(1-z_0)z_0
 =gz_0(1-z_0)m.
\]

The remaining identities follow from the definitions preceding \eqref{eq:4.8}. At finite cutoffs the conditions of Section~\hyperref[sec:5]{5} have already been checked. The full-line cases are Sections~\hyperref[sec:9]{9} and \hyperref[sec:10]{10}, with \(m_+=Z\). Equation \eqref{eq:9.1} or \eqref{eq:10.2} gives the required downstream limits, and \(c_R\) has at most a simple pole.

The weights in Sections~\hyperref[sec:12]{12}--\hyperref[sec:15]{15} all satisfy \(m_0=m,\ c_R>0,\ \beta>0\) and have no jumps. Each lower bound from \eqref{eq:4.2} holds for all five test components. In particular, taking \(y\ne0\) with the other four zero gives \(C/W>0\). In all these sections \(d_R=0\), so the integral defining \(\ell\) has the upstream limit of Condition 3. At both ends \(J,U,E\to0,\ T=gm\). The respective definitions give
\[
n_B\to mV/z,\quad X\to zT,\quad
         C,f\to VzT,\qquad m>0\quad\text{at the endstates}.
\]

This verifies all hypotheses. For Sections~\hyperref[sec:12]{12}--\hyperref[sec:15]{15} it gives a proof independent of the additional test \eqref{eq:16.2}. This completes the proof of Proposition~\hyperref[result:16.4]{16.4}.\qed

\Needspace{5.3\baselineskip}

\subsection{Construction of a flux in the open right half-plane from imaginary-axis inequalities}\label{sec:16.8}

We give a third proof. It uses the identity of Section~\hyperref[sec:16.1]{16.1}, the real quadratic form of Section~\hyperref[sec:4]{4} and the endpoint conditions, together with Section~\hyperref[sec:16.6]{16.6} for a finite cutoff. It is independent of the parameter tests of Sections~\hyperref[sec:16.2]{16.2}--\hyperref[sec:16.5]{16.5} and the deformation of planes in Section~\hyperref[sec:16.7]{16.7}.

\begin{statement}{16.5}{Theorem 16.5}
Fix any normalized shock. Choose weights in \eqref{eq:4.1} satisfying Conditions 1, 3 and 4 of Proposition~\hyperref[result:16.4]{16.4}. Replace Condition 2 by the following algebraic hypothesis.

Let \(\mathcal N(A,B,\psi,Q,y,R)\) denote the right-hand side of \eqref{eq:4.2}, with \(A=A_r,\ B=B_r,\ Q=q_r,\ y=y_0\). On each smooth piece require, for six independent real variables,
\begin{equation*}
\mathcal N\ge0,\qquad
   \mathcal N=0\quad\Longrightarrow\quad A=B=\psi=Q=y=0.
\tag{16.16}\label{eq:16.16}
\end{equation*}

Then the original operator has no nonzero eigenvalues in the closed right half-plane. The weights of Sections~\hyperref[sec:7]{7}--\hyperref[sec:15]{15} all meet this criterion.

\end{statement}

For the full line we need only solve a real two-dimensional linear ordinary differential equation. At a finite cutoff we also use the maximum principle for a subharmonic function on right-decaying data. The wave stays fixed throughout, and no low- or high-frequency asymptotic expansions are needed.

\Needspace{4.6\baselineskip}

\subsubsection{The equation for the correction}\label{sec:16.8.1}

Write \(\zeta=\bar\Lambda,\ r=\Re\zeta,\ \lambda=-\zeta,\ T=\alpha V+\beta z,\ s=s_p\). In this subsection \(D\) is a real function to be determined. Modify \eqref{eq:4.1} by setting
\[
\widehat\Phi=\Phi+\frac{rD}{U}|R|^2,\qquad
  R=-\frac{U}{\zeta}(Q+Hy),\quad R_z=A+B-H\psi.
\]

By \eqref{eq:16.1}, if
\begin{equation*}
D_z=\frac{D U_z-T+\ell}{U}+
        \frac{D^2}{m}+\frac{(\beta+D)^2}{n_B}+\frac{(\ell-HD)^2}{C},
\tag{16.17}\label{eq:16.17}
\end{equation*}
then
\begin{equation*}
\widehat\Phi_z=\mathcal N+
  \frac rU\left\{
    \frac{|mA+DR|^2}m+
    \frac{|n_BB+(\beta+D)R|^2}{n_B}+
    \frac{|C\psi+(\ell-HD)R|^2}C
  \right\}.
\tag{16.18}\label{eq:16.18}
\end{equation*}

Expanding the three squares proves the identity. On complex vectors the real quadratic form \(\mathcal N\) is evaluated by adding its values on the real and imaginary parts. Equation \eqref{eq:16.17} can develop a pole at a finite point. We use the sign of the same form \(\mathcal N\) to prove existence of the required solution.

\Needspace{4.6\baselineskip}

\subsubsection{The induced real two-dimensional system}\label{sec:16.8.2}

Temporarily let \(A,B,\psi,R\) be real variables independent of the spectral solution. Define
\[
\mathcal P= \tfrac12(mA^2-2mAB+n_BB^2)
         +XA\psi+\tfrac f2\psi^2+R(\alpha A+\beta B+s\psi)-c_R R^2/2.
\]

Restrict to the section
\begin{equation*}
B=(mA-\beta R)/n_B,\quad
  \psi=-(mHA+\ell R)/C,\qquad
  p(A,R)=2\mathcal P=aA^2+2e_*AR+d_*R^2.
\tag{16.19}\label{eq:16.19}
\end{equation*}

The three coefficients are given by \eqref{eq:16.12}, with \(d_*=d\). Set \(K_A=m(A-B)+X\psi+\alpha R,\ K_\psi=XA+f\psi+sR\). Require the real unknowns \(A,R\) to solve the linear system
\begin{equation*}
\begin{aligned}
  R_z&=A+B-H\psi,\\
  (mA)_z&=(U_z/U)mA+(T-\ell)R/U+\beta B+\ell\psi.
 \end{aligned}
\tag{16.20}\label{eq:16.20}
\end{equation*}

Keep \(A,R\) continuous at the junctions. As long as \(R\ne0\), differentiation shows that \(D=-mA/R\) solves \eqref{eq:16.17}.

\paragraphhead{Key identity}
Along \eqref{eq:16.20} we have
\begin{equation*}
\frac12\frac{d}{dz}p(A,R)=
       \mathcal N\big(A,B,\psi,K_A/m,-K_\psi/C,R\big).
\tag{16.21}\label{eq:16.21}
\end{equation*}

To prove this, retain \(d_q,d_y,D_\ell\) from \eqref{eq:4.2}. By \eqref{eq:16.19} and \eqref{eq:16.20},
\[
m(A_z+g\psi)=V K_A/U+d_q,\qquad
  C\psi_z=e K_\psi/U-d_y-D_\ell R.
\]

For the first identity use \(U_z=V-z-H,\ \beta R=mA-n_BB,\ -\ell R=C\psi+mHA\). For the second differentiate \(C\psi=-mHA-\ell R\) and substitute
\[
HU_z+UH_z=(e-U/V)H-egz,\qquad
 U D_\ell=U\ell_z+HT+es-(H+e)\ell-\epsilon\beta E.
\]

Then eliminate \(E\) using \(\epsilon E/U=H/V\) to obtain the stated equality. Now differentiate \(\mathcal P\). Since \(\partial_B\mathcal P=0\), using first \(A_z=-g\psi,\ \psi_z=0\) gives exactly \(\mathcal N(A,B,\psi,0,0,R)\). The two remaining terms are \(K_A(A_z+g\psi)+K_\psi\psi_z\). The preceding identities furnish precisely the terms needed for \eqref{eq:16.21}. At a jump the increment of \(p\) is \(\Delta f\,\psi^2-\Delta c_R\,R^2\ge0\). Hence \(p\) is nondecreasing along \eqref{eq:16.20}.

\Needspace{4.6\baselineskip}

\subsubsection{Exclusion of poles}\label{sec:16.8.3}

Write \(\Delta=z-z_0,\ J_1=E+gz_0\Delta\). On the section \eqref{eq:16.19},
\[
\begin{aligned}
 \mathcal J&=R-\Delta(A+B)+J_1\psi=l_R R-l_A A,\\
 l_A&=\Delta(1+m/n_B)+J_1mH/C,\qquad
 l_R=1+\Delta\beta/n_B-J_1\ell/C.
 \end{aligned}
\]

Thus \(l_A>0\) at every interior point. At any such point, on the line \(\mathcal J=0\),
\begin{equation*}
(A,R)\ne(0,0)\quad\Longrightarrow\quad p(A,R)>0.
\tag{16.22}\label{eq:16.22}
\end{equation*}

Indeed, take the four prescribed values \(A,B,\psi,R\) at the point and extend them to the left by \(A_z=-g\psi,\ B_z=\psi_z=0,\ R_z=A+B-H\psi\). Here we impose \eqref{eq:16.19} only at the prescribed point. Since \(E_z=H-gz\), the quantity \(\mathcal J\) remains zero and hence \(R(z_0)=0\). Along this solution \(\mathcal P_z=\mathcal N(A,B,\psi,0,0,R)\ge0\), and the jumps are nonnegative. By the upstream conditions the left limit of \(2\mathcal P\) is
\[
m\left\{
    (V/z)(B-zA/V)^2+gzV(\psi+A/V)^2+
        (V-(1+g)z)A^2/V
  \right\}>0.
\]

All coefficients here are evaluated at the left end. The strict sign follows from the upstream Lax condition since the three components cannot all vanish. This proves \eqref{eq:16.22}.

Suppose at some right cutoff \(z_c\) we can choose \(D_c\) such that
\begin{equation*}
p(-D_c/m,1)\le0,\qquad l_R+l_A D_c/m>0.
\tag{16.23}\label{eq:16.23}
\end{equation*}

Solve \eqref{eq:16.20} to the left from \((A,R)=(-D_c/m,1)\). The coefficients are bounded on compact interior intervals, and the solution cannot become the zero vector. By \eqref{eq:16.21} we have \(p\le0\), and by \eqref{eq:16.22} we have \(\mathcal J>0\). If \(R\) had a last zero we would have \(A<0\) there, hence
\[
R_z=(1+m/n_B+mH^2/C)A<0,
\]
contradicting \(R>0\) to its right. Thus \(D=-mA/R\) is continuous throughout the interval and \(D(z_c)=D_c\). Since
\[
a=m-m^2/n_B-2XmH/C+f(mH/C)^2
      \longrightarrow \left.\frac mV
       \left(\delta-2H+\frac{H^2}{gz}\right)\right|_{z_0}>0,
\]
and the other two coefficients are bounded at the left end, \(p(-D/m,1)\le0\) forces \(D\) to be bounded there. Positivity of the limit also follows from \(\delta-2H+H^2/(gz)=\delta-gz+(H-gz)^2/(gz)\). For an actual left-decaying solution \(R=-U(Q+Hy)/\zeta\) thus implies \(\widehat\Phi\to0\) at the left end.

\Needspace{4.6\baselineskip}

\subsubsection{The full line}\label{sec:16.8.4}

For the full-line alternative in Condition 4, \(a\) has the same limiting expression at the right end, now with negative sign. Indeed, there
\[
\delta-H<0,\qquad H(\delta-H)=e(H-gZ),
\]
so \(0<H<gZ\). It follows that \(\delta-2H+H^2/(gZ)<0\). For \(z_c\) sufficiently far to the right, \(e_*,l_R\) are bounded, \(d_*=O(1/(Z-z_c))\) and \(l_A\) is bounded away from zero. Choose a sufficiently large fixed \(K>0\). Then
\[
D_c=K/\sqrt{Z-z_c}
\]
satisfies \eqref{eq:16.23}. For an actual solution decaying at both ends, \(U=O(Z-z)\) implies \(rD_c|R|^2/U\to0\), and the original flux also tends to zero at the right end.

If this solution is nontrivial, \eqref{eq:16.16} and uniqueness for the ordinary differential equation give \(\int\mathcal N\,dz>0\) on any fixed interior interval. Choose \(z_c\) to the right of that interval. By \eqref{eq:16.18}, the signs of the jumps and the left limit, \(\widehat\Phi(z_c)\) is bounded below by this positive integral. The lower bound is independent of \(z_c\) even though \(D\) may vary with the cutoff. Letting \(z_c\uparrow Z\) gives a contradiction.

\Needspace{4.6\baselineskip}

\subsubsection{Terminal data at a finite cutoff}\label{sec:16.8.5}

Consider the finite-cutoff alternative in Condition 4. Retain \(\mathsf H_+,\mathsf M_+,\mathsf D_+,r_c,L_c\) of Section~\hyperref[sec:5]{5}. Denote the spectral solution by \(\mathbf Y=(A,\psi,B,Q,y)^\top\) and put \(E_0=-\mathsf H_+[\mathbf Y]\). For every nontrivial right-decaying solution the proof of \eqref{eq:5.7} and Proposition~\hyperref[result:16.3]{16.3} give \(E_0>0\). At the cutoff \(\ell=0,\ l_R=1\). By the strict margin in \eqref{eq:5.10} there is a constant \(\delta_1>0\) depending only on the wave and the weights such that
\begin{equation*}
\Phi\le-\delta_1 E_0,\qquad
   \Phi\big|_{R=0}\le-\delta_1 E_0,\qquad |R|\le r_c\sqrt{E_0}.
\tag{16.24}\label{eq:16.24}
\end{equation*}

The second expression keeps the five actual components in \eqref{eq:4.1} and omits all terms explicitly containing \(R\). This uses only the first line of the loss in the proof of \eqref{eq:5.10}.

We claim that \(a(z_c)<0\). Take a sufficiently small nonzero imaginary frequency. Imposing the single condition \(mHA+C\psi=0\) on the two-dimensional right-decaying space leaves a nonzero vector. Replacing \(Q\) by \(-Hy\) in the second form of \eqref{eq:16.24} changes its value by at most
\[
m |A|\,|\zeta|\,|R|/U\le
           (m\sqrt{L_c}\,r_c/U)|\zeta| E_0.
\]

Since \(U(z_c)>0\), the resulting form is still strictly negative. Twice its value equals \(a|A|^2+n_B|B-mA/n_B|^2\), so \(a<0\).

If \(d_*\le0\) take \(D_c=0\). If \(d_*>0\) let \(D_c\) be the unique positive root of \(p(-D_c/m,1)=0\). Both choices satisfy \eqref{eq:16.23}. The first already gives negativity at the cutoff. For the second we must show
\begin{equation*}
\Phi+\frac{rD_c}U|R|^2\le0
                  \qquad\text{on the right-decaying subspace}.
\tag{16.25}\label{eq:16.25}
\end{equation*}

\Needspace{4.6\baselineskip}

\subsubsection{The corrected cutoff inequality}\label{sec:16.8.6}

\paragraphhead{A bound relative to \(E_0\)}
Take \(R_1=\mathbf Y\) in \eqref{eq:5.8} and argue as in the proof of \eqref{eq:5.9}, retaining half of \(\mathsf D_+\). By \eqref{eq:5.6} and the additional real-part terms of Section~\hyperref[sec:16.6]{16.6},
\[
\begin{aligned}
 E_0'/2
 &\le-\mathsf D_+-r\mathsf M_+
       +h C_2\sqrt{E_0\mathsf D_+}+C_1 U E_0\\
 &\le-\mathsf D_+/2-r\mathsf M_+ + U E_0/(2h_0).
 \end{aligned}
\]

Here \(\mathsf M_+,\mathsf D_+\) are evaluated on \(\mathbf Y\), and the prime denotes the derivative in \(\xi\). Multiplication by \(\exp(-(z-z_c)/h_0)\) and integration yield
\[
\int_{\xi_c}^\infty (\mathsf D_++2r\mathsf M_+)\,d\xi
     \le\exp(1) E_0(\xi_c).
\]

For \(r>0\) we have \(R=-U(Q+Hy)/\zeta,\ R'=U(A+B-H\psi)\), hence
\[
r |R(\xi_c)|^2\le2r\|R\|_2\|R'\|_2
         \le C_*\,\frac{\sqrt r}{|\zeta|}\, E_0(\xi_c),
\]
where \(C_*\) depends only on the fixed wave and cutoff. The last bound of \eqref{eq:16.24} also gives \(r |R|^2/E_0\le r r_c^2\). Thus for \(0\le \tau\le D_c\) the form
\[
\Phi_{\tau}=\Phi+r\tau|R|^2/U
\]
is uniformly strictly negative for sufficiently small \(r\) or sufficiently large \(|\zeta|\). Here \(\tau\) is only a real parameter.

\paragraphhead{Subharmonicity}
For \(0\le \tau<D_c\) we have \(p(-\tau/m,1)>0\). If negativity at the cutoff failed in this range, increasing \(\tau\) from zero would give a first parameter with equality on a nonzero vector. Indeed, it suffices to consider unit right-decaying vectors over a compact subset of the open right half-plane, and the plane depends continuously on frequency. Fix this first parameter. We have \(\Phi_{\tau}\le0\) throughout the open right half-plane, with equality at an interior point.

On the right-decaying space take coordinates
\[
I=A+\tau R/m,\qquad Y=C\psi+mHA.
\]

To show that these two coordinates uniquely determine the solution, substitute \(Q=-Hy-\zeta R/U\) in \eqref{eq:4.1}. Since \(\ell=0\),
\[
2\Phi_{\tau}=2\mathcal P+2[y,Y]+\frac{2m}U[I,\zeta R].
\]

Here \(\mathcal P\) is read as a Hermitian form. If \(I=Y=0\) the right-hand side becomes
\[
p(-\tau/m,1)|R|^2+n_B|B-(mA-\beta R)/n_B|^2.
\]

Nonpositivity gives \(R=B=A=\psi=0\). Thus \(E_0=0\) and the vector vanishes. The projection is an isomorphism.

Choose a vector attaining equality and hold its nonzero coordinate pair \((I,Y)\) fixed. The components of the corresponding right-decaying solution at the cutoff are holomorphic in \(\zeta\). Indeed, the coefficients depend holomorphically on \(\zeta\), and the right-decaying space has a local holomorphic basis near each frequency in the open right half-plane by Section~\hyperref[sec:1.2]{1.2}. Solving with the isomorphism just proved gives local holomorphy. Uniqueness makes the local solutions agree on overlaps.

Both real-part pairings above are now harmonic. Substitute \(A=I-\tau R/m,\ \psi=(Y-mHA)/C\) in \(2\mathcal P\). The quadratic part in \(R,B\) consists precisely of the two nonnegative squares above. The remaining terms are constants and real parts of holomorphic functions. Thus \(2\Phi_{\tau}\) is subharmonic. It attains the maximum zero at an interior point. The strong maximum principle forces it to vanish throughout the open right half-plane, contradicting strict negativity for small \(r\). Hence the cutoff form is strictly negative for \(0\le \tau<D_c\). Letting \(\tau\uparrow D_c\) gives \eqref{eq:16.25}.

By \eqref{eq:16.18} and the zero limit at the left end, a nontrivial solution decaying at both ends must satisfy \(\widehat\Phi>0\) at the cutoff, contradicting \eqref{eq:16.25}. The conclusion for the original operator follows by the integration in Section~\hyperref[sec:1]{1} and the duality of Section~\hyperref[sec:16.1]{16.1}. In Sections~\hyperref[sec:7]{7}--\hyperref[sec:15]{15} all six real components in \eqref{eq:4.2} can be chosen independently before completing squares. The lower bounds are strictly positive for every nonzero quadruple \((A,B,\psi,y)\). When those components vanish, the completed square in \(Q\) gives \eqref{eq:16.16}. Section~\hyperref[sec:16.7.7]{16.7.7} checks the remaining endpoint hypotheses. This proves Theorem~\hyperref[result:16.5]{16.5}.\qed

\Needspace{4.6\baselineskip}

\subsubsection{Failure of the uncorrected algebraic criterion}\label{sec:16.8.7}

The weights of Section~\hyperref[sec:8]{8} can fail \eqref{eq:16.2}. Fix any \(t=B/b\in[1/16,1)\) and \(0<\epsilon\le1/2\) and let \(b\downarrow0\). Take \(z=4^{-1/\epsilon}\le1/16\). For sufficiently small \(b\) this point lies in the open profile to the left of the cutoff. Then \(g\to0,\ z_0\to0,\ Z\to1\). The inequality
\[
S_z=\epsilon V(S-F_p)/U\ge\epsilon(S-F_p)/z,\qquad S(Z)=1
\]
gives
\[
S(z)\le z^\epsilon\left(Z^{-\epsilon}
        +\epsilon\int_z^Z F_p(v)v^{-1-\epsilon}\,dv\right).
\]

Here \(F_p=x-qx(1-x)\), evaluated with \(v\) as the profile coordinate. Since \(x\to v,\ q\to1\) and \(z^\epsilon=1/4\), the right-hand side tends to \((2z^\epsilon-\epsilon z^2)/(2-\epsilon)\le1/3\). Thus \(\limsup\mu\le 3/8+(5/8)/3=7/12\). Also \(P\le bZ,\ U\to z(1-z)\). Comparison with the constant \(-cg\) in \eqref{eq:4.3} gives \(\ell\ge-cg\), using only \(d_s\ge0\). Consequently
\[
\limsup_{b\downarrow0}
 \left(\alpha V+\beta z-\ell-\frac{U\beta^2}{n_B}\right)
 \le z\,\frac{21}{25}\left(1-\frac{21}{25}\frac{12}{7}\right)<0.
\]

Even the principal block of \eqref{eq:16.1} in \(B,R\) can have a negative direction. For each fixed \(\nu>2\), sufficiently small \(b\) gives \(\nu>\max(2,1+2g)\), placing these parameters in the range of Section~\hyperref[sec:8]{8}. Theorem~\hyperref[result:16.5]{16.5} preserves all its imaginary-axis estimates by adding a single term to the flux that vanishes on the axis.

The \suppfile{77}{supplementary calculation} differentiates \eqref{eq:16.19} along \eqref{eq:16.20} to check \eqref{eq:16.21}. It also separates the complex spectral solution into real and imaginary parts and differentiates using \eqref{eq:A7} to check \eqref{eq:16.18}.

\Needspace{5.3\baselineskip}

\subsection{A pointwise formula for the correction}\label{sec:16.9}

Fix a wave and the original flux \(\Phi\). We now use only the four conditions of Proposition~\hyperref[result:16.4]{16.4}. In particular the derivative may have nontrivial null directions. Retain \(R,\mathcal P,p,\mathcal J,\mathcal N\) and \(\zeta,r\) of Section~\hyperref[sec:16.8]{16.8}. At every interior point set
\[
\Theta(z,D)=p(-D/m,1),\qquad D_L=-m l_R/l_A.
\]

By the definitions of Section~\hyperref[sec:16.8.3]{16.8.3}, \(l_A>0\).

\begin{statement}{16.6}{Theorem 16.6}
At each interior point (both traces at a junction), \(\Theta(z,\cdot)\) has degree at most two. Its first zero \(D_*(z)\) to the right of \(D_L\) exists and is simple. On each smooth piece,
\begin{equation*}
\boxed{\quad
 \left(\Phi+\frac{rD_*}{U}|R|^2\right)_z
 \ \ge\ \frac rU
 \left\{\frac{|mA+D_*R|^2}{m}
    +\frac{|n_B B+(\beta+D_*)R|^2}{n_B}
    +\frac{|C\psi+(\ell-HD_*)R|^2}{C}\right\}.
 \quad}
\tag{16.26}\label{eq:16.26}
\end{equation*}

At each junction the quantity in parentheses on the left has a nonnegative jump. This excludes nonzero eigenvalues in the closed right half-plane in both the full-line and finite-cutoff cases.

\end{statement}

Computing \(D_*\) requires only the weights and profile at the given point and the upstream endstate. If \(\Theta(z,D_L+w)=a_2w^2-2a_1w+a_0\), then
\begin{equation*}
D_*=D_L+\frac{a_0}{a_1+\sqrt{a_1^2-a_2a_0}}.
\tag{16.27}\label{eq:16.27}
\end{equation*}

This expression covers \(a_2=0\). We prove below that its denominator is strictly positive.

\Needspace{4.6\baselineskip}

\subsubsection{Equivalence to a scalar multiplier condition}\label{sec:16.9.1}

Fix a point on a smooth piece. For a real six-tuple \(v=(A,B,\psi,Q,y,R)\) set \(\mathcal B(v)=R(Q+Hy)\). On complex vectors add the forms on the real and imaginary parts, so \(\mathcal B=[R,Q+Hy]\). Condition 2 of Proposition~\hyperref[result:16.4]{16.4} is equivalent to the existence, at this point, of a real number \(\sigma\) such that
\begin{equation*}
\mathcal N_\sigma=\mathcal N+\sigma\mathcal B\ge0
                \quad\text{for all }v\in\mathbb R^6.
\tag{16.28}\label{eq:16.28}
\end{equation*}

Indeed, on the imaginary axis \(Q+Hy\) is a nonzero purely imaginary multiple of \(R\). Conversely, if the complex numbers \(R,Q+Hy\) are both nonzero and orthogonal for the real inner product, their ratio gives such a frequency. Use \(A,B,\psi,Q,y\) as local initial data for \eqref{eq:A7}. If one of the two numbers vanishes, approximate by nondegenerate data satisfying the relation by adding an arbitrarily small component orthogonal to the other number. If both vanish the relation already holds. Thus \(\mathcal N\) is nonnegative on all complex vectors satisfying \(\mathcal B=0\).

For real vectors \(v,w\) with \(\mathcal B(v)>0,\ \mathcal B(w)<0\) use the vectors
\[
v/\sqrt{\mathcal B(v)},\qquad w/\sqrt{-\mathcal B(w)}
\]
as the real and imaginary parts, respectively. We obtain
\[
-\mathcal N(v)/\mathcal B(v)\le-\mathcal N(w)/\mathcal B(w).
\]

Take \(\sigma\) to be the supremum of all values on the left. Both classes of vectors are nonempty, so this supremum is finite. The converse follows immediately from \(\mathcal B=0\). Testing first with \(R=1\) alone, then with \(R=1,\ Q=\pm1\) and all other components zero, gives
\begin{equation*}
(c_R)_z\le0,\qquad |\sigma|\le mV/U-(c_R)_z/2.
\tag{16.29}\label{eq:16.29}
\end{equation*}

We use \(\sigma\) only pointwise. No derivative or integral of this multiplier is needed.

\Needspace{4.6\baselineskip}

\subsubsection{Existence of a negative direction}\label{sec:16.9.2}

Write \(M=mA,\ v=(M,R)^\top,\ P(z,v)=p(M/m,R)\). For \(R\ge0\) and \(\mathcal J=l_R R-l_A M/m\ge0\) say that \(v\) lies in the closed cone \(\mathcal C_z\). The proof of strict positivity on \(\mathcal J=0\) in Section~\hyperref[sec:16.8.3]{16.8.3} still applies. The test vectors there have \(Q=y=0\), so \eqref{eq:16.28} gives \(\mathcal N\ge0\). Thus
\[
P(z,v)>0\quad (v\ne0,\ \mathcal J=0).
\]

In particular \(a_0>0\).

Use \eqref{eq:16.19} for \(B,\psi\) and modify the right-hand side of \eqref{eq:16.20} in one place to define the linear map
\[
L_\sigma v=\binom{U_zM/U+\{(T-\ell)/U+\sigma\}R+\beta B+\ell\psi}
                      {A+B-H\psi}.
\]

At \(R=0\) its second component is \((1/m+1/n_B+H^2/C)M\). Equation \eqref{eq:16.21} gives the directional derivative identity
\begin{equation*}
\partial_z P+\nabla_v P\cdot L_\sigma v
   =2\mathcal N_\sigma(A,B,\psi,K_A/m,-K_\psi/C,R)\ \ge0.
\tag{16.30}\label{eq:16.30}
\end{equation*}

We need check only the additional term. Since \(\partial_B\mathcal P=0\) we have \(\partial_M P=2(K_A/m-HK_\psi/C)\). Both sides increase by the same signed quantity \(\sigma R\partial_M P\). We shall have no need to solve a differential equation with coefficient \(L_\sigma\).

Set
\[
b_*(z)=\min_{v\in\mathcal C_z,\ |v|=1}P(z,v).
\]

On each open smooth piece \(b_*\) is locally Lipschitz. Indeed, one endpoint of the circular arc is fixed at \((-1,0)\) and the other is the unit vector specified by \(\mathcal J=0,\ R>0\). A linear parametrization of the central angle on a fixed interval proves the assertion. At a junction the arc is unchanged and \(P\) increases by \(\Delta f\,\psi^2-\Delta c_R\,R^2\). Hence the jumps of \(b_*\) are nonnegative.

Fix a compact interior interval. By \eqref{eq:16.29} we have \(\|L_\sigma\|\le K(1-(c_R)_z)\) with \(K\) independent of the choice of \(\sigma\). Suppose \(b_*<0\) at a point of differentiability. Every minimizer \(v\) has \(\mathcal J>0\). Keeping \(v\) fixed in comparisons on both sides gives \((b_*)_z=\partial_zP(z,v)\). For \(R>0\) we have \(\nabla_vP=2b_*v\). For \(R=0\) we have \(M=-1,\ \partial_R P\ge0\) and \((L_\sigma v)_2<0\). In both cases \eqref{eq:16.30} yields
\[
(b_*)_z\ge-2b_*\, v^\top L_\sigma v
            \ge2K(1-(c_R)_z)b_*.
\]

Thus \(e^{-2K(z-c_R)}b_*\) is nondecreasing on every smooth subinterval where \(b_*<0\). By continuity and the direction of the jumps, a strictly negative value on the right forces strict negativity at every point to its left, including both one-sided limits.

On the full line Section~\hyperref[sec:16.8.4]{16.8.4} gives \(a<0\) sufficiently far to the right. At a finite cutoff Section~\hyperref[sec:16.8.5]{16.8.5} also gives \(a<0\). Both conclusions use only the endpoint conditions. Thus \(v=(-1,0)\) gives the strictly negative value \(a/m^2\) on the right, and \(b_*<0\) at every interior point.

\Needspace{4.6\baselineskip}

\subsubsection{Selecting the root}\label{sec:16.9.3}

By continuity a strictly negative value occurs with \(R>0,\ \mathcal J>0\). Dividing by \(R^2\) shows that \(\Theta\) is negative at some \(D>D_L\). Since it is positive at \(D_L\), the first root is simple and \(\Theta_D(z,D_*)<0\). This proves \eqref{eq:16.27}, including strict positivity of the denominator. The root is differentiable on each smooth piece. Since \(D_L\) is continuous and \(\Theta^+\ge\Theta^-\) at a junction, we have \(D_*^+\ge D_*^-\).

Write \(F(z,D)\) for the right-hand side of \eqref{eq:16.17}. At \(v=(-D_*,1)\) the directional derivative of \(-M/R\) along \(L_\sigma v\) is \(F(z,D_*)-\sigma\). By homogeneity \(P=R^2\Theta(z,-M/R)\), so at the root \eqref{eq:16.30} gives
\[
0\le \Theta_z+\Theta_D(F-\sigma)
       =-\Theta_D\{(D_*)_z-F+\sigma\}.
\]

Thus \((D_*)_z-F+\sigma\ge0\). On an actual solution \(\mathcal B=-r|R|^2/U\). Completing squares in \eqref{eq:16.1}, the left-hand side of \eqref{eq:16.26} minus the right-hand side is exactly
\[
\mathcal N_\sigma+
           \frac rU\{(D_*)_z-F+\sigma\}|R|^2\ge0.
\]

This proves monotonicity.

\Needspace{4.6\baselineskip}

\subsubsection{Endpoint behavior and the equality case}\label{sec:16.9.4}

By the upstream limits in Section~\hyperref[sec:16.8.3]{16.8.3} the quadratic coefficient of \(\Theta\) tends to a positive number and the other coefficients stay bounded. Thus \(D_*\) stays bounded upstream. On the full line we have \(D_L=O(1)\) downstream, and Section~\hyperref[sec:16.8.4]{16.8.4} gives \(D_*\le K/\sqrt{Z-z}\). The corrected flux therefore tends to zero at both ends on a solution decaying there.

At a finite cutoff \(l_R=1\), hence \(D_L<0\). For \(D_*\le0\) use \eqref{eq:16.24} directly. If \(D_*>0\) then \(\Theta(z_c,0)>0\), and \(D_*\) is precisely the unique positive root chosen in Section~\hyperref[sec:16.8.5]{16.8.5}. Thus \eqref{eq:16.25} gives the required nonpositive sign. In either case a solution decaying at both ends must have identically zero corrected flux.

It remains to exclude equality. For a nontrivial solution \(\mathbf Y=(A,\psi,B,Q,y)^\top\) take \(\xi_j\to-\infty\). Uniqueness gives \(\mathbf Y(\xi_j)\ne0\). Choose a subsequence such that
\[
\mathbf Y(\xi_j+\cdot)/|\mathbf Y(\xi_j)|
                        \longrightarrow\mathbf Y_-
\]
uniformly on bounded intervals. First take a convergent subsequence of the unit initial data, then use coefficient convergence and continuous dependence for the ordinary differential equation. The limit \(\mathbf Y_-\) solves \eqref{eq:A7} frozen upstream and satisfies \(|\mathbf Y_-(0)|=1\). Since \(R=-U(Q+Hy)/\zeta\), all terms involving \(R\), including the correction, vanish in this limit. Hence \(\Phi_-[\mathbf Y_-]\equiv0\), where \(\Phi_-\) is the form \eqref{eq:4.1} with \(R=0\) and the upstream coefficients.

Compute directly on the constant-coefficient equation. Using \(n_B=mV/z,\ X=gzm,\ f=C=gzVm\) of Condition 3 gives
\begin{equation*}
\frac{d}{d\xi}\Phi_-[\mathbf Y_-]
 =mV|Q|^2+Ce|y|^2+
       r\{m|A|^2+n_B|B|^2+C|\psi|^2\}.
\tag{16.31}\label{eq:16.31}
\end{equation*}

Hence \(Q=y=0\). The equations \(y'=\zeta\psi,\ Q'=-\zeta(A+B)\) imply \(\psi=A+B=0\). From \(A'=0,\ B'=\zeta B\) and \(\zeta\ne0\) we now obtain \(\mathbf Y_-=0\), a contradiction. Duality and the integration transformation return the result to the original operator. This proves Theorem~\hyperref[result:16.6]{16.6}.\qed

The \suppfile{78}{algebraic check} independently differentiates the expressions in \eqref{eq:16.30}, the difference between the two sides of \eqref{eq:16.26}, and \eqref{eq:16.31}. The final step works entirely with the frozen equations and requires no limit of the variable-coefficient flux derivative.

\Needspace{5.3\baselineskip}

\subsection{Local decrease of the original flux at a positive real frequency}\label{sec:16.10}

Section~\hyperref[sec:16.8.7]{16.8.7} exhibits a negative direction of the added form \eqref{eq:16.1}. The positive contributions in \eqref{eq:4.2} could still keep the full derivative nonnegative. We give a direct test and construct an example with strictly negative full derivative.

\Needspace{4.6\baselineskip}

\subsubsection{A real pointwise criterion}\label{sec:16.10.1}

Fix a point on a smooth piece and assume \(m,n_B,C>0\). Write \(\mathcal G\) for the form in braces in \eqref{eq:16.1}. The following two conditions together are equivalent to nonnegativity of the uncorrected \(\Phi_z\) at every nonzero frequency in the closed right half-plane and on every local solution.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item When \(R=0\), the other five independent real components satisfy \(\mathcal N\ge0\).
\item For each real \(\chi>0\) all real data with \(Q+Hy=-\chi R\) satisfy \(\mathcal N+\chi\mathcal G\ge0\).
\end{enumerate}

For necessity of the first condition, fix the five components and send the modulus of a purely imaginary frequency to infinity. For the second take \(\zeta=U\chi\). Conversely, multiply all components by a common phase so that \(R\) is real. The real parts satisfy the constraint of the second condition with \(\chi=r/U\). At \(\chi=0\) pass to the limit using \(Q=-Hy-\chi R\). The imaginary part has zero \(R\) component, hence gives a nonnegative contribution by the first condition and \(m,n_B,C>0\). Addition proves the claim.

In particular, if \(\mathcal N\) is independent of \(R\), put
\[
v=Q+Hy,\qquad c_*=(T-\ell)/U,\qquad
     L_*=mA^2+n_B B^2+C\psi^2.
\]

Substituting \(R=-v/\chi\) in the second condition leaves only the minimization of \(\chi L_*+c_*v^2/\chi\). Thus the criterion is equivalent to \(c_*\ge0\) together with the following inequalities for all five real components,
\begin{equation*}
\mathcal N\ge0,\qquad
 \mathcal N-2v(\beta B+\ell\psi)+2|v|\sqrt{c_*L_*}\ge0.
\tag{16.32}\label{eq:16.32}
\end{equation*}

If \(c_*<0\), taking \(v=1,\ \chi\downarrow0\) already violates the second condition.

\Needspace{4.6\baselineskip}

\subsubsection{A counterexample satisfying the full-line imaginary-axis estimate}\label{sec:16.10.2}

\begin{statement}{16.7}{Proposition 16.7}
Set \(g=2,\ \nu=3\). For each \(0<L\le 1/1024\) consider the shock with \(z_0=1/4-L/2,\ Z=1/4+L/2\). There are weights satisfying the full-line hypotheses of Theorem~\hyperref[result:16.5]{16.5} for which, at some positive real frequency, \eqref{eq:A7} has a local solution with \(\Phi_z<0\).

\end{statement}

\proofstart{Proof}
Equation \eqref{eq:A1} gives
\[
\begin{gathered}
 x=(z-z_0)/L,\qquad U=2L^2x(1-x)/3,\quad P=zV-U,\quad
 E_1=2U,\quad H=2V/3,\quad e=V/3,\quad\varphi=V.
 \end{gathered}
\]

Indeed, \(x'=2Lx(1-x)/3\) gives a full-line solution connecting \(0,1\) with \(P>0\). Put \(\theta=1/1024\) and take
\begin{equation*}
\begin{aligned}
 a&=1/5+(33/10)\min(x/\theta,1),\qquad
 W_0=\min\{x,\theta(1-x)/(1-\theta)\},\\
 \alpha&=\beta=a,\quad c_R=a_z,\quad
 s_p(z_0)=3/10,\quad (s_p)_z=2a-Ha_z,\\
 m_0&=m=1+5(z-1/4),\quad n_B=mV/z+11LW_0,\\
 X&=2zm,\quad C=f=2zVm+(57/8)LW_0.
 \end{aligned}
\tag{16.33}\label{eq:16.33}
\end{equation*}

Require \(s_p\) to be continuous and take the bounded solution of \(\varphi\ell-\ell'=Ha+es_p-aE_1/3\) given by integration to the right. Then \(d_R=0\), and \((c_R)_z=0\) on both smooth pieces. Hence \(\mathcal N\) is independent of \(R\). The only jump is a decrease at \(x=\theta\) in \(c_R\). At both ends \(W_0=0\), and the endpoint conditions on the weights hold. In particular the upstream limit gives
\[
\ell_-=(2a_-+s_{p,-})/3=7/30>1/5=a_-.
\]

Here \(T=a\). At an interior point sufficiently far to the left take
\[
\chi=\frac{\ell-a}{2Vm}>0,\quad \zeta=U\chi,\quad
       R=1,\quad Q=-\chi,\quad A=B=\psi=y=0.
\]

These are compatible local data for \eqref{eq:A7}. By \eqref{eq:16.1},
\begin{equation*}
\Phi_z=\frac{Vm\chi^2+(a-\ell)\chi}{U}
               =-\frac{(\ell-a)^2}{4VmU}<0.
\tag{16.34}\label{eq:16.34}
\end{equation*}

\Needspace{4.6\baselineskip}

\subsubsection{Verification of the strict imaginary-axis estimate}\label{sec:16.10.3}

We still have to prove \eqref{eq:16.16}. All decimals below are rational. Write \(s_*=2/5-a/2\). The bound \(|H-1/2|\le L/3\) and the total increase \(33/10\) of \(a\) give
\[
|s_p-s_*|\le 7L+(33/10)L/3<9L.
\]

For \(x<\theta\) take \(j_*=1\) and on the other open piece take \(j_*=0\). First set \(Q=y=0\) and consider the matrix \(M_3\) of the variables \((A,B,\psi)\) in \eqref{eq:4.2}. Replacing \(z,V,H,m,s_p,(W_0)_x\) by \(1/4,3/4,1/2,1,s_*,j_*\) gives
\[
M_*=\begin{pmatrix}
 a+5/2&a-5/2&(29/10-a)/2\\
 *&a-1/2+11j_*/2&(12/5-a)/2\\
 *&*&7/16+57j_*/16-s_*/2
 \end{pmatrix}.
\]

This matrix is affine in \(a\) on the first piece, and \(a=7/2\) on the second. The table gives the three leading principal minors of \(M_*-I/3\).
\[
\begin{array}{c|c|c|c}
 (a,j_*)&1&2&3\\\hline
 (1/5,1)&71/30&1121/180&18019/5400\\
 (7/2,1)&17/3&815/18&525047/2700\\
 (7/2,0)&17/3&127/9&25301/2700
 \end{array}
\]

Hence \(M_*>I/3\). On both pieces \(0.24<z<0.26,\ 0.99<m<1.01\). The identities
\[
(n_B)_z=1/(4z^2)-5+11(W_0)_x,\qquad
 \partial_z\{(1-6z)m+5zV\}=-6m+10-40z
\]
bound the errors in entries \((2,2)\) and \((3,3)\) by \(19L/2+6\theta,\ 9L+4\theta\), respectively. The errors in entries \((1,3)\) and \((2,3)\) are each at most \(8L\). All other errors vanish. Thus \(\|M_3-M_*\|\le50(L+\theta)\).

Finally complete squares in \(Q,y\). In \eqref{eq:4.2} write \(v=(A,B,\psi)^\top\). We have
\[
\begin{aligned}
 d_q&=(-5,a,2m+\ell)v+(LW_0/U)(0,-11z,57/8)v,\\
 d_y&=(\ell,\ell+(a-n_B/V)H,C_z)v.
 \end{aligned}
\]

The source in the rightward integral divided by \(V\) has absolute value at most four, giving \(|\ell|\le4\). By \eqref{eq:16.33}, \(n_B/V<5,\ |C_z|<11,\ mV>1/2,\ Ce>1/16\). Thus the norms of the three rows are smaller than \(9,8,14\), respectively. Using \(W_0^2/(x(1-x))\le\theta/(1-\theta)\) yields
\[
\frac{U|d_q|^2}{4Vm}+\frac{U|d_y|^2}{4Ce}
 \le\left(865 U+\frac{96\theta}{1-\theta}\right)|v|^2,\qquad
 50(L+\theta)+865L^2/6+\frac{96\theta}{1-\theta}<1/4.
\]

After completing squares the remaining three-dimensional form is bounded below by \(|v|^2/12\). When \(v=0\), the original two squares control \(Q,y\). This proves \eqref{eq:16.16}.\qed

The \suppfile{79}{rational calculation} recomputes the matrix and error bounds of this example from \eqref{eq:4.2}. Proposition~\hyperref[result:16.7]{16.7} shows why an arbitrary admissible imaginary-axis flux need not work directly in the open right half-plane. Equation \eqref{eq:16.34} uses data prescribed at one point only. By Theorem~\hyperref[result:16.5]{16.5} or 16.6 this local solution cannot decay at both ends.
\manuscriptsection{Spectral stability at all strengths and the structure of the spectrum}{The spectrum and the resolvent}\label{sec:17}

\Needspace{5.3\baselineskip}

\subsection{Proof of the main theorem away from zero}\label{sec:17.1}

The reflection and scaling in Section~\hyperref[sec:1]{1} reduce the problem to first-family shocks with arbitrary fixed \(g,\nu>0\). The admissible shocks satisfy
\[
0<z_0<z_s=\frac1{2+g},\qquad
     Z=\frac2{2+g}-z_0.
\]

Write \(\nu_c(g)=\max\{2,1+2g\}\). Every choice of coefficients belongs to at least one of the following three cases.

\paragraphhead{Case 1}
Suppose \(0<g\le2,\ 0<\nu\le\nu_c(g)\). Proposition~\hyperref[result:3.2]{3.2} directly excludes nonzero eigenvalues in the closed right half-plane for every shock. At the boundary \(g=2\) the coefficient of \(|\phi|^2\) in \eqref{eq:3.3} vanishes. On the right tail Lemma~\hyperref[result:3.1]{3.1} reduces the two equality conditions to a scalar equation with an integrable coefficient. This excludes nonzero imaginary frequencies also at the boundary.

\paragraphhead{Case 2}
Suppose \(0<g<2,\ \nu>\nu_c(g)\). Throughout \(0<z_0<z_s\) use Proposition~\hyperref[result:11.1]{11.1} for \(Z>1/2\) and Proposition~\hyperref[result:12.1]{12.1} for \(Z\le1/2\). Thus \eqref{eq:A7} has no solution decaying at both ends at any nonzero imaginary frequency for the full interval of strengths, apart from the zero solution. The dimension identity in Section~\hyperref[sec:1.5]{1.5} excludes nonzero imaginary eigenvalues of the original operator. If an eigenvalue lay in the open right half-plane at any strength, the reduction theorem of Section~\hyperref[sec:1]{1} would give a strictly weaker wave at the same \(g,\nu\) with a nontrivial mode of \eqref{eq:A7} decaying at both ends at a nonzero imaginary frequency. This is impossible.

\paragraphhead{Case 3}
Assume \(g\ge2\), which overlaps Case 1 for \(g=2,\ \nu\le5\). For \(\nu\) in the respective intervals
\[
(0,1/3],\qquad [1/3,3],\qquad [3,\infty),
\]
apply Propositions~\hyperref[result:15.1]{15.1}, \hyperref[result:14.1]{14.1} and \hyperref[result:13.1]{13.1} to exclude nonzero imaginary modes of \eqref{eq:A7}. Each proposition covers the entire interval \(0<z_0<z_s\) at fixed coefficients. Duality and the reduction of Section~\hyperref[sec:1]{1} again yield the conclusion.

In all three cases we have
\[
\sigma_{\rm p}(L_S)\cap
       \{\lambda\ne0,\ \Re\lambda\ge0\}=\varnothing.
\]

Positive rescaling preserves the sign of the real part of the spectral parameter. Reflection preserves the operator domain, giving the assertion for both shock families.

\paragraphhead{A simplification in Case 2}
If \(g\le g_*\), Theorem~\hyperref[result:1.2]{1.2} may replace Proposition~\hyperref[result:12.1]{12.1} throughout \(Z\le1/2\). Starting from \(Z>1/2\) it then suffices to decrease the strength to \(Z=1/2\). This avoids the finite calculations in Section~\hyperref[sec:12]{12}.

\paragraphhead{Proof on a fixed wave}
For Case 1 use Section~\hyperref[sec:3]{3} as before. Theorem~\hyperref[result:16.5]{16.5} treats Cases 2 and 3 together. The matrix bounds of Sections~\hyperref[sec:7]{7}--\hyperref[sec:15]{15} for independent real components give \eqref{eq:16.16}. Solving the real two-dimensional system \eqref{eq:16.20} backward and excluding zeros of the denominator by \eqref{eq:16.21} and \eqref{eq:16.22} gives \eqref{eq:16.18}. On the line the flux tends to zero at both ends. For a finite cutoff \eqref{eq:16.25} gives a nonpositive value at the right end. Both contradict strict positivity of the integral for a nontrivial solution. From Section~\hyperref[sec:1]{1} this proof uses only the normalization, the integrated system, hyperbolicity at the ends and duality. It requires no low-frequency, high-frequency or weak-shock estimates.

\paragraphhead{Pointwise choice of the correction}
In Cases 2 and 3 one may use only nonnegativity along local solutions on the imaginary axis. Theorem~\hyperref[result:16.6]{16.6} then gives \eqref{eq:16.26} directly. Choose the correction at each interior point by \eqref{eq:16.27}. Identity \eqref{eq:16.31} excludes equality, dispensing with the solution of \eqref{eq:16.20}.

\paragraphhead{Further alternatives}
Proposition~\hyperref[result:16.4]{16.4} also applies in Cases 2 and 3. For the ranges of Sections~\hyperref[sec:12]{12}--\hyperref[sec:15]{15} we may use Proposition~\hyperref[result:16.1]{16.1} directly. Each argument requires inequalities only on the given wave, independently of a weak-shock starting point and continuation in strength.

Alternatively retain continuation in strength only for \(Z>1/2\) and omit Proposition~\hyperref[result:16.4]{16.4}. In this case \(B=g/(2+g)<1/2\). For a starting value \(z_1\) take \(z_2=\tfrac12-B\). Then \(z_1<z_2<z_s\). Proposition~\hyperref[result:16.1]{16.1} directly excludes nonzero eigenvalues in the closed right half-plane at \(z_2\). On \([z_1,z_2]\) use the low- and high-frequency bounds and the supremum argument of Section~\hyperref[sec:1]{1}.

\Needspace{5.3\baselineskip}

\subsection{The unintegrated operator at zero}\label{sec:17.2}

\begin{statement}{translation}{Corollary}
For every profile in the \hyperref[result:main]{main theorem},
\[
\sigma_{\rm p}(L_S)\cap\{\Re\lambda\ge0\}=\{0\},
 \qquad \ker L_S=\mathbb C S',
 \qquad \operatorname{Ran} L_S\cap\ker L_S=\{0\}.
\]

\end{statement}

\proofstart{Proof}
In the normalized coordinates of Section~\hyperref[sec:1]{1} write \(\mathcal S=(V,V,\mathfrak e+V^2/2)\) for the profile in conserved variables. Translation invariance of the profile equation and exponential convergence show that \(\mathcal S'\) is a nonzero kernel vector in the original domain. For any kernel vector \(\eta\) in that domain put \(J=\delta\mathcal C[\eta]\). We have \(J'=0\) and \(J\in(H^1)^3\), hence \(J=0\). The first row gives \(\eta_2=\eta_1\). Set
\[
a=\eta_1,\qquad p_1=g(\eta_3-V\eta_2).
\]

The second and third rows give the variational equation of \eqref{eq:A1} in \((V,P)\),
\[
\begin{pmatrix}a\\p_1\end{pmatrix}'=
 \begin{pmatrix}
 V-z&1\\ E_1/\nu+egz&e
 \end{pmatrix}
 \begin{pmatrix}a\\p_1\end{pmatrix},\qquad e=V/\nu.
\]

Indeed, \(J=0\) fixes the three flux constants. The limiting matrix at the right end has determinant \(b\{b-(1+g)Z\}/\nu<0\). By the conjugation on the tail in Section~\hyperref[sec:1.2]{1.2}, the right-decaying space has dimension one and contains \((V',P')\). Hence \(\eta\) is a constant multiple of \(\mathcal S'\).

If some \(h\) in the domain satisfied \(L_{\mathcal S}h=\mathcal S'\), equality of distributional derivatives would give \(\delta\mathcal C[h]=\mathcal S+\mathrm{const}\). The left-hand side belongs to \((L^2)^3\). The two endstates on the right are distinct, so at least one limit is nonzero, a contradiction. Returning to physical coordinates proves the corollary and completes the \hyperref[result:main]{main theorem}.\qed

The kernel and range statements rule out a chain of generalized eigenvectors of length at least two starting at the translation mode. The proof makes no assumption that zero is isolated and uses no transformation containing \(1/\lambda\) at zero.

\Needspace{5.3\baselineskip}

\subsection{From point spectrum to the full spectrum}\label{sec:17.3}

For the remaining results fix a wave and allow constants to depend on it and on the coefficients. Denote the unintegrated operator in the coordinates of Section~\hyperref[sec:1]{1} by \(\mathcal L\) and put
\[
\mathcal X=L^2(\mathbb R;\mathbb C^3),\qquad
 \mathcal D=H^1\times H^2\times H^2,\qquad
 \mathcal J\eta=\delta\mathcal C[\eta].
\]

Then \(\mathcal L=\partial_\xi\mathcal J\). Abbreviate the three-component first-order Sobolev space by \(\mathcal H=(H^1)^3\). Initially equip \(\mathcal D\) with its product norm.

\begin{statement}{17.1}{Theorem 17.1}
The original operator is densely defined and closed, with
\begin{equation*}
\begin{gathered}
  \sigma(L_S)\cap\{\Re\lambda_{\rm ph}\ge0\}=\{0\},\\
  \operatorname{Ran}L_S=\partial_y\mathcal H
   =\{F\in\mathcal X:\widehat F(k)/k\in\mathcal X\}.
 \end{gathered}
\tag{17.1}\label{eq:17.1}
\end{equation*}

\end{statement}

Its range is dense and nonclosed. The first identity uses the \hyperref[result:main]{main theorem}. The second uses only the behavior of the profile at its ends.

\Needspace{4.6\baselineskip}

\subsubsection{An inhomogeneous equation retaining all three fluxes}\label{sec:17.3.1}

Write \(J=\mathcal J\eta\) and take \(a=\eta_1,\ u=\eta_2,\ T=g(\eta_3-Vu)\). Varying \(\mathcal C\) of Section~\hyperref[sec:1]{1} gives
\begin{equation*}
\begin{aligned}
  a&=u-J_1,\\
  u'&=V(J_2+u)+T-za,\\
  \nu T'&=V\{T+gzu+g(J_3-VJ_2)\}+E_1 a.
 \end{aligned}
\tag{17.2}\label{eq:17.2}
\end{equation*}

The second row uses \(P-V'=Vz\). The third follows from the variation of the internal energy flux in \(J_3-VJ_2\).

First suppose \(\lambda\ne0\). In solving \((\lambda-\mathcal L)\eta=F\) we have \(J'=\lambda\eta-F\). Set
\[
Y=(J_1,J_2,g(J_3-VJ_2),\lambda u,\nu\lambda T)^\top.
\]

Equation \eqref{eq:17.2} gives
\begin{equation*}
Y'=\mathcal M Y+\mathcal G F,\qquad
 \mathcal G F=(-F_1,-F_2,-g(F_3-VF_2),0,0)^\top.
\tag{17.3}\label{eq:17.3}
\end{equation*}

The matrix is precisely that of \eqref{eq:A4}. Conversely, from any solution \(Y\in(H^1)^5\) of \eqref{eq:17.3} recover \(J,a,u,T\) using the definitions and the first row of \eqref{eq:17.2}. The last two rows give \(u,T\in H^2\) because their right-hand sides already lie in \(H^1\). Thus \(\eta=(a,u,T/g+Vu)\in\mathcal D\) solves the prescribed inhomogeneous equation. This argument requires only \(F\in\mathcal X\). No square-integrable primitive of the source is assumed.

\paragraphhead{The two Evans function conventions at zero}\label{sec:evans}
For the different orders of vanishing of the two Evans functions at zero, compare \cite[(5.5)--(5.6)]{BFZ}. We relate the integrated determinant \(D_c\) of Section~\hyperref[sec:1.3]{1.3} to the unintegrated one. In the homogeneous problem take the unscaled coordinates
\(\widehat Y=(J_1,J_2,g(J_3-VJ_2),u,\nu T)^\top\).
By \eqref{eq:17.2} and \(J'=\lambda\eta\) their first-order equation is regular at \(\lambda=0\). If \(Y_I\) denotes the column of \eqref{eq:A4} associated with \(H_c\), then \(\eta=H_c'\), \(J=\lambda H_c\) give
\[
 \widehat Y=T_\lambda Y_I,\qquad
 T_\lambda=\operatorname{diag}(\lambda,\lambda,\lambda,1,1).
\]
This is the unintegrated column for \(\lambda\ne0\). It differs from the \(Y\) in \eqref{eq:17.3}, whose last two entries are also multiplied by \(\lambda\).

Choose the five analytic columns of Section~\hyperref[sec:1.3]{1.3}, two fast at the left, one fast and two slow at the right. At zero the derivative of each right primitive solves the zero-flux variational equation and tends to zero at \(+\infty\). It is therefore a multiple of \(\mathcal S'\), and the right fast column gives a nonzero multiple. Subtract the corresponding constant multiples of the analytic right fast column from the two slow columns. Their primitives at zero are now constant, with independent values given by the two limiting right modes. Thus their images under \(T_\lambda\) vanish at zero and may each be divided holomorphically by \(\lambda\). The resulting two columns have independent first three components at zero. The right fast image has only its last two components there and is nonzero by uniqueness for the variational equation.

The two left fast images also remain independent at zero. A combination with both last components zero at the matching point would have identically zero derivative of its primitive by the same uniqueness, and hence a constant primitive vanishing at the left. We have therefore obtained full-rank analytic bases on each side through zero. With the same column order their unintegrated matching determinant is
\[
 D_{\rm un}(\lambda)=\lambda^{-2}\det(T_\lambda)D_c(\lambda,z_0)
                   =\lambda D_c(\lambda,z_0).
\]
Other full-rank local analytic bases multiply the determinant by a nonvanishing analytic factor. Hence the unintegrated Evans function has a simple zero at the origin. This is an assertion about the continued determinant, compatible with the nonisolated spectral point in Section~\hyperref[sec:17.4]{17.4}.

\Needspace{4.6\baselineskip}

\subsubsection{Matching half-line solutions}\label{sec:17.3.2}

Continue to assume \(\lambda\ne0\), with neither limiting matrix of \eqref{eq:A4} having a purely imaginary spatial root. Denote by \(E_\pm\) the values at the origin of homogeneous solutions decaying at the indicated ends. First allow any five-component \(L^2\) source in \eqref{eq:17.3}. Set
\[
\mathcal T_\lambda Y=Y'-\mathcal M Y,\qquad
 \mathcal T_\lambda:(H^1)^5\longrightarrow (L^2)^5.
\]

On each half-line there is a particular solution with \(H^1\) norm bounded by a constant times the \(L^2\) norm of the source. Indeed, conjugate to constant coefficients on the right tail as in Section~\hyperref[sec:1.2]{1.2}. Integrate the right-decaying component forward from the start of the tail and the growing component backward from plus infinity. Both kernels are bounded by integrable exponentials, giving an \(L^2\) solution. The equation then gives the \(H^1\) bound. On the left integrate in the respective directions of exponential decay and use variation of constants on the finite intervals to reach the origin.

Matching is possible precisely when the difference of the two particular solutions at zero belongs to \(E_-+E_+\). The map from the source to the class of this difference in \(\mathbb C^5/(E_-+E_+)\) is continuous and onto. Indeed, on the left half-line take a smooth function with arbitrary value at zero that vanishes on the left tail. Use its image under \(\mathcal T_\lambda\) as source on the left, with zero source on the right. Different choices of particular solutions give the same quotient class. Thus \(\mathcal T_\lambda\) has closed range of codimension \(5-\dim(E_-+E_+)\).

The quotient map is still onto for sources of the form \(\mathcal G F\). If \(Z\) is orthogonal to the range of \(\mathcal T_\lambda\) and to every \(\mathcal G F\), testing against compactly supported functions gives
\[
Z'=-\mathcal M^*Z,\qquad Z_1=Z_2=Z_3=0.
\]

Rows two and three give \(\bar\lambda VZ_4=\bar\lambda VZ_5=0\), hence \(Z=0\). Since the quotient is finite dimensional this proves surjectivity. The two-way correspondence in \eqref{eq:17.3} now yields
\begin{equation*}
\begin{aligned}
  \dim\ker(\lambda-\mathcal L)&=\dim(E_-\cap E_+),\\
  \operatorname{codim}\operatorname{Ran}(\lambda-\mathcal L)
         &=5-\dim(E_-+E_+).
 \end{aligned}
\tag{17.4}\label{eq:17.4}
\end{equation*}

Here \(\operatorname{Ran}(\lambda-\mathcal L)=\mathcal G^{-1}(\operatorname{Ran}\mathcal T_\lambda)\) is also closed.

For \(\Re\lambda\ge0,\ \lambda\ne0\), Section~\hyperref[sec:1]{1} and the \hyperref[result:main]{main theorem} give hyperbolicity at both ends and \(E_-\oplus E_+=\mathbb C^5\). Thus every \(F\) has a unique solution. For fixed \(\lambda\) the bounded inverse theorem gives \(\|\eta\|_{\mathcal D}\le C_\lambda\|F\|_2\). Returning to the original coordinates gives the spectral intersection in \eqref{eq:17.1}.

Closedness also follows directly, independently of spectral exclusion. Put \(X=(u,T)^\top\). Since \(J'=\mathcal L\eta\), \eqref{eq:17.2} gives \(a'=u'-(\mathcal L\eta)_1\) and \(\|J\|_2\le C(\|\eta\|_2+\|X'\|_2)\). Differentiating the last two rows of \eqref{eq:17.2} with bounded coefficients and bounded first derivatives gives
\[
 \|X''\|_2\le C(\|\mathcal L\eta\|_2+\|\eta\|_2+\|X'\|_2).
\]
Use \(\|X'\|_2^2\le\|X\|_2\|X''\|_2\) to absorb the first derivative. Recovering \(\eta_3=T/g+Vu\) gives equivalence of the graph and product norms, hence closedness. The domain contains all smooth compactly supported functions and is dense.

\Needspace{4.6\baselineskip}

\subsubsection{The range at zero}\label{sec:17.3.3}

Prescribe an arbitrary \(J\in\mathcal H\). After substitution of \(a=u-J_1\), system \eqref{eq:17.2} is a two-dimensional inhomogeneous equation in \((u,T)\). Its coefficient matrix is exactly the zero-frequency variational matrix of Section~\hyperref[sec:17.2]{17.2}. The right end has one positive and one negative exponent, giving a particular \(H^1\) solution on the right half-line. The left determinant is \(V_-\{V_--(1+g)z_0\}/\nu>0\) and the trace is \(V_--z_0+V_-/\nu>0\). Both roots are positive and real. Thus extending the right solution to the left from its value at the origin always gives an \(H^1\) solution there, since both left modes decay toward the left. By \eqref{eq:17.2} we again have \(u,T\in H^2\). This proves
\begin{equation*}
\mathcal J(\mathcal D)=\mathcal H,\qquad
    \ker\mathcal J=\mathbb C\mathcal S'.
\tag{17.5}\label{eq:17.5}
\end{equation*}

Consequently \(\operatorname{Ran}\mathcal L=\partial_\xi\mathcal H\). Reflection, invertible constant matrices and positive dilations preserve this derivative space. By Fourier transformation the existence of an \(H^1\) primitive is equivalent to \(\widehat F(k)/k\in\mathcal X\). Removing the frequencies \(|k|\le\delta\) and letting \(\delta\downarrow0\) approximates any \(L^2\) function, proving density. A smooth compactly supported function of nonzero mean lies outside the range, so the range is nonclosed. In particular \(\ker L_S^*=\{0\}\). This proves Theorem~\hyperref[result:17.1]{17.1}.\qed

\Needspace{5.3\baselineskip}

\subsection{Eigenvalues near the origin}\label{sec:17.4}

This and the next subsection use only the profile equations of a fixed shock and local analysis at the two ends. Work with the normalized frequency \(\lambda\). For each end \(i\in\{-,+\}\) put
\[
z_-=z_0,\quad z_+=Z,\quad V_i=1-z_i,\quad
 c_i=\sqrt{(1+g)z_i/V_i},\quad c_-<1<c_+.
\]

Here \(c_i\) is the normalized sound speed.

\Needspace{4.6\baselineskip}

\subsubsection{Six curves}\label{sec:17.4.1}

Let \(\mathcal A_i\) denote the matrix in Section~\hyperref[sec:1.3]{1.3} and put \(\mathcal B_i=\operatorname{diag}(0,1/V_i,\nu/V_i)\). In the constant coordinates \((\eta_1,\eta_2,\eta_3-V_i\eta_2)\) at the corresponding endstate the frozen operator is \(-\mathcal A_i\partial_\xi+\mathcal B_i\partial_\xi^2\). Index the branches as in the table, with \(a_{j,i}=1-v_{j,i}\).
\[
\begin{array}{c|c|c|c}
 j&v_{j,i}&\mathcal A_i\text{ right eigenvector}&\beta_{j,i}\\ \hline
 1& c_i &(1,c_i,-z_i)^\top &(1+g+g\nu)/(2V_i(1+g))\\
 2& 0 &(1,0,z_i/g)^\top &\nu/(V_i(1+g))\\
 3&-c_i &(1,-c_i,-z_i)^\top &(1+g+g\nu)/(2V_i(1+g))
 \end{array}
\]

For a spatial exponent \(r\) the three analytic eigenvalues of \(-r\mathcal A_i+r^2\mathcal B_i\) have expansions
\[
\lambda_{j,i}(r)=-a_{j,i}r+\beta_{j,i}r^2+O(|r|^3)
 \quad (r\to0).
\]

Indeed, after removing \(r\) the three roots are distinct at zero. In the inner product defined by \(D_i=\operatorname{diag}(z_i,V_i,g/z_i)\) the matrix \(\mathcal A_i\) is self-adjoint. For a vector \(X\) of the table, differentiating the eigenvalue equation and pairing with \(X\) gives \(\beta_{j,i}=X^*D_i\mathcal B_iX/(X^*D_iX)>0\).

Put \(r=ik,\ k\) real. Each curve \(\lambda_{j,i}(ik)\) lies in the spectrum of \(\mathcal L\). Indeed, convert the corresponding eigenvector to conserved coordinates and normalize it to a unit vector \(X_k\). Choose \(\chi\in C_c^\infty((-1,1)),\ \|\chi\|_2=1\). With centers \(\xi_n=\pm n^2\) at the indicated end set
\[
u_n(\xi)=n^{-1/2}\chi((\xi-\xi_n)/n)e^{ik\xi}X_k.
\]

Then \(\|u_n\|_2=1,\ u_n\rightharpoonup0\). Each derivative on the cutoff gains a factor \(1/n\), and the coefficients of the original operator tend to their frozen values at this end. Thus \(\|(\lambda_{j,i}(ik)-\mathcal L)u_n\|_2\to0\). If the range at this point were closed, the operator restricted to the orthogonal complement of its finite-dimensional kernel would have a bounded inverse onto its image. Subtracting the kernel projection of \(u_n\) gives a contradiction. Finite dimensionality of the kernel follows at zero from Section~\hyperref[sec:17.2]{17.2} and elsewhere from the five-dimensional system. In particular zero is nonisolated.

Since \(a_{j,i}\ne0\), for small \(\omega=\Im\lambda\) each curve has a representation \(\Re\lambda=\kappa_{j,i}(\omega)\), where
\begin{equation*}
\kappa_{j,i}(\omega)=-d_{j,i}\omega^2+O(\omega^4),\qquad
 d_{j,i}=\beta_{j,i}/a_{j,i}^2.
\tag{17.6}\label{eq:17.6}
\end{equation*}

Evenness follows from the real coefficients. The corresponding slow spatial root of \eqref{eq:A4} is given by the local inverse of the dispersion relation,
\begin{equation*}
r_{j,i}(\lambda)=-\lambda/a_{j,i}
      +\beta_{j,i}\lambda^2/a_{j,i}^3+O(|\lambda|^3).
\tag{17.7}\label{eq:17.7}
\end{equation*}

Indeed, the frozen system \eqref{eq:A3} has the same exponential equation as the frozen original operator. For fixed small \(\omega\) the derivative of \(\Re r_{j,i}\) with respect to \(\Re\lambda\) has the sign of its value \(-1/a_{j,i}\) at the origin throughout a neighborhood.

\Needspace{4.6\baselineskip}

\subsubsection{Counting strictly decaying slow roots}\label{sec:17.4.2}

\begin{statement}{17.2}{Theorem 17.2}
For every fixed shock there is an \(r_0>0\) such that the following holds. For \(0<|\lambda|<r_0\) define
\[
\begin{aligned}
 N(\lambda)&=\#\{j:\Re r_{j,-}(\lambda)>0\}
                +\#\{j:\Re r_{j,+}(\lambda)<0\}\\
 &=\sum_{j=1}^3\mathbf 1_{\{\Re\lambda<\kappa_{j,-}(\omega)\}}
      +\mathbf 1_{\{\Re\lambda<\kappa_{1,+}(\omega)\}}
      +\sum_{j=2}^3\mathbf 1_{\{\Re\lambda>\kappa_{j,+}(\omega)\}}.
 \end{aligned}
\]

Then
\begin{equation*}
\boxed{\dim\ker(\lambda-\mathcal L)=(N(\lambda)-2)_+.}
\tag{17.8}\label{eq:17.8}
\end{equation*}

The formula holds also on the six curves. On the curves the range is dense and nonclosed. Off the curves the range is closed with codimension \((2-N(\lambda))_+\). Thus off the curves \(\lambda\) belongs to the resolvent set precisely when \(N(\lambda)=2\).

\end{statement}

\proofstart{Proof}
Fix a frequency. Select all strictly decaying solutions at each end and compute the rank of their combined matrix of values at the origin. The two fast roots at each end are distinct and nonzero at zero frequency. The slow roots are chosen analytically by \eqref{eq:17.7}, with three linearly independent limiting eigenvectors. The conjugation of Section~\hyperref[sec:1.2]{1.2} gives for each slow branch a solution column analytic in \(\lambda\). Together with the fast branches these columns form a basis at that end. On a curve the component associated with a purely imaginary spatial root is excluded from the half-line \(L^2\) space, as one sees componentwise in the constant-coefficient basis. Matching therefore uses three fast branches, two on the left and one on the right, together with \(N\) slow branches.

\paragraphhead{Quotient by the three fast branches}
At \(\lambda=0\) use \eqref{eq:A4} and the primitive in conserved variables \(H_c=(f,u_1,w+Vu_1)\) from Section~\hyperref[sec:1]{1}, without dividing by the frequency. Constant primitives form a three-dimensional space \(\mathcal C_0\). Indeed, the final two rows of \eqref{eq:A4} form a closed two-dimensional system, and their two unknowns vanish precisely when \(H_c\) is constant.

Denote the left and right fast spaces still decaying at zero by \(F_-,F_+\). Their intersection is trivial. If the primitive vanishes at both ends, its derivative belongs to the kernel of the original operator and is therefore a multiple of the translation mode. Distinct endstates force that multiple to vanish. Moreover the two columns of \(F_-\) have independent projections onto the last two components. Otherwise a nonzero constant primitive would tend to zero. Thus
\[
\dim(F_-+F_+)=3,\qquad
 \dim(\mathcal C_0\cap(F_-+F_+))=1.
\]

The primitives \(\mathcal S-\mathcal S_-\) and \(\mathcal S-\mathcal S_+\) lie in \(F_-\) and \(F_+\), respectively, and their difference is the jump vector. The quotient of the five-dimensional space by the sum of the fast spaces can therefore be identified with
\[
\mathbb C^3/\operatorname{span}\{(1,1,B)^\top\},\qquad
 B=g/(2+g).
\]

Here \([\mathcal S]=[V](1,1,B)^\top\) by the internal energy jump formula of Section~\hyperref[sec:1]{1}. At zero each slow branch tends to a constant primitive at its own end. Subtracting the constant gives a solution vanishing there and hence in that fast space. Thus only the constant vectors at the two ends need be considered in the quotient.

\paragraphhead{Independence of two slow branches}
Use the projection
\[
(f,u_1,E_c)\longmapsto(u_1-f,E_c-Bf).
\]

In conserved coordinates the first and third eigenvectors in the table are \((1,v_{j,i},V_i v_{j,i}-z_i)\) and the second is \((1,0,z_i/g)\). The first projected coordinate is always nonzero. Denote the ratio of the second to the first by \(s_j^i\). Simplification gives
\[
s_1^i=\frac{V_i(g-2c_i)}{g+2},\qquad
 s_2^i=B-z_i/g,\qquad s_3^i=\frac{V_i(g+2c_i)}{g+2}.
\]

Set \(R_i=V_i c_i,\ L=Z-z_0\). From \(R_i^2=(1+g)z_i(1-z_i)\) we obtain
\[
R_+^2-R_-^2=(1+g)BL,\qquad
 R_++R_-<2(1+g)/(2+g).
\]

The second inequality uses strict concavity of \(\sqrt{z(1-z)}\) and the midpoint \(1/(2+g)\) of the two endstates in this coordinate. Hence \(2(R_+-R_-)>gL\). On the one hand,
\begin{equation*}
s_3^+>s_3^->s_2^->s_2^+,\qquad
 s_3^->s_1^->s_1^+,
\tag{17.9}\label{eq:17.9}
\end{equation*}
where \(s_3^--s_2^-=R_-\{2-(g-2)c_-/g\}/(g+2)>0\). On the other hand, \(V_i(1\pm c_i)^2=1+gz_i\pm2R_i\) gives
\begin{equation*}
d_{3,+}<d_{3,-}<d_{1,-}<d_{1,+},\qquad d_{2,-}<d_{2,+}.
\tag{17.10}\label{eq:17.10}
\end{equation*}

Thus whenever the first branch from either end enters the matching, the third branch on the left also enters. For \(\omega\ne0\) this follows from \eqref{eq:17.6} and \eqref{eq:17.10}, and for \(\omega=0\) directly from the strict inequalities. By \eqref{eq:17.9}, every admissible selection with \(N\ge2\) contains two independent projections. For \(N=1\) the single projection is nonzero.

There are only finitely many admissible subsets. At zero the \(3+N\) columns of each subset already attain rank \(3+\min(2,N)\). By continuity all subsets attain this rank in a common small neighborhood. Hence the intersection of the two decaying spaces has dimension \((N-2)_+\). Off the curves the codimension formula follows from \eqref{eq:17.4}.

\paragraphhead{The range on a curve}
On any curve enlarge the admissible spaces at both ends from decaying to bounded modes. This replaces strict by weak inequalities in the count. At least one contact branch enters because \(d_{2,-}<d_{2,+}\). If a contact branch is neutral, both contact branches enter. If an acoustic branch is neutral, we have it and at least one contact branch. By \eqref{eq:17.10} the first branch still implies the presence of the third branch on the left. The projection argument therefore shows that the enlarged spaces span the full space.

This proves density of the range. Indeed, for a smooth compactly supported source, take bounded homogeneous solutions outside the support, use variation of constants inward and match at the origin. Equation \eqref{eq:17.2} gives a bounded solution of the original equation with bounded first derivatives. Multiply by \(\chi(\xi/R)\) with \(\chi\) smooth, compactly supported and equal to one near zero. For large \(R\) the residual comes only from derivatives of the cutoff and has \(L^2\) norm \(O(R^{-1/2})\). Letting \(R\to\infty\) proves density. Section~\hyperref[sec:17.4.1]{17.4.1} gives nonclosedness.\qed

\Needspace{4.6\baselineskip}

\subsubsection{Different frequencies on the same shock}\label{sec:17.4.3}

For each fixed shock, every negative real number sufficiently close to zero has \(N=4\) and thus a two-dimensional eigenspace. The dimensions can differ in the adjacent curvilinear regions.

For example, take \(g=\nu=1,\ z_0=1/12,\ Z=7/12\). The bounds \(2/5<c_-=\sqrt{2/11}<3/7\) and \(5/3<c_+=\sqrt{14/5}<17/10\) give
\[
\begin{aligned}
 d_{3,+}<1/3<d_{3,-}<1/2<d_{2,-}<1
     <d_{2,+}<2<d_{1,-}<3<d_{1,+}<5.
 \end{aligned}
\]

On \(\lambda=-s\omega^2+i\omega\) with sufficiently small \(0<|\omega|\) we obtain
\[
\begin{array}{c|rrrrrr}
 s&1/3&1/2&1&2&3&5\\\hline
 N&1&2&3&2&3&4\\
 \dim\ker(\lambda-\mathcal L)&0&0&1&0&1&2\\
 \operatorname{codim}\operatorname{Ran}(\lambda-\mathcal L)&1&0&0&0&0&0
 \end{array}
\]

Here \(s\) simply labels the parabola. In the first column the solution is unique whenever it exists, but the admissible sources form a closed subspace of codimension one. The second and fourth columns lie in the resolvent set.

\Needspace{5.3\baselineskip}

\subsection{Sharp resolvent growth}\label{sec:17.5}

Mascia and Zumbrun~\cite{MaZ} obtained pointwise Green function bounds for systems with real viscosity under spectral, transversality and inviscid stability hypotheses. Here we estimate the resolvent in operator norm and separate the translation mode.

Fix a shock. Let \(P_0\) denote the orthogonal projection from \(\mathcal X\) onto \(\mathbb C\mathcal S'\) and put
\[
\Delta=\Re\lambda+(\Im\lambda)^2,\qquad
 \mathcal R(\lambda)=(\lambda-\mathcal L)^{-1}.
\]

We write \(\asymp\) when the ratio is bounded above and below by positive constants depending only on the fixed profile and the coefficients. For a bounded operator \(T\) set \(\|T\|_{\rm ess}=\inf_{K\ {\rm compact}}\|T-K\|_{\mathcal X\to\mathcal X}\).

\begin{statement}{17.3}{Theorem 17.3}
For \(\Re\lambda\ge0\) and sufficiently small \(0<|\lambda|\) we have
\begin{equation*}
\begin{aligned}
 \|\mathcal R(\lambda)\|_{\mathcal X\to\mathcal X}
 &\asymp\|\mathcal R(\lambda)\|_{\mathcal X\to\mathcal D}
 \asymp \frac1{|\lambda|\sqrt{\Delta}},\\
 \|\mathcal R(\lambda)\|_{\rm ess}
 &\asymp\|(I-P_0)\mathcal R(\lambda)\|_{\mathcal X\to\mathcal X}
 \asymp\|(I-P_0)\mathcal R(\lambda)\|_{\mathcal X\to\mathcal D}
 \asymp \frac1{\Delta}.
 \end{aligned}
\tag{17.11}\label{eq:17.11}
\end{equation*}

On the positive real axis the respective orders are \(\lambda^{-3/2},\lambda^{-1}\). On the punctured imaginary axis both are of order \(|\lambda|^{-2}\). No commutation of \(P_0\) with \(\mathcal L\) is assumed.

\end{statement}

\proofstart{Proof}
By \eqref{eq:17.6} and \(\partial_{\Re\lambda}\Re r_{j,i}(0)=-1/a_{j,i}\),
\[
|\Re r_{j,i}(\lambda)|\asymp\Delta,\qquad
 |r_{j,i}(\lambda)|\asymp|\lambda|.
\]

At both ends the real parts of the fast roots are uniformly separated from zero. Here \(N=2\) and the limiting decaying spaces are complementary. Hence the matching matrix for \eqref{eq:17.3} at the origin and its inverse are uniformly bounded. This also follows directly from Section~\hyperref[sec:1.3]{1.3}.

\paragraphhead{Upper bounds}
On each side use the conjugation of Section~\hyperref[sec:1]{1} on the tail, followed by the eigenvector basis of the constant matrix. Both transformations and their inverses are uniformly bounded. For particular solutions on the half-lines the kernels are bounded by \(Ce^{-c\Delta|\xi|}\) on the slow components and by \(Ce^{-c|\xi|}\) on the fast components, with \(c>0\). Use the \(L^2\) norm of the kernel for the supremum norm of the particular solution and the \(L^1\) norm of the kernel for its \(L^2\) norm. Propagate to zero by variation of constants on the finite intervals. The coefficients of the homogeneous corrections are at most \(C\Delta^{-1/2}\|F\|_2\). The \(L^2\) norm of each decaying slow mode is \(O(\Delta^{-1/2})\), and the fast modes have uniformly bounded norms. Hence
\begin{equation*}
\|Y\|_\infty\le C\Delta^{-1/2}\|F\|_2,\qquad
 \|Y\|_{H^1}\le C\Delta^{-1}\|F\|_2.
\tag{17.12}\label{eq:17.12}
\end{equation*}

The derivative bound follows from \eqref{eq:17.3}. In the conjugated coordinates on the two tails the \(L^2\) norm of the fast components alone is at most \(C\Delta^{-1/2}\|F\|_2\).

The last two components of the frozen slow eigenvectors vanish at zero. Analyticity gives \(O(|\lambda|)\) for small frequencies. The conjugating transformation differs from the identity by \(O(e^{-c|\xi|})\), so the supremum bound in \eqref{eq:17.12} controls the \(L^2\) contribution of the difference. The same supremum bound applies on the finite interval. Thus
\[
\|(Y_4,Y_5)\|_2
 \le C(\Delta^{-1/2}+|\lambda|\Delta^{-1})\|F\|_2
 \le 2C\Delta^{-1/2}\|F\|_2.
\]

The last inequality uses \(|\lambda|^2\le\Delta\). Dividing by the frequency in the definition of \eqref{eq:17.3} and recovering derivatives from \eqref{eq:17.2} gives the first upper bound.

By \eqref{eq:17.5} the restriction of \(\mathcal J\) to \(\mathcal D\cap(\mathcal S')^\perp\) has bounded inverse from \(\mathcal H\). Thus
\[
\|(I-P_0)\eta\|_{\mathcal D}\le C\|J\|_{H^1}
       \le C\Delta^{-1}\|F\|_2.
\]

Since \(P_0\mathcal R(\lambda)\) has rank at most one, the essential norm has the same upper bound.

\paragraphhead{Lower bound in the first line}
Choose an analytic solution column \(Y^r(\xi,\lambda)\) on the unique fast branch of \eqref{eq:A4} decaying at the right end. Use the integrated variables of Section~\hyperref[sec:1]{1} and denote its conserved primitive by \(H^r\), normalized by \(H^r(\xi,0)=\mathcal S(\xi)-\mathcal S_+\). Then \(h_\lambda=\partial_\xi H^r\) solves the original homogeneous equation and tends to \(\mathcal S'\) on every compact interval.

Expand this solution in the five left basis columns. The coefficients are determined by values at the origin and are uniformly bounded. Both left fast branches decay exponentially to the left. The three slow branches on the interval
\[
-2/\Delta\le\xi\le-1/\Delta
\]
have uniformly bounded exponential factors since \(|\Re r_{j,-}|\le C\Delta\). Differentiating a slow exponential contributes \(O(|\lambda|)\). The first two derivatives of the conjugation and of \(V\) are \(O(e^{c\xi})\) on the left, for the former by differentiation of the conjugation equation. Thus on this interval
\[
|h_\lambda|+|h_\lambda'|
       \le C\{|\lambda|+e^{-c/\Delta}\}\le C'|\lambda|.
\]

The last step uses \(\Delta\le2|\lambda|\).

Choose a fixed smooth cutoff \(\chi\) equal to zero on \((-\infty,-2]\) and one on \([-1,\infty)\). Set \(u_\lambda=\chi(\Delta\xi)h_\lambda\). Then \(u_\lambda\in\mathcal D\) and compact convergence gives \(\|u_\lambda\|_2\ge c_0>0\). Each term of \((\lambda-\mathcal L)u_\lambda\) contains a first or second derivative of the cutoff and is bounded by \(C\Delta|\lambda|\) on a support of length \(1/\Delta\). Hence
\[
\|(\lambda-\mathcal L)u_\lambda\|_2\le C|\lambda|\sqrt{\Delta}.
\]

This gives the first lower bound.

\paragraphhead{Lower bound in the second line}
Choose a point \(\mu\) of \eqref{eq:17.6} with the same imaginary part as \(\lambda\). Then \(0<|\lambda-\mu|\le C\Delta\). Let \(u_n\) be the unit sequence of Section~\hyperref[sec:17.4.1]{17.4.1} at \(\mu\). Thus
\[
F_n=(\lambda-\mathcal L)u_n=(\lambda-\mu)u_n+o_{L^2}(1).
\]

For every compact operator \(K\) we have \(KF_n\to0\), hence \(\|(\mathcal R(\lambda)-K)F_n\|_2\to1\), while \(\|F_n\|_2\to|\lambda-\mu|\). Taking the infimum gives the second line.\qed

The frequencies and curvature constants in Theorems~\hyperref[result:17.2]{17.2} and \hyperref[result:17.3]{17.3} use the coordinates of Section~\hyperref[sec:1]{1}. For a fixed shock the return to physical units multiplies the frequency by a fixed positive number and changes space and perturbation variables by bounded invertible transformations. The growth orders at zero are unchanged. The norms after orthogonal projection in the two coordinate systems remain comparable because both measure distance from the translation line.

\Needspace{5.3\baselineskip}

\subsection{Two spectral boundaries at large imaginary frequencies}\label{sec:17.6}

All three slow spatial roots enter the low-frequency analysis. At large imaginary frequencies in a strip of bounded real parts, only one spatial root has bounded real part. This simplifies the geometry of the spectrum.

\begin{statement}{17.4}{Theorem 17.4}
Fix \(M>Z\). There exists \(\omega_M>0\) such that for all real \(|\omega|>\omega_M\),
\begin{equation*}
\begin{aligned}
 \{\alpha\ge-M:\alpha+i\omega\in\sigma(\mathcal L)\}
   &=[\kappa_+^\infty(\omega),\kappa_-^\infty(\omega)],\\
 \kappa_i^\infty(\omega)
   &=-z_i+\frac{(g-\nu)V_i z_i^2}{\nu\omega^2}
        +O(|\omega|^{-4}),\qquad i\in\{-,+\}.
 \end{aligned}
\tag{17.13}\label{eq:17.13}
\end{equation*}

Here \(\kappa_i^\infty(\omega)+i\omega\) lies on the frozen spectral curve at end \(i\). In the open interval \(\lambda-\mathcal L\) is surjective with one-dimensional kernel. At each endpoint it is injective with dense nonclosed range.

\end{statement}

\Needspace{4.6\baselineskip}

\subsubsection{Separation of the four fast branches}\label{sec:17.6.1}

It suffices to consider \(|\Re\lambda|\le M\). Theorem~\hyperref[result:17.1]{17.1} excludes spectrum to the right. For the homogeneous equation use \(a,u,T,J\) of \eqref{eq:17.2} and write
\[
\begin{gathered}
 X=(u,T)^\top,\quad W=J_2+u,\quad
 Z_f=(W,g(J_3-VJ_2)+T)^\top,\\
 D=\operatorname{diag}(1,\nu)/V,\quad b_f=(z,-E_1/\nu)^\top,
 \quad C X=(-T/V,-gzu)^\top.
 \end{gathered}
\]

From \eqref{eq:17.2} and \(J'=\lambda\eta\) we obtain
\begin{equation*}
\begin{aligned}
  Z_f&=D(X'+b_f a)+CX,\\
  a'&=-\lambda a+u',\qquad
  Z_f'=\lambda X+X'+(0,-gV'(W-u))^\top.
 \end{aligned}
\tag{17.14}\label{eq:17.14}
\end{equation*}

Let \(\Lambda^2=\lambda,\ \Re\Lambda>0\) and set
\[
A=a-VW/\lambda,\qquad X_\pm=(X\pm D^{-1/2}Z_f/\Lambda)/2.
\]

For fixed nonzero frequency the transformation and its inverse are bounded on the line. The first variable satisfies
\[
A'=-\lambda A+T-za-Vu-(V'W+Vu')/\lambda.
\]

This eliminates the unscaled term \(W\). By \eqref{eq:17.14} the principal part on \((X,Z_f/\Lambda)\) is \(\Lambda\left(\begin{smallmatrix}0&D^{-1}\\ I&0\end{smallmatrix}\right)\). Since \(D,D^{-1},D'\) are bounded, \(a=A+VW/\lambda\) and \(W/\Lambda\) is a bounded linear combination of \(X_\pm\), the coefficient matrix in the new coordinates is
\begin{equation*}
\operatorname{diag}(-\lambda,\ \Lambda D^{-1/2},\
                  -\Lambda D^{-1/2})+\mathcal E(\xi,\lambda),
 \quad \sup_{\xi,\lambda}\|\mathcal E(\xi,\lambda)\|\le C_M.
\tag{17.15}\label{eq:17.15}
\end{equation*}

The supremum here is over the indicated strip at sufficiently large imaginary part in modulus. In particular \(\Re\Lambda\ge c\sqrt{|\lambda|}\).

At each end multiply \(\mathcal E\) by a parameter running from zero to one. Take the component of largest modulus in an eigenvector. Its equation places the eigenvalue within a fixed distance of one of the leading diagonal entries. The disks form three disjoint groups, so the root count in each group is constant by continuity. Two roots have real parts greater than \(c_1\sqrt{|\lambda|}\) and two have real parts less than \(-c_1\sqrt{|\lambda|}\). The remaining simple root is \(r=-\lambda+O(1)\). Fast roots of the same sign need not be distinct.

\Needspace{4.6\baselineskip}

\subsubsection{The crossing curve of the remaining root}\label{sec:17.6.2}

In the frozen system \eqref{eq:A3} put \(\ell=\lambda+r,\ t=1/r^2\). Dividing the characteristic determinant by \(r^4\) gives
\begin{equation*}
\ell(V_i\ell t-1)(V_i\ell t-\nu)
       -gV_i z_i\ell t-z_i(V_i\ell t-\nu)=0.
\tag{17.16}\label{eq:17.16}
\end{equation*}

At \(t=0\) the left-hand side is \(\nu(\ell+z_i)\). By the implicit function theorem the unique bounded branch is
\[
\ell_i(t)=-z_i+(\nu-g)V_i z_i^2 t/\nu+O(t^2).
\]

For \(r=ik\) the value \(\ell_i(-1/k^2)\) is real. Thus \(\Im\lambda=-k\), giving the two curves in \eqref{eq:17.13}. Conversely the root \(r=-\lambda+O(1)\) satisfies \(\lambda=-r+\ell_i(1/r^2)\), hence \(dr/d\lambda=-1+O(|\lambda|^{-3})\). The other roots stay away from the imaginary axis. Consequently the indicated root at the left end decays to the left exactly for \(\alpha<\kappa_-^\infty\) and the root at the right end decays to the right exactly for \(\alpha>\kappa_+^\infty\). For sufficiently large \(|\omega|\) we have \(\kappa_+^\infty<\kappa_-^\infty\).

\Needspace{4.6\baselineskip}

\subsubsection{At most one independent bounded solution on the line}\label{sec:17.6.3}

Write \(u_\pm=|X_\pm|^2,\ u_0=|A|^2,\ H_f=u_++u_-+u_0\). By \eqref{eq:17.15} there are constants \(c>0,\ C>0\) such that
\[
u_+'\ge c|\Lambda|u_+-C H_f,\qquad
  u_-'\le-c|\Lambda|u_-+C H_f,\qquad |u_0'|\le C H_f.
\]

If a nontrivial solution satisfies \(u_+\ge u_-+u_0\) at any point, then \((u_+-u_--u_0)'>0\) on the boundary of this region and \(u_+'\ge(c|\Lambda|-2C)u_+\) inside it. Thus the solution is unbounded to the right. The reverse argument applies on the left. Every nontrivial bounded solution on the line therefore satisfies
\[
u_+<u_-+u_0,\qquad u_-<u_++u_0.
\]

In particular \(A\) never vanishes. Evaluation of \(A\) at any fixed point gives an injection of the solution space into \(\mathbb C\), so its dimension is at most one.

We also have \((u_-+u_0)'\le4C(u_-+u_0)\). If a bounded solution contained only fast decaying branches at the left end, the conjugation of Section~\hyperref[sec:1]{1} would give \(H_f(\xi)=O(\exp(c_1|\Lambda|\xi))\) as \(\xi\to-\infty\). Decreasing the exponent absorbs any polynomial due to a repeated root. For \(c_1|\Lambda|>4C\) integration from the left would give \(u_-+u_0=0\), a contradiction. The same argument applies on the right. A nontrivial solution decaying at both ends must therefore contain the root of Section~\hyperref[sec:17.6.2]{17.6.2} at each end, with strict decay in both cases.

In the open interval \((\kappa_+^\infty,\kappa_-^\infty)\) both decaying spaces are three dimensional, so their intersection has dimension at least one. The upper bound proves equality and \eqref{eq:17.4} proves surjectivity. Outside the closed interval the dimensions sum to five and the intersection is trivial. Thus \eqref{eq:17.4} gives a bounded inverse. At either endpoint the neutral root is excluded from the half-line \(L^2\) space, so the kernel is trivial. The localized plane waves of Section~\hyperref[sec:17.4.1]{17.4.1} give nonclosed range. Allowing bounded modes yields two three-dimensional spaces whose intersection still has dimension at most one. They therefore span the full space. The cutoff argument at the end of Section~\hyperref[sec:17.4.2]{17.4.2} proves density of the range.\qed

\Needspace{5.3\baselineskip}

\subsection{Scalar transport at high frequency and global resolvent bounds}\label{sec:17.7}

On \(\mathcal X\) define
\[
\mathcal P(\lambda)F=(P_a(\lambda)F_1,0,0)^\top,\qquad
 P_a(\lambda)=(\lambda+\partial_\xi+z)^{-1}.
\]

This is the resolvent of a scalar transport equation acting on the specific volume component.

\begin{statement}{17.5}{Theorem 17.5}
Suppose \(\alpha=\Re\lambda\ge0\). For sufficiently large \(|\lambda|\) we have
\begin{equation*}
\frac{1}{|\lambda|}\le
 \|\mathcal R(\lambda)-\mathcal P(\lambda)\|_{\rm ess}
 \le\|\mathcal R(\lambda)-\mathcal P(\lambda)\|_{\mathcal X\to\mathcal X}
 \le\frac C{|\lambda|}.
\tag{17.17}\label{eq:17.17}
\end{equation*}

Thus for bounded nonnegative real parts as \(|\Im\lambda|\to\infty\), both the norm and the essential norm of \(\mathcal R\) equal \((\alpha+z_0)^{-1}+O(|\lambda|^{-1})\).

\end{statement}

\proofstart{Proof}
Suppress the frequency in the scalar inverse. Its integral formula is
\[
P_a f(\xi)=\int_{-\infty}^{\xi}
  \exp\left(-\lambda(\xi-y)-\int_y^\xi z(s)\,ds\right) f(y)\,dy.
\]

The bound \(z\ge z_0\) gives the norm bound \(1/(\alpha+z_0)\). At the left end localize plane waves as in Section~\hyperref[sec:17.4.1]{17.4.1} with \(k=-\Im\lambda\). On this sequence the action of \(\lambda+\partial_\xi+z\) differs from multiplication by \(\alpha+z_0\) by \(o_{L^2}(1)\). The bound is therefore attained in the limit for both the norm and the essential norm of \(\mathcal P\).

\paragraphhead{A priori bound}
For \(\eta=\mathcal R(\lambda)F\) the notation of \eqref{eq:17.14} gives
\begin{equation*}
\begin{aligned}
  (\lambda+\partial_\xi)a&=u'+F_1,\\
  (\lambda+\partial_\xi)X&=Z_f'+
               (F_2,g(F_3-VF_2)+gV'(W-u))^\top.
 \end{aligned}
\tag{17.18}\label{eq:17.18}
\end{equation*}

Pair the two equations with \(a\) and \(X\), respectively, and take real parts. Write \(N=\|(a,X)\|_2\). After integration by parts the principal term is \(\langle DX',X'\rangle\) on the left. The pairing with \(u'\) and the two remaining flux terms together cost at most \(CN\|X'\|_2\). From \eqref{eq:17.14} we have \(\|W\|_2\le C(\|X'\|_2+N)\). In particular, for every \(\delta>0\),
\[
 \big|\langle gV'(W-u),T\rangle\big|
   \le C(\|X'\|_2+N)\|X\|_2
   \le\delta\|X'\|_2^2+C_\delta N^2 .
\]
Use Young's inequality also on \(CN\|X'\|_2\). Choosing \(\delta\) sufficiently small compared with the positive lower bound for \(D\) gives
\begin{equation*}
\alpha\|(a,X)\|_2^2+c\|X'\|_2^2
 \le C\|(a,X)\|_2^2+C\|F\|_2\|(a,X)\|_2.
\tag{17.19}\label{eq:17.19}
\end{equation*}

Writing \(N_f=\|\eta\|_2+\|F\|_2\), we obtain \(\|Z_f\|_2+\|X'\|_2\le CN_f\).

\paragraphhead{Elimination of the specific volume derivative}
Take \(\widetilde X=X-b_f a/\lambda\). The mass equation gives
\[
X'+b_f a=\widetilde X'+\lambda^{-1}\{b_f'a+b_f(u'+F_1)\}.
\]

Thus
\[
\lambda\widetilde X=(D\widetilde X')'+R'+G,\qquad
 \|R\|_2\le C N_f/|\lambda|,\quad \|G\|_2\le CN_f.
\]

Here \(R=D\{b_f'a+b_f(u'+F_1)\}/\lambda\). The remaining terms are \((CX)'\), \(-X'\), \(-b_f a\) and the last vector in the second row of \eqref{eq:17.18}. All are controlled by \eqref{eq:17.19}. Pairing with \(\widetilde X\) and using \(\alpha\ge0\) gives
\[
\begin{aligned}
 c\{|\lambda|\|\widetilde X\|_2^2+\|\widetilde X'\|_2^2\}
 &\le\left|\lambda\|\widetilde X\|_2^2+
      \langle D\widetilde X',\widetilde X'\rangle\right|\\
 &\le CN_f(\|\widetilde X\|_2+|\lambda|^{-1}\|\widetilde X'\|_2).
 \end{aligned}
\]

Absorbing the products gives \(\|X\|_2\le CN_f/|\lambda|\). Also \(W'=\lambda u+u'-F_2\), whence \(\|W'\|_2\le CN_f\).

Since \(u'=VW+T-za\),
\[
a=P_a(F_1+VW+T),\qquad
 P_a(VW)=\lambda^{-1}\{VW-P_a((VW)'+zVW)\}.
\]

Therefore \(\|\eta-\mathcal P(\lambda)F\|_2\le CN_f/|\lambda|\). First use \(\|\mathcal P\|\le 1/z_0\) and absorb the error to get \(N_f\le C'\|F\|_2\). Substitution gives the upper bound in \eqref{eq:17.17}. For the lower bound use the localized unit sequence \(u_n\) at the left end with \(k=0\) and direction \((0,1,0)\) in conserved coordinates. We have \(\mathcal Lu_n\to0\), so at each fixed nonzero resolvent point \(\mathcal R(\lambda)u_n-u_n/\lambda\to0\). Moreover \(\mathcal P(\lambda)u_n=0\) and every compact operator sends this sequence to zero in norm. This proves the lower bound.\qed

\paragraphhead{Combining the frequency ranges}
For \(\Re\lambda\ge0,\ \lambda\ne0\) put \(\Delta=\Re\lambda+(\Im\lambda)^2\). Then
\begin{equation*}
\begin{aligned}
 \|\mathcal R(\lambda)\|_{\mathcal X\to\mathcal X}
 &\asymp \frac1{1+\alpha}+\frac1{|\lambda|\sqrt\Delta},\\
 \|\mathcal R(\lambda)\|_{\rm ess}
 &\asymp\|(I-P_0)\mathcal R(\lambda)\|_{\mathcal X\to\mathcal X}
 \asymp \frac1{1+\alpha}+\frac1{\Delta}.
 \end{aligned}
\tag{17.20}\label{eq:17.20}
\end{equation*}

At high frequency the first upper bound follows from \eqref{eq:17.17} and \(|\lambda|\ge\alpha\). For a common lower bound when \(|\Im\lambda|\ge1\), freeze at the left end and take \(k=-\Im\lambda,\ (a,u,T)=(1,-z_0/(ik),0)\). Then \(W=0\), and the residual of \eqref{eq:17.18} in \((a,u,T)\) coordinates is \((\alpha+z_0,\alpha u,-gz_0^2)\), of size at most \(C(1+\alpha)\). Localization and passage to the limit give the essential norm lower bound \(c/(1+\alpha)\). For \(|\Im\lambda|\le1\) take \(k=0\) to get the lower bound \(1/|\lambda|\). The remaining bounds follow from Theorem~\hyperref[result:17.3]{17.3} and continuity of the resolvent on compact subsets away from zero in the closed right half-plane.

\paragraphhead{Physical units}
Write \(p_{\rm up},p_{\rm down}\) for the upstream and downstream pressures. In the first family they are \(p_-,p_+\), respectively, and in the third the order is reversed. The frequency multiplier in Section~\hyperref[sec:1]{1} is \(a_*\sigma^2/\mu\). Multiplication by \(z_0,Z\) gives \(p_{\rm up}/\mu,\ p_{\rm down}/\mu\), respectively. Thus the real parts of the left and right boundaries of \eqref{eq:17.13} tend to \(-p_{\rm down}/\mu,\ -p_{\rm up}/\mu\), respectively. The constant matrix for the velocity shift preserves the splitting of the specific volume from the other components. In its action on \(\mathcal P\) the matrix and its inverse cancel. Multiplying by a constant makes the spatial dilation unitary. Hence for bounded nonnegative real part as \(|\Im\lambda_{\rm ph}|\to\infty\),
\[
\|(\lambda_{\rm ph}-L_S)^{-1}\|_{\mathcal X\to\mathcal X}
   =\frac{1}{\Re\lambda_{\rm ph}+p_{\rm up}/\mu}
       +O(|\lambda_{\rm ph}|^{-1}).
\]

The same asymptotic formula holds for the essential norm. All bounds here concern a fixed shock. No uniformity is asserted under degeneration of the coefficients or the endstates.
\manuscriptsection{Existence of a thermal weight}{Existence of a thermal weight}\label{sec:18}

Fix a shock, a cutoff and all weights except the thermal weight \(F_s\). Suppose the acoustic block and the last thermal diagonal condition already hold. Can we choose \(F_s\) so that the flux derivative is positive on the left interval and the flux at the cutoff is negative on right-decaying solutions?

For the specific sufficient conditions of Sections~\hyperref[sec:4]{4} and \hyperref[sec:5]{5} this question has an exact answer. The lowest Rayleigh quotient of a scalar quadratic form gives the optimal margin attainable by the thermal weight. For several simultaneous comparisons the choice of coefficients must be allowed to vary from point to point. This argument is independent of the finite checks used in the \hyperref[result:main]{main theorem}.

\Needspace{5.3\baselineskip}

\subsection{A scalar formulation}\label{sec:18.1}

In this section a prime denotes differentiation in \(z\). In the notation of \eqref{eq:4.12} suppose \(M>0,\ D_y>0\) and write
\begin{equation*}
\begin{aligned}
 H_0&=u\{K_*A_H l-Q(P_*,Y_*)/2\},\\
 a&=2/(W^2 D_y),\qquad r=W(C_s'+H_0),\qquad q=C_s'-L_x,\qquad
 f=F_s-C_s.
 \end{aligned}
\tag{18.1}\label{eq:18.1}
\end{equation*}

Here \(f\) denotes the difference of two weights and is distinct from the unscaled coefficient in \eqref{eq:4.1}. For the right interval of Section~\hyperref[sec:9]{9} denote the quantity in \eqref{eq:9.8} by \(D_y^{(9)}\). In \eqref{eq:18.1} use \(D_y=2\eta D_y^{(9)}\) and \(H_0=u\eta\{A_H L_y-Q(P_*,Y_*)/2\}\). On the corresponding left interval set \(L_y=0\). On both intervals take for \(L_x\) the term in the last line of \eqref{eq:9.8} independent of \(D_{xy}\).

At the cutoff \(z_c\) suppose \(\mathcal C<m_c=m(z_c)\) and \(C_s(z_c)=Zm_c/2\). All the requirements of \eqref{eq:4.12} and \eqref{eq:5.10} on \(F_s\), including the left normalization, now read
\begin{equation*}
f(z_0)=0,\qquad
  f'+q-a(f+r)^2>0,\qquad
  f(z_c)<\Gamma,\qquad
  \Gamma=\frac{Z(m_c-\mathcal C)}{2\theta}.
\tag{18.2}\label{eq:18.2}
\end{equation*}

For weights on the full profile replace the endpoint conditions by \(f(z_0)=f(Z)=0\) and omit the cutoff term. At a degenerate end restrict attention to weights for which \(f\) vanishes at least linearly in the distance to the endpoint.

For several simultaneous comparisons first choose a common reference function \(C_{\rm ref}\) and set \(f=F_s-C_{\rm ref}\). In comparison \(i\) take
\[
\begin{aligned}
 a_i&=2/(W_i^2 D_{y,i}),\qquad q_i=C_{\rm ref}'-L_{x,i},\\
 r_i&=C_{\rm ref}-C_{s,i}+W_i(C_{s,i}'+H_{0,i}).
 \end{aligned}
\]

At a zero-slope vertex of Lemma~\hyperref[result:4.2]{4.2} where the last row and column vanish, the remaining condition is \(F_s'>L_{x,i}\). This case is included by taking \(a_i=r_i=0\).

Use one interval and one reference for the boundary data as well. At a degenerate end the required values of \(F_s\) must agree there with \(C_{\rm ref}\). If the cutoff conditions are \(F_s(B)<b_i\), use \(\Gamma=\min_i b_i-C_{\rm ref}(B)\). The criterion below assumes \(\Gamma\ge0\) and, for every comparison, the bounds in \eqref{eq:18.3}.

\Needspace{5.3\baselineskip}

\subsection{The optimal margin}\label{sec:18.2}

Let \(I=(A,B)\) be a finite interval, always degenerate at the left. Put \(s=z-A\) in the cutoff case and \(s=\min(z-A,B-z)\) when both ends are degenerate. Consider finitely many real triples \((a_i,r_i,q_i)\) continuous on each of finitely many open pieces, with the following bounds for some \(C>0\) independent of \(z,i\),
\begin{equation*}
0\le a_i\le C/s,\qquad |r_i|\le Cs,\qquad |q_i|\le C.
\tag{18.3}\label{eq:18.3}
\end{equation*}

Let \(\mathcal F\) consist of continuous real functions on \([A,B]\), of class \(C^1\) on the open pieces of a finite partition, with \(f=O(s)\) at the degenerate ends. At a cutoff \(B\) also require \(f(B)\le\Gamma\), where \(0\le\Gamma<\infty\). Derivatives need not extend to the endpoints of the pieces.

Let a measurable function \(\iota\) select one index at each position and write \(a,r,q\) for the selected coefficients. Define
\begin{equation*}
\begin{aligned}
 \mathcal Q_\iota[v]
 &=\int_I \left\{\frac{|v'|^2}{a}+2r\,v'v+qv^2\right\}\,dz
    +\Gamma v(B)^2,\\
 \lambda_1(\iota)&=\inf_{v\ne0}\mathcal Q_\iota[v]\bigg/\int_I v^2\,dz.
 \end{aligned}
\tag{18.4}\label{eq:18.4}
\end{equation*}

Omit the boundary term when both ends are degenerate. Here \(v\) is real and locally absolutely continuous, with \(v\in L^2,\ \int |v'|^2/a<\infty\). Where \(a=0\) take the quotient to be zero for \(v'=0\) and positive infinity otherwise. At a nondegenerate cutoff finite energy gives the usual one-sided trace. The bound \(2rv'v\ge-|v'|^2/(2a)-2ar^2v^2\) and the constant test function give finite lower and upper bounds for the infima, uniformly over all selections.

\begin{statement}{18.1}{Theorem 18.1}
Under \eqref{eq:18.3} we have
\begin{equation*}
\boxed{\quad
 \max_{f\in\mathcal F}\ 
   \operatorname*{ess\,inf}_{z\in I}
       \min_i\{f'+q_i-a_i(f+r_i)^2\}
  =\min_{\iota}\lambda_1(\iota)=\lambda_* .
 \quad}
\tag{18.5}\label{eq:18.5}
\end{equation*}

A measurable selection attains the minimum on the right and has a positive minimizer. Requiring the strict cutoff inequality \(f(B)<\Gamma\) replaces the maximum on the left by a supremum with the same value. In particular simultaneous strict feasibility in \eqref{eq:18.2} is equivalent to \(\lambda_*>0\). The same result holds when both endpoints are degenerate.

\end{statement}

\Needspace{4.6\baselineskip}

\subsubsection{An upper bound by completion of squares}\label{sec:18.2.1}

For a fixed selection,
\begin{equation*}
\frac{|v'|^2}{a}+2rv'v+qv^2
 =\frac{|v'+a(f+r)v|^2}{a}
      +\{q+f'-a(f+r)^2\}v^2-(fv^2)'.
\tag{18.6}\label{eq:18.6}
\end{equation*}

Integrating from an interior point and using Cauchy--Schwarz and \eqref{eq:18.3} gives
\[
|v(z)|\le |v(z_*)|+
   \left(\int_I |v'|^2/a\right)^{1/2}
   \left|\int_{z_*}^z a\right|^{1/2}
   =O(1+\sqrt{|\log s|}).
\]

Thus \(fv^2\) tends to zero at a degenerate end. The contribution at the cutoff is \((\Gamma-f(B))v(B)^2\ge0\). To prove the upper bound in \eqref{eq:18.5}, take any finite lower bound on the margin in that formula. If none exists there is nothing to prove. In \eqref{eq:18.6} first replace the expression in braces by this lower bound, then integrate on compact subintervals of each open piece. Pass to the one-sided limits and sum. This argument needs no integrability assumption on \(f'\) at a partition point. Allowing finitely many upward jumps of \(f\) adds each jump times the corresponding value of \(v^2\), giving the same upper bound.

\Needspace{4.6\baselineskip}

\subsubsection{A scalar equation from a degenerate endpoint}\label{sec:18.2.2}

Temporarily write \(\lambda_*\) for the infimum on the right. For real \(\eta\le\lambda_*\) solve from a degenerate endpoint
\begin{equation*}
f'=\eta+\max_i\{a_i(f+r_i)^2-q_i\},\qquad f=O(s).
\tag{18.7}\label{eq:18.7}
\end{equation*}

At the left end integrate the right-hand side from \(A\) to \(z\) and at the right end integrate backward. Use the norm \(\sup|f|/s\). On the ball of radius \(K>|\eta|+C+1\) the quadratic term is bounded by \(C(K+C)^2s\) and has Lipschitz constant in \(f\) at most \(2C(K+C)\). A finite maximum preserves the bound. On a sufficiently short endpoint interval of length \(\delta\) the integral map thus preserves the ball and contracts by a factor at most \(C(K+C)\delta\). The solution exists and is unique in the class \(O(s)\). The same ball and contraction factor work in a small neighborhood of \(\eta\). In the interior use continuous dependence for ordinary differential equations.

Where the solution exists, select the smallest index attaining the maximum. This defines a measurable \(\iota\). Starting with \(v=1\), set \(v'=-a(f+r)v,\ P=-fv\). Then
\begin{equation*}
v'=a(P-rv),\qquad P'=rv'+(q-\eta)v,\qquad
  (vP)'=|v'|^2/a+2rv'v+(q-\eta)v^2.
\tag{18.8}\label{eq:18.8}
\end{equation*}

Since \(a(f+r)\) is bounded we have \(v\to1,\ P\to0\) at the initial end, with finite energy nearby. Once a selection is fixed the first two equations form a linear system with bounded coefficients on compact interior intervals.

If \(f\) fails to reach an interior point or a finite cutoff, then \(v=0\) at the first obstruction. Indeed, the linear solution has a finite limit. If \(v\ne0\) then \(-P/v\) remains bounded. Extend \(v\) by zero from this first zero through the rest of the interval, with an arbitrary selection beyond the zero. By \eqref{eq:18.8} its quotient is \(\eta\), impossible if \(\eta<\lambda_*\). If \(\eta=\lambda_*\) the extension is a minimizer for this selection. Varying by the constant function one gives
\[
\int_I\{rv'+(q-\eta)v\}\,dz+\Gamma v(B)=0.
\]

As usual omit the last term for two degenerate ends. By \eqref{eq:18.8} this forces \(P\) to vanish at the same point, contrary to uniqueness for the linear system. Thus the left solution can reach any interior point and the nondegenerate cutoff. The right solution can reach any interior point.

\Needspace{4.6\baselineskip}

\subsubsection{Attaining the same margin}\label{sec:18.2.3}

In the cutoff case \eqref{eq:18.8} gives
\[
(\Gamma-f(B))v(B)^2
       =\mathcal Q_\iota[v]-\eta\int_I v^2
       \ge(\lambda_*-\eta)\int_I v^2.
\]

Thus the cutoff condition is strict for \(\eta<\lambda_*\). For \(\eta=\lambda_*\) we must have \(f(B)=\Gamma\). Otherwise continuity in the parameter would preserve the cutoff condition under a small increase in \(\eta\), contradicting the upper bound from \eqref{eq:18.6}. The positive function so obtained minimizes the quotient on the right. Under a strict cutoff condition let \(\eta\uparrow\lambda_*\) to obtain the same supremum. The nonzero boundary term in \eqref{eq:18.6} for this positive function prevents attainment of that supremum.

For two degenerate ends take \(\eta=\lambda_*\) and solve from both ends to any interior point \(z_m\). Normalize the two positive functions by \(v(z_m)=1\) and join them there to form a continuous function. Use the maximizing selection on each side. By \eqref{eq:18.8},
\[
f_R(z_m)-f_L(z_m)=\mathcal Q_\iota[v]-\lambda_*\int_I v^2\ge0.
\]

If this difference were strictly positive, the two solutions could still be joined with an upward jump at the same point after a small increase in \(\eta\). This contradicts the upper bound from \eqref{eq:18.6}. The weights therefore match continuously. The selection and positive function attain their respective minima.

In both cases we have constructed the extrema in \eqref{eq:18.5}. If a weight gives strict inequalities pointwise on every open piece, use it in \eqref{eq:18.6} with the minimizing selection and positive function just constructed. The integrated margin is strictly positive, hence \(\lambda_*>0\). Conversely use the cutoff solution with \(0<\eta<\lambda_*\) or the optimal solution for two degenerate ends.\qed

\Needspace{5.3\baselineskip}

\subsection{A single criterion and a counterexample}\label{sec:18.3}

\paragraphhead{One coefficient triple}
For \(a>0\) write \(p=1/a\). The positive minimizer of the lowest quotient satisfies
\begin{equation*}
P=pv'+rv,\qquad P'=rv'+(q-\lambda_*)v,\qquad
      f=-P/v.
\tag{18.9}\label{eq:18.9}
\end{equation*}

We have \(P=0\) at a degenerate end and \(P=-\Gamma v\) at a cutoff. This is the flux formulation of a one-dimensional Sturm--Liouville problem. Even for discontinuous \(p,r\) only \(v,P\) need be continuous. If \(r\) is differentiable, eliminating \(P\) gives
\[
-(pv')'+(q-r')v=\lambda_*v.
\]

By \eqref{eq:18.6} every continuous weight attaining the optimal margin must annihilate the first term on this positive function. The weight is therefore unique. Formula \eqref{eq:18.9} also recovers it from the minimizer.

\paragraphhead{An obstruction}
If a measurable selection and a nonzero test function satisfy \(\mathcal Q_\iota[v]\le0\), no weight satisfies the simultaneous strict inequalities. Taking \(v=1\) is particularly simple. For one cutoff problem the resulting necessary condition is
\[
\int_{z_0}^{z_c} L_x\,dz<C_s(z_c)-C_s(z_0)+\Gamma.
\]

This also follows by integrating \(F_s'>L_x\) directly. Nonconstant test functions can detect the effect of the cross coefficient \(r\). With coefficients drawn from enlarged intervals the obstruction applies only to weights required to work over the entire enlargement.

\paragraphhead{Individual and simultaneous feasibility}
On \(0<x<1\) impose the two-endpoint conditions and take
\[
a_1=a_2=\frac1{x(1-x)},\qquad r_1=r_2=0,\qquad
 q_1(x)=
 \begin{cases}-1/8,&x<1/2,\\1,&x>1/2,\end{cases}
 \qquad q_2(x)=q_1(1-x).
\]

Individually take \(f_1=\min(x,1-x)/2,\ f_2=-f_1\). Since \(a_if_i^2\le1/4\), each margin is at least \(1/8\). For a common weight, choosing the smaller \(q_i\) at each point gives the constant \(-1/8\). The constant test function \(v=1\) bounds the common margin above by \(-1/8\), attained by \(f=0\). Thus separate strict feasibility can coexist with failure of simultaneous strict feasibility.

\Needspace{5.3\baselineskip}

\subsection{Endpoints of the shock problem}\label{sec:18.4}

We check only the actual coefficients of a fixed shock. In the interior we still require \(M>0,\ D_y>0\), with positive definite one-sided limits at each junction. For a finite family of enclosures, condition \eqref{eq:18.3} must be checked for each member before applying the theorem.

\paragraphhead{Left endpoint}
For the particular weights used in Sections~\hyperref[sec:7]{7}--\hyperref[sec:11]{11}, take the actual loss in eliminating the primitive. We have
\[
\mu(z_0)=d\in[3/8,3/4],\quad
 \mu'(z_0+)\ge0,\quad \alpha\ge0,\quad
 \beta-\alpha=\beta_*\in[0.84,1].
\]

Indeed, in \(\mu=d+(1-d-f_b)S\) the correction at the left end is at most \(0.10\) in Section~\hyperref[sec:7]{7}, zero in Sections~\hyperref[sec:8]{8} and \hyperref[sec:9]{9}, and at most \(0.1675\) for the rows of Section~\hyperref[sec:11]{11}. These choices have \(d\le3/5\). In Section~\hyperref[sec:10]{10} use \(f_0\le0.095(5/2)<1-d\). Thus \(S(z_0)=0\) and \(S_z(z_0+)>0\) give the derivative sign. The general prescription of Section~\hyperref[sec:6]{6} by itself would require a separate check of this sign.

There is no loss from elimination of the primitive at this end. Since \(U=J_0/(1+\rho)\),
\[
U/(z-z_0)\longrightarrow r_-=\delta_- -H_->0,
       \qquad W/(z-z_0)\longrightarrow r_-/e_-.
\]

Write \(X=V_0\mu'(z_0+)\) and \(y=m'(z_0+)\). From \(p'=(p+H)/V\) we have
\[
y=d+(1-d)r_-/V_0+(z_0/V_0)X,\qquad d\le y\le1+X.
\]

Remove the positive semidefinite term \(\alpha{\bf1}{\bf1}^\top\) from the limit of \(M\). The remaining leading entry is \(y/2>0\) and four times the determinant is
\[
y(4\beta_*+X-d-y)-\beta_*^2.
\]

This is concave in \(y\). At \(d,1+X\) it is bounded below by \(d(4\beta_*-2d)-\beta_*^2\) and \(4\beta_*-1-d-\beta_*^2\), respectively. These two expressions are separately concave in each variable. Checking the four corners in \((d,\beta_*)\) gives a common lower bound of \(7/32\).

Since \(C_D(z_0)=0\) we have \(C_D=O(z-z_0)\). The explicit weights, the bounded solution of \eqref{eq:4.3} and \eqref{eq:4.10} show that \(X_g,P_*,Y_*\) are bounded. In particular,
\[
C_s(z_0)=d(1-t)z_0V_0/2>0,\qquad
     D_y=4C_s/W+O(1),\qquad
     1/a\sim 2C_s(z_0)r_-(z-z_0)/e_-.
\]

Thus \eqref{eq:18.3} holds at the left end.

\paragraphhead{Right endpoint}
For Sections~\hyperref[sec:9]{9} and \hyperref[sec:10]{10} take \(h=Z-z,\ v=\mu'(Z-)=(1-d)n/(BL)\). In Section~\hyperref[sec:9]{9} set \(k_*=\omega\). In Section~\hyperref[sec:10]{10} let \(k_*\) be the endpoint limit of \(w_0K_s\). Since \(\mu(Z)=1\) and \(m'(Z-)=1+Zv\), twice the limiting acoustic block is
\[
\begin{pmatrix}
 1+Zv-k_*&\beta-1-Zv-k_*\\
 *&2\beta+bv-1-k_*
 \end{pmatrix}.
\]

Its leading entry is positive and its determinant is
\[
4\beta-2-2k_*-\beta^2+
 v\{Z(4\beta-3-3k_*-Dv)+b(1-k_*)\}.
\]

The constant term is at least \(0.1544\). In Section~\hyperref[sec:10]{10} we have \(Dv\le1-d\le0.30,\ b\ge7/16,\ \beta\ge0.98,\ k_*\le1/4\). The expression in braces is at least \(-0.13(9/16)+0.75(7/16)>0\).

In Section~\hyperref[sec:9]{9} we have \(k_*\le0.025+b/2\). Using \(n(D+n+\epsilon b)=\epsilon b gZ,\ \epsilon\le1/2\) gives
\[
Dv\le\frac{(1-d)2bZ}{(1-B)(2-3b)}.
\]

Hence the expression in braces is at least
\[
C-(C+0.525)b+b^2-
       \frac{(1-d)2b(1-b)^2}{(1-B)(2-3b)},\qquad C=4\beta-3.075.
\]

In the three ranges of Proposition~\hyperref[result:9.1]{9.1} the values of \(C\) are \(0.285,0.445,0.525\), respectively. The first three terms together decrease on each range. The positive fraction being subtracted increases in \(b,B\), since the derivative of \(2b(1-b)^2/(2-3b)\) has numerator \(2(1-b)(2-6b+6b^2)>0\). Substituting the upper limits for \(b,B\) in each range gives positive lower bounds, the first being \(0.145-1/7\). Proposition~\hyperref[result:9.2]{9.2} has smaller \(b,B\) and larger \(\beta\), so the first bound still applies.

Thus \(M^{-1}\) is bounded at the right end. Also \(W\sim\rho_*h/e_+,\ C_s(Z)=Z^2/2>0,\ C_D(Z)=0\). In Section~\hyperref[sec:10]{10} both columns are bounded by \eqref{eq:4.10}. On the right interval of Section~\hyperref[sec:9]{9} use also \(hD_\ell=\beta Hp/T\) and \(T\to\rho_*>0\). Hence \(1/a\sim2C_s(Z)\rho_*h/e_+\), giving \eqref{eq:18.3} at the right end as well.

\Needspace{5.3\baselineskip}

\subsection{Diagnosing failure of a trial weight}\label{sec:18.5}

When a proposed weight fails a strict test, Theorem~\hyperref[result:18.1]{18.1} permits a single zero-margin comparison. Set \(\eta=0\) in \eqref{eq:18.7}. For a cutoff solve from the left to \(B\). For two degenerate ends solve from both endpoints to the same interior point \(z_m\). If either solution becomes unbounded before or at its target, then \(\lambda_*<0\) by the first-zero argument of Section~\hyperref[sec:18.2]{18.2}. Otherwise define
\begin{equation*}
D_0=
       \begin{cases}
       \Gamma-f(B),&\text{cutoff problem},\\
       f_R(z_m)-f_L(z_m),&\text{two-endpoint problem}.
       \end{cases}
       \qquad
       \operatorname{sgn}\lambda_*=\operatorname{sgn}D_0.
\tag{18.10}\label{eq:18.10}
\end{equation*}

Indeed, the test functions from \eqref{eq:18.8} give \(\mathcal Q_\iota[v]=D_0 v(B)^2\) and \(\mathcal Q_\iota[v]=D_0\), respectively. For \(D_0<0\) this gives a negative upper bound. If \(D_0=0\), applying \eqref{eq:18.6} as well gives \(\lambda_*=0\). If \(D_0>0\) we may increase \(\eta\) slightly above zero and still satisfy the strict cutoff inequality or join the solutions with an upward jump, so \(\lambda_*>0\).

For a direct error estimate take a Lipschitz trial weight \(f\in\mathcal F\). Define the margin
\[
 m_f=f'-\max_i\{a_i(f+r_i)^2-q_i\}.
\]
The maximum is bounded by \eqref{eq:18.3} and the endpoint conditions. Consequently \(m_f\) is essentially bounded. The Lipschitz assumption here is additional to the open-piece regularity in Theorem~\hyperref[result:18.1]{18.1}.

Select the smallest maximizing index pointwise and set \(v=\exp(-\int_{z_*}^z a(f+r))\). The exponent has bounded derivative almost everywhere, with \(a(f+r)\) bounded. Thus \(v\) is bounded above and away from zero and has finite energy since \(|v'|^2/a=a(f+r)^2v^2\) almost everywhere, with the convention of \eqref{eq:18.4}. Equation \eqref{eq:18.6} gives
\begin{equation*}
\operatorname*{ess\,inf}m_f\le\lambda_*
 \le\frac{\int_I m_f v^2\,dz+(\Gamma-f(B))v(B)^2}{\int_I v^2\,dz}.
\tag{18.11}\label{eq:18.11}
\end{equation*}

Omit the final term when both ends are degenerate. In that case or when \(f(B)=\Gamma\), the upper bound is at most the essential supremum of \(m_f\). Thus a nearly constant margin tightens both bounds. If the upper bound is already nonpositive, varying only the thermal weight cannot give strict feasibility.

More generally \eqref{eq:18.11} holds with a finite integral for every absolutely continuous \(f\in\mathcal F\) on \([A,B]\), allowing the lower bound to be \(-\infty\). Indeed, integrability of \(m_fv^2\) is equivalent to \(f'\in L^1\), hence to absolute continuity by continuity of \(f\) and the finite open-piece partition. Essential boundedness of \(m_f\) is equivalent to Lipschitz continuity. Open-piece regularity alone permits, for example, \(f(x)=x(1-x)\sin(1/x)\) on \((0,1)\) with \(a=1\), \(r=q=0\) and two degenerate ends. Here \(f=O(s)\), but \(f'\) contains \(-(1-x)\cos(1/x)/x\), whose positive and negative parts both have infinite integral at zero.

\paragraphhead{Scope}
Theorem~\hyperref[result:18.1]{18.1} decides whether a thermal weight permits the required completion of squares for the chosen form. A nonpositive lowest quotient still leaves open the possibilities of changing other weights, relaxing the trace criterion or using a different proof. The criterion alone produces no eigenfunction of the original operator.
\manuscriptsection{Two thresholds for the direct energy method}{Two thresholds for the energy method}\label{sec:19}

Why does Section~\hyperref[sec:3]{3} give way to adjoint estimates? Humpherys~\cite[Remark~6.7]{H} identifies an upstream obstruction to a particular constant weight on the limiting profile. Even when the weights can be chosen separately for each wave, one upstream interval can obstruct both square completions of Section~\hyperref[sec:3]{3}. The results below are independent of the proof of the \hyperref[result:main]{main theorem}.

\Needspace{5.3\baselineskip}

\subsection{Two weight problems}\label{sec:19.1}

Retain \(d,c,q\) from Section~\hyperref[sec:3]{3} and write \(N=\nu\). For fixed \(g,N>0\) let \(z_0\downarrow0\) and consider
\[
\mathcal I=\{\xi:\sqrt{z_0}\le z(\xi)\le z_0^{1/4}\}.
\]

On this interval take positive continuous piecewise smooth functions \(\omega,A\) with finitely many pieces and finite one-sided derivative limits at their endpoints. Here \(A\) denotes \(\alpha\) of Section~\hyperref[sec:3.7.1]{3.7.1}. Set
\begin{equation*}
r=-(\log A)'\ge0,\qquad \delta=d+r+(\log\omega)',\qquad
 B=r'+(d-q)r-r^2+(2-g)zd.
\tag{19.1}\label{eq:19.1}
\end{equation*}

Only upward jumps of \(r\) are allowed. Use this \(\delta\) in \eqref{eq:3.2} to define \(I,M,P_1\). We have
\[
(Az(q+r))'=AzB,\qquad B=dVC_*\quad\text{when } n=r/d.
\]

The single-weight problem requires \(A=1\) and positive semidefiniteness of the upper left two-by-two matrix \(\mathcal H_0\). The two-weight problem requires the full matrix inequality
\begin{equation*}
\mathcal H_1=
 \begin{pmatrix}
 I&M&0\\
 M&P_1&gr\sqrt\omega/2\\
 0&gr\sqrt\omega/2&B/2
 \end{pmatrix}\succeq0
\tag{19.2}\label{eq:19.2}
\end{equation*}
on every smooth piece. For \(g>2\) the single-weight problem imposes no sign on the coefficient of \(|\phi|^2\) in \eqref{eq:3.3}.

\begin{statement}{19.1}{Theorem 19.1}
There are two constants \(N_0,N_*\) independent of \(g\) with
\[
5.97398775<N_0<5.97398776,\qquad
  5.97537379<N_*<5.97537380.
\]

For every fixed \(g>0,\ N>1\) there exists \(z_{\rm c}>0\) such that for all \(0<z_0<z_{\rm c}\),
\[
\begin{aligned}
 \mathcal I\text{ admits a single weight}&\quad\Longleftrightarrow\quad N\le N_0,\\
 \mathcal I\text{ admits a pair of weights}&\quad\Longleftrightarrow\quad N\le N_*.
 \end{aligned}
\]

In both assertions the weights may depend on the wave. Whenever feasible, one can even achieve strict positive definiteness on this interval. The lower bound need not be uniform in \(z_0\).

\end{statement}

\begin{statement}{19.2}{Theorem 19.2}
Impose on the pair of weights the regularity, boundedness and jump conditions of Section~\hyperref[sec:3.7.1]{3.7.1} on the full line. In particular, require \(n=r/d\) to be bounded. Fix either \(g>2,\ N>0\) or \(g=2,\ N>N_0\). Then for every sufficiently small \(z_0>0\) there is no such pair satisfying \eqref{eq:19.2} on the full line.

\end{statement}

Local feasibility refers only to the sign of the matrix on the specified interval. The thresholds concern \eqref{eq:19.2} and its leading two-by-two block. Other multipliers, energies after a change of variables and test functions subject to additional differential constraints lie outside their scope. The single-weight obstruction for \(0<g\le2,\ N\ge6\) is included in the two exact criteria proved below.

\Needspace{5.3\baselineskip}

\subsection{A long interval with asymptotically constant coefficients}\label{sec:19.2}

First assume \(N>1\). Write \(K=gc=\rho d,\ k=1-1/N\). For sufficiently small \(z_0\) we have
\begin{equation*}
\begin{aligned}
 |\mathcal I|&\asymp |\log z_0|,\\
 V&=1+O(z_0^\beta),\quad d=1/N+O(z_0^\beta),\\
 K&=k+O(z_0^\beta),\quad |q|+|d'|+|q'|=O(z_0^\beta)
 \end{aligned}
\tag{19.3}\label{eq:19.3}
\end{equation*}
uniformly on \(\mathcal I\) for some \(\beta>0\). The constants may depend on \(g,N\).

Indeed, \eqref{eq:A2} gives
\[
(\rho-N+1)'= (V\rho/N)(\rho-N+1)+z(\rho-g).
\]

The coefficient of the first term is bounded away from zero. Integrate to the right as far as \(z=z_0^{1/8}\). The distance to this point from any point in \(\mathcal I\) is at least \(|\log z_0|/8\) since \(d=(\log z)'\le1\). Thus \(\rho=N-1+O(z_0^\beta)\). Now use
\[
d=\frac{V-gz/2-\mathfrak c/z}{1+\rho},\qquad
 q=(1-g/2)z-\mathfrak c/z,\quad \mathfrak c=O(z_0)
\]
together with the resulting estimate for \(\rho'\) to obtain \eqref{eq:19.3}. For the length use \(d\xi=d(\log z)/d\).

\Needspace{5.3\baselineskip}

\subsection{A change of weight variables}\label{sec:19.3}

Write
\[
\begin{aligned}
 L&=g^2\omega,\quad s=N\delta,\quad
 X_1=(N-1)^2K^2/(4N),\\
 Y_1(s)&=gVz+V(1+1/N)K-gzd-2Kd\\
     &\hspace{2em}-(1+1/N)K^2/2+(N-1)Ks/(2N),\\
 D_1(s)&=2Nzd+2Vs-(s-K)^2.
 \end{aligned}
\]

By \eqref{eq:3.2},
\[
I=1-X_1/L,\qquad 2\sqrt L\,M=Y_1(s)-L,\qquad
 4NP_1=D_1(s).
\]

On \(\mathcal I\) the condition \(P_1\ge0\) bounds \(|s|\) uniformly. The inequality \(I\ge0\) gives \(L\ge X_1\ge c_0>0\), and
\[
(L-Y_1(s))^2\le (L-X_1)D_1(s)/N
\]
also gives \(L\le C\). For two weights \(B\ge0\) implies \(r'\ge r^2-Cr-C\). If \(r\) becomes sufficiently large it subsequently satisfies \(r'\ge r^2/2\), and jumps can only increase it. Blowup then occurs within one unit of time. Hence \(r\) is uniformly bounded after discarding a unit interval at the right end.

The key change of variables is to use \(A\) and \(T=A/L\). Set
\[
R=N(dT-T')=sT,\qquad
 J=-A''-(d-q)A'+(2-g)zdA.
\]

On smooth pieces \(J=AB\). Apply congruence to \eqref{eq:19.2} with the diagonal matrix \(\operatorname{diag}(\sqrt A,\sqrt T,\sqrt A)\), then represent the negative square in the thermal diagonal entry by a fourth row and column. This gives
\begin{equation*}
\begin{pmatrix}
 A-X_1T &(TY_1(s)-A)/2&0&0\\
 *&(2VR+2NzdT)/(4N)&-A'/2&(R-KT)/(2\sqrt N)\\
 0&-A'/2&J/2&0\\
 0&*&0&T
 \end{pmatrix}\succeq0.
\tag{19.4}\label{eq:19.4}
\end{equation*}

The asterisks are determined by symmetry. Since the product \(Ts\) in \(TY_1(s)\) equals \(R\), each matrix entry is linear in \(A,T\) and their derivatives. For a single weight take \(A=1\) and delete row and column three.

Distributional derivatives are allowed here. Positive semidefiniteness means that the quadratic form on every constant real vector acts nonnegatively on every smooth nonnegative compactly supported test function. Each jump contributes precisely the nonnegative atom \(A[r]\) to \(J\), so the original assumptions imply \eqref{eq:19.4} in this sense.

\Needspace{5.3\baselineskip}

\subsection{Reduction to exponential weights}\label{sec:19.4}

Suppose admissible weights exist along a sequence \(z_0\downarrow0\). Center the interval at the origin and divide both \(A,T\) by \(A(0)\). Section~\hyperref[sec:19.3]{19.3} gives
\begin{equation*}
c_0 A\le T\le C A,\qquad |A'|+|T'|\le C A,\qquad A'\le0,
\tag{19.5}\label{eq:19.5}
\end{equation*}
with constants independent of the sequence. On every compact interval both functions are uniformly bounded above and away from zero and are equicontinuous. A locally uniformly convergent subsequence gives two positive functions on the line. They satisfy \eqref{eq:19.5} and \eqref{eq:19.4} with the limiting coefficients of \eqref{eq:19.3}. For the derivative terms transfer derivatives to the test functions and coefficients, using in particular \((d-q)'\to0\). For a single weight we still have \(A=1\).

\begin{statement}{19.3}{Lemma 19.3}
If this constant-coefficient inequality on the line has a solution satisfying \eqref{eq:19.5}, it also has a solution of the form
\begin{equation*}
(A,T)(\xi)=e^{-p\xi}(1,1/L),\qquad p\ge0,\quad L>0.
\tag{19.6}\label{eq:19.6}
\end{equation*}

\end{statement}

\proofstart{Proof}
Put \(p=-\limsup_{x\to+\infty}x^{-1}\log A(x)\). By \eqref{eq:19.5} we have \(0\le p\le C\). For \(\eta>0\) set
\[
M(H)=\int_0^H e^{(p+\eta)x} A(x)\,dx.
\]

Along a sequence tending to infinity the integrand is at least \(e^{\eta x/2}\). Its logarithmic derivative is bounded, so \(M(H)\to\infty\). By the definition of the upper limit, for any \(\varepsilon>0\) and all sufficiently large \(x\) the integrand is at most \(e^{(\eta+\varepsilon)x}\). Hence \(\limsup H^{-1}\log M(H)\le\eta\). There exist arbitrarily large \(H\) such that
\[
M'(H)/M(H)\le2\eta,\qquad M(H)>1/\eta,
\]
since otherwise the logarithmic growth rate would be at least \(2\eta\).

By linearity and translation invariance of the limiting inequality, the following pair also solves it,
\[
\binom{A_\eta}{T_\eta}(\xi)=
  \frac1{M(H)}\int_0^H e^{(p+\eta)x}\binom{A}{T}(\xi+x)\,dx.
\]

After changing variables to \(y=x+\xi\), replace the integration interval \([\xi,H+\xi]\) by \([0,H]\). For \(|\xi|\le R_0\) the error from the two short endpoint intervals after normalization is at most \(C_{R_0}(1+M'(H))/M(H)\) by \eqref{eq:19.5}, with \(0<\eta\le1\). Thus
\[
(A_\eta,T_\eta)(\xi)=e^{-(p+\eta)\xi}(1,T_\eta(0))+O_{R_0}(\eta).
\]

Since \(T_\eta(0)\) lies in a compact subinterval of the positive axis, taking a subsequence as \(\eta\downarrow0\) gives \eqref{eq:19.6}. The constant-coefficient inequality is closed under this limit.\qed

\Needspace{5.3\baselineskip}

\subsection{Exact solution of the constant-coefficient problem}\label{sec:19.5}

Put
\[
X=\frac{Nk^4}4,\qquad Y(s)=\frac{k^2(s+k)}2,\qquad
 D(s)=2s-(s-k)^2.
\]

These are the limits of \(X_1,Y_1,D_1\). Substitute \eqref{eq:19.6} and let \(t=Np\). Then \(r=t/N,\ s=1+t,\ B=t(1-t)/N^2\). In the two-weight case \(0\le t<1\) since \(t=1\) would give a zero last diagonal entry with a nonzero off-diagonal entry in the same row. In the single-weight case \(t=0\). Thus positive semidefiniteness is equivalent to
\begin{equation*}
L\ge X,\qquad
 \frac{D(1+t)}N\ge
 \frac{(L-Y(1+t))^2}{L-X}+\frac{2tL}{1-t}.
\tag{19.7}\label{eq:19.7}
\end{equation*}

If \(L=X\), interpret the first fraction as zero when \(Y(1+t)=X\) and positive infinity otherwise. For \(t=0\) the third row and column vanish.

Set
\begin{equation*}
v=\sqrt{\frac{1+t}{1-t}},\quad C=X-Y(1+t),\quad
 F(N,t)=(v^2-1)X+2C+2v|C|-\frac{D(1+t)}{N}.
\tag{19.8}\label{eq:19.8}
\end{equation*}

Writing \(L=X+u\), the right-hand side of \eqref{eq:19.7} becomes \((v^2-1)X+2C+v^2u+C^2/u\). The optimum occurs at \(L=X+|C|/v\). A necessary condition for a single weight is therefore \(F(N,0)\le0\). For two weights it is
\[
\min_{0\le t<1} F(N,t)\le0.
\]

If the relevant inequality is strict, continuity permits \(L>X\) and, for two weights, \(0<t<1\). Choose the constant \(\omega=L/g^2\) and take \(A=e^{-t\xi/N}\). Substitution into the original matrix before congruence gives strict positive definiteness on this interval for every sufficiently strong wave by \eqref{eq:19.3}. Section~\hyperref[sec:19.7]{19.7} treats equality.

\Needspace{5.3\baselineskip}

\subsection{Determination of the thresholds}\label{sec:19.6}

Let
\[
f(N)=4(X-Y(1))-D(1)/N=N-8+14/N-12/N^2+4/N^3.
\]

When \(X\le Y(1)\) both \(f\) and \(F(N,0)\) are negative. Otherwise they agree. With \(x=N-1>0\) we have \(N^3 f=x^4-4x^3-4x^2-4x-1\). Division by \(x^4\) gives a strictly increasing function. Thus \(f\) has exactly one zero \(N_0\) on \(N>1\), with \(59/10<N_0<6\).

\paragraphhead{Exclusion of \(N\ge6\)}
By \eqref{eq:19.8} and \(v\ge1\),
\[
\begin{aligned}
 F(N,t)&\ge4C-D(1+t)/N+2Xt/(1-t)\\
 &\ge f(N)+2(X-k)t+(1/N+2X)t^2\\
 &\ge 1/54-(95/432)t+(625/432)t^2>0.
 \end{aligned}
\]

The last step uses the increase of \(f,X-k,X\) on \(N\ge6\) and the negative discriminant of the quadratic in the last line.

\paragraphhead{The range \(N_0\le N\le6\)}
Set \(t_c=N/2-3+3/(2N)\). Then
\[
C=k^2(t_c-t)/2,\qquad 1/5<t_c\le1/4.
\]

On \(0\le t\le t_c\) differentiate on the side \(C\ge0\) to obtain
\[
\begin{aligned}
 F_t&=\frac{2X}{(1-t)^2}-(1+v)k^2+2v'C-2(k-t)/N,\\
 F_{tt}&=\frac{4X}{(1-t)^3}-2k^2v'+2Cv''+2/N>1.
 \end{aligned}
\]

Here primes denote derivatives in \(t\). We used \(v'=v/(1-t^2)\le(1-t)^{-3}\), \(v''>0\) and \(X>2/3,\ k\le5/6\). The initial derivative is
\[
F_t(N,0)=k(N^3-7N^2+6N-2)/N^2<0,
\]
since the cubic in parentheses increases on this interval and is negative at six. The left derivative at \(t_c\) is strictly positive by \(v(t_c)<13/10,\ 2k/N<1/3\) and the bounds above. For \(t>t_c\) write \(2C+2v|C|=2(v-1)|C|\) to obtain \(F_t\ge2X-2k/N>0\). Thus the minimizer \(t(N)\) is unique and \(0<t(N)<t_c\).

Near the minimizer,
\[
\partial_N X=\frac{k^3(1+3/N)}4>
 \frac{k(1+t+k)+k^2/2}{N^2}=\partial_N Y(1+t),
 \qquad \partial_N\{D(1+t)/N\}<0.
\]

The first inequality uses \(k>4/5,\ t<1/4,\ N>59/10\). The second follows from \(D(1+t)\ge1\) and \(N\partial_ND(1+t)=2(t+1/N)/N<1\). Hence \(F_N>0\). The implicit function theorem and \(F_t=0\) show that the minimum \(F(N,t(N))\) is strictly increasing. It is negative at \(N_0\) and positive at six. Define \(N_*\) to be its unique zero.

\paragraphhead{Rational enclosures}
Only four rational evaluations are needed. Set \(m=10^8,\ v=103085857/m,\ t=(v^2-1)/(v^2+1)\). Expansion of \eqref{eq:19.8} over common denominators gives
\[
\begin{array}{c|r}
 mN&\lfloor10^{12}f(N)\rfloor\\\hline
 597398775&-6384\\
 597398776&725
 \end{array}
 \qquad
 \begin{array}{c|rr}
 mN&\lfloor10^{12}F(N,t)\rfloor&\lfloor10^{12}F_t(N,t)\rfloor\\\hline
 597537379&-5029&-6917\\
 597537380&2301&479
 \end{array}
\]

In the table on the right \(t\) lies in \((0,t_c)\). Since \(F_{tt}>1\), the minimum is at least \(F(N,t)-F_t(N,t)^2/2\). Thus the minimum in the second row is strictly positive and that in the first row strictly negative. This gives the two rational intervals in Theorem~\hyperref[result:19.1]{19.1}.

\Needspace{5.3\baselineskip}

\subsection{Attainment at the thresholds}\label{sec:19.7}

Write \(H=|\mathcal I|\) and let \(\xi_c\) be the midpoint. By \eqref{eq:19.3} the coefficient error is \(O(z_0^\beta)=o(H^{-2})\). First fix \(\varepsilon>0\) sufficiently small, then let \(z_0\downarrow0\).

\paragraphhead{One weight}
At \(N=N_0\) we have \(C=X-Y(1)>0\). Take \(L_*=2X-Y(1)\). Define
\[
W(s,L)=D(s)/N-(L-Y(s))^2/(L-X).
\]

At \((1,L_*)\) we have \(W=W_L=0,\ W_s=2k/N+2k^2=2k>0\). Take
\[
A=1,\qquad L=L_*\exp\{\varepsilon(\xi-\xi_c)/H^2\}.
\]

Then \(s=1+N\varepsilon/H^2+o(H^{-2})\) and \(L-L_*=O(\varepsilon/H)\). Taylor expansion on the actual profile gives
\[
4P_1-\frac{(L-Y_1(s))^2}{L-X_1}
 \ \ge\ (2kN\varepsilon-C_1\varepsilon^2)/H^2+o(H^{-2})>0.
\]

Since \(L_*>X\) the upper left two-by-two matrix is positive definite.

\paragraphhead{Two weights}
At \(N=N_*\) put \(t_*=t(N_*)\) and \(L_*=X+C/v>X\), with \(C,v\) evaluated at \(t_*\). Take
\[
L=L_*,\qquad Nr(\xi)=t_*+\varepsilon(\xi-\xi_c)/H^2,
  \qquad A(\xi)=\exp\left(-\int_{\xi_c}^{\xi}r(\eta)\,d\eta\right).
\]

In the constant-coefficient problem fix \(L=L_*\), set \(t=Nr\) and temporarily take \(r'=0\). Then the expression
\[
W(1+t,L_*)-\frac{2tL_*}{1-t}
\]
has both value and derivative zero at \(t=t_*\) because \(L_*\) is an interior optimizer of \eqref{eq:19.7} and \(F_t(N_*,t_*)=0\). On the interval in question this expression is bounded below by \(-C_2\varepsilon^2/H^2\). On the actual profile \(B\) satisfies
\[
B=\frac{t(1-t)}{N^2}+\frac{\varepsilon}{NH^2}+o(H^{-2}).
\]

Since \(0<t_*<1\), the second term increases \(-2L_*r^2/B\) by at least \(c_2\varepsilon/H^2\) with \(c_2>0\) independent of \(H,\varepsilon\). Hence
\[
4P_1-\frac{(L_*-Y_1(s))^2}{L_*-X_1}-\frac{2L_*r^2}{B}
 \ge (c_2\varepsilon-C_2\varepsilon^2)/H^2+o(H^{-2})>0.
\]

We also have \(B>0,\ L_*>X_1\). This gives strict positive definiteness in \eqref{eq:19.2}, completing the proof of Theorem~\hyperref[result:19.1]{19.1}.\qed

\Needspace{5.3\baselineskip}

\subsection{The stronger restriction on the full line}\label{sec:19.8}

\proofstart{Proof of Theorem~\hyperref[result:19.2]{19.2}}
Let \(g\ge2,\ a=g/2-1\) and allow arbitrary \(N>0\). Equations \eqref{eq:19.1}, \eqref{eq:19.2} and the jump signs imply that
\[
J_0^*=Az(q+r)=A\{-az^2-\mathfrak c+zr\}
\]
is nondecreasing. Along the full shock \(A(+\infty)>0,\ r(+\infty)=0\), hence \(J_0^*(+\infty)<0\). This gives
\begin{equation*}
0\le r<az+\mathfrak c/z.
\tag{19.9}\label{eq:19.9}
\end{equation*}

If \(g=2,\ N>1\), then \(r\to0\) uniformly on \(\mathcal I\). Thus \(A\equiv1\) in the normalized limit of Section~\hyperref[sec:19.4]{19.4} and we must have \(F(N,0)\le0\). This rules out \(N>N_0\).

Now assume \(g>2\). Fix \(0<2\ell<2/(2+g)\) and normalize \(A=1\) at \(z=\sqrt{z_0}\). For \(\sqrt{z_0}\le z\le2\ell\) Section~\hyperref[sec:1]{1} gives
\[
d=\frac{(1+g/2)(z-z_0)(Z-z)}{z(1+\rho)}\ge c_1>0.
\]

Using \eqref{eq:19.9} on this interval yields
\[
\int r\,d\xi\le c_1^{-1}
         \int_{\sqrt{z_0}}^{2\ell}(a+\mathfrak c/z^2)\,dz\le C_3.
\]

Consequently \(A\ge e^{-C_3}\). The left endpoint value and monotonicity give \(-C_4z_0\le J_0^*<0\). Restricting to \(\ell\le z\le2\ell\) yields
\begin{equation*}
r=az+O(z_0),\qquad \int B\,d\xi=O(z_0).
\tag{19.10}\label{eq:19.10}
\end{equation*}

The second estimate uses a uniform positive lower bound for \(Az\) and nonnegative jumps of \(J_0^*\).

On the other hand, \(P_1\ge0\) implies \(|s|+P_1\le C_5\). We have \(L\ge c_2>0\) on this interval. Indeed, for \(N\ne1\) use \(L\ge X_1\) and \(K=\rho d\). Since \(z/V\ge\ell\) from this point on, \eqref{eq:A2} gives an \(\eta>0\) such that when \(0<\rho\le\eta\) the derivative \(\rho'\) is bounded above by a fixed negative number. If \(\rho\) entered this interval it would reach zero in finite time, a contradiction. If \(N=1\) then
\[
Y_1=(gz+2K)(V-d)-K^2\ge g^2 z^2/2,\qquad
 V-d=K+gz/2+\mathfrak c/z,
\]
so \((L-Y_1)^2\le4P_1 L\) also gives a positive lower bound.

Finally the last two rows and columns of \eqref{eq:19.2} give \(2P_1 B\ge Lr^2\). The first estimate in \eqref{eq:19.10} gives \(r\ge a\ell/2>0\), so \(B\) is bounded below by a uniform positive constant. Since \(d\le1\) the interval has length at least \(\log 2\), contradicting the second estimate in \eqref{eq:19.10}. This proves Theorem~\hyperref[result:19.2]{19.2}.\qed

The two restrictions have different origins. The local growth rates of the two weights determine the obstruction on the long upstream interval. The full-line restriction also uses the downstream sign of \(Az(q+r)\). Local semidefiniteness of the matrix and existence of an eigenfunction of the original operator are separate questions.
\manuscriptsection{Sharp constants for the logarithmic derivative of the profile}{A sharp profile bound}\label{sec:20}

Section~\hyperref[sec:14]{14} estimates \(M=\rho'/\rho\), where \(\rho=E_1/U\). We seek the least \(a\) for which \(M\le aqh\) on every profile with fixed coefficients. The argument combines scalar comparison with one finite polynomial calculation. The \hyperref[result:main]{main theorem} uses only the weaker, independently derived estimates of Sections~\hyperref[sec:14]{14} and~\hyperref[sec:15]{15}.

\paragraphhead{Change from v1.0.0}
At \(M=aqh\) one has \(-a q'/q=a(1-q)M=a^2q(1-q)h\). The missing factor \(q\) in v1.0.0 invalidated its upper-bound argument and both sufficiency tests in Proposition~20.3. Below we give a new proof of the bounds, a new polynomial for the test and a corrected tail calculation. The old tests and their counterexamples are recorded in the \href{https://github.com/areink/ideal-gas-shock-stability/blob/97bf79362b504eec915168222a39c002b70503f4/ERRATA.md}{errata for v1.0.0}.

\Needspace{5.3\baselineskip}

\subsection{Results}\label{sec:20.1}

Assume \(g>0,\ 0<\nu\le1+g\). Use the variables of \eqref{eq:13.1}, now allowing \(d>1\). More precisely set
\[
\begin{gathered}
 d=\frac4{2+g},\quad G=2-d,\quad \epsilon=1/\nu,\quad
 t=2z/d,\quad h=1-t,\quad V=1-dt/2,\quad \delta=1-dt,\\
 \eta=\epsilon\rho,\quad q=\frac1{1+\rho}=\frac{\epsilon}{\epsilon+\eta},
 \qquad M=(\log\rho)',\qquad R=\frac M{qh}.
 \end{gathered}
\]

A prime denotes differentiation in the normalized spatial variable \(\xi\). Denote the upstream endpoint by \(t_-\). Then \(0<t_-<1/2\) and the downstream endpoint is \(t_+=1-t_-\). Define
\[
\mathfrak a(g,\nu)=
      \sup_{0<t_-<1/2}\ \sup_{\xi\in\mathbb R}R(\xi).
\]

Let \(s>0\) be the positive root of \(s^2+(\epsilon-1+d/G)s=2\epsilon\) and put \(r=\epsilon/(\epsilon+s)\). Throughout this section \(s\) denotes an endpoint upper bound for \(\eta\). Write
\begin{equation*}
\begin{gathered}
 a_{\rm L}=\min\{1,(\epsilon-1)_+\},\qquad
 a_{\rm R}=\frac{G\epsilon/s+d(\epsilon+s-2)/2}{Gs/2+G\epsilon/s+r},
 \qquad a_0=\max(a_{\rm L},a_{\rm R}).
 \end{gathered}
\tag{20.1}\label{eq:20.1}
\end{equation*}

\begin{statement}{20.1}{Theorem 20.1}
For each such choice of coefficients,
\[
a_0\le\mathfrak a(g,\nu)\le\max(1/2,a_0).
\]

Under any one of the following conditions we have
\begin{equation*}
\boxed{\ \mathfrak a(g,\nu)=a_0.\ }
\tag{20.2}\label{eq:20.2}
\end{equation*}

\begin{itemize}
\item The parameter satisfies \(g\ge2\).
\item We have \(a_0\ge1/2\), in particular when \(\nu\le 2/3\).
\item We have \(\nu=1+g\), in which case both sides vanish.
\end{itemize}

\end{statement}

Section~\hyperref[sec:20.6]{20.6} gives a pointwise test for the remaining parameters. Strict inequality \(\mathfrak a>a_0\) does occur. Section~\hyperref[sec:20.7]{20.7} gives the example \(g=6/17,\ \nu=1\).

\begin{statement}{20.2}{Theorem 20.2}
The sharp uniform constant over all \(g>0,\ 1\le\nu\le1+g\) is
\begin{equation*}
\boxed{\quad
     a_*=\frac{2+x_*-2x_*^2-x_*^3}{4+x_*+x_*^2},\qquad
     x_*^4+2x_*^3+15x_*^2+20x_*-2=0,\quad x_*>0 .
 \quad}
\tag{20.3}\label{eq:20.3}
\end{equation*}

We have \(0.505869233<a_*<0.505869234\). The sharp constant is unchanged upon imposing \(g\ge2\) as well.

\end{statement}

\Needspace{5.3\baselineskip}

\subsection{Comparison in shock strength at fixed coefficients}\label{sec:20.2}

For \(\nu=1+g\) equation \eqref{eq:A2} gives \(\rho=g\), hence \(M=0\), with \(s+r=1,\ a_{\rm R}=0\). Assume henceforth \(\nu<1+g\). Set
\[
D=t_-(1-t_-),\qquad w=D/(th),\qquad j=h(1-w),\qquad
 \varphi=V(\epsilon+\eta),\quad H=V\eta.
\]

By \eqref{eq:A1} and \eqref{eq:A2}, in the open profile
\begin{equation*}
\begin{aligned}
 t'&=qtj,\qquad \eta'=\eta M,\qquad q'=-q(1-q)M,\\
 M&=\varphi-\delta-Gt\epsilon/\eta>0,\\
 M'&=(H+Gt\epsilon/\eta)M+qtj
           \{d-d\varphi/(2V)-G\epsilon/\eta\}.
 \end{aligned}
\tag{20.4}\label{eq:20.4}
\end{equation*}

Strict positivity follows from strict monotonicity of the positive root in \eqref{eq:A2} and integration from the right. At both ends \(M\to0\). The positive root increases strictly with \(t\), so \(0<\eta<s<2\). Here \(s\) is obtained by setting \(t=1\), and substitution of two into its quadratic gives a positive value.

Compare two waves at the same \(t\). If \(D_1<D_2\), then at the right endpoint \(t_+(D_2)\) of the shorter interval the second value \(\eta_2\) equals the positive root of \(M=0\), whereas the first value \(\eta_1\) lies strictly above that root. At any interior crossing the equation
\[
\frac{d\eta}{dt}=\frac{\eta M}{q(th-D)}
\]
gives \(d(\eta_1-\eta_2)/dt<0\). Thus \(\eta_1>\eta_2\) throughout the common open interval. At fixed \(t\), the quantity \(M\) increases strictly with \(\eta\) and \(q\) decreases strictly, so \(R_1>R_2\).

Let \(D\downarrow0\) to obtain the limit \(\eta_\infty(t)\). On any compact subinterval of \((0,1)\) a fixed weaker wave provides a positive lower bound for \(\eta\), and the denominator above is uniformly bounded away from zero. The integral equation therefore gives a continuously differentiable limit there satisfying the equation with \(D=0\). For each fixed \(t\) it strictly exceeds the value on any admissible finite wave, so \(M>0\) still holds. Write \(R_\infty\) for the limiting ratio. By monotonicity and pointwise approximation,
\begin{equation*}
\mathfrak a(g,\nu)=\sup_{0<t<1} R_\infty(t),\qquad
 R_\infty(t)=\frac{d\log\eta_\infty}{d\log t}.
\tag{20.5}\label{eq:20.5}
\end{equation*}

Along the limiting solution take \(dt/d\xi=qth\). Then \(t\) runs from zero to one as \(\xi\) covers the line. The limit is used only to establish the optimal bound for waves with positive endstates.

\Needspace{5.3\baselineskip}

\subsection{Comparison from the right}\label{sec:20.3}

Write \(X=\epsilon+\eta\). Use \(\partial_\eta\) for derivatives at fixed coefficients and fixed subscript \(a\). Define
\begin{equation*}
\begin{aligned}
 C_a&=X-1-aq,\qquad
 \Gamma=G\epsilon+(1-d)\eta-G\eta X/2
            =\tfrac G2(s-\eta)(\eta+2\epsilon/s),\\
 A_a&=a\eta\,\partial_\eta C_a+(a-1)C_a\\
    &=(2a-1)C_a+a(1+a-\epsilon)-a^2\eta^2/X^2,\\
 B_a&=-a\,\partial_\eta\Gamma-C_a
     =(aG-1)\eta+aq+\{ad+(2-aG)(1-\epsilon)\}/2 .
\end{aligned}
\tag{20.6}\label{eq:20.6}
\end{equation*}
The argument \(\eta\) is suppressed when no confusion is possible. Setting \(K=G(s+2\epsilon/s)/2\), we have
\begin{equation*}
\begin{aligned}
 M-aqh &=hC_a-t\Gamma/\eta,\\
 B_a(s)&=(K+r)(a-a_{\rm R}),\qquad
 B_a(\eta)-B_a(s)=(s-\eta)(1-aG+ar/X).
\end{aligned}
\tag{20.7}\label{eq:20.7}
\end{equation*}
Indeed \(V=h+Gt/2\), \(q-r=r(s-\eta)/X\), and the root equation gives
\(a_{\rm R}=(\epsilon+s-1)/(K+r)\).

\paragraphhead{Direction of crossing}
Put \(u=t/h\). Then \(u'=qu(1-w)\) and \(q(R-a)=C_a-u\Gamma/\eta\). Differentiate this last identity with \(a\) fixed. At \(R=a\) we have \(\eta'=a\eta qh\) and \(u\Gamma/\eta=C_a>0\). Thus
\begin{equation*}
\begin{aligned}
 R'&=a\eta h\,\partial_\eta C_a-(1-w)C_a
                   -at\,\partial_\eta\Gamma+ahC_a\\
   &=hA_a+tB_a+wC_a .
\end{aligned}
\tag{20.8}\label{eq:20.8}
\end{equation*}
This identity holds for a finite wave and for the limiting curve, where \(w=0\). In particular the first two terms on the last line are an exact expression on the limit. On a finite wave the last term is strictly positive. Hence for \(a>0\) it suffices to prove
\[
 F_a:=A_a+\eta C_a B_a/\Gamma\ge0
             \qquad (0<\eta<s,\ C_a>0).
\]
Indeed, every crossing would have \(R'>0\), whereas \(R\to0\) at the right end of a finite wave. This would preclude a return from \(R>a\) to \(R<a\). It follows that \(R<a\) everywhere on that wave.

\paragraphhead{A cubic identity}
We record an expansion used for two ranges of coefficients and for the interior test below. Write \(b=1+a-\epsilon\) and put
\begin{equation*}
\begin{aligned}
 Q_a(\eta)&=2\epsilon^2(1-a)b
        +2\epsilon\{asb+(2a-1)(2\epsilon-1)\}\eta\\
 &\quad+\{as+(6a-2-2as)\epsilon\}\eta^2
                 +(d/G)s\eta\,X C_a .
\end{aligned}
\tag{20.9}\label{eq:20.9}
\end{equation*}
Then, for any real \(a\),
\begin{equation*}
 F_a=\frac{Q_a(\eta)}{X(s\eta+2\epsilon)}
                  +\frac{\eta C_a B_a(s)}{\Gamma}.
\tag{20.10}\label{eq:20.10}
\end{equation*}
To check this, remove the last term on the right from \(F_a\). By \eqref{eq:20.7} the remainder is
\[
 ab-\frac{a^2\eta^2}{X^2}
    + C_a\,\frac{2\epsilon(2a-1)+(d/G)s\eta
                       +a\epsilon(2-s)\eta/X}{s\eta+2\epsilon},
\]
using \(2rs/G=\epsilon(2-s)\). Multiplication by \(X(s\eta+2\epsilon)\) gives \eqref{eq:20.9}, since \(XC_a=X(X-1)-a\epsilon\).

\paragraphhead{The general upper bound}
Take \(a=\max(1/2,a_0)\). We have \(B_a(s)\ge0\) and \(a<2/G\), since \(s<2\) gives \(K>G(s+\epsilon)/2\) and \(a_{\rm L}\le1<2/G\). At a possible crossing \(0<C_a<X\), and
\[
 B_a\ge-(aG-1)_+(s-\eta),\qquad
 \Gamma\ge\tfrac G2(s-\eta)X .
\]
If \(a\ge1\), then \(A_a\ge a\eta\) by its first expression in \eqref{eq:20.6}, as \(\partial_\eta C_a=1+a\epsilon/X^2\). Thus \(F_a\ge \eta\{a-(2a-2/G)_+\}\ge0\).

Suppose \(1/2\le a<1\). For \(\epsilon\le1\) the second expression for \(A_a\) gives \(A_a\ge(2a-1)C_a\). Hence
\[
 F_a\ge C_a\{2a-1-(2a-2/G)_+\}\ge0.
\]
For \(\epsilon>1\), the choice \(a\ge a_{\rm L}\) gives \(\epsilon\le1+a\). Now \(b\ge0\), so the constant and linear terms of \eqref{eq:20.9} are nonnegative, as is the last term at a crossing. The root polynomial for \(s\) takes the value
\[
 a(1+a)+(a-1)\epsilon+(d/G)(1+a)
                 \ge(1+a)(2a-1)
\]
at \(1+a\). Thus \(s\le1+a\). The coefficient \(as+(6a-2-2as)\epsilon\) decreases with \(s\). At \(s=1+a\) it is affine in \(\epsilon\), with values \(a(1+a)\) and \((1+a)(2a-1)(2-a)\) at \(0\) and \(1+a\), respectively. This proves \(Q_a\ge0\) at the crossing. Equation \eqref{eq:20.10} finishes the general upper bound.

\paragraphhead{The sharper bound when \(g\ge2,\ a_0<1/2\)}
Take \(a=a_{\rm R}\), so \(B_a(s)=0\). The endpoint parametrization is
\[
 \epsilon=\frac{rs}{1-r},\qquad
 \frac dG=\frac{1+r-s}{1-r},\qquad
 a_{\rm R}=\frac{(s+r-1)(2-s)}{(1-r)\{s+2r(2-s)\}}
           =\frac{s+r-1}{1-d+3r-2r^2}.
\]
Here \(s>1-r\), equivalently \(s+\epsilon>1\). When \(\epsilon<1\), the root polynomial at \(1-\epsilon\) equals \((d/G)(1-\epsilon)-2\epsilon<0\) by \(\nu<1+g\). Thus \(a_{\rm R}>0\). We have \(s<1+r\) and \(d\le1\). For fixed \(d\) use \(s=1+r-(d/G)(1-r)\). The function
\(2(s+r-1)-(1-d+3r-2r^2)\)
has derivative \(1+2d/G+4r>0\) in \(r\) and value \(d(1-d)/G\ge0\) at \(1/2\). Consequently \(a_{\rm R}<1/2\) implies \(r<1/2\).

It remains to check \(Q_{a_{\rm R}}\ge0\). Use \(U,W,Z\) only as coordinates on the following cube, unrelated to the profile quantities of earlier sections. Make the substitutions
\[
  r=U/2,\qquad s=1-r+2rW,\qquad \eta=sZ,\qquad
                   0\le U,W,Z\le1 .
\]
These cover the required range. With the endpoint parametrization just given, form
\[
 \mathcal Q(U,W,Z)=128(1-r)^4\{s+2r(2-s)\}^2\,Q_{a_{\rm R}}(sZ)/s^2 .
\]
The multiplier is positive. In \eqref{eq:20.9} each term has a factor \(s^2\) after replacing \(\epsilon,\eta\). Clearing denominators gives an integer polynomial of degrees \((10,5,3)\). For reproducibility we give the entire coefficient test. On each axis in turn apply
\[
 (p_i)_{i=0}^n\longmapsto
           \left(\sum_{i=0}^j\binom{n-i}{j-i}p_i\right)_{j=0}^n
\]
to each line of its power coefficients. Take \(n=10,6,3\), respectively, padding the \(W^6\) coefficient with zero before the transformation. For a variable \(x\) this computes the coefficients of \((1+x)^n p(x/(1+x))\). The following integers result, grouped by the transformed \(Z\) exponent.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Exponent & Negative & Zero & Least positive & Largest & Sum\\
\midrule
0 &0&15&32&82608&917504\\
1 &0& 8&80&299936&3686400\\
2 &0& 9&16&247920&3072000\\
3 &0&18&40&189456&2293760\\
\bottomrule
\end{tabular}
\end{center}
Each row has \(11\cdot7=77\) entries. The exact calculation is in \filetag{17}{\texttt{audit/profile.py}}. Nonnegativity of every coefficient proves \(\mathcal Q\ge0\) on the cube by substitution and continuity. Equation \eqref{eq:20.10} gives the required sign. Thus \(R<a_{\rm R}\) on every finite wave in this range.

\Needspace{5.3\baselineskip}

\subsection{Sharpness of the two endpoint bounds}\label{sec:20.4}

First consider the right end of the limiting curve in \eqref{eq:20.5}, suppressing the subscript \(\infty\). As \(t\uparrow1\), the value \(\eta\) lies between the positive root of \(M=0\) and \(s\), so \(\eta\to s\). Boundedness needs no polynomial test. Indeed, setting the subscript to zero in \eqref{eq:20.7} gives
\[
 0<\frac{M}{h}=\epsilon+\eta-1-\frac{t\Gamma}{h\eta}\le\epsilon+s-1,
 \qquad q\ge r>0.
\]
Thus \(R\) is bounded. Taking \(j=h\) in \eqref{eq:20.4} gives
\begin{equation*}
R'=\{H+Gt\epsilon/\eta+(1-q)M+qt\}R
           +t\{d-d\varphi/(2V)-G\epsilon/\eta\}.
\tag{20.11}\label{eq:20.11}
\end{equation*}

This is a scalar equation along the known curve. The expression in braces tends to \(Gs/2+G\epsilon/s+r>0\). Writing \(R'=A R+B\), boundedness gives
\[
R(\xi)=-\int_0^\infty
       \exp\left(-\int_0^u A(\xi+v)\,dv\right) B(\xi+u)\,du
\]
for all sufficiently large \(\xi\). Exponential domination gives \(R\to a_{\rm R}\). Fixing \(t<1\) first and then letting \(D\downarrow0\) shows that the original family of finite waves must satisfy \(\mathfrak a\ge a_{\rm R}\).

Now consider the upstream end. Only for \(\epsilon>1\) do we need to prove \(\mathfrak a\ge a_{\rm L}\). Suppose \(R\le a\) for some \(0<a<\min(\epsilon-1,1)\). On the limiting curve for \(0<t\le T\) with sufficiently small fixed \(T\) we have
\[
0<c\le\varphi-\delta-M=Gt/\rho\le\epsilon+2.
\]

The lower bound uses \(\varphi-\delta\ge\epsilon V-\delta=\epsilon-1+O(t)\) and \(M\le a\). Hence \(\eta(t)\le C t\). On the other hand, integration of \eqref{eq:20.5} from \(t\) to \(T\) gives \(\eta(T)\le\eta(t)(T/t)^a\le CT^a t^{1-a}\to0\), a contradiction. Thus \(\mathfrak a\ge a_0\). This and Section~\hyperref[sec:20.3]{20.3} prove Theorem~\hyperref[result:20.1]{20.1}.\qed

\Needspace{5.3\baselineskip}

\subsection{The optimal constant over a family of coefficients}\label{sec:20.5}

The endpoint parametrization in Section~\hyperref[sec:20.3]{20.3} gives, for all \(0<d<2\),
\begin{equation*}
a_{\rm R}=f_\epsilon(s),\qquad
 f_\epsilon(s)=\frac{(\epsilon+s-1)(2-s)(\epsilon+s)}{s^2+(4-s)\epsilon}.
\tag{20.12}\label{eq:20.12}
\end{equation*}

For fixed \(0<s<2\) and \(\epsilon+s\ge1\) this expression is increasing in \(\epsilon\). Indeed, \(s^2+(4-s)\epsilon-(4-s)(\epsilon+s-1)=2s^2-5s+4>0\).

If \(\epsilon\le1\) then \(a_{\rm L}=0,\ a_{\rm R}\le f_1(s)\). Set \(x=s-1\). We have
\[
f_1(s)=\frac{2+x-2x^2-x^3}{4+x+x^2}
       =\frac12+\frac{x-5x^2-2x^3}{2(4+x+x^2)}.
\]

For \(-1<x\le0\) the upper bound is \(1/2\). On \(0<x<1\) the numerator of the derivative is \(2-20x-15x^2-2x^3-x^4\), with a unique positive root \(x_*\) in \((0,1/8)\). Substituting the endpoints \(0.09337554114,\ 0.09337554115\) for \(x\) gives opposite signs of the quartic. Inserting the resulting interval into the first expression gives the two rational bounds following \eqref{eq:20.3}.

For this family, the case \(\epsilon\le1\) of the general upper bound in Section~\hyperref[sec:20.3]{20.3} gives \(\mathfrak a\le\max(1/2,a_{\rm R})\le a_*\) directly. Conversely, take \(\epsilon=1,\ s=1+x_*,\ g=2s/(2-s^2)>2\). The endpoint equation holds and the downstream construction yields \(\mathfrak a\ge a_{\rm R}=a_*\). This proves Theorem~\hyperref[result:20.2]{20.2} without using the coefficient table in Section~\hyperref[sec:20.3]{20.3}.\qed

There is also a short comparison for \eqref{eq:14.1}. For \(\epsilon\le5/4\),
\[
\begin{aligned}
 &\tfrac35(s^2-5s/4+5)-(s+1/4)(2-s)(s+5/4)\\
 &\qquad=(s-1)^2(s+21/10)-19(s-1)/80+3/80>0.
 \end{aligned}
\]

In the last step replacing \(s+21/10\) by \(21/10\) leaves a strictly positive quadratic. Thus the second range of \eqref{eq:14.1} also permits \(3/5\). For \(g\ge2,\ \epsilon\le3\) the denominator of \(a_{\rm R}\) in \eqref{eq:20.1} minus its numerator equals
\[
(1-d)s+r+d(1-\epsilon/2)>0,
\]
since \(r>1/2\) for \(\epsilon>2\). This also recovers the bound one in the third range.

Fix \(\epsilon\ge1\) and allow arbitrary \(g>0\). Let \(s_{\max}>0\) satisfy \(s_{\max}^2+(\epsilon-1)s_{\max}=2\epsilon\). Then
\[
\sup_{g>0}\mathfrak a(g,1/\epsilon)
       =\max\{a_{\rm L},\ \max_{0\le s\le s_{\max}} f_\epsilon(s)\}.
\]

Indeed, \(s\) runs over \((0,s_{\max})\), with the endpoints included by continuity. Taking \(s=1\) gives \(f_\epsilon(1)\ge1/2\), so the term \(1/2\) in the upper bound of Theorem~\hyperref[result:20.1]{20.1} may be dropped.

\Needspace{5.3\baselineskip}

\subsection{An interior test for the optimal constant}\label{sec:20.6}

This subsection concerns only
\[
0<g<2,\quad \nu<1+g,\quad a_0<1/2.
\]

Thus \(1<d<2,\ 0<G<1,\ \epsilon<3/2\). Given \(a_0<a<1/2\) we ask whether \(\mathfrak a(g,\nu)\le a\). The test below requires at most one value of the profile in \eqref{eq:20.5}. Again suppress the limiting subscript \(\infty\).

\begin{statement}{20.3}{Proposition 20.3 (revised)}
With \(Q_a\) as in \eqref{eq:20.9}, set
\begin{equation*}
\begin{aligned}
   \eta_c&=(1+\sqrt{1+4a\epsilon})/2-\epsilon,\\
   \Pi_a(\eta)&=\frac{G}{2s}(s-\eta)Q_a(\eta)
                     +\eta\{X(X-1)-a\epsilon\}B_a(s).
 \end{aligned}
\tag{20.13}\label{eq:20.13}
\end{equation*}

If \(s\le\eta_c\) or if \(\Pi_a\) is nonnegative on \((\eta_c,s)\), then \(\mathfrak a\le a\). Otherwise \(\Pi_a\) has exactly two distinct roots in this interval. Denote the smaller by \(\eta_1\). Set
\[
t_1=\frac{\eta_1 C_a(\eta_1)}
                 {\Gamma(\eta_1)+\eta_1C_a(\eta_1)}.
\]

Then
\begin{equation*}
\boxed{\quad \mathfrak a(g,\nu)\le a
               \quad\Longleftrightarrow\quad \eta_\infty(t_1)\le\eta_1 .\quad}
\tag{20.14}\label{eq:20.14}
\end{equation*}

If \(\mathfrak a>a_0\), the limiting ratio \(R\) attains its global maximum at exactly one interior point.

\end{statement}

\proofstart{Proof}
As \(t\downarrow0\) we have \(\eta\to(1-\epsilon)_+\). Indeed, \(\eta\) is monotone and lies above the positive root corresponding to \(M=0\), which tends to \((1-\epsilon)_+\). A larger limit would give a strictly positive limit for \(M\) and \eqref{eq:20.5} would force \(\eta\to0\), a contradiction. Thus for \(\epsilon<1\) we have \(R\to0\). For \(\epsilon\ge1\) the bound \(M\le\varphi-\delta\) gives \(\limsup R\le\epsilon-1\). Both endpoint bounds at the left are strictly below \(a\). At the other end we already have \(R\to a_{\rm R}<a\).

Here \(\eta_c\) is the unique positive zero of \(C_a\) and \(\eta_c>(1-\epsilon)_+\), since \(a>(\epsilon-1)_+\) and \(C_a\) is strictly increasing. For \(\eta\le\eta_c\), \eqref{eq:20.7} gives \(R<a\). We need only treat the case \(\eta_c<s\). By \eqref{eq:20.10},
\[
 \Pi_a=X\{A_a\Gamma+\eta C_a B_a\}.
\]
In particular \(\Pi_a(\eta_c)>0\), since \(A_a(\eta_c)=a\eta_c\,\partial_\eta C_a(\eta_c)>0\). Also \(\Pi_a(s)>0\), since \(C_a(s)>0\) and \(a>a_{\rm R}\). In \eqref{eq:20.9} the leading term of \(Q_a\) is \((d/G)s\eta^3\). Thus \eqref{eq:20.13} is a quartic with leading coefficient \(-d/2\), so it has a root beyond \(s\). The number of roots in \((\eta_c,s)\), counted with multiplicity, is even and at most three. A negative interior value therefore gives exactly two simple roots, with the sign pattern \(+,-,+\).

Use \(\eta\) as independent variable on the strictly increasing limiting curve. Apply \eqref{eq:20.7} and \eqref{eq:20.8} at each point, taking the constant subscript equal to the value of \(R\) at that point. As \(\eta'=\eta R qh\), we obtain
\begin{equation*}
\begin{aligned}
 R'&=hA_R+tB_R,\qquad \frac{t}{h}=\frac{\eta C_R}{\Gamma},\\
 \frac{dR}{d\eta}
     &=\frac{\Pi_R(\eta)}{\epsilon\eta R\Gamma(\eta)}
       =:\mathcal G(\eta,R).
\end{aligned}
\tag{20.15}\label{eq:20.15}
\end{equation*}
On every compact interior interval \(R,\eta,\Gamma>0\), so
\[
 \frac{d(R-a)}{d\eta}=b_*(\eta)(R-a)+\mathcal G(\eta,a),
 \qquad b_*=\int_0^1\partial_2\mathcal G(\eta,a+v(R-a))\,dv .
\]
Multiplying \(R-a\) by \(\exp(-\int b_*)\) gives a function whose derivative has the sign of \(\Pi_a\). Choose the interval to start at \(\eta_c\) and end sufficiently near \(s\), where \(R<a\). If \(\Pi_a\ge0\) throughout, the product is nondecreasing and negative at its right endpoint. With two simple roots the product increases, decreases and increases again, so it suffices to check its sign at \(\eta_1\). At that point \eqref{eq:20.7} gives
\[
 q(R-a)=C_a(\eta_1)-\frac{t}{1-t}\frac{\Gamma(\eta_1)}{\eta_1}.
\]
Thus \(R\le a\) at \(\eta_1\) if and only if the time \(t\) when \(\eta=\eta_1\) is at least \(t_1\). By strict monotonicity this means exactly \(\eta_\infty(t_1)\le\eta_1\), proving \eqref{eq:20.14}.

For every \(a_0<a<1/2\) the strict superlevel set \(\{t:R(t)>a\}\) is therefore empty or an interval. If \(\mathfrak a>a_0\), the upper limits at both ends are strictly smaller than the supremum, which is attained in the interior. Two distinct maximizers would force a constant interval between them by taking \(a\uparrow\mathfrak a\). This is impossible by \eqref{eq:20.15}, since the leading coefficient of \(\Pi_{\mathfrak a}\) is nonzero.\qed

\Needspace{5.3\baselineskip}

\subsection{An example requiring an interior comparison}\label{sec:20.7}

Take \(g=6/17,\ \nu=1\). Then
\[
d=17/10,\quad G=3/10,\quad s=1/3,\quad r=3/4,\quad
 a=a_{\rm R}=10/51,\qquad a_{\rm L}=0.
\]

In this case \(B_a(s)=0\). By \eqref{eq:20.7},
\(B_a(\eta)=(s-\eta)(1-aG+ar/X)\).
We have \(C_a(s)=19/102\) and \(A_a(s)=-803/10404\). Hence along the limiting curve, using \(R\to a\) in \eqref{eq:20.15},
\[
 \lim_{t\uparrow1}\frac{hA_a+tB_a}{h}
   =A_a(s)+\frac{2s C_a(s)}{G(s+2\epsilon/s)}
            \left(1-aG+\frac{ar}{\epsilon+s}\right)
   =-\frac{22}{2601}.
\]
Taking the divided difference in the subscript of \(hA_R+tB_R\), with the derivative at equality, gives
\[
 (R-a)'=k(\xi)(R-a)+hA_a+tB_a,\qquad
 k(\xi)\longrightarrow K+r=17/10 .
\]
Indeed \(\partial_a B_a(s)=K+r\) and \(h\to0\). Integrate from the right as in Section~\hyperref[sec:20.4]{20.4} and divide by \(h(\xi)\). Since \(h'/h=-qt\), the factor \(h(\xi+v)/h(\xi)\) is at most one for \(v\ge0\) and tends to \(e^{-rv}\) at each fixed \(v\). The source divided by \(h\) is bounded near the end, and \(k\) is bounded below by a positive constant there. Dominated convergence therefore gives
\[
 \lim_{t\uparrow1}\frac{R-a}{h}
       =\frac{22}{2601(17/10+3/4)}=\frac{440}{127449}>0.
\]
In particular \(R>a\) sufficiently far to the right on the limit. Fix any \(t<1\) in this range and use Section~\hyperref[sec:20.2]{20.2} to transfer the strict inequality to a finite wave with positive endstates. Thus
\[
10/51<\mathfrak a(6/17,1)\le1/2.
\]

The quantity compared here is the sharp constant for the profile slope. Failure of the endpoint formula leaves the \hyperref[result:main]{main theorem} unchanged.

\Needspace{7\baselineskip}
\paragraphhead{The revised test on the two examples from the errata}
Both thresholds rejected by the counterexamples to v1.0.0 also fail the new test, now at its own smaller root. We verify this directly. In each row below \(\nu=1\). Put \(y=\eta\) and \(v=50(y-57/250)/3\). For the two rows respectively set
\[
 L_1(y)=\frac{49}{250}+\frac{1/3-y}{20}-\frac35(1/3-y)^2,\qquad
 L_2(y)=\frac{17367-8v-1018v^2+191v^3}{10^5}.
\]
Write \(L=L_i\) in row \(i\) and \(E=yL\Gamma\,dL/dy-\Pi_L(y)\), evaluating the subscript at \(L(y)\). The last three entries are lower bounds on the normalized Bernstein coefficients of \(L\) on \([\ell,s]\), \(L-a\) on \([\ell,u]\) and \(E\) on \([\ell,s]\), respectively, scaled by \(10^{10}\) and rounded down.
\begin{center}
\begin{tabular}{@{}crrrrrrrr@{}}
\toprule
\(i\)& \(g\)& \(s\)& \(a\)& \(1000\ell\)& \(1000u\)& \(L\)& \(L-a\)& \(E\)\\
\midrule
1 & \(6/17\) & \(1/3\)& \(197/1000\)&287&288&1960000000&286000&30102\\
2 & \(14/47\)& \(2/7\)& \(3473/20000\)&227&228&1658738173&184967&9501\\
\bottomrule
\end{tabular}
\end{center}
Here \(C_a(\ell)>0\), \(\Pi_a(\ell)>0>\Pi_a(u)\), \(\Pi_a(s)>0\) and \(L(s)<a_{\rm R}<a\). These are rational substitutions. To reproduce the table, write each polynomial on \([p,q]\) as \(\sum_{j=0}^n c_j x^j\) with \(y=p+(q-p)x\). Take the minimum over \(0\le k\le n\) of \(\sum_{j\le k}c_j\binom{k}{j}/\binom{n}{j}\). Use degrees \(2,2,5\) and \(3,3,8\), respectively. See \filetag{17}{\texttt{audit/profile.py}}.

The smaller root \(\eta_1\) lies in \((\ell,u)\) by the root count in Section~\hyperref[sec:20.6]{20.6}. At a contact with \(L\), equation \eqref{eq:20.15} gives \(d(R-L)/dy=-E/(yL\Gamma)<0\). As \(R-L\) has a positive limit at \(s\), it stays positive down to \(\ell\). Hence \(R(\eta_1)>L(\eta_1)>a\), where \(R\) is viewed as a function of \(y\). Thus \(\eta_\infty(t_1)>\eta_1\) in both cases.
\unsection{Computational index}\label{sec:calculations}

\noindent
The \ArchiveLink{verification archive}{verification archive (ZIP)} contains the sources, input tables and logs. The tests use outward rounding or exact polynomial arithmetic. Sections~\ref{sec:6} and~\ref{sec:11} explain how the local tests give a bound on a continuous interval. Sections~\ref{sec:12}--\ref{sec:15} treat the full profile. Section~\ref{sec:16} gives alternative arguments.

\paragraphhead{File index}
Paths are relative to the directory described on page~\pageref{app:files}. For the checks and commands see \S\ref{sub:H2}--\ref{sub:H3} or \fileref{verification.md}.

\begingroup
\small\raggedright
\begin{description}[font=\normalfont\small\bfseries,style=multiline,leftmargin=6.3em,
                    labelwidth=5.8em,itemsep=.33em,parsep=0pt]
\item[Section~\ref{sec:3}] \phantomsection\label{supp:1}\fileref{checks/energy\_table.py},
\phantomsection\label{supp:2}\fileref{logs/energy\_table\_all.txt},
\phantomsection\label{supp:3}\fileref{checks/energy.cs},
\phantomsection\label{supp:4}\fileref{checks/energy.plan}.
\item[Section~\ref{sec:7}] \phantomsection\label{supp:5}\fileref{checks/sonic\_left.cs},
\phantomsection\label{supp:6}\fileref{checks/sonic.plan},
\phantomsection\label{supp:7}\fileref{checks/sonic\_right.cs},
\phantomsection\label{supp:8}\fileref{checks/verify.ps1}.
\item[Section~\ref{sec:8}] \phantomsection\label{supp:9}\fileref{checks/inlet\_start.cs},
\phantomsection\label{supp:10}\fileref{checks/inlet\_body.cs},
\phantomsection\label{supp:11}\fileref{checks/inlet.plan}.
\item[Section~\ref{sec:9}] \phantomsection\label{supp:12}\fileref{checks/small.plan},
\phantomsection\label{supp:13}\fileref{checks/small\_left.cs},
\phantomsection\label{supp:14}\fileref{checks/small\_right.cs},
\phantomsection\label{supp:15}\fileref{checks/edge.plan},
\phantomsection\label{supp:16}\fileref{checks/edge\_left.cs},
\phantomsection\label{supp:17}\fileref{checks/edge\_right.cs}.
\item[Section~\ref{sec:10}] \phantomsection\label{supp:18}\fileref{checks/thin\_s2.cs},
\phantomsection\label{supp:19}\fileref{checks/thin\_e.cs},
\phantomsection\label{supp:20}\fileref{checks/thin.plan}.
\item[Section~\ref{sec:11}] \phantomsection\label{supp:21}\fileref{checks},
\phantomsection\label{supp:22}\fileref{checks/outlet.plan},
\phantomsection\label{supp:23}\fileref{checks/fast.plan},
\phantomsection\label{supp:24}\fileref{checks/transition.plan},
\phantomsection\label{supp:25}\fileref{checks/arc.cs},
\phantomsection\label{supp:26}\fileref{checks/transition.cs},
\phantomsection\label{supp:27}\fileref{checks/outlet.cs},
\phantomsection\label{supp:28}\fileref{checks/product.txt},
\phantomsection\label{supp:29}\fileref{checks/coverage.py},
\phantomsection\label{supp:30}\fileref{logs/coverage\_normal.txt},
\phantomsection\label{supp:31}\fileref{logs/normal},
\phantomsection\label{supp:32}\fileref{logs/coverage\_triple.txt}.
\item[Section~\ref{sec:12}] \phantomsection\label{supp:33}\fileref{checks/smooth\_a.cs},
\phantomsection\label{supp:34}\fileref{checks/smooth\_c.cs},
\phantomsection\label{supp:35}\fileref{checks/smooth\_b.cs},
\phantomsection\label{supp:36}\fileref{checks/smooth\_d.cs},
\phantomsection\label{supp:37}\fileref{checks/smooth.plan}.
\item[Section~\ref{sec:13}] \phantomsection\label{supp:38}\fileref{audit/comparison.py},
\phantomsection\label{supp:39}\fileref{checks/bernstein.py},
\phantomsection\label{supp:40}\fileref{logs/bernstein\_A.txt},
\phantomsection\label{supp:41}\fileref{logs/bernstein\_B.txt},
\phantomsection\label{supp:42}\fileref{logs/bernstein\_C.txt},
\phantomsection\label{supp:43}\fileref{logs/bernstein\_D.txt},
\phantomsection\label{supp:44}\fileref{logs/bernstein\_S.txt},
\phantomsection\label{supp:45}\fileref{checks/coefficients.py},
\phantomsection\label{supp:46}\fileref{checks/identity.py},
\phantomsection\label{supp:47}\fileref{logs/coefficients\_A.txt},
\phantomsection\label{supp:48}\fileref{logs/identity\_A.txt},
\phantomsection\label{supp:49}\fileref{logs/coefficients\_B.txt},
\phantomsection\label{supp:50}\fileref{logs/identity\_B.txt},
\phantomsection\label{supp:51}\fileref{logs/coefficients\_C.txt},
\phantomsection\label{supp:52}\fileref{logs/identity\_C.txt},
\phantomsection\label{supp:53}\fileref{logs/coefficients\_D.txt},
\phantomsection\label{supp:54}\fileref{logs/identity\_D.txt},
\phantomsection\label{supp:55}\fileref{logs/coefficients\_S.txt},
\phantomsection\label{supp:56}\fileref{logs/identity\_S.txt}.
\item[Section~\ref{sec:14}] \phantomsection\label{supp:57}\fileref{checks/middle.cs},
\phantomsection\label{supp:58}\fileref{checks/middle.plan},
\phantomsection\label{supp:59}\fileref{logs/normal/gas\_1\_0.txt},
\phantomsection\label{supp:60}\fileref{logs/normal/gas\_1\_1.txt},
\phantomsection\label{supp:61}\fileref{logs/normal/gas\_1\_2.txt},
\phantomsection\label{supp:62}\fileref{logs/normal/gas\_1\_3.txt},
\phantomsection\label{supp:63}\fileref{logs/normal/gas\_0\_0.txt},
\phantomsection\label{supp:64}\fileref{logs/normal/gas\_0\_1.txt},
\phantomsection\label{supp:65}\fileref{logs/normal/gas\_0\_2.txt},
\phantomsection\label{supp:66}\fileref{logs/normal/gas\_0\_3.txt}.
\item[Section~\ref{sec:15}] \phantomsection\label{supp:67}\fileref{checks/low\_0.cs},
\phantomsection\label{supp:68}\fileref{checks/low\_1.cs},
\phantomsection\label{supp:69}\fileref{checks/low.plan},
\phantomsection\label{supp:70}\fileref{logs/normal/low\_0.txt},
\phantomsection\label{supp:71}\fileref{logs/normal/low\_1.txt}.
\item[Section~\ref{sec:16}] \phantomsection\label{supp:72}\fileref{checks/halfplane.py},
\phantomsection\label{supp:73}\fileref{logs/halfplane\_full.txt},
\phantomsection\label{supp:74}\fileref{checks/direct.cs},
\phantomsection\label{supp:75}\fileref{checks/direct.ps1},
\phantomsection\label{supp:76}\fileref{logs/direct.txt},
\phantomsection\label{supp:77}\fileref{audit/correction.py},
\phantomsection\label{supp:78}\fileref{audit/cone.py},
\phantomsection\label{supp:79}\fileref{audit/example.py}.
\item[Section~\ref{sec:20}] \filetag{17}{\fileref{audit/profile.py}}, \filetag{87}{\fileref{audit/interpolate20.py}}, \filetag{88}{\fileref{audit/coefficients20.csv}}.
\end{description}
\endgroup

\paragraphhead{Verification and scope}
Each of three arithmetic modes covers 95 rows and 3,890 initial boxes, of which 3,830 are logged individually. Each gives 35,010,350 accepted leaves. The modes share formulas and branching logic. The reductions, coverage and implementation require mathematical review alongside the replay.

\Needspace{8\baselineskip}
\unsection{Acknowledgments}\label{sec:thanks}
\noindent
The project initiator gratefully acknowledges the generations of mathematicians
who developed the theory of viscous shock waves. In particular, Humpherys and Zumbrun~\cite{HZ} established spectral
stability for small shocks. Humpherys, Lyng and Zumbrun~\cite{HLZ} derived
high-frequency bounds and computed the Evans function for ideal-gas shocks.
Humpherys~\cite{H} studied the strong-shock limit. The introduction specifies
the scope of each result.

The initiator also thanks the researchers and engineers who developed
Danus, the GPT models and Codex. Their work made it possible to explore
the problem and produce the candidate proof described in
\hyperref[sec:contributions]{Contributions and provenance}.
\clearpage
\markboth{References}{}
\phantomsection

\clearpage
\thispagestyle{plain}
\markboth{Appendices and verification guide}{}
\phantomsection\label{app:overview}
\pdfbookmark[0]{Mathematical appendices and verification guide}{appendices}
\addtocontents{toc}{\protect\setcounter{tocdepth}{-1}}
\begin{center}
{\LARGE\bfseries Mathematical appendices and verification guide\par}
\vspace{.62em}
{\small
  \hyperref[result:main]{Main theorem}\enspace\textperiodcentered\enspace
  \hyperref[main:toc]{Contents}\enspace\textperiodcentered\enspace
  \hyperref[sec:17.1]{Proof of the theorem}\enspace\textperiodcentered\enspace
  \hyperref[sec:calculations]{Computational index}}
\end{center}
\noindent
Appendices A--G give the calculations behind the adjoint flux, a second proof
of the frozen trace bounds and the algebraic details of the finite tests.
Appendices H and I explain how to reproduce the computations and locate their
inputs. Numbered sections and equation labels refer to the main text unless
a local label is specified.

\par\bigskip
\newcommand{\aprow}[2]{%
  \par\noindent\hyperref[ap:#1]{\textbf{#1}\hspace{.9em}#2}\nobreak
  \leaders\hbox to .63em{\hss{\color{running}\small.}\hss}\hfill\nobreak
  \makebox[2.3em][r]{\pageref{ap:#1}}\par\vspace{.42em}}
\begingroup
\aprow{A}{Algebra of the flux and the four-by-four matrices}
\aprow{B}{A complex-analytic proof of the frozen trace bounds}
\aprow{C}{Checking two weights directly from the integrated equations}
\aprow{D}{From the adjoint flux to the slopes in the interval programs}
\aprow{E}{Slope formulas and completion of squares near the endpoints}
\aprow{F}{Differentiating the flux and checking the seven interval programs}
\aprow{G}{Coefficients of two determinants and integer division}
\aprow{H}{Verification guide}
\aprow{I}{File index}
\endgroup
\medskip
\smallhead{Reading the argument.}
Compare the matrix entries in Appendix~\ref{ap:A} with the flux identity
\eqref{eq:4.2} and the slope condition \eqref{eq:6.8}.
Appendices~\ref{ap:B} and~\ref{ap:C} can be read independently.
Appendices~\ref{ap:D}--\ref{ap:G} identify the inequalities implemented
for each parameter range.
\smallhead{Checking the calculations.}
Section~\ref{sub:H1} distinguishes the short checks from a full replay.
Section~\ref{sub:H2} gives the commands. The table in
\S\ref{sub:H3} relates the programs to the proof. For the analytical
reductions and their implementation, see \S\ref{sub:H5}.
A successful replay checks the stated arithmetic tests. The complete
argument awaits independent review.

\archivepanel

\smallhead{Using the archive.}
Extract the ZIP and open \texttt{README.md} in the \texttt{ideal-gas-shocks}
directory. All paths in the \hyperref[ap:I]{file index} are relative to that
directory. The archive also contains Appendices A--H as Markdown files.
\smallhead{Provenance.}
See \hyperref[sec:contributions]{Contributions and provenance} on
page~\pageref{sec:contributions} and the
\hyperref[sec:thanks]{Acknowledgments} on page~\pageref{sec:thanks}.

\clearpage
\appendix
\setlist{leftmargin=1.8em,labelsep=.55em,parsep=.1em,itemsep=.35em,topsep=.4em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\setlength{\LTpre}{.8\baselineskip}
\setlength{\LTpost}{.8\baselineskip}
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\fancyhead[CE]{\footnotesize\color{running}\textsc{\hyperref[app:overview]{Mathematical appendices and verification guide}}}
\setcounter{secnumdepth}{2}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.4ex \@plus .2ex}%
  {\normalfont\large\bfseries\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -.7ex \@minus -.2ex}{.95ex \@plus .2ex}%
  {\normalfont\normalsize\bfseries\raggedright}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-2ex \@plus -.5ex \@minus -.2ex}{.9ex \@plus .2ex}%
  {\normalfont\normalsize\itshape\raggedright}}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname\quad}
\makeatother
\entryheading{Algebra of the flux and the four-by-four matrices}{Flux and matrix entries}\label{ap:A}

There are two separate algebraic questions. Does differentiating the flux along the linear system give the stated quadratic form? After substitution of the weights, how does this form give the matrices tested in each section? This appendix treats the identities. See the \hyperref[ap:H]{verification guide} for positivity, admissible weights and parameter coverage.

\Needspace{5.2\baselineskip}
\subsection{Treating the primitive as a separate component}\label{sub:A1}

Write \(A=A_r,\ B=B_r,\ Q=q_r,\ Y=y_0,\ E_0=\epsilon E\) and use a prime for the spatial derivative. Temporarily allow \(R\) as a sixth independent complex component and prescribe

\[
\begin{aligned}
 A'&=-VQ-gU\psi,& B'&=-zQ-E_0Y-\lambda B,\\
 \psi'&=eY,&Q'&=(z-V)Q+(egz+E_0)Y+\lambda(A+B),\\
 Y'&=Q-eY-\lambda\psi,& R'&=U(A+B-H\psi).
 \end{aligned}
\]

Let \(\mathcal B\) denote the right side of \hyperref[eq:4.2]{(4.2)} in \hyperref[sec:4]{Section 4} and put \(r=-\Re\lambda,\ X_0=\beta B+\ell\psi\). In \(U\mathcal B\) first use

\[
U/d_U=V,\qquad U/W=e,\qquad UH/V=E_0 .
\]

Direct differentiation of \hyperref[eq:4.1]{(4.1)}, before imposing \(U(Q+HY)=\lambda R\), gives

\[
\begin{aligned}
 \Phi'={}&U\mathcal B+r(m|A|^2+n_B|B|^2+C|\psi|^2)\\
 &+(\ell-\alpha V-\beta z)[R,Q+HY]
     +[R,-\lambda X_0]-U[Q+HY,X_0].
 \end{aligned}\tag{I}
\]

Here \([X,Y]=\Re(X\bar Y)\). For a solution satisfying \(U(Q+HY)=\lambda R\) we have

\[
[R,Q+HY]=-r|R|^2/U,\qquad
 [R,-\lambda X_0]=U[Q+HY,X_0]+2r[R,X_0].
\]

Dividing (I) by \(U\) gives \hyperref[eq:4.2]{(4.2)} plus \hyperref[eq:16.1]{(16.1)} in \hyperref[sec:16]{Section 16}. To check propagation of the constraint, substitute \(U'=(V-z-H)U\) and \(H'=(H+e-V+z)H-egz-E_0\) into the derivative of \(U(Q+HY)\).

\smallhead{Full coefficient comparison.}Two functions in \filetag{40}{\texttt{flux.py}} evaluate \(2\Phi'\) by the product rule and by (I), respectively. Each complex number is a pair of integers. The expressions have the following structure.

\begin{enumerate}
\item In the nine variables \(z,V,U,e,g,H,E_0,\Re\lambda,\Im\lambda\) the degree in each variable is at most one and the total degree is at most three. There are no denominators. The identity holds even if one drops the relations among these quantities.
\item The expressions are jointly linear in \(\alpha,\beta,s_p,\ell,c_R,m_0,m,n_B,X,C,f\) and their \(z\) derivatives taken together. The program uses \(\partial_\xi=U\partial_z\).
\item Both are Hermitian forms in the six complex components.
\end{enumerate}

For the first group it suffices to test binary vectors of weight at most three. There are \(1+9+36+84=130\) such vectors. The coefficient of the monomial with support \(S\) is \(\sum_{T\subseteq S}(-1)^{|S|-|T|}P({\bf1}_T)\). For the second group take 22 unit vectors. For the third take \(e_i,e_i+e_j,e_i+\mathrm i e_j\), with \(j<i\) in the last two types. These 36 vectors determine all coefficients by polarization. Thus the \filetag{77}{102,960 comparisons} suffice for (I). The interpolation nodes need not correspond to admissible shocks.

\Needspace{5.2\baselineskip}
\subsection{The ten common entries}\label{sub:A2}

Assume \(m=m_0>0,\ \alpha_z=\beta_z=k\) with constant slope, and take \((s_p)_z=g\alpha-kH,\ c_R=k-\chi\). Define the real row vectors

\[
\begin{gathered}
  a_B=\beta+(Vm-zn_B)/U,\qquad a_\psi=gm+\ell+(C-VX)/U,\\
  v=(-m_z,a_B,a_\psi,0),\qquad w=(\chi,\chi,-H\chi,D_\ell),\qquad
  D=(A,B,\psi,Y)^\top .
 \end{gathered}
\]

Write \(2M^0\) in the form

\[
\begin{pmatrix}
 m_z+2\alpha&\alpha+\beta-m_z&X_z-gm+s_p-\alpha H&(X-gzm)e/U+\ell\\
 *&(n_B)_z+2\beta&gm+s_p-\beta H&\ell+(\beta-n_B/V)H\\
 *&*&f_z-2gX-2Hs_p&(f-C)e/U+C_z\\
 *&*&*&2Ce/U
 \end{pmatrix}.
\]

Equation \hyperref[eq:4.2]{(4.2)} gives

\[
\mathcal B=D^*M^0D+(Vm/U)|Q|^2+[Q,vD]+(\chi_z/2)|R|^2+[R,wD].
\]

For \(\chi_z>0\) this becomes

\[
\begin{aligned}
 &\frac{Vm}U\left|Q+\frac{U}{2Vm}vD\right|^2+
 \frac{\chi_z}2\left|R+\frac{wD}{\chi_z}\right|^2\\
 &+ D^*\left(M^0-\frac{U v^\top v}{4Vm}-\frac{w^\top w}{2\chi_z}\right)D .
 \end{aligned}\tag{II}
\]

If \(\chi=\chi_z=D_\ell=0\), omit both terms involving \(w,R\). The frequency occurs only in the remainder in (I) and the constraint defining the primitive.

\Needspace{5.2\baselineskip}
\subsection{Sections 6--11}\label{sub:A3}

Here \(a_B=\beta+1-\mu,\ a_\psi=0\). Set

\[
K=\chi^2/\chi_z,\qquad J_R=\chi D_\ell/(g\chi_z),\qquad
 K_2=D_\ell^2/(g^2\chi_z).
\]

If (II) has no term from the primitive, set all three coefficients to zero. With \(\mathcal D=A+B-H\psi\) the last deduction is exactly

\[
(K/2)|\mathcal D|^2+gJ_R[\mathcal D,Y]+(g^2 K_2/2)|Y|^2 .
\]

\begingroup\small
\begin{longtable}{@{}L{174pt}C{56pt}C{60pt}C{90pt}@{}}
\toprule
\bfseries Weights & \bfseries \(K\) & \bfseries \(J_R\) & \bfseries \(K_2\)\\
\midrule
\endhead
\bottomrule\endfoot
Sections 6--8 and 10--11 & \(w_0K_s\) & \(K_s l\) & \(K_s l^2/w_0\)\\
Section 9, left interval & 0 & 0 & 0\\
Section 9, right interval & \(\omega\) & \(\eta L_y\) & \(\eta^2 L_y^2/\omega\)\\
\end{longtable}
\endgroup

The first row follows from \(\chi=w_0\sigma/h,\ D_\ell=g\sigma l/h\). Any enlargement of \(K_s\) must apply to the entire square. In the tail of Section 8 take \(\sigma=b/V\), so \(K_s=b/(V+h)\). The third row uses \(\ell=0,\ \chi=\omega/h,\ hD_\ell/g=\eta L_y\).

Scale the last two coordinates using \(\Lambda^2=2gb,\ u=g^2/\Lambda^2\). Divide each of the last two rows and columns by \(\Lambda\). Use \(X_g=X/g\) and \(C_D=C_s-Pm/(2b)\). After removing the common factor \(\sqrt u/2\) from the two columns of \hyperref[eq:4.11]{(4.11)} we obtain

\[
\begin{aligned}
 P_1&=(X_g)_z-m-s_1-\alpha A_H+K A_H,&
 P_2&=m-s_1-(\beta-K)A_H,\\
 Y_1&=2bC_D/(VW)+(1+\epsilon)l-J_R,&
 Y_2&=l+(\beta-\mu)A_H-J_R.
 \end{aligned}
\]

On the right interval of Section 9 differentiate the first expression directly with \(\ell=0\). On the other pieces one may use \hyperref[eq:4.3]{(4.3)}. For example, take \(m=m_b+\Delta m\) while keeping \(C_s\) fixed. The increment of \(X_g\) is \(U\Delta m/V\). Since \((U/V)_z=1-p_z\), the increment of \(P_1\) is \(U(\Delta m)_z/V-p_z\Delta m\). This accounts for the sign in \hyperref[eq:6.3]{(6.3)}. Taking the Schur complement of the acoustic block leaves the two-by-two matrix

\[
\begin{pmatrix}
 \big((F_s)_z-L_x\big)/2&T_y/2\\ T_y/2&D_y/4
 \end{pmatrix},
\]

where

\[
\begin{aligned}
 D_y&=4C_s/W-u\{Q(Y_*,Y_*)+2K_2\},\\
 T_y&=(F_s-C_s)/W+(C_s)_z+u\{A_HJ_R-Q(P_*,Y_*)/2\},\\
 L_x&=u\{2X_g-2A_Hs_1+K A_H^2+Q(P_*,P_*)/2\}.
 \end{aligned}\tag{III}
\]

Here \(Q(\cdot,\cdot)\) denotes the bilinear form of \hyperref[eq:4.10]{(4.10)}. The same letter in \(Q=q_r\) denotes an adjoint component. Positive definiteness requires and follows from \(D_y>0,\ (F_s)_z>L_x+2T_y^2/D_y\).

\smallhead{Three rescalings.}At the tail in Section 6 multiply both \(D_y,T_y\) by \(W\). The last term becomes \(2\widetilde T^2/(W\widetilde D)\). For \hyperref[eq:6.7]{(6.7)} write both \(Y_*,l\) as \(w_-/g\) times new quantities. From \(W=gv\Omega/w_H,\ w_-w_+=w_H\) we get the two factors

\[
Wu(w_-/g)^2=\Omega v w_-/(2bw_+),\qquad
      Wu w_-/g=\Omega g v/(2bw_+).
\]

Section 9 sets \(Y_*=\eta Y_*^{(9)}\). Inserting the last two rows of the table into (III) gives \(D_y=2\eta D_y^{(9)},\ T_y=\eta D_{xy}\). Thus the corresponding term is \(\eta D_{xy}^2/D_y^{(9)}\). Section 10 takes

\[
\mathcal D=WD_y,\quad\mathcal T=M_0T_y/a,\quad
 \mathcal P=Lv_0((F_s)_z-L_x),\quad M_0=Lm_0 .
\]

Since \(W=LR_s/a\) we have \(2Lv_0T_y^2/D_y=2v_0aR_s\mathcal T^2/(m_0^2\mathcal D)\). These transformations require positive denominators on the actual open profile. At zero endpoints in the closed interval enclosures, use the finite formulas or limits of the corresponding section.

\Needspace{5.2\baselineskip}
\subsection{Sections 12--15}\label{sub:A4}

The script \filetag{48}{\texttt{matrices.py}} evaluates the five derivatives \(m_z,(n_B)_z,X_z,C_z,f_z\) for (II), then constructs its ten entries. It assembles a second set directly from \hyperref[eq:12.4]{(12.4)}, \hyperref[eq:13.4]{(13.4)}, \hyperref[eq:14.12]{(14.12)} and \hyperref[eq:15.4]{(15.4)}. Each comparison uses twice the matrix, in the order

\[
11,\ 12,\ 22,\ 13,\ 23,\ 33,\ 14,\ 24,\ 34,\ 44 .
\]

Here \(\chi=\chi_z=D_\ell=0\). All four sections have \(a_B=0\). The first three have \(a_\psi=0\), whereas Section 15 has \(a_\psi=-\omega\). The program checks these identities before each comparison. Set \(d=1,\ G=g/2\) in Section 12 and \(G=2-d\) in the other three sections. Take

\[
\begin{gathered}
z=dt/2,\quad V=1-z,\quad J=zj,\quad U=qJ,\\
 E=J-U,\quad
  e=q\varphi,\quad H=(1-q)\varphi,\quad \epsilon=e/V.
\end{gathered}
\]

Define \(C=VX-U(T+\ell+\omega)\) with \(\omega=0\) in the first three sections. Retain

\[
C_z=-X+VX_z-c(T+\ell+\omega)-U(T_z+\omega_z)
       -\{\varphi\ell-H(\alpha V+\beta z)-es+\epsilon\beta E\}.
\]

In Sections 12 and 13 apply a congruence, replacing the old \(A\) by \(A_{\rm new}-VY\). Sections 14 and 15 retain the original coordinates.

\smallhead{Recovering exact identities from lower bounds.}

\begin{itemize}
\item Add \(q(1-t-j)/(2dt)\) to entry (2,2) of twice the matrix in Sections 12 and 13. For \(j=(1-t)(1-w)\) this is the nonnegative term that was dropped.
\item In the last diagonal entry of Sections 13--15 restore the exact value \(1/j\). Relative to the positivity test this keeps the positive term from \(1/(1-w)-(1+w)=w^2/(1-w)\). Use \(\Gamma=q,\ \tau=\epsilon b_1\) in Section 13 and retain \(1/(\delta(1-w))=1/j\) in Section 12.
\item In the last line of \hyperref[eq:15.4]{(15.4)} when dividing by \(\nu h\), cancel the common factor \(h\) first. Here \(\nu=V/(q\varphi)\). No interval comparison endpoint enters this calculation.
\end{itemize}

\smallhead{Why finitely many interpolation nodes suffice.}First allow \(r,r_t\) as independent variables in Sections 12 and 13. In Section 14 also allow \(x,x_t\) independently. Each entry is jointly affine in these variables, so the zero vector and the unit vectors suffice. Section 15 uses the prescribed \(x_1,\omega,f_0\) and their derivatives.

Take \(L=1\) in Sections 12--14 and \(L=1-(1-t)/8\) in Section 15. After substitution of \(a_B=0,\ a_\psi=-\omega\) the expressions on both sides have the common denominator

\[
d^2G^2t^2 V^2 L\,j q\varphi .
\]

One way to check the degree bounds is to regard \(d,G,t,V,L\) as separate factors. Count only positive exponents in each monomial. Write \(T_+\) for the sum of the positive exponents of \(t,V,L\) and \(D_+\) for the corresponding sum for \(d,G,V\). For an expression take the maximum over its expanded terms. Keep both positive and negative exponents of \(q,j,\varphi\). For the degree count one may first use \(T=Gt^2/2\) or \(T=t^2L/2,\ e/U=\varphi/(zj)\), writing \(U/(2Vm)\) as \(qj/(Vt)\) or \(qjG/(VtL)\), respectively.

\begingroup\small
\begin{longtable}{@{}L{137pt}C{45pt}C{45pt}L{201pt}@{}}
\toprule
\bfseries Terms before clearing denominators & \bfseries Bound on \(T_+\) & \bfseries Bound on \(D_+\) & \bfseries Reason\\
\midrule
\endhead
\bottomrule\endfoot
\(m_z,(n_B)_z\), acoustic block and loss from completing squares & 5 & 4 & In Section 15, \(m_z=tL_*/G\) and \(\omega\) contains powers up to \(t^2\). The loss involves only quadratic products.\\
\(X,X_z,s_p,T\) & 4 & 3 & Use \(X=zT+Jx\), with \(x=Vx_1/(q\varphi)\) in Section 15.\\
\(C_z,\ (f-C)e/U,\ Ce/U\) & 7 & 6 & Keep \(\ell_z\) in the form \(U\ell_z\). The factor \(\nu\) occurs only once in Section 15.\\
\(f_z-2gX-2Hs_p\) & 8 & 6 & \(zl\) contains powers through \(t^5\). Its derivative contributes \(J(l_1)\) and \((H-Gt)zl\).\\
Additional terms from changing the \(A\) column in Sections 12 and 13 & 8 & 6 & The first row and column acquire a factor \(V\) and the first diagonal entry a factor \(V^2\). There is no extra factor \(V^2\) on the last diagonal entry.\\
Ten expanded entries & 8 & 6 & Substitute \(1-t-j\) for \((1-t)w\) first and retain only \(1/j\) as the reciprocal factor in this substitution.\\
\end{longtable}
\endgroup

For example, \(X_z=T+zT_z+(\delta-gz)x+tjx_t\) and in Sections 12--14,

\[
f_z=\delta T+VzT_z+(H-gz)(s_k-T+zl)+
       E\{gk-H/(2d)-T_z+l_1\}+cr+2U r_t/d .
\]

In Section 15 differentiate \(f=VzT-U(T+s+\omega)+\nu J f_0\) directly with \(\nu\) fixed along the profile. One may also use these expressions to check the denominators against the ten entries in (II). Apart from constants the only denominator factors are \(d,G,t,V,L,j,q,\varphi\), with negative exponents of absolute value at most \(2,2,2,2,1,1,1,1\), respectively.

Before clearing denominators the exponents of \(j,q\) lie in \([-1,2]\) since products of \(J,U,E,s_p\) involve at most two factors of \(j\) or \(q\) and \(e/U\) has lost its factor \(q\) by cancellation. The exponent of \(\varphi\) lies in \([-1,1]\). A negative exponent can come only from \(\nu\) and a positive exponent from one of \(e,H,c,\epsilon,\varphi\). After using the displayed formula for \(U\ell_z\), the degree in \(\ell\) is at most one. Set \(V=1-dt/2\), substitute for \(L,G\) and clear denominators. The following degree bounds suffice.

\begingroup\small
\begin{longtable}{@{}L{201pt}R{71pt}R{104pt}@{}}
\toprule
\bfseries Variable & \bfseries Degree bound & \bfseries Interpolation nodes\\
\midrule
\endhead
\bottomrule\endfoot
\(t\) & 16 & \(-8,-9,\ldots,-24\)\\
\(G\) in Section 12, \(d\) in the other sections & 12 & \(3,4,\ldots,15\)\\
\(j\) & 3 & \(1,2,3,4\)\\
\(q\) & 3 & \(1,2,3,4\)\\
\(\varphi\) & 2 & \(1,2,3\)\\
\(\ell\) & 1 & \(0,1\)\\
\end{longtable}
\endgroup

Every denominator is nonzero at these nodes. Applying the univariate root bound successively in each variable proves the identities from equality on the grid. All the \(t\) nodes are negative. They serve only for interpolation.

\begingroup\small
\begin{longtable}{@{}L{141pt}R{111pt}R{126pt}@{}}
\toprule
\bfseries Formula checked & \bfseries Affine test vectors & \bfseries Total over ten entries\\
\midrule
\endhead
\bottomrule\endfoot
\filetag{80}{(12.4)} & 3 & 636,480\\
\filetag{81}{(13.4)} & 3 & 636,480\\
\filetag{82}{(14.12)} & 5 & 1,060,800\\
\filetag{83}{(15.4)} & 1 & 212,160\\
\end{longtable}
\endgroup

The four tables account for 2,545,920 comparisons. All computations use exact integers and fractions from the Python standard library. The tests compare the ten entries with the four expanded matrices. Admissibility of the endpoint comparisons and positive definiteness on the enlarged parameter regions require the corresponding sections and the interval and polynomial calculations.

\Needspace{5.2\baselineskip}
\subsection{Reproduction}\label{sub:A5}

Run the following commands from the root of the extracted archive.

\Needspace{3\baselineskip}
\begin{Commands}
python -B checks/flux.py
python -B checks/matrices.py all
\end{Commands}

The first command prints the number of polarization comparisons. The second prints four entry counts, one per section. Replace the last argument by 12, 13, 14 or 15 to check one table.
\entryheading{A complex-analytic proof of the frozen trace bounds}{Frozen trace bounds}\label{ap:B}

This is an alternative proof. The labels (R.2) and (R.3) are local to this note. Other labels agree with \hyperref[sec:5]{Section 5}. Subsections~\ref{sub:B1}--\ref{sub:B3} treat nonzero imaginary frequencies and Subsection~\ref{sub:B4} extends the estimates to the interior of the right half-plane. The finite-dimensional argument in the paper covers the closed half-plane directly.

In \hyperref[eq:A7]{(A7)} write \(A=A_r,\ B=B_r,\ Q=q_r,\ y_0=\nu F_r\). Here \(B\) denotes an adjoint component and \(x,p\) are two positive numbers at the frozen right end. Use \([u,v]=\Re(u\bar v)\). For a Hermitian matrix \(\mathsf H\) write \(\mathsf H[u]=u^*\mathsf H u,\ \mathsf H(u,v)=\Re(u^*\mathsf H v)\). Freeze the coefficients at a state with \(z+V=1\) and set

\[
\epsilon=1/\nu,\quad e=\epsilon V,\quad x=z/V,\quad
 p=\sqrt{(1+g)x}>1,\quad \delta=V-z,\quad g>0.
\]

Take a nonzero purely imaginary frequency \(\lambda\) and consider solutions decaying to the right on a half-line. The frozen adjoint equations are

\[
\begin{gathered}
\psi'=e y_0,\quad A'=-V Q,\quad B'=-zQ-\lambda B,\\
 Q'=-\delta Q+egz y_0+\lambda(A+B),\qquad
 y_0'=Q-e y_0-\lambda\psi .
\end{gathered}
\]

Let \(t_+>1\) be the positive root of \((1-x-\epsilon t)(1-t)=gx\). Write

\[
\begin{gathered}
S_\epsilon=\frac1{t_+}+\frac{\epsilon+g/(1+g)}{2(p-1)},\\
 \mathcal F=\tfrac12|A|^2-[A,Q+B]+\tfrac V{2z}|B|^2
     +gz[A+V y_0,\psi]+\tfrac{gzV}2|\psi|^2 .
\end{gathered}
\]

\smallhead{Proposition.}For each right-decaying solution and every cutoff \(\xi_0\) we have

\[
\boxed{\quad
  2\mathcal F(\xi_0)\le
   -\frac{\epsilon|A(\xi_0)|^2+g z V |\psi(\xi_0)|^2}{S_\epsilon}.
 \quad} \tag{5.1}
\]

The only downstream restriction here is \(p>1\).

\Needspace{5.2\baselineskip}
\subsection{The sum of two roots}\label{sub:B1}

By conjugation suppose \(s=-\lambda/e\) lies in the upper half-plane. With spatial exponent \(-j\) put \(w=-\lambda/j,\ a=1+w,\ t=j/e=s/w\). Then

\[
y_0=-t\psi,\quad Q=j(t-a)\psi,\quad
 A=V(t-a)\psi,\quad B=z(t-a)\psi/a .
\]

Substitution into the equation for \(Q'\) gives

\[
(a^2-x-\epsilon ta)(a-t)=gx a .
\]

At nonzero imaginary frequency \(j=0\) is impossible. If \(a=0\), then \(Q=0\). The relation \(Q=j t\psi\) implies \(\psi=0\), and the remaining components also vanish. Thus the preceding equation gives the complete characteristic polynomial. The nonvanishing factors used in elimination preserve multiplicities. Write the equation as

\[
P_s(w)=\{w(a^2-x)-\epsilon s a\}(w a-s)-gx w^2 a=0 .\tag{R.2}
\]

This is a monic quintic. For \(\Im s>0\) it has no real root. Indeed, \(w=0,-1\) are excluded, and any other real root would give a nonreal generalized eigenvalue \(t\) for the following real symmetric pencil with positive definite weight.

\[
\begin{pmatrix} a-x/a&\sqrt{gx}\\ \sqrt{gx}&a\end{pmatrix}
    -t\begin{pmatrix}\epsilon&0\\0&1\end{pmatrix}.
\]

At \(s=0\) the roots are \(0,0,-1,p-1,-p-1\). To split the two branches at zero set \(w=s/t\). The roots of \((1-x-\epsilon t)(1-t)=gx\) have opposite signs and give two analytic branches of slopes \(1/t_\pm\). At \(p-1\) the implicit function theorem gives slope \((\epsilon+g/(1+g))/(2(p-1))>0\). At \(-p-1\) the corresponding denominator is \(2(-p-1)\). At \(-1\) the slope is \(-1/(1+g)\). Hence exactly two roots lie in the upper half-plane. Their sum \(W(s)\) is a holomorphic self-map of that half-plane even at a collision, and

\[
W(0)=p-1,\qquad W'(0)=S_\epsilon.
\]

Integrate \(w\partial_w P_s/P_s\) on a contour enclosing the two upper roots to see holomorphy at collisions. Given any such self-map \(W\), send \(z_1,W(z_1)\) to the origins of their respective disks. The Schwarz lemma gives

\[
\frac{|W(s)-W(z_1)|^2}{\Im W(s)\Im W(z_1)}
       \le\frac{|s-z_1|^2}{\Im s\Im z_1}.
\]

Let \(z_1\to0\) along the positive imaginary axis. We obtain \(|W(s)-W(0)|^2\le S_\epsilon |s|^2\Im W(s)/\Im s\). For purely imaginary \(s\) in the upper half-plane, \(\Re j>0\) holds precisely when \(\Im w>0\), giving

\[
0<\Re(1/j_1+1/j_2)\le S_\epsilon/e . \tag{R.3}
\]

\Needspace{5.2\baselineskip}
\subsection{Two integrals}\label{sub:B2}

Direct differentiation gives \(\mathcal F'=V|Q|^2+gzVe |y_0|^2\). On the right-decaying data space, denote the matrix in any fixed basis by \(G_s\). Its eigenvalues are \(-j_1,-j_2\). For any row vector \(a\) put

\[
X_\delta=\int_0^\infty e^{rG_s^*}(a^*a+\delta I)e^{rG_s}\,dr,\qquad\delta>0.
\]

Here \(\delta\) is a regularization parameter. We have \(X_\delta>0\) and

\[
G_s^{-*}(a^*a+\delta I)G_s^{-1}
    =-X_\delta G_s^{-1}-G_s^{-*} X_\delta
    \le 2\Re\operatorname{tr}(-G_s^{-1})X_\delta .
\]

For the identity, integrate the derivative of the integrand. For the inequality, apply a congruence by \(X_\delta^{-1/2}\) and use the bound of the largest eigenvalue of a positive semidefinite matrix by its trace. Let \(\delta\downarrow0\) and evaluate on any initial vector. The left side is the squared modulus of the integral. By (R.3),

\[
\left|\int_{\xi_0}^{\infty}h\,d\xi\right|^2
          \le \frac{2S_\epsilon}e\int_{\xi_0}^{\infty}|h|^2\,d\xi
             \quad(h=Q,\ y_0).
\]

The same proof covers repeated roots. Substitute \(\int Q=A(\xi_0)/V,\ \int y_0=-\psi(\xi_0)/e\) and integrate \(\mathcal F'\) to get \hyperref[eq:5.1]{(5.1)}.

\smallhead{Scope.}This estimate concerns the frozen right endstate. On the actual profile \(z\) varies even to the right of a finite cutoff. A solution there need not be a linear combination of two exponentials.

\Needspace{5.2\baselineskip}
\subsection{Controlling the acoustic components simultaneously}\label{sub:B3}

Put \(u=(A,\psi,B,Q,y_0)^\top,\ \mathsf H[u]=2\mathcal F\). Square brackets applied to a matrix denote the corresponding Hermitian form. Set

\[
\mathsf D[u]=V|Q|^2+gzVe|y_0|^2,\qquad
 \mathsf M[u]=|A|^2+gzV|\psi|^2+x^{-1}|B|^2 .
\]

The frozen matrix \(L\) satisfies

\[
\mathsf H L=\mathsf D-\lambda\mathsf M .\tag{5.4}
\]

This full matrix identity retains the imaginary part of the frequency. In the prescribed component order,

\[
\mathsf H=
 \begin{pmatrix}
  1&gz&-1&-1&0\\
  gz&gzV&0&0&gzV\\
  -1&0&V/z&0&0\\
  -1&0&0&0&0\\
  0&gzV&0&0&0
 \end{pmatrix}.
\]

Multiplication gives the five components \(-\lambda A,-\lambda gzV\psi,-\lambda B/x,VQ,gzVe y_0\). Solving rows four, five and three for \(A,\psi,B\), in that order, gives \(0,0,x\) for the first three diagonal entries of the inverse. The matrix \(\mathsf H\) is invertible with positive and negative indices \(3,2\), as one sees by completing squares in the blocks \((A,Q),(\psi,y_0),B\).

Let \(S\) be the two-dimensional space of right-decaying data and \(P=S^{\perp_{\mathsf H}}\) its orthogonal complement with respect to \(\mathsf H\). By \hyperref[eq:5.4]{(5.4)} and decay, \(\mathsf H|_S\) is negative definite. Vanishing integrated dissipation gives \(Q=y_0=0\), hence \(\psi=A=B=0\). Thus \(\mathsf H|_P\) is positive definite. Write \(d=x-1+\epsilon t_+=gx/(t_+-1)>0\) and set

\[
L_*=\frac1{p-1}+
       \frac{(1+x)(t_+-1)+d}{t_+\{\epsilon(t_+-1)+d\}} .
\]

Then

\[
\boxed{\quad
 \mathsf M[u]\le
 \begin{cases}
    L_*(-\mathsf H[u]),&u\in S,\\
    (1+L_*)\mathsf H[u],&u\in P .
 \end{cases}\quad} \tag{5.5}
\]

For fixed \(x>1,\ g>0\) the quantity \(L_*\) remains bounded as \(\epsilon\downarrow0\). In this limit the coefficient of \(|A|^2\) in \hyperref[eq:5.1]{(5.1)} tends to zero and \hyperref[eq:5.5]{(5.5)} still controls \(A,B\) simultaneously.

\smallhead{Proof.}Choose the columns of \(T\) as an orthonormal basis of \(S\) for \(-\mathsf H\). By \hyperref[eq:5.4]{(5.4)} the matrix of \(-L|_S\) in this basis is \(T^*\mathsf D T-\lambda T^*\mathsf M T\). Thus

\[
\operatorname{tr}(T^*\mathsf M T)
       =\frac{\Im(t_1+t_2)}{\Im s},\qquad t_i=s/w_i=j_i/e .
\]

When \(s\) lies in the upper half-plane the two upper roots of (R.2) give \(\Im t_i>0\). To see this, apply the two-by-two pencil of Subsection~\ref{sub:B1} to a kernel vector, pair with that vector and take imaginary parts. Since \(\Im(a-x/a)>0,\ \Im a>0\), the coefficient \(t_i\) of the positive matrix must have positive imaginary part. The sum of the two \(t_i\) is again a holomorphic self-map. Near \(s=0\) the branch from \(w=p-1\) has \(t'(0)=1/(p-1)\). The branch from \(t=t_+\) satisfies

\[
(a-x/a-\epsilon t)(a-t)=gx,\qquad a=1+s/t .
\]

Implicit differentiation gives \(t'(0)=\{(1+x)(t_+-1)+d\}/(t_+\{\epsilon(t_+-1)+d\})\). The Schwarz lemma argument of Subsection~\ref{sub:B1} gives the upper trace bound \(L_*\). The matrix \(T^*\mathsf M T\) is positive semidefinite, so each eigenvalue is bounded by its trace.

Next choose the columns of \(R\) as an orthonormal basis of \(P\) for \(\mathsf H\). From \(\mathsf H^{-1}=RR^*-TT^*\) and \(\operatorname{tr}(\mathsf H^{-1}\mathsf M)=1\) we get \(\operatorname{tr}(R^*\mathsf M R)=1+\operatorname{tr}(T^*\mathsf M T)\). This proves \hyperref[eq:5.5]{(5.5)}. At each frequency one may choose bases independently.

\Needspace{5.2\baselineskip}
\subsection{From the boundary to the interior}\label{sub:B4}

Take \(\zeta=-\lambda=\bar\Lambda\) with \(\Re\zeta>0\). The frozen matrix satisfies \(\mathsf H L=\mathsf D+\zeta\mathsf M\). Along a right-decaying solution the derivative of the \(\mathsf H\) form is given by \(2(\mathsf D+\Re\zeta\,\mathsf M)\). Thus the right-decaying space \(S(\zeta)\) is a negative two-plane. Take a fixed basis in which \(\mathsf H=\operatorname{diag}(-I_2,I_3)\). This space is necessarily a graph

\[
S(\zeta)=\{(v,K(\zeta)v)\},\qquad \|K(\zeta)\|<1 .
\]

In the open right half-plane \(K\) is holomorphic and extends continuously to each nonzero finite point on the imaginary axis. Indeed, use the spectral projection of Section 1.2 to choose two local analytic columns. Their first two rows form an invertible matrix. Right multiplication of the last three rows by its inverse gives the unique \(K\).

Let \(B\) be a fixed linear map in the new basis. Suppose \(|BY|^2\le-\mathsf H[Y]\) holds on the nonzero imaginary axis for \(Y\in S\). For fixed \(v\) the bounded holomorphic vector function

\[
(K(\zeta)v,\ B(v,K(\zeta)v))
\]

has boundary norm at most \(|v|\). Map the disk to the open right half-plane, sending its center to the point of interest. Apply the mean value formula on concentric circles and let the radius increase to one by bounded convergence. The preimages of \(0,\infty\) form at most two points and do not affect the integral. This gives the same bound in the interior. Take \(B\) in turn to be the column of the two observations in \hyperref[eq:5.1]{(5.1)} and the normalized square root of \(\mathsf M\) in \hyperref[eq:5.5]{(5.5)}. This gives both bounds on the negative subspace. The positive subspace is \(\{(K(\zeta)^*u,u)\}\). Apply the same argument to the corresponding antiholomorphic functions to obtain the estimates on the positive subspace, including the bound on \(\beta\) in Section 5.4.\hfill\(\square\)
\space 
\entryheading{Checking two weights directly from the integrated equations}{Junction terms for two weights}\label{ap:C}

The same local identity verifies \hyperref[eq:3.3]{(3.3)} and \hyperref[eq:3.11]{(3.11)} in \hyperref[sec:3]{Section 3}. We retain every boundary term from integration by parts to track jumps in \(n\). The script \filetag{10}{\texttt{energy.py}} uses real functions. For complex functions add the real and imaginary identities, using \(\Re\lambda\) in the spectral term.

Write \(u=u_1\) and denote by \(r_i\) the residuals, left side minus right side, of the three rows of \hyperref[eq:A3]{(A3)} in \hyperref[sec:1]{Section 1}. Put

\[
d=\frac{U}{z},\qquad c=\frac{E_1}{gz},\qquad
 q=z+d+gc-V,\quad h=w+cu,\qquad L=u'-du.
\]

Take positive weights \(\alpha,\omega\) and write on each smooth piece

\[
\begin{gathered}
\alpha'/\alpha=-nd,\qquad
 \delta=(1+n)d+\omega'/\omega,\qquad
 p=gc/d,\\
 C_*=(2-g-2n)\frac zV+\frac{n'}V+
 n\left(2-\frac p\nu-(1+n+p)\frac dV\right).
\end{gathered}
\]

Use \(I,M,P_1\) from \hyperref[eq:3.2]{(3.2)} with \(\delta\) as above. With \([u,v]=\Re(u\bar v)\) define

\[
\begin{aligned}
 \mathscr B=\alpha\bigg\{&
 \frac{|f-u|^2}{2}-\frac{[L,u]}{z}
 -\frac{q+nd}{2z}|u|^2+\frac g z[h,u]\\
 &+\frac{V|h|^2/2-\nu[h',h]+(\nu-1)c[L,h]}{z\omega}\bigg\}.
\end{aligned}
\]

\smallhead{Identity.}On every smooth piece,

\[
\begin{aligned}
 &\alpha\left([r_1,f]+\frac{[r_2,u]}z+
            \frac{[r_3+cr_2,h]}{z\omega}\right)-\mathscr B'\\
 ={}&\alpha\,\Re\lambda\left(|f|^2+\frac Vz|u|^2+
                         \frac V{z\omega}|h|^2\right)
     +\frac{\alpha nd}2|f-u|^2\\
 &+\frac{\alpha\nu}{z\omega}
     \left|h'-\frac\delta2h+\frac{gc}{2\nu}h
                         -\frac{(\nu-1)c}{2\nu}L\right|^2\\
 &+\frac{\alpha}{z\omega}
    \left\{\omega I|L|^2+2\sqrt\omega\,M[L,h]+P_1|h|^2
          +gnd\omega[h,u]+\frac{dV C_*\omega}2|u|^2\right\}.
\end{aligned}
\]

\smallhead{Derivation.}Substitute \(w=h-cu\) into \hyperref[eq:A3]{(A3)}. The profile equations give

\[
z'=zd,\quad V'=-zd,\quad
 d'=(V-z-d)d-gVc/\nu,\quad
 c'=Vc/\nu-(z+c)d .
\]

The first combination is \( [f'-u',f]-[f',u]+[u',u]=(|f-u|^2)'/2\). Extracting the total derivative from the weighted term containing \(-[L',u]/z\) leaves \(\alpha |L|^2/z-\alpha nd[L,u]/z\). Combine its second term with \(-\alpha q[L,u]/z\) and use \((\alpha z(q+nd))'=\alpha dzVC_*\) to obtain the coefficient of \(|u|^2\). In the thermal equation differentiate the last term of \(\mathscr B\). The remaining terms containing \(h'\) complete the square on the right. The mixed term has coefficient

\[
2\sqrt\omega\,M=
 V\{z+(\nu+1)c/\nu\}-zd-2cd
 -g(\nu+1)c^2/(2\nu)+(\nu-1)c\delta/2-g\omega .
\]

This is precisely \hyperref[eq:3.2]{(3.2)}. The program first checks \hyperref[eq:3.1]{(3.1)} for \(r_2,\ r_3+cr_2\) separately, then compares the coefficients of the two sides of the local identity using all three original rows.

\smallhead{Junctions.}Integrate on each piece for a decaying solution. Suppose \(n\) jumps at \(\xi_*\) from \(n_-\) to \(n_+\) while \(\alpha,\omega\) remain continuous. The two boundary terms sum to

\[
\mathscr B(\xi_*-) - \mathscr B(\xi_*+)
 =\frac{\alpha d}{2z}(n_+-n_-)|u|^2.
\]

This gives the jump direction in \hyperref[eq:3.11]{(3.11)}. Taking \(\alpha=1,\ n=0\) yields \({dVC_*}|u|^2/(2z)=(1-g/2)d|u|^2\) and hence the single-weight formula \hyperref[eq:3.3]{(3.3)}.

\smallhead{Notation in the program.}In \(\texttt{pair()}\) the symbols \(a,o,v,D\) denote \(\alpha,\omega,\nu,\delta\), respectively. The routine \(\texttt{weights()}\) also computes the two linear expressions in \hyperref[eq:3.5]{(3.5)} and the cancellation in \hyperref[eq:3.6]{(3.6)}. In the latter check \(\alpha\) denotes the constant correcting the thermal weight in Section 3.3. Positive semidefiniteness requires the separate parameter estimates in Section 3.
\entryheading{From the adjoint flux to the slopes in the interval programs}{Interval slopes}\label{ap:D}

The three programs in Section 11 share formulas. If all three contained the same error, changing the integer arithmetic could reproduce that error. The script \filetag{1}{\texttt{blocks.py}} reads selected assignments directly and compares them with the identities in Sections 4 and 6. The \filetag{2}{transcript} gives the accumulated counts for each part.

\Needspace{5.2\baselineskip}
\subsection{The slope inequality}\label{sub:D1}

Let \(\sigma_i=1\) or \(1-x_i\) as in Lemma 6.1 and put \(\psi_0=F/x\). On each piece we use

\[
\sigma_i F_x>H_i+K_i(T_i+R_i(\psi_0-O_i))^2 .
\]

In the notation of \hyperref[eq:4.12]{(4.12)}, all five representations have \(H_i=\sigma_i L L_x\). The table specifies the remaining terms. Here \(D\) denotes a quantity tested for positivity before division. The table applies to \(a>0\).

\begingroup\small
\begin{longtable}{@{}L{134pt}C{58pt}C{81pt}C{136pt}@{}}
\toprule
\bfseries Location and variable & \bfseries \(D\) & \bfseries \(K_iD\) & \bfseries \(T_i+R_i(\psi_0-O_i)\)\\
\midrule
\endhead
\bottomrule\endfoot
\(x\le1/2\) using \(l\) & \(D_y\) & \(2L\) & \(T_y\)\\
\(x\le1/2\) using \(j=l/a\) & \(D_y/a\) & \(2La\) & \(T_y/a\)\\
\(x\ge1/2\) using \(l\) & \(WD_y\) & \(2\sigma_i L/W\) & \(WT_y\)\\
\(x\ge1/2\) using \(j\) & \(WD_y\) & \(2\sigma_i L/W\) & \(WT_y\)\\
\(x\ge3/4\) using \hyperref[eq:6.7]{(6.7)} & \(WD_y\) & \(2\sigma_i L/W\) & \(WT_y\)\\
\end{longtable}
\endgroup

In the last three rows we use \(2(WT_y)^2/(W\cdot WD_y)=2T_y^2/D_y\). In the second row we use \(2a(T_y/a)^2/(D_y/a)=2T_y^2/D_y\). A smaller lower bound on \(D\), provided \(D>0\), can only increase the target for the slope. On the first piece \(\psi_0\) is constant. On each subsequent piece \(F\) is affine, so \(\psi_0\) lies between its endpoint values. The algebraic comparison is pointwise. The convexity argument of Lemma 6.1 extends the test to the entire piece.

At an additional vertex with \(a=0\) the program uses the finite formula after cancellation. The last row and column of the matrix vanish. The semidefinite endpoint argument in Lemma 4.2 applies. The actual profile has \(a>0\).

\Needspace{5.2\baselineskip}
\subsection{Comparing the algebra}\label{sub:D2}

The inputs are \filetag{28}{\texttt{arc.cs}}, \filetag{65}{\texttt{transition.cs}} and \filetag{50}{\texttt{outlet.cs}}. The script reads common assignments by line number in the first file and requires the expressions to occur in the corresponding functions of both other files. It reads the special rescaling separately from the third file. The parser accepts addition, subtraction, multiplication, division, squaring and intersection in simple assignments. At an intersection the two exact expressions must agree. For the lower bound Lo of a positive quotient the script compares exact quotients first. The direction of rounding is a separate issue in Subsection~\ref{sub:D3}.

Treating locally nonzero variables as invertible, the script stores rational coefficients indexed by exponent vectors. Multiplication adds exponents and convolves the finite coefficient lists. Division requires one nonzero monomial. The two sides must agree coefficient by coefficient. The substitutions used are listed below.

\begin{itemize}
\item \textbf{Acoustic block.} Apply a congruence to \(M\) in \hyperref[eq:4.11]{(4.11)} and compare the three entries in \hyperref[eq:4.13]{(4.13)}. Multiply through by \(\det M\) to check the quadratic form defined by the inverse.
\item \textbf{Thermal column.} Differentiate \(VX_g=2bC_s+U(m_b+\Delta m+l)\). Use \(U_z=V-z-H\) and \(Ul_z=(H+e+d_s)l-\beta_0A_Hp+ce\) to eliminate two terms and compare the result with \(P_{*,1}=(X_g)_z-m_b-\Delta m-s_1-\alpha A_H+k_dA_H\). Multiply the two inlet difference quotients by \(x\) and use \(p-z_0=Lx(z_0+Bs_x)/V\).
\item \textbf{First four representations.} Compare \(D,K_iD,H_i\) and the affine function of \(\psi_0\) separately in each row. In the representation using \(j\) one may fix \(D_c\) within an enclosure of the actual derivative quotient and use \(aD_c\) in the thermal cross term. The calculation of \(P_{*,1}\) still uses \((N_c)_z\) from \hyperref[eq:6.4]{(6.4)}.
\item \textbf{Fifth representation.} Write \(r=w_-w_+=H/M_0,\ j_*=gl/r,\ v=h/M_0\). The substitutions \(a=2M_0r/((1-B)g)\) and \(R_s=2M_0v\Omega/((1-B)L)\) give \(W=gv\Omega/r\). First compare \(w_-Y_0/g=Y_*\), then the last row of the table.
\item \textbf{Two profile derivatives.} Use \(P/b=Z-tL(1-S)\), \(p=P/V\) and \(R_s=h(Z+z)/((1-B)L)-(1-S)\) to compare \hyperref[eq:6.4]{(6.4)} and \hyperref[eq:6.5]{(6.5)}. Also check \((F_p)_x=2z/(1-B)\). Equality of the two expressions is used only on the actual profile.
\end{itemize}

The comparisons may use quantities checked earlier. For example, the thermal column takes \(m_b,(m_b)_z\) as two inputs. The 63 identities include those at intersections. The 2,386 nonzero coefficients count matching terms over all comparisons.

\Needspace{5.2\baselineskip}
\subsection{Inequalities and branches requiring separate review}\label{sub:D3}

\begingroup\small
\begin{longtable}{@{}L{74pt}L{364pt}@{}}
\toprule
\bfseries Routine & \bfseries Mathematical check\\
\midrule
\endhead
\bottomrule\endfoot
Init, Stage & Equation \hyperref[eq:B5]{(B5)} bounds the positive root from above. In \hyperref[eq:B6]{(B6)} use \(J_{\min}\ge0\). Initially \(J=1-a_{\min}\). The arc and inlet body routines cap \(a_{\min}\) at one. For transition and outlet, \(a_{\min}\) is intersected with \((1-D/\rho_*)\rho_*/B\). The transformed input boxes satisfy \(0\le D/\rho_*\le1\), \(0<\rho_*/B\le1/2\). Each later \(J\) enclosure explicitly has a nonnegative lower bound. Even without \hyperref[eq:B7]{(B7)}, \(r_1\le J_2/x_1\).\\
Section & Use monotonic increase of \(J,\gamma\), monotonic decrease of \(r\) and \(a\ge1-J\). When \(2z<b\) we have \(K_j\ge1-2z>Z\). On the other piece use \(K_j\ge h+\bar H\).\\
Form & The estimate \(V(\mu_b)_z\ge1-\mu_b\) follows from \(V\ge Ly,\ a\ge1-J\). Thus \((m_b)_z\ge\mu_b\). This last bound is not imposed at the extra vertices.\\
Damping & Capping the upper bound on \(I\) at 4096 is used only in \((1-I/64)_+^{64}\), which vanishes for \(I\ge64\). If the denominator lacks a positive lower bound, take zero as the lower bound of the damping factor.\\
Cut, Terminal & Accept a cutoff only when \hyperref[eq:5.6]{(5.6)} and \(2h_c<\rho_*\) hold. Equation \hyperref[eq:5.10]{(5.10)} gives the strict upper bound on \(F_s\).\\
Corners & For \hyperref[eq:4.14]{(4.14)} take both endpoints of the vertical edges and the intersections of horizontal and sloping edges. An extension of a vertical edge must preserve containment of the polygon. Vertices may lie off the profile.\\
Matrix & Taking upper bounds on \(K_s\) and \(w=U/(Vm)\) increases the subtracted rank-one squares. Lo gives a nonnegative lower bound for \(Pm_b/(2bR_s)\) and may return zero in the absence of a positive denominator bound. The program must still check strict positivity of the reduced thermal diagonal margin.\\
Slope & After rounding the endpoint upward, retest the right endpoint using the actual terminal value. The generation of candidates alone proves no inequality.\\
Test & Sections 11.1 and 11.2 describe the permissible exclusions and the narrowing in \hyperref[eq:11.2]{(11.2)}. Failure of a weight choice never suffices to exclude a box.\\
\end{longtable}
\endgroup

For example, after rescaling we have \(d_s/M_0=(D/\rho_*-h/\rho_*)_+\). If \(d_s>0\), then \(h<D\le\rho_*\). Hence

\[
K_s=\frac{(d_s/M_0)^2}{(d_s/M_0)(d_s/M_0+w_H)+v(1-J)B/M_0}.
\]

Use zero when \(d_s=0\). It is legitimate to bound \(d_s/M_0\) from above before evaluating this fraction because the fraction is nondecreasing in that variable. If \(f_b>0\) then \(v\ge1/2\), so \(f_b/v=f_b/\max(v,1/2)\).

\Needspace{5.2\baselineskip}
\subsection{Negative controls}\label{sub:D4}

The script \filetag{15}{\texttt{negative.py}} introduces six errors in memory, always starting from the original source. It alters common expressions in all three programs at once. Each corresponding identity must fail. The changes reverse a sign on the acoustic diagonal, replace \(\beta_0\) by \(\beta\), omit division by \(W\) at the outlet, omit multiplication by \(LR_s\), drop a factor of two in \hyperref[eq:6.7]{(6.7)} and omit the denominator \(1-B\) in \((F_p)_x\).

The two scripts leave the C\# files used to generate the records unchanged. They test the assignments and substitutions above. Independent review must still cover the meaning of the inputs, the coefficient bounds, the branch conditions and the spectral argument.
\entryheading{Slope formulas and completion of squares near the endpoints}{Scalings near the endpoints}\label{ap:E}

For Sections 7--10 run these commands from the root of the extracted archive.

\Needspace{3\baselineskip}
\begin{Commands}
python -B audit/ends.py
python -B audit/scales.py
\end{Commands}

The two scripts read arithmetic operations, squares and selected pairs of expressions before intersection from the C\# code. They compare rational coefficients as described in the \hyperref[ap:F]{implementation notes}. The caller specifies the scales, coordinates and subintervals. Each previously checked positive pivot may be represented by a separate formal variable, so clearing denominators requires only multiplication by monomials. At a lower bound Lo the exact quotient is used for the algebraic comparison. Taking a minimum, rounding downward and truncating require separate inequalities. The scripts do not establish their direction.

\Needspace{5.2\baselineskip}
\subsection{The sonic limit and small downstream specific volume}\label{sub:E1}

The script \filetag{9}{\texttt{ends.py}} first tests the \filetag{46}{inlet} in Section 8. Put \(r=1/(1+a)\) and \(A=M_{11},\ D=M_{12},\ E=M_{22}-D^2/A\). Take \(P=P_*,\ Y_*=aY_j\). From

\[
B_2=rE,\quad P_B=r(P_2-DP_1/A),\qquad Y_B=Y_{j2}-DY_{j1}/A
\]

it follows that PP, PY and YY in the program are \(rQ(P,P),Q(P,Y_j),aQ(Y_j,Y_j)\), respectively. Checking the decomposition in \hyperref[eq:6.5]{(6.5)}, \(\Delta_P^S\) and the two columns gives the following expression for line 167.

\[
r\{(F_s)_z-L_x-2aT_j^2/D_j^-\}.
\]

The term \(2Pm/(bLR_s)\) dropped in passing from \(D_j\) to \(D_j^-\) is nonnegative. In this product \(P\) denotes pressure times specific volume on the profile.

The \filetag{60}{interior in Section 7} and the \filetag{45}{middle interval in Section 8} use different acoustic coordinates. The former adds the first column to the second and transforms both mixed columns accordingly. Set \(m=m_b+\Delta m,\ \Delta m=-f_bSp\). Use

\[
\begin{aligned}
 X_g&=(2bC_s+U(m+l))/V,\\
 (X_g)_z&=\{2b(C_s)_z+(V-z-H)(m+l)+U m_z+Ul_z+X_g\}/V,\\
 Ul_z&=(H+\epsilon V)l-\beta_0 A_Hp+c\epsilon V .
 \end{aligned}
\]

Differentiate the first identity and compare \(X_g,P_*,Y_*\) and the completed squares term by term in both programs. For \(x<1/2\) and \(x\ge1/2\) separately, compare the three expressions \(H_i,K_i,T_i+R_i(F/x-O_i)\) in \hyperref[eq:6.8]{(6.8)}. The second program also tests two branches using \(j=l/a\). Along the true profile \(aD_c=(C_s)_z\). For vertices consult the last paragraph of Section 6.1 for the branch using \(aD_c\).

The \filetag{61}{tail in Section 7} uses \(M_0=\max(h,\rho_*)\). Define \(\tau=T/M_0,\ v=h/M_0,\ w_\pm\) as in \hyperref[eq:6.7]{(6.7)}. Check

\[
t_1=M_0m_z,\quad t_2=M_0(m_z-2+\mu),\qquad
 \frac{U}{Vm}=\frac{M_0^2v\tau}{Vm}
\]

and the two representations of the reciprocal for \(d_1=0\) and \(d_1>0\). Substituting \(H=M_0w_-w_+,\ W=g v\Omega/(w_-w_+),\ l=w_-\ell_0/g,\ Y_*=w_-Y_0/g\) into \hyperref[eq:4.12]{(4.12)} must give the expressions for \(WD_y,WT_y\) in the code. In \(P_1\) put \(\xi=(2h-D+d_s)/(2h)\). Then

\[
1+\epsilon+(d_s-p)/V=\epsilon+(2h\xi+U/V)/V .
\]

Since \(d_s=(D-h)_+\), we have \(0\le\xi\le1\). The estimate following \hyperref[eq:7.2]{(7.2)} gives the upper bound on \(2X_g\).

\Needspace{5.2\baselineskip}
\subsection{Two small-parameter scalings}\label{sub:E2}

For Section 9 the script \filetag{22}{\texttt{scales.py}} reads the \filetag{54}{left} and \filetag{55}{right} intervals and the strengthened \filetag{35}{left} and \filetag{36}{right} tests. First reconstruct the two mixed columns from \hyperref[eq:9.6]{(9.6)}--\hyperref[eq:9.8]{(9.8)}. On the left, write \(r_0=1/(1+\eta),\ r_1=1/(1+b\eta)\). The three acoustic factors are \(r_1,r_1,r_0\), those in the first column are \(r_1,r_0\) and those in the other column are \(1/b,1\). Hence elimination at the second pivot needs the factor \(r_0/r_1\). Multiply the whole final line of the criterion by \(r_0\). On the right, include the three terms generated together by completing the square in \hyperref[eq:9.5]{(9.5)}. For each interval compare both diagonal entries and the mixed entry of the resulting quadratic form.

In the \filetag{64}{first} and \filetag{63}{second} branches of Section 10 take \(\widehat M=v_0 M_{\rm ac}\) with columns \(Lv_0 P_*,\,M_0Y_*/a\). Change coordinates by \hyperref[eq:4.13]{(4.13)} and check \hyperref[eq:10.3]{(10.3)}--\hyperref[eq:10.5]{(10.5)}. Take \(m_0=1,\ v_0=1/(1+a)\) on the first branch and \(v_0=1\) on the second. Retain the term containing \(f_0p^2S/R_s\) in the thermal column.

Each of the six programs has a difference quotient check. For \(C_D=C_s-Pm/(2b)\) restore the factor \(S\) at the left end and \(1-x\) at the right end. In Section 10 use the affine dependence of \(D_1\) on \(\vartheta=J/(J+qx)\) to obtain

\[
(J+qx)D_1(\vartheta)=J D_1(1)+qxD_1(0).
\]

Finally use \(V=1-z\) to clear common denominators and compare individual coefficients.

\Needspace{5.2\baselineskip}
\subsection{Results and scope}\label{sub:E3}

\begingroup\small
\begin{longtable}{@{}L{223pt}R{63pt}R{135pt}@{}}
\toprule
\bfseries Check & \bfseries Identities & \bfseries Matching nonzero coefficients\\
\midrule
\endhead
\bottomrule\endfoot
Section 8, inlet & 25 & 452\\
Section 7, interior and Section 8, middle interval & 126 & 20,924\\
Section 7, tail & 50 & 8,487\\
Sections 9 and 10, including six difference quotients & 126 & 2,540\\
\end{longtable}
\endgroup

Each script also introduces four errors in memory and requires detection of the specified discrepancy. The table counts only the original expressions. The tests cover real identities represented by selected assignments. The parameter enclosures, cutoff estimates, endpoint matching, coordinate ranges, use of lower pivot bounds and integer rounding still require review. See the \hyperref[ap:H]{verification guide} for a complete replay.
\space 
\entryheading{Differentiating the flux and checking the seven interval programs}{Seven interval programs}\label{ap:F}

The \filetag{14}{script} differentiates the weights, assembles the ten entries in the \hyperref[ap:A]{algebraic supplement}, and compares rational coefficients with selected C\# assignments used in Sections 12, 14 and 15. From the root directory run

\Needspace{2\baselineskip}
\begin{Commands}
python -B audit/interior.py
\end{Commands}

\Needspace{5.2\baselineskip}
\subsection{Why read the source code?}\label{sub:F1}

The \filetag{48}{matrix identity check} compares the matrices in the paper with the ten entries. Implementing the matrices in interval arithmetic involves further substitutions, combinations of terms, estimates and removal of small factors. This additional step requires its own check.

Section 12 illustrates the issue. When \(0<G=g/2\le1/4\), set \(T_0=T/G,\ J_0=J/G,\ X_0=zT_0+kJ_0\). In this calculation \(J_0\) denotes a local variable in the program. Since \(X=zT+kJ\), entry (3,3) contains

\[
\frac{-2gX}{G}=-4GX_0=-2t(T+jk).
\]

The comparison concerns \(2M_{33}/G\). \filetag{57}{Program B} uses the last expression and \filetag{58}{program D} uses the middle one. An earlier version of D omitted a factor of two and overestimated this diagonal entry. Its 1,551 accepted boxes cannot be used for the lower bound. Repeating the subdivision from the root after correction gave 2,187 accepted boxes, eight exclusions and 2,194 bisections in each of the three arithmetic modes. The calculation in B is unchanged.

\Needspace{5.2\baselineskip}
\subsection{Quantities compared}\label{sub:F2}

Use \(\mathfrak d=1,\ d=1\) in Section 12 and \(\mathfrak d=dG\) in Sections 14 and 15. For

\[
m=\frac{z^2 L}{\mathfrak d},\quad
 X=zT+Jx,\quad T=gm,\quad C=VX-U(T+\ell+\omega)
\]

differentiate using \(t_z=2/d,\ J_z=\delta-gz,\ U_z=c,\ E_z=H-gz\). The routine direct computes \(x_t,r_t,\omega_t\) from the chosen polynomials. In Sections 12 and 14 use \(L=1,\ \omega=0\). In Section 15 use \(L=(7+t)/8,\ \omega=(1-d)t^2/6\). Differentiate \(n_B\) and \(f\) separately from their original definitions. The ten entries give

\[
\beta+(Vm-zn_B)/U=0,\qquad T+\ell+(C-VX)/U=-\omega .
\]

Thus completing the square costs \(U v^\top v/(4Vm)\) with \(v=(-m_z,0,-\omega,0)\). In the last diagonal entry the check takes the stated lower bound for \(T/j\) in each section. Its validity requires separate review.

In the comparison of \(M\) in Section 12 omit \(q\delta w/(4t)\) as in \hyperref[eq:12.4]{(12.4)}. One branch of C and all of D use the matrix \(\widehat M\) before the change of variables. On this branch first take

\[
M_{i4}=\widehat M_{i4}-V\widehat M_{i1}\quad(1\le i\le3),\qquad
 M_{44}=\widehat M_{44}-2V\widehat M_{14}+V^2\widehat M_{11}.
\]

Programs B and D divide \(M_{13},M_{23},M_{33}\) by \(G\). At the endpoint \(P_*=0\) divide \(M_{34}\) by \(G\) as well. At \(P_*=z\) multiply \(M_{44}\) by \(G\). Restore the scales before comparing both endpoints with A. Treat \(L=G l_0\) and \(P_*\) as independent for this purpose. Apply \hyperref[eq:12.1]{(12.1)} only on the profile. When \(t+q\) is small, A and C divide the last three mixed entries by \(t+q\). Substitute \(t/(t+q)\) or \(q/(t+q)\) for the unit-interval variable as appropriate.

For Section 14 read the differentiated and regrouped expressions separately in the four coefficient ranges. In Section 15 first use \(\varphi=V/\nu+H,\ \epsilon E=qHJ/V\) and compare the expansion for independent \(q,H\). The mixed terms in \(qH\) must vanish except in entries (2,4) and (3,4). This comparison precedes conversion to Bernstein coefficients. For the middle coefficient the two surviving occurrences of \(qH\) still require the replacements specified in the paper.

\Needspace{5.2\baselineskip}
\subsection{Coefficients and signs}\label{sub:F3}

The routine read extracts specified lines. A restricted Python syntax tree accepts selected integers, rational arithmetic operations and squares. The caller specifies branch values, interval endpoints and normalized coordinates. Quotients of integer coefficients in these expressions represent real interval division. On both sides multiply by common monomials to clear negative powers, then substitute \(j=(1-t)(1-w),\ V=1-dt/2\) and, where applicable, \(G=2-d,\ L=(7+t)/8\). Every nonzero coefficient has an integer numerator and denominator.

Set \(a=1/M_{22},\ A=M_{11}-a M_{12}^2\). After the first elimination we have \(u=M_{13}-a M_{12}M_{23},\ i=M_{14}-a M_{12}M_{24}\). The two diagonal deductions for indices three and four, followed by the mixed deduction, are

\[
aM_{23}^2+u^2/A,\quad aM_{24}^2+i^2/A,\quad
 aM_{23}M_{24}+ui/A .
\]

The routine schur checks the completed squares and determinant separately. In B and D of Section 12, the thermal column uses the preceding scaling, so the first deduction carries the extra factor \(G\).

\begingroup\small
\begin{longtable}{@{}L{212pt}R{68pt}R{138pt}@{}}
\toprule
\bfseries Cumulative stages & \bfseries Identities & \bfseries Matching nonzero coefficients\\
\midrule
\endhead
\bottomrule\endfoot
Section 14 & 96 & 2,568\\
Section 15 & 138 & 3,414\\
Section 12 & 216 & 7,327\\
Completion of squares and determinant & 253 & 7,559\\
\end{longtable}
\endgroup

Finally the script restores the old error in D in a memory copy. In separate tests it changes a pivot coefficient in Section 14, a mixed sign in Section 15 and the determinant scaling. The script requires an error at the specified stage each time. The files used for the proof remain unchanged.

These tests cover the algebraic meaning of the selected assignments. Rounding, branch execution, the source of each variable range, root box coverage and the spectral reduction require separate checks. The script supplies no compiler-level proof of equivalence between the C\# operations and real arithmetic.
\entryheading{Coefficients of two determinants and integer division}{Determinants and division}\label{ap:G}

These checks concern the implementation of rational inequalities in Sections 3 and 16. They can be run independently of the parameter coverage test and the complete arithmetic replay. See the \hyperref[ap:H]{verification guide} for the commands.

\Needspace{5.2\baselineskip}
\subsection{Section 3}\label{sub:G1}

The \filetag{26}{direct convolution} multiplies the entire last row of the three-by-three matrix by \(Q\) and expands its determinant. For comparison with \hyperref[eq:3.12]{(3.12)} use

\[
W=JR-(1+t)k,\qquad U_*=JR+(1+t)\nu xy .
\]

For the two choices of weight the expression read from \filetag{37}{\texttt{energy.cs}} is \(g_0+t\{g_1+ty(g_2+tg_3)\}\). Setting \(u=1-y\) gives agreement with the determinant coefficient by coefficient. Here \(g_2,g_3\) denote \(G_2,G_3\) divided by \(y\). Each of the two rows may use its own \(Q\). The first comparison keeps \(Q\) as an indeterminate.

For the short table substitute \(y=Y/d_1,\ u=Z/d_1\). First multiply by \(D_1\) using only \(Y,Z,d_1\) and their integer powers. Collect terms, check that all exponents are nonnegative and substitute the polynomials in rows A through E. Direct convolution gives degree at most three in \(t\) and degree in \(X\) at most three in row C and five elsewhere. For each of 24 vertex choices, take the four columns

\[
G_0,\qquad G_1,\qquad 2G_1+G_2,\qquad 2G_3+G_2
\]

and multiply by \(D_1\). All 544 integers agree with \filetag{39}{finite differences}. In row A the constant term still requires the cubic lower bound in Section 3. For the other strict terms check endpoint coefficients or the linear term in row C.

\Needspace{5.2\baselineskip}
\subsection{Section 16}\label{sub:G2}

The \filetag{6}{discriminant check} compares polynomials obtained by clearing denominators in different ways. For Sections 12 and 13 start with \((qF-q\xi)C/U-\ell^2\), form the difference in \hyperref[eq:16.3]{(16.3)} and apply \hyperref[eq:16.4]{(16.4)}. Put \(X_1=(2-t+at)(1+t^2)\) with \(a=1-d\). The positive factors needed for comparison with the \filetag{42}{integer expressions} are

\begingroup\small
\begin{longtable}{@{}L{225pt}L{153pt}@{}}
\toprule
\bfseries Difference & \bfseries Multiplier\\
\midrule
\endhead
\bottomrule\endfoot
Section 12 at the endpoint \(G=(1-t)/(1+t)\) & \(8(1+t)^2(2-t)(1+t^2)\)\\
Section 13, A and B & \(8X_1\)\\
Section 13, C & \(96X_1\)\\
Section 13, D & \(8X_1\{2+(2+7a)t\}\)\\
Section 15, \(P(\nu)\) at \(\nu=0,1/3\) & \(96\cdot1440/(1+2\nu)\)\\
\end{longtable}
\endgroup

For Section 14 start from the expression in \hyperref[eq:16.5]{(16.5)},

\[
K_-Y-\ell_+(Y+hK_-),\qquad \ell_+=S-QD_1+q^{2+i}/(4+i)
\]

Multiply this expression and the quantity tested for positivity in the \filetag{32}{direct interval comparison} by \((4+i)160qM(8Gr_0)^2\). Substitute \(G=2-d,\ r_0=2(V+qh)\) and compare the coefficients of both results with the integer expression. Use \(M=10V-8q^2h\) for \(Q_*\) and \(M=9\) for \(Q=4/9\). On \(0\le q,t,d\le1\) we have \(h\le V\), so \(5V-4q^2h\ge V\). In the real identity the maximum in the interval program may therefore be replaced by \(5V-4q^2h\). All three test intervals for \(q\) have positive lower endpoints.

Together the two scripts check 39 identities, 2,606 matching nonzero coefficients and 544 individual integers. Each script also alters two expressions in memory and checks where the error is detected.

\Needspace{5.2\baselineskip}
\subsection{Interpreting division in the compiler}\label{sub:G3}

The \filetag{7}{division check} reads 22 C\# programs with their original interval library. It asks Roslyn, supplied with PowerShell, for the type of every division. The C\# programs under examination are never executed by this test. The recorded environment used PowerShell 7.6.9 and .NET 10. If the compiler references differ, run this check separately in a compatible environment. The \filetag{8}{reference output} lists the source filename, line, result type and expression for every integer quotient, followed by a total.

There are 2,034 interval divisions and 299 integer quotients. Write \(S=2^K\) for the integer scale. The main cases for integer quotients are as follows.

\begin{itemize}
\item For parallel root coordinates \(Sk/r,\ S(k+w)/r\), \filetag{31}{\texttt{coverage.py}} checks that \(r\) is a power of two at most 2048. The left sonic calculation uses denominator eight. These divisions are exact.
\item At non-dyadic endpoints lower bounds such as \(S/5,4S/9,3S/5,4S/5,S/6\) round down and upper bounds such as \((3S+4)/5\) round up. The threshold \(31S/40+1\) is strictly greater than \(31S/40\). The expression \(S/10+1\) relaxes an upper bound.
\item A lower bound on a positive quotient divides the lower end of the nonnegative numerator times \(S\) by the upper end of the positive denominator and rounds down. The upper bound uses the lower end of the denominator and adds that endpoint minus one before division. Capping an upper bound requires an independent bound. The signed floor routine treats negative arguments separately.
\item Other integer divisions occur in square roots, midpoints, grid selection and branch decisions. Rounding during grid construction may change subdivision points. Coverage of the continuous interval follows from the endpoint checks, shared nodes and slope tests.
\end{itemize}

This check can reveal accidental integer division in a real quotient. It does not verify containment of each real quantity by its interval expression or analyze the modified library sources. See the \hyperref[ap:H]{complete replay in three arithmetic modes} for a separate test of those sources.
\entryheading{Verification guide}{Verification guide}\label{ap:H}

Read this guide with the \hyperref[result:main]{main theorem} and \hyperref[sec:17]{Section 17}. Extract the \ArchiveLink{verification archive}{verification archive (ZIP)} and run the commands from its root. The checks work offline. Compiling the mathematical paper is a separate, optional step.

\Needspace{5.2\baselineskip}
\subsection{Levels of verification}\label{sub:H1}

\begingroup\small
\begin{longtable}{@{}L{95pt}L{176pt}L{160pt}@{}}
\toprule
\bfseries Operation & \bfseries What it establishes & \bfseries What remains to check\\
\midrule
\endhead
\bottomrule\endfoot
File integrity & Agreement with the supplied list of SHA-256 digests & Origin of the list and mathematical validity\\
Quick checks & Closed-box assignments, consistency of inputs, source, root boxes and stored results, selected identities & All individual inequalities in the subdivision trees\\
Arithmetic replay & Repetition of the finite tests from source code and inputs & The reduction from the differential equations to the tests and their faithful implementation\\
\end{longtable}
\endgroup

The recorded calculation used Python 3.12, PowerShell 7.6 and .NET 10. The scripts target Python 3.10 or later and PowerShell 7.4 or later. The commands \texttt{python} and \texttt{pwsh} must be available on the search path. PowerShell must be able to compile the supplied C\# files using \texttt{Add-Type}. Keep Python assertions enabled and omit \texttt{-O} and \texttt{-OO}. The arithmetic uses the Python standard library and .NET. It requires no numerical profile solver or computer algebra system.

\Needspace{5.2\baselineskip}
\subsection{Commands}\label{sub:H2}

\smallhead{Quick verification.}\filetag{19}{\texttt{quick.py}} checks the manifest and relative links, three sets of archived records, integer divisions in the source and the 22 auxiliary checks listed below. A message containing ``detected'' in a negative control indicates detection of a deliberately introduced error. Look for the final line beginning ``PASS archive''.

\Needspace{2\baselineskip}
\begin{Commands}
python -B audit/quick.py
\end{Commands}

\smallhead{Integrity after extraction.}The manifest \texttt{SHA256SUMS} covers all distributed files except itself. Recompiling can change the PDF hash. Work in a separate directory when rebuilding.

\Needspace{2\baselineskip}
\begin{Commands}
python -B inspect_files.py
\end{Commands}

\smallhead{Running individual checks.}The \filetag{52}{receipt check} calls \filetag{31}{\texttt{coverage.py}}, reads the stored records and recomputes the short coefficient tables in Sections 3 and 16 and the flux identity of Section 4. The option \texttt{-{}-triple} includes all three interval modes. The option \texttt{-{}-both} includes the first two.

\Needspace{22\baselineskip}
\begin{Commands}
python -B checks/receipts.py --triple
python -B audit/estimates.py
python -B audit/blocks.py
python -B audit/negative.py
python -B audit/interior.py
python -B audit/ends.py
python -B audit/scales.py
python -B audit/third.py
python -B audit/determinants.py
python -B audit/weak.py
python -B audit/correction.py
python -B audit/profile.py
python -B audit/interpolate20.py
python -B audit/partition11.py
python -B audit/comparison.py
python -B audit/cone.py
python -B audit/example.py
python -B audit/reduction.py
python -B audit/outlet.py
python -B audit/energy.py
python -B audit/spectrum.py
python -B audit/signs.py
python -B audit/secants.py
\end{Commands}

\smallhead{Numerical constants.}The script \filetag{11}{\texttt{estimates.py}} checks 170 rational comparisons, with 53 in Section 7, 84 in Section 8, ten in Section 9, six in Section 10 and 17 in Section 19. The \filetag{12}{reference output} is included. The script assumes the analytical reductions to these constants.

\smallhead{Parameter cover.}\filetag{89}{\texttt{partition11.py}} expands all 3,830 parallel roots from the tables. Each box contributes masses \((-1)^{i+j+k}\) at its corners, using 0 for a lower endpoint and 1 for an upper one. Their cumulative sum is the indicator of the box with its upper faces removed. For each domain only its eight outer corner masses remain. Taking closures gives the closed cover. To avoid overlap, only \(\epsilon\le1/512\) is used from the second region of Proposition~\hyperref[result:10.1]{10.1}.

\smallhead{Assignments in Section 11.}\filetag{1}{\texttt{blocks.py}} reads selected acoustic entries, thermal cross terms, five representations of the slope and two derivatives. It checks 63 identities with 2,386 nonzero coefficients. \filetag{15}{\texttt{negative.py}} introduces six errors in memory, one at a time, each of which must be detected. See the \hyperref[ap:D]{derivation}.

\smallhead{Matrices on the full profile.}\filetag{14}{\texttt{interior.py}} reads the seven programs of Sections 12, 14 and 15. It checks 253 identities and 7,559 nonzero coefficients. The \hyperref[ap:F]{assignment notes} document a corrected factor in row D and four negative controls.

\smallhead{Endpoint scalings.}\filetag{9}{\texttt{ends.py}} and \filetag{22}{\texttt{scales.py}} check selected assignments in ten programs from Sections 7--10. They cover 327 identities, 32,403 nonzero coefficients and eight negative controls. See the \hyperref[ap:E]{slope and matrix formulas}.

\smallhead{Determinants and division.}\filetag{26}{\texttt{third.py}} convolves the three-by-three determinant directly and compares 544 integers with the short table of Section 3. \filetag{6}{\texttt{determinants.py}} compares the Section 16 discriminants with the integer polynomials in each region. Together they check 39 identities, 2,606 coefficients and four negative controls. Run \texttt{pwsh -NonInteractive -File audit/divisions.ps1} for the \filetag{8}{list of integer divisions}. See the \hyperref[ap:G]{rounding notes}.

\smallhead{Weak shocks.}\filetag{27}{\texttt{weak.py}} subtracts the flux derivative from the real part of \hyperref[eq:A3]{(A3)} and checks the two squares and remainder in \hyperref[eq:A6.1]{(A6.1)}. Rational arithmetic checks the constants in Lemma 1.1 and the cubic expression, limiting determinant, root intervals and positivity bounds of Theorem 1.2.

\smallhead{Corrected flux.}\filetag{5}{\texttt{correction.py}} differentiates the binary form in \hyperref[eq:16.21]{(16.21)}, then the full flux in the ten real coordinates of the five complex variables to compare with \hyperref[eq:16.18]{(16.18)}. It checks the quadratic part governing subharmonicity at the cutoff, for a total of 16 identities and 339 nonzero coefficients. One negative control replaces \(Q=-Hy\) at the cutoff by \(Q=0\). The hypotheses of the maximum principle and the endpoint signs are analytical issues.

\smallhead{Optimal profile bound.}\filetag{17}{\texttt{profile.py}} differentiates the quotient \(R\) using the vector field of \hyperref[eq:20.4]{(20.4)}. It checks the corrected crossing identity, cubic, quartic, endpoint formulas and extremum of Section~20. It compares 26 identities with 620 nonzero coefficients and checks all 308 transformed coefficients separately. Rational tests cover the extremum bracket and the corrected tail. For both v1.0.0 counterexamples the program brackets the new smaller root and checks all coefficients of the lower comparisons in Section 20.7. The \filetag{87}{independent interpolation} recomputes the entries of \filetag{88}{\texttt{coefficients20.csv}} from the vector field at rational algebraic crossings. Section~20 supplies the comparison and limiting arguments.

\smallhead{Comparison functions.}\filetag{3}{\texttt{comparison.py}} recomputes crossing derivatives, the two expressions in \hyperref[eq:14.5]{(14.5)} and selected scalings in Sections 12--15 from \(\rho'\), \(H'\) and the sources of the right-hand integrals. It checks 54 identities, 323 nonzero coefficients and a further 479 coefficients in 32 tables. Lemma 13.2 needs only 181 integers in three of the tables. The function \(\texttt{slopes()}\) reconstructs \hyperref[eq:13.11]{(13.11)} and its sharp constants. The function \(\texttt{cert()}\) convolves the original power coefficients with binomial coefficients. Negative controls alter a coefficient difference, a sign and boundary vanishing. Check the comparison direction and applicability of the endpoint limits in the paper.

\smallhead{Pointwise formula.}\filetag{4}{\texttt{cone.py}} checks directional derivatives, the root formula, the corrected complex flux and the frozen upstream flux in Theorem 16.6. It covers 15 identities and 646 nonzero coefficients, reusing definitions from \filetag{5}{\texttt{correction.py}}. Section 16.9 treats the direction of minimization on the closed cone, monotonicity at jumps and existence of the upstream limit.

\smallhead{Counterexample for the uncorrected flux.}\filetag{13}{\texttt{example.py}} obtains the example in Proposition 16.7 from the real quadratic form in \hyperref[eq:4.2]{(4.2)}. It extracts the Hessian of the ternary form and checks principal minors after subtracting \(I/3\) from the three endpoint matrices. Rational bounds on \(s_p,\ell\) and on both completions of squares, and the negative sign in \hyperref[eq:16.34]{(16.34)}, are also checked. There are seven identities and 95 nonzero coefficients.

\smallhead{Spectral reduction.}\filetag{20}{\texttt{reduction.py}} starts with the three conservation fluxes in physical units, keeping the velocity shift. It checks variations of the conserved variables and internal energy, \hyperref[eq:A3]{(A3)}, \hyperref[eq:A4]{(A4)}, the frozen characteristic equation, the jump at zero, the two-dimensional variational equation of the original operator, the adjoint system \hyperref[eq:A7]{(A7)} and the derivative of the primitive. These are 40 identities and 176 nonzero coefficients. Section 1 establishes the Sobolev class of the integrated variables and the selection of decaying modes.

\smallhead{Downstream traces.}\filetag{16}{\texttt{outlet.py}} retains the frequency in \hyperref[eq:5.4]{(5.4)}, checks two limiting vectors at zero and the table of three forms. Two independent vectors test the bilinear identity \hyperref[eq:5.8]{(5.8)} and all coefficient differences in \(2\Phi-m\mathsf H_+\) at the cutoff. There are 63 identities and 174 nonzero coefficients. The sign follows from Section 5.4 and decay to the right.

\smallhead{Two weights.}\filetag{10}{\texttt{energy.py}} checks the identity for two weights and its single-weight specialization from \hyperref[eq:A3]{(A3)}. It checks 12 identities with 160 nonzero coefficients. The \hyperref[ap:C]{local identity} retains all junction terms.

\smallhead{Spectrum and resolvent.}\filetag{25}{\texttt{spectrum.py}} derives \hyperref[eq:17.2]{(17.2)} and \hyperref[eq:17.3]{(17.3)} from the conservation fluxes. Substitution of \(\lambda=-a r+\beta r^2\) in the fifth-degree spatial characteristic polynomial checks \(\beta\) at order four. The script compares projected slopes and the six slow-mode counts in Section 17.4.3. At high frequency it checks \hyperref[eq:17.14]{(17.14)}, the polynomial and first root corrections in \hyperref[eq:17.16]{(17.16)}, the sources in \hyperref[eq:17.18]{(17.18)} and localized plane waves. Both \(V'\) signs are read from the \filetag{73}{actual English \LaTeX{}}. A reversed sign in transposition must be detected. The 64 identities with 169 nonzero coefficients include the algebraic change of Evans coordinates at nonzero frequency. Section 17 proves the half-line matching, range codimensions, fast and slow differential inequalities and resolvent norm estimates.

\smallhead{Choice of columns.}\filetag{24}{\texttt{signs.py}} uses \hyperref[eq:17.9]{(17.9)} and \hyperref[eq:17.10]{(17.10)} for Section 17.4.2. The four acoustic curves and the two contact curves are strictly ordered within each group. Counting the intervals between curves, their exteriors and the curves themselves gives \(9\cdot5=45\) possibilities. The script selects both strictly decaying and bounded columns using the proved comparisons of projected slopes.

\smallhead{Profile secants.}\filetag{23}{\texttt{secants.py}} checks the secant equation from \hyperref[eq:B1]{(B1)}, the coefficients in \(M_{zz}\), the scaling in \hyperref[eq:B3]{(B3)} and the tangent, root and variable changes in \hyperref[eq:B5]{(B5)}--\hyperref[eq:B7]{(B7)}. There are 24 identities and 353 nonzero coefficients. It also checks the former undefined input to \hyperref[eq:B6]{(B6)}, the four initialization formulas and 16 transformed input rows. Section~2 proves monotonicity and convexity.

\Needspace{5.2\baselineskip}
\subsubsection{Short trial run}

\Needspace{2\baselineskip}
\begin{Commands}
python -B checks/replay.py new-smoke --smoke --jobs 2
\end{Commands}

The script copies the source into a new directory, rebuilds the Section 3 short table and three interval rows, checks polarization in Section 4, the scalar comparisons and identity between the two proofs in Section 13, and the interval and integer comparisons in Section 16. It also tests selected entries from Sections 12--15. The message ``PASS smoke only'' confirms only this subset. For a \textbf{complete replay with one arithmetic mode}, use the following command. It runs all 95 interval rows, the short table, the flux identity, all matrix comparisons, both polynomial computations, their identity checks and the supplemental Section 16 calculations. It checks the new logs, without copying the archived logs. Require exit code zero and ``PASS fresh arithmetic replay 1 interval mode(s)''.

\Needspace{2\baselineskip}
\begin{Commands}
python -B checks/replay.py new-full --modes 1 --jobs 6
\end{Commands}

\smallhead{Replay with three arithmetic modes.}The destination must not already exist. The option \texttt{-{}-jobs} limits simultaneous tables, while \texttt{-{}-threads} caps the number of workers inside each parallel table and defaults to one. Time depends heavily on the processor and concurrency.

\Needspace{2\baselineskip}
\begin{Commands}
python -B checks/replay.py new-triple --modes 3 --jobs 6
\end{Commands}

Optionally run \filetag{18}{\texttt{progress.py}} in another shell while the replay is running. After checking source and inputs it compares completed rows and completed initial boxes in parallel rows. It reports accepted leaves, exclusions, bisections and attempted slabs. Some tables use no slabs. The number of slab attempts per accepted leaf varies too much to estimate remaining time directly.

\Needspace{2\baselineskip}
\begin{Commands}
python -B audit/progress.py new-triple --modes 3
\end{Commands}

After a successful replay compare the source files, input tables and records sorted by initial coordinates. For a three-mode run, \filetag{90}{\texttt{revision.py}} also checks the full end summaries, including the maximum depths and grid units, against the \filetag{91}{revision record}. It normalizes the thread limit and order of completion.

\Needspace{3\baselineskip}
\begin{Commands}
python -B checks/compare.py new-triple --modes 3
python -B audit/revision.py new-triple
\end{Commands}

Mode 1 uses the integer interval operations in the C\# files. Mode 2 adds a run replacing multiplication by \filetag{51}{\texttt{product.txt}}. Mode 3 further adds the \filetag{41}{guarded library}, which checks for empty intervals when reading endpoints, verifies integer floor and ceiling quotients by multiplication and compares square roots with consecutive squares. All three share mathematical formulas, profile enclosures and branching logic. Their agreement covers only part of the implementation.

\smallhead{A single input row.}To keep the distributed records unchanged, work in a replay copy such as \texttt{new-smoke}. Supply the input table name without its \texttt{.plan} extension after \texttt{-Section} and the name from its first column after \texttt{-Case}.

\Needspace{3\baselineskip}
\begin{Commands}
pwsh -File new-smoke/checks/verify.ps1 -Section energy -Case energy_high
pwsh -File new-smoke/checks/verify.ps1 -Section energy -Case energy_high -Guarded
\end{Commands}

\smallhead{Replay retained from v1.0.0.}The \filetag{21}{original comparison} used \texttt{-{}-modes 3 -{}-jobs 7 -{}-threads 2} on 17 December 2026 (UTC+09:00). All 76 jobs completed. The 59 files in \texttt{checks/} are unchanged in \ReleaseTag. Each mode matched 95 rows including the 3,830 individually recorded parallel boxes, compared by coordinates. All 27 supplementary records matched. The \hyperref[ap:F]{correction of row D in Section~12} predates v1.0.0. Each mode gives 2,187 accepted leaves, eight exclusions and 2,194 bisections for that row.

For \ReleaseTag{} we reran all 76 jobs with \texttt{-{}-modes 3 -{}-jobs 6 -{}-threads 2}. Each mode matched all 95 rows and all 3,830 parallel boxes. All 27 supplementary records matched.

Replay recomputes the subdivisions. The final comparison operates at the level of recorded rows and initial boxes. The comparison report does not record every intermediate node of each recursive tree. The common formulas and branches require independent mathematical review. If a complete three-mode run is available, combine the quick checks and both comparisons with one command.

\Needspace{2\baselineskip}
\begin{Commands}
python -B audit/quick.py --compare new-triple
\end{Commands}

\Needspace{5.2\baselineskip}
\subsection{From the paper to the programs}\label{sub:H3}

The \hyperref[ap:A]{ten-entry table} derives the flux from \hyperref[eq:A7]{(A7)} and compares \hyperref[eq:4.2]{(4.2)} and \hyperref[eq:16.1]{(16.1)} by 102,960 integer polarization tests. For Sections 12--15 it substitutes each choice of weights and restores the omitted nonnegative terms before comparing 2,545,920 entries. It documents the degrees, denominators and polarization rules.

\begingroup\small
\begin{longtable}{@{}L{42pt}L{129pt}L{260pt}@{}}
\toprule
\bfseries Section & \bfseries Input or program & \bfseries Mathematical reduction to review\\
\midrule
\endhead
\bottomrule\endfoot
1--2 & Analytical argument & Reflection and rescaling, integrated variables and operator domain, frequency limits, \hyperref[eq:B1]{(B1)}--\hyperref[eq:B7]{(B7)}\\
3 & \filetag{39}{Short table} and \filetag{38}{interval rows} & Matrix in \hyperref[eq:3.12]{(3.12)}, 24 vertex choices and the alternative interval proof\\
4--6 & \filetag{28}{\texttt{arc.cs}} and related programs & Flux derivative \hyperref[eq:4.2]{(4.2)}, matrix \hyperref[eq:4.11]{(4.11)}, trace comparison \hyperref[eq:5.2]{(5.2)}, two uses of \hyperref[eq:5.3]{(5.3)}, cutoff cost \hyperref[eq:5.10]{(5.10)} and slope condition \hyperref[eq:6.8]{(6.8)}\\
7 & \filetag{59}{\texttt{sonic.plan}} & Junction between the left and right pieces and nonnegative weight jumps\\
8 & \filetag{44}{\texttt{inlet.plan}} & Inlet and middle interval, with an analytical estimate on the far right\\
9 & \filetag{53}{\texttt{small.plan}} and \filetag{34}{\texttt{edge.plan}} & Identical coefficient intervals on both pieces and matching of the weights at the midpoint\\
10 & \filetag{62}{\texttt{thin.plan}} & Two scalings and four cases in the larger regime\\
11 & \filetag{31}{\texttt{coverage.py}}, \filetag{89}{\texttt{partition11.py}} & Closed-box coverage, interfaces after changes of coordinates and validity of each exclusion\\
12 & \filetag{56}{\texttt{smooth.plan}} & Corners and admissible relaxations on four subregions\\
13 & \filetag{29}{\texttt{bernstein.py}}, \filetag{30}{\texttt{coefficients.py}}, \filetag{43}{\texttt{identity.py}} & Separate affine dependence or quadratic Bernstein expansion, denominator signs, degrees and strict inequalities\\
14 & \filetag{49}{\texttt{middle.plan}} & Original and simplified computations on the same four closed intervals\\
15 & \filetag{47}{\texttt{low.plan}} & Two formulas for low conductivity\\
16 & \filetag{42}{\texttt{halfplane.py}} and \filetag{33}{\texttt{direct.ps1}} & Supplementary comparisons in 16.1--16.5, cutoff and fixed-wave continuation in 16.6--16.7, corrections via the \filetag{5}{two-dimensional system} and \filetag{4}{root formula} in 16.8--16.9, and a failure of the original flux in 16.10\\
17 & \filetag{25}{\texttt{spectrum.py}} & Coverage of all coefficients and strengths, range at zero, number of slow modes and two-sided resolvent bounds\\
18 & Analytical argument & Feasibility of a temperature weight and boundary terms at degenerate endpoints\\
19 & Direct substitution of four rational numbers & Long-interval limit, common exponential weights, slowly varying corrections at threshold and a full-line obstruction\\
20 & \filetag{17}{\texttt{profile.py}}, \filetag{87}{\texttt{interpolate20.py}} & Comparison at fixed coefficients and different strengths, critical endpoints and sharpness\\
\end{longtable}
\endgroup

In Section 11 the original coordinate tables band, border, mid, narrow, regular and ratio0 through ratio4 use \filetag{28}{\texttt{arc.cs}}. Under the change of variables \hyperref[eq:11.2]{(11.2)}, transition uses \filetag{65}{\texttt{transition.cs}}, while outlet and fast use \filetag{50}{\texttt{outlet.cs}}. The middle part of Section 8 uses the same steps in \filetag{45}{\texttt{inlet\_body.cs}} with the endpoint treatment of that section.

\Needspace{5.2\baselineskip}
\subsection{Reading the records}\label{sub:H4}

Each .plan row starts with a record name, a program name and the integer parameters. See \filetag{84}{normal}, \filetag{78}{four} and \filetag{79}{guarded} for the row logs. Their first line gives the actual input, their second the SHA-256 hash of the source before compilation after removing carriage returns, and their last line must report ``result 0''. Output order and worker counts may vary. Comparison is by initial coordinates.

Every accepted bisection tree consists of leaves that pass strict tests or have justified exclusions or reassignments, and internal nodes with two successful children. For a single tree,

\[
\#\{\text{accepted leaves}\}+\#\{\text{excluded or reassigned leaves}\}
 =1+\#\{\text{bisections}\}.
\]

The coverage script compares rational breakpoints and checks containment of whole closed boxes. There are 704 closed cells in the original enclosure and 27 in transformed coordinates. The \filetag{74}{standard record} totals 35,010,350 accepted leaves, 11,303,951 excluded or reassigned leaves and 46,310,411 bisections. The tests include strengthened inequalities and overlapping regions. They do not count distinct physical waves. Slab attempts include unsuccessful attempts on parent boxes that were subsequently subdivided.

The \filetag{75}{three modes} agree row by row. The \filetag{86}{receipt summary} gives all counts.

Section 13 treats the four leading principal minors of 164 matrices and five scalar polynomials. Each of the two implementations checks \(10\,921\,941\) coefficient signs. Negative interpolation nodes are used only for polynomials with proved degree bounds. Agreement at sufficiently many distinct nodes gives equality by the two degree bounds in Section 13.6.1. The first line of each \texttt{identity\_*.txt} file gives the SHA-256 digests of the raw bytes of the three Python programs.

\Needspace{5.2\baselineskip}
\subsection{Priorities for independent review}\label{sub:H5}

\begin{itemize}
\item The reversible changes using \hyperref[eq:A4]{(A4)} and the duality with \hyperref[eq:A7]{(A7)} concern nonzero frequencies. Work in the original domain for the kernel and generalized kernel at zero.
\item Use the endpoint coefficients in \hyperref[eq:B3]{(B3)} and \hyperref[eq:4.3]{(4.3)}. In Section 14 near \(\epsilon>1\) use the current piecewise constant bounds.
\item Verify that each relaxation at a vertex decreases the form being bounded below. The upper loss bounds may vary by vertex. Concavity applies to the true matrix before relaxation.
\item The two coverage counts in Section 11 show that the tables leave no geometric gaps. The monotonicity implied by each leaf test and the opposite sign at the cutoff come from the proof.
\item Proposition 16.4 changes the right boundary condition on a fixed shock. The low-frequency limit and the high-frequency bounds must hold along the entire deformation. This argument shares local inequalities with continuation from weak shocks in Section 1.
\item Theorem 16.6 uses all local data at nonzero purely imaginary frequencies. The bounds in \hyperref[eq:16.28]{(16.28)} come from the real and imaginary parts. In Section 16.9.2 the minimization is on a closed cone, so only one-sided variations are available on its boundary.
\end{itemize}

\Needspace{5.2\baselineskip}
\subsection{Rebuilding the paper}\label{sub:H6}

The \filetag{66}{archived source} is for the GitHub edition~\ReleaseTag{}. The present revision expands the citations and leaves the mathematical argument and computations unchanged. Use a current TeX Live installation with pdf\LaTeX{} and the newtx fonts. Work in a copy of the \texttt{latex} directory.

\Needspace{7\baselineskip}
\begin{Commands}
Copy-Item -Recurse -LiteralPath latex -Destination new-typeset
Push-Location -LiteralPath new-typeset
pdflatex -interaction=nonstopmode -halt-on-error -no-shell-escape main.tex
pdflatex -interaction=nonstopmode -halt-on-error -no-shell-escape main.tex
pdflatex -interaction=nonstopmode -halt-on-error -no-shell-escape main.tex
Pop-Location
\end{Commands}

Compile three times to resolve all links and the contents. Alternatively run \texttt{latexmk -pdf main.tex} in the copy. This builds one PDF. The optional file \texttt{edition-settings.tex} supplies the archive digest and a release address when available. See \texttt{latex/README.md}. The arithmetic replay does not require TeX.

\Needspace{5.2\baselineskip}
\subsection{Two calculations for Section 3}\label{sub:H7}

Recompute the table in the paper independently. Its three-by-three matrix uses a larger \(Q\). First use affinity to remove \(v,p,h_*\). The script constructs the matrix from \(JR\) and \(\nu x\), then expands its determinant directly. Compare the output with the \filetag{76}{544 coefficients}. Only integers and fractions are used. Section 3.7.4 proves the interpolation degree bound.

\Needspace{2\baselineskip}
\begin{Commands}
python -B checks/energy_table.py
\end{Commands}

For comparison with \filetag{37}{\texttt{energy.cs}}, here is the earlier interval argument. It retains \(Q\) from Section 3.7.3 without replacing it by a bound depending only on \(y\). Denote the smaller vertex set used in this argument by (3.13a).

\smallhead{Reduction to endpoints.}For fixed \(v,y,t\) the quantities \(W,C,U_*,E_*\) are affine in \((p,h_*)\) and \(W^2+Q(JC^2+vCW)\) is positive semidefinite. Thus \(G\) is concave. It suffices to check

\[
\begin{array}{c|cc}
 &p&h_*\\\hline
 p\ge1/4 &1/4,\ \min(v,u/y)&0,\ v-p\\
 p\le1/4 &0,\ \min(1/4,u/y)&0,\ v-p .
 \end{array} \tag{3.13a}
\]

These vertices bound a concave function and need not be attained on a profile. The first row has \(y\le4/5\). When \(y\ge31/40\) in that row, \(gx/2+k\le u,\ a\ge y/(4u)\) gives

\[
t\le\frac{16}3u\frac{1-a}{a}
 \le\frac{16}3 u\frac{5u-1}{y}\le\frac{16}3\frac9{40}\frac18\frac{40}{31}<1/5.
\]

This bound depends only on \(y\), so the endpoint reduction still applies.

Write \(D=Qv^2/4,\ G(t)=\sum_{i=0}^3 G_i t^i\). Expansion gives

\[
\begin{aligned}
 G_0&=(1-D)(2U_0-W_0^2-E_*)-Q(C+vW_0/2)^2,\\
 G_1&=2U_0-QC^2+2(1-D)U_1-(2W_0+QvC)W_1-(2-D)E_*,\\
 G_2&=2U_1+2(1-D)U_2-W_1^2-E_*,\qquad G_3=2U_2 .
 \end{aligned}\tag{3.14}
\]

For all endpoints in (3.13a) except \(p=0\), the \filetag{37}{two-variable test} and \filetag{38}{three input rows} check

\[
G_0>0,\quad G_1>0,\quad G_3\ge0,\qquad
 G_2\ge0\ \text{or}\ 4G_1G_3>G_2^2 .
\]

On the first row for \(y>31/40\) one may also use \(G_1+G_2/5>0\) in place of the last alternative. Hence \(G_1+G_2t+G_3t^2>0\). On \(v\in[1/2,1]\) the program uses three initial regions, corresponding to the first row and to the two cases \(p=1/4,\ 0\le y\le4/5\) and \(p=u/y,\ 4/5\le y\le1\) of the second row. In the code U1, U2, W1, E, g2 and g3 denote the corresponding quantities divided by \(y\). If \(p=u/y\) then \(a/y=1/y\), bounded also at \(y=1\). If the interval for \(y\) includes zero, enclose the upper endpoint in the first row using \(p\le v\) and \(\min(v_{\min},u_{\min}/y_{\max})\le p\). The three rows test 194, 68 and 34 subboxes, respectively.

\smallhead{Limiting endpoint \(p=0\).}Only the second row is needed. Keep \(0<y<1\), as on the open profile. Here \(U_0=b_2+h_*,\ C=\nu+1-2\nu y\). At \(h_*=0\) we have \(W_0=b_2\) and

\[
2U_0-W_0^2=1-v^2(1-8y/5)^2\ge(8y/5)(2-8y/5).
\]

The expression \(C+vW_0/2\) is affine in \(y\), lies between \(-1\) and \(3(1-y)\), and is nonnegative for \(y\le1/2\). When it is nonnegative, \(G_0>0\) follows from

\[
(1-y/12)(8/5)(2-8y/5)-3(1-y)^2>0.
\]

The left side is a concave quadratic positive at both endpoints. When the affine expression is negative, use \((8y/5)(2-8y/5)\ge16/25\) for \(y\ge1/2\). At \(h_*=v\) we have \(W_0=1+3vy/5\) and \(2U_0-W_0^2=1+2vy-9v^2y^2/25\ge1\). Now \(C+vW_0/2\) lies between \(-1\) and \(7(1-y)/2\), hence \(Q(C+vW_0/2)^2\le\max(1/3,49/81)<11/12\).

Finally the derivative of \(G_1\) with respect to \(h_*\) equals \(2+(2-v^2 y/6)y-2u\nu y\ge2-4uy>0\). Also \(G_2\) is nondecreasing and \(G_3=0\). Taking \(h_*=0\) gives \(G_2=\nu y(2-\nu y)\ge0\) and

\[
G_1=2b_2(1-\nu y)+\nu y(2-v^2y/6)-yC(C+v\nu y)/3 .
\]

For \(\nu y\le1\) use \(0\le C\le C+v\nu y\le\nu+1\) and \(11\nu/6>(\nu+1)^2/3\). For \(\nu y>1\) the first two terms sum to at least \(16/5-41\nu y/30\). If \(C\ge0\) then \(\nu y\le3/2,\ C\le1,\ C+v\nu y\le2\). If \(C<0\) then \(C(C+v\nu y)\le1\). In both cases \(G_1\) remains strictly positive. This proves \hyperref[eq:3.11]{(3.11)}.
\clearpage
\entryheading{File index}{File index}\label{ap:I}
\noindent
The paths below are relative to the root of the \hyperref[app:files]{extracted archive}.
The index covers the programs, records and sources cited in these appendices.
The full inventory and checksums are in \texttt{SHA256SUMS}.
\setlength{\columnsep}{1.25em}
\begin{multicols}{2}\raggedcolumns\raggedright\footnotesize
\par\addvspace{.65em}\noindent\textbf{Auxiliary checks}\par\nobreak
\fileentry{1}{audit/blocks.py}
\fileentry{2}{audit/blocks.txt}
\fileentry{88}{audit/coefficients20.csv}
\fileentry{3}{audit/comparison.py}
\fileentry{4}{audit/cone.py}
\fileentry{5}{audit/correction.py}
\fileentry{6}{audit/determinants.py}
\fileentry{7}{audit/divisions.ps1}
\fileentry{8}{audit/divisions.txt}
\fileentry{9}{audit/ends.py}
\fileentry{10}{audit/energy.py}
\fileentry{11}{audit/estimates.py}
\fileentry{12}{audit/estimates.txt}
\fileentry{13}{audit/example.py}
\fileentry{14}{audit/interior.py}
\fileentry{87}{audit/interpolate20.py}
\fileentry{15}{audit/negative.py}
\fileentry{16}{audit/outlet.py}
\fileentry{89}{audit/partition11.py}
\fileentry{17}{audit/profile.py}
\fileentry{18}{audit/progress.py}
\fileentry{19}{audit/quick.py}
\fileentry{20}{audit/reduction.py}
\fileentry{21}{audit/replay.txt}
\fileentry{90}{audit/revision.py}
\fileentry{91}{audit/revision.txt}
\fileentry{22}{audit/scales.py}
\fileentry{23}{audit/secants.py}
\fileentry{24}{audit/signs.py}
\fileentry{25}{audit/spectrum.py}
\fileentry{26}{audit/third.py}
\fileentry{27}{audit/weak.py}
\par\addvspace{.65em}\noindent\textbf{Arithmetic and inputs}\par\nobreak
\fileentry{28}{checks/arc.cs}
\fileentry{29}{checks/bernstein.py}
\fileentry{30}{checks/coefficients.py}
\fileentry{31}{checks/coverage.py}
\fileentry{32}{checks/direct.cs}
\fileentry{33}{checks/direct.ps1}
\fileentry{34}{checks/edge.plan}
\fileentry{35}{checks/edge\_left.cs}
\fileentry{36}{checks/edge\_right.cs}
\fileentry{37}{checks/energy.cs}
\fileentry{38}{checks/energy.plan}
\fileentry{39}{checks/energy\_table.py}
\fileentry{40}{checks/flux.py}
\fileentry{41}{checks/guard.txt}
\fileentry{42}{checks/halfplane.py}
\fileentry{43}{checks/identity.py}
\fileentry{44}{checks/inlet.plan}
\fileentry{45}{checks/inlet\_body.cs}
\fileentry{46}{checks/inlet\_start.cs}
\fileentry{47}{checks/low.plan}
\fileentry{48}{checks/matrices.py}
\fileentry{49}{checks/middle.plan}
\fileentry{50}{checks/outlet.cs}
\fileentry{51}{checks/product.txt}
\fileentry{52}{checks/receipts.py}
\fileentry{53}{checks/small.plan}
\fileentry{54}{checks/small\_left.cs}
\fileentry{55}{checks/small\_right.cs}
\fileentry{56}{checks/smooth.plan}
\fileentry{57}{checks/smooth\_b.cs}
\fileentry{58}{checks/smooth\_d.cs}
\fileentry{59}{checks/sonic.plan}
\fileentry{60}{checks/sonic\_left.cs}
\fileentry{61}{checks/sonic\_right.cs}
\fileentry{62}{checks/thin.plan}
\fileentry{63}{checks/thin\_e.cs}
\fileentry{64}{checks/thin\_s2.cs}
\fileentry{65}{checks/transition.cs}
\par\addvspace{.65em}\noindent\textbf{Paper source}\par\nobreak
\fileentry{66}{latex/main.tex}
\fileentry{67}{latex/sections/00-theorem.tex}
\fileentry{68}{latex/sections/01-reduction.tex}
\fileentry{69}{latex/sections/03-energy.tex}
\fileentry{70}{latex/sections/04-flux.tex}
\fileentry{71}{latex/sections/05-outlet.tex}
\fileentry{72}{latex/sections/16-halfplane.tex}
\fileentry{73}{latex/sections/17-conclusion.tex}
\par\addvspace{.65em}\noindent\textbf{Calculation records}\par\nobreak
\fileentry{74}{logs/coverage\_normal.txt}
\fileentry{75}{logs/coverage\_triple.txt}
\fileentry{76}{logs/energy\_table\_all.txt}
\fileentry{77}{logs/flux\_all.txt}
\fileentry{78}{logs/four}
\fileentry{79}{logs/guarded}
\fileentry{80}{logs/matrices\_12.txt}
\fileentry{81}{logs/matrices\_13.txt}
\fileentry{82}{logs/matrices\_14.txt}
\fileentry{83}{logs/matrices\_15.txt}
\fileentry{84}{logs/normal}
\fileentry{85}{logs/normal/smooth\_d.txt}
\fileentry{86}{logs/receipts\_triple.txt}
\end{multicols}
\end{document}